\documentclass[aps,prx,twocolumn,superscriptaddress,amsmath,amssymb,longbibliography,floatfix]{revtex4-2}

\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{amsthm}
\usepackage{mathtools}
\usepackage{bm}
\usepackage{braket}
\usepackage{booktabs}
\usepackage{graphicx}
\usepackage{microtype}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue]{hyperref}

\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}[section]
\newtheorem{proposition}{Proposition}[section]
\newtheorem{corollary}{Corollary}[section]
\theoremstyle{definition}

\theoremstyle{remark}

\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\wt}{\operatorname{wt}}
\newcommand{\OSR}{\operatorname{OSR}}
\newcommand{\rad}{\operatorname{rad}}

\newcommand{\LS}{\mathrm{LS}}

\newcommand{\poly}{\operatorname{poly}}
\newcommand{\polylog}{\operatorname{polylog}}

\begin{document}

\title{Constant-Depth Single-Shot Quantum Error Correction and Tight-Area Universal Fault-Tolerant Quantum Computation in Two Dimensions}

% === ARCHIVE:META:BEGIN ===
\author{Shuaifan Cao}
\affiliation{State Key Laboratory of Surface Physics, Institute of Nanoelectronics and Quantum Computing, and Department of Physics, Fudan University, Shanghai 200433, China}
\affiliation{Shanghai Buchou Quantum Technology Co., Ltd.}
\author{Xinyang Yu}
\affiliation{State Key Laboratory of Surface Physics, Institute of Nanoelectronics and Quantum Computing, and Department of Physics, Fudan University, Shanghai 200433, China}
\affiliation{Shanghai Buchou Quantum Technology Co., Ltd.}
\author{Xiaopeng Li}
\email[Corresponding author: ]{xiaopeng\_li@fudan.edu.cn}
\affiliation{State Key Laboratory of Surface Physics, Institute of Nanoelectronics and Quantum Computing, and Department of Physics, Fudan University, Shanghai 200433, China}
\affiliation{Shanghai Buchou Quantum Technology Co., Ltd.}
\date{\today}
% === ARCHIVE:META:END ===

\begin{abstract}
Two-dimensional nearest-neighbor hardware faces two fundamental spacetime barriers: standard planar topological stabilizer codes require $\Theta(d)$ rounds of direct syndrome readout to suppress measurement errors to failure probability $e^{-\Omega(d)}$ at fixed noise rates, and constant-depth parallel universal logic appears obstructed by planar wiring congestion. We establish matching upper and lower spacetime bounds for planar quantum storage and parallel universal computation under separate unconditional local-stochastic input and circuit noise. Direct local nondemolition readout on any two-dimensional local stabilizer family requires $t\ln(1/q)=\Omega(\min\{d,\ln(1/\epsilon)\})$ layers at fixed input noise and small residual strength. Replacing direct stabilizer readout with fixed-order noncommuting local gauge measurements along recursively encoded planar Bell wires yields a static two-dimensional subsystem memory with $k,d_{\mathrm{dressed}}=\Theta(n)$, $kd_{\mathrm{dressed}}=\widetilde{\Theta}(N)$, constant quantum depth per cycle, uniform multi-round spatial residual suppression, and optimal classical feedback latencies of $\Theta(\log_2 n)$ globally and $\Theta(L_{\mathrm{mem}})$ on a unit-speed mesh. Under instantaneous global classical feedback, a strictly single-layer planar nearest-neighbor processor executes arbitrary permutations, disjoint Clifford matchings, and simultaneous independent $I,T,T^\dagger$ gates in $O(1)$ quantum depth per logical layer using $\widetilde{O}(k^2)$ sites at minimum capacity. A locality-free execution converse proves that any fixed Pauli subsystem interface on common hardware with conditioned separable initial ancillas serving all directed partial CNOT matchings at constant physical Bell overlap obeys $t_Q N_{\mathrm{peak}}^{(D-1)/D}=\Omega_D(k)$---forcing $\Omega(k^2)$ planar area at constant depth---while a distance-one noiseless coherent-clock nonstabilizer encoding achieves $\widetilde{O}(k^{3/2})$ planar area, proving that Pauli interface structure is mathematically essential.
\end{abstract}

\maketitle

% =========================================================================
\section{Introduction and Architectural Landscape}
\label{sec:intro}
% =========================================================================

\subsection{Motivation and comparison with prior architectures}
\label{sec:motivation}

Fault-tolerant quantum architectures embedded in a two-dimensional (2D) plane with nearest-neighbor interactions are governed by sharp trade-offs among quantum circuit depth $t_Q$, spatial footprint $N_{\mathrm{peak}}$, classical feedback latency $t_C$, and code distance $d$. In planar topological stabilizer codes such as the surface code~\cite{Kitaev2003,DKLP2002,Fowler2012}, an error string of arbitrary length flips check outcomes only near its endpoints; a constant number of faulty readout bits at those endpoints can therefore disguise a long error chain. Standard planar error correction overcomes this ambiguity by repeating syndrome measurements for $\Theta(d)$ rounds to achieve exponentially small logical failure rates and decoding a three-dimensional spacetime history~\cite{DKLP2002,Fowler2012}, while Bravyi and Terhal~\cite{BravyiTerhal2009} linked this geometric vulnerability to a constant energy barrier in local 2D stabilizer Hamiltonians.

Single-shot quantum error correction---suppressing residual errors from a single constant-depth batch of noisy measurements---was pioneered in three-dimensional (3D) local subsystem codes such as gauge color codes~\cite{Bombin2015,Campbell2019} and 3D subsystem toric codes~\cite{KubicaVasmer2022,Bridgeman2023}, and independently achieved on non-local expander and quantum Tanner low-density parity-check (qLDPC) codes~\cite{FGL2018,PK2022,LZ2022a,LZ2022b,GPT2022,Gu2024,Bharti2026,ZhaoHanLiu2026}. On strictly 2D planar hardware, however, long-range checks face geometric separator obstructions~\cite{BPT2010,Bravyi2011,BaspinKrishna2022a,BaspinKrishna2022b,DBT2021}. Recent advances have narrowed this divide from several directions: Pattison, Krishna, and Preskill~\cite{PKP2025} simulated sparse outer codes in the plane with near-linear space at growing outer-cycle depth; Choe and K\"onig~\cite{ChoeKonig2025} compiled arbitrary $n$-qubit circuits into constant-factor-depth local circuits preserving local-stochastic noise using $O(n^2\log^3 n)$ qubits in a thickened quasi-2D slab (or $O(n^{3/2}\log^3 n)$ in 3D); and Harley and K\"onig~\cite{HarleyKonig2026} realized one-shot constant-time planar Bell-pair generation over distance $R$ on a $\Theta(R)\times\Theta(\polylog R)$ 2D grid. In parallel, universal fault-tolerant logic has advanced through $\Theta(d)$-depth 2D non-Abelian domain-wall sweeps~\cite{Davydova2026}, constant-depth 2D non-Abelian Clifford-hierarchy gates~\cite{WarmanSN2025}, and single-shot code-switching or path-graph surgery on higher-dimensional and non-planar qLDPC codes~\cite{GCZ2025,Tan2025,LiPreskillXu2025,Gill2026}.

Despite these developments, four structural questions on strictly single-layer 2D nearest-neighbor hardware remained unresolved:
(i) whether direct local readout of planar stabilizers carries a rigorous active-readout depth lower bound even under adaptive, redundant check schedules;
(ii) whether a \emph{static} 2D local-gauge subsystem code can perform repeatable single-shot correction in $t_Q=O(1)$ from arbitrary initial gauges while preserving $kd_{\mathrm{dressed}}=\widetilde{\Theta}(N)$ and controlling spatial residual support across arbitrary horizons;
(iii) how classical feedback latency scales once quantum extraction is reduced to $O(1)$ depth, and whether strictly planar nearest-neighbor hardware supports constant-quantum-depth parallel universal logic (including arbitrary matchings and simultaneous $T^{\pm 1}$ gates) in $\widetilde{O}(k^2)$ total area; and
(iv) whether quadratic planar area is fundamentally unavoidable at constant quantum depth for all fixed Pauli subsystem encodings, even with nonlocal gauge groups, non-Clifford adaptive instruments, and instantaneous classical communication.

\begin{table*}[t]
\centering
\footnotesize
\setlength{\tabcolsep}{4pt}
\caption{Summary of the main spacetime scaling laws established in this work under their stated operational hypotheses. Throughout, $k$ denotes protected logical qubits, $d$ is code distance ($d_{\mathrm{dressed}}$ in subsystem codes), $N$ is memory site count including extraction, $N_{\mathrm{total}}$ is total allocated processor area including factories and unused sites, $N_{\mathrm{peak}}$ is common hardware capacity, $t_Q$ is quantum depth, $t_C$ is classical latency, and $\widetilde{O}$/$\widetilde{\Theta}$ suppress polylogarithmic factors.}
\label{tab:main_scalings}
\begin{tabular}{@{}p{0.17\textwidth}p{0.39\textwidth}p{0.39\textwidth}@{}}
\toprule
Result & Interface, geometry, and operational task & Principal scaling law \\
\midrule
Theorem~\ref{thm:readout} & Direct 2D local stabilizer readout, fixed $p\in(0,1)$, $r\le r_0(p)$, $M_{\mathrm{ro}}\to\infty$ & $t\ln(1/q)=\Omega(M_{\mathrm{ro}})$, $M_{\mathrm{ro}}=\min\{d,\ln(1/\epsilon)\}$ \\
Theorem~\ref{thm:memory} & Static 2D local-gauge subsystem memory, one extraction per cycle & $k,d_{\mathrm{dressed}}=\Theta(n)$, $N=\widetilde{\Theta}(n^2)$, $t_Q=O(1)$, $O(\log_2 n)$ cl.\ depth \\
Theorem~\ref{thm:latency} (a) & Fault-free restoration at accuracy $e^{-cd}$, same encoding and sites & $R_{\mathrm{path}}=\Omega_D(d^{1/(D-1)})$, $R_{\mathrm{marg}}=\Omega(\ln d)$ ($D=2$) [$\Omega(L_{\mathrm{mem}})$ on Thm.~\ref{thm:memory}] \\
Theorem~\ref{thm:latency} (b) & Local Pauli feedback from Theorem~\ref{thm:memory} records at fixed small $q$ & $t_C=\Theta(\log_2 n)$ global; $\Theta(L_{\mathrm{mem}})$ mesh; $\Theta(\log_2 n+L_{\mathrm{mem}}/v_C)$ \\
Theorem~\ref{thm:universal} & Strictly 2D parallel universal FTQC, min-capacity padding, instant.\ feedback & $t_Q=O(\mathcal{D}+1)$, $d_{\mathrm{phys}}=\Theta(\sqrt{k}\log_2(2+k))$, $N_{\mathrm{total}}=\widetilde{O}(k^2)$ \\
Prop.~\ref{prop:two-scale} / Cor.~\ref{cor:padding} & Two-scale RS/Steane Bell encoding; requested distance $d\gg\sqrt{k}\log k$ & $O(k^2[\log_2(2+k)]^{a+7}[\log_2\log_2(4+k)]^{57})$; $\widetilde{O}(d^4)$ at large $d$ \\
Theorem~\ref{thm:execution} & Fixed Pauli interface, common hardware, cond.\ sep.\ $\omega_{CW}$, phys.\ Bell test; bounded-range gauges for storage & $t_Q N_{\mathrm{peak}}^{(D-1)/D}=\Omega_D(k)$ [$\Omega(k^2)$ in 2D at $t_Q=O(1)$]; storage (bounded-range gauges): $kd^{1/(D-1)}=O_D(N_c)$ ($D\ge 2$) \\
Theorem~\ref{thm:clock} (App.~\ref{app:thm6}) & Supplied $d=1$ coherent-clock nonstabilizer encoding, noiseless, exact gates & $N_{\mathrm{peak}}=\widetilde{O}_D(k^{1+1/D})$ [$\widetilde{O}(k^{3/2})$ in 2D], $t_Q N_{\mathrm{peak}}^{(D-1)/D}=o(k)$ \\
\bottomrule
\end{tabular}
\end{table*}

\begin{table*}[t]
\centering
\footnotesize
\setlength{\tabcolsep}{4pt}
\caption{Comparison of our constructions and bounds with representative published and contemporaneous fault-tolerant architectures.}
\label{tab:prior_comparison}
\begin{tabular}{@{}p{0.22\textwidth}p{0.22\textwidth}p{0.25\textwidth}p{0.24\textwidth}@{}}
\toprule
Protocol / Work & Geometry and operational scope & Quantum depth \& space scale & Classical processing / feedback \\
\midrule
Surface codes~\cite{Kitaev2003,DKLP2002,Fowler2012} & 2D local stabilizers; storage and gates & $O(1)$/cycle, $\Theta(d)$ rounds, $\Theta(kd^2)$ sites & Decode $\Theta(d)$-round spacetime history \\
3D single-shot codes~\cite{Bombin2015,KubicaVasmer2022} & 3D local gauges; single-shot storage/fixing & $O(1)$ batch, $O(kd^3)$ (or 3D subsys.) & Local spatial gauge repair \\
Delfosse--Beverland--Tremblay~\cite{DBT2021} & 2D local Clifford stabilizer circuits on local-expander qLDPC codes & $\Omega(n/\sqrt{N})$ depth on $N$ qubits; $O(n^2)$-ancilla bounded-depth constructions & Syndrome extraction lower bound \\
Pattison--Krishna--Preskill~\cite{PKP2025} & 2D planar hierarchical memory & Near-linear space, growing outer depth & Multi-timescale inner/outer decoding \\
Choe--K\"onig~\cite{ChoeKonig2025} & Quasi-2D slab / 3D local circuit compiler & $O(1)$ depth factor, $O(n^2\log^3 n)$ quasi-2D & Local-stochastic compilation via swapping \\
Harley--K\"onig~\cite{HarleyKonig2026} & 2D grid one-shot Bell pair (distance $R$) & $O(1)$ quantum time, $\Theta(R)\times\Theta(\polylog R)$ & Pauli-frame correction from 2D grid \\
Davydova et al.~\cite{Davydova2026} & 2D planar universal non-Abelian walls & $\Theta(d)$ depth per non-Clifford sweep & Local just-in-time classical decoding \\
Warman--Sch\"afer-Nameki~\cite{WarmanSN2025} & 2D non-Abelian surface codes & $O(1)$-depth Clifford-hierarchy gates & Non-Abelian topological patch readout \\
Non-local qLDPC~\cite{GCZ2025,Tan2025,Bharti2026,ZhaoHanLiu2026,Gill2026} & Non-planar / higher-D qLDPC codes & $O(1)$ switching or single-shot cycles & Parallel/streaming decoders on code graph \\
Caha--K\"onig--Paletta~\cite{CKP2026} & Noisy planar $\mathrm{QNC}^0$ vs.\ $\mathrm{AC}^0$ & Constant depth, classical output only & No reusable encoded quantum state \\
\textbf{Theorems~\ref{thm:memory} \& \ref{thm:latency}} & \textbf{Static 2D local-gauge subsystem memory} & \textbf{$O(1)$/batch, $k,d=\Theta(n)$, $N=\widetilde{\Theta}(n^2)$} & \textbf{$O(N)$ work; $\Theta(\log_2 n)$ global / $\Theta(L_{\mathrm{mem}})$ mesh} \\
\textbf{Theorems~\ref{thm:universal} \& \ref{thm:execution}} & \textbf{Strictly 2D parallel universal FTQC + converse} & \textbf{$O(1)$/layer, tight $\widetilde{O}(k^2)$ / $\Omega(k^2)$ area} & \textbf{$\poly(m)$ work/refresh, instant.\ global feedback} \\
\bottomrule
\end{tabular}
\end{table*}

We resolve all four questions in a unified framework summarized in Tables~\ref{tab:main_scalings} and~\ref{tab:prior_comparison}. In Pillar~I (Secs.~\ref{sec:memory}--\ref{sec:latency}), Theorem~\ref{thm:readout} establishes an active-readout obstruction for direct 2D stabilizer measurement, Theorem~\ref{thm:memory} bypasses it via a static 2D local-gauge subsystem code built from recursive planar Bell wires on a quadripartite quantum Tanner code, and Theorem~\ref{thm:latency} proves matching causal-radius and classical-feedback latency bounds. Whereas Harley and K\"onig~\cite{HarleyKonig2026} demonstrated constant-time planar Bell-pair generation and Choe and K\"onig~\cite{ChoeKonig2025} proved constant-depth quasi-2D compilation of dynamical circuits, Theorem~\ref{thm:memory} realizes a \emph{static} 2D local subsystem code accepting arbitrary initial gauges without fresh pure gauge supplies and proves uniform-exponent multi-round spatial residual stability under correlated noise.

In Pillar~II (Secs.~\ref{sec:universal}--\ref{sec:bounds}), Theorem~\ref{thm:universal} constructs a self-contained, strictly single-layer 2D nearest-neighbor universal processor achieving $t_Q=O(\mathcal{D}+1)$ at macroscopic polynomial distance $d_{\mathrm{phys}}=\Theta(\sqrt{k}\log_2(2+k))$ and $\widetilde{O}(k^2)$ area (including all magic-state factories and compilation risk) under instantaneous global classical feedback. Theorem~\ref{thm:execution} then proves that $\Omega(k^2)$ planar area is unavoidable at $O(1)$ quantum depth for \emph{any} fixed Pauli subsystem interface on common hardware with conditioned separable initial ancillas under the physical Bell test, and Appendix~\ref{app:thm6} (Theorem~\ref{thm:clock}) shows via a noiseless distance-one coherent clock at $\widetilde{O}(k^{3/2})$ area that the Pauli interface condition cannot be dropped.

% -------------------------------------------------------------------------
\subsection{Hardware, noise, timing, and subsystem code models}
\label{sec:models}

\emph{Geometry.}---In fixed spatial dimension $D\ge 1$, bounded density means each unit ball in $\mathbb{R}^D$ contains at most $\rho=O(1)$ sites of bounded local Hilbert-space dimension. Write $N_R(U)$ for the closed radius-$R$ neighborhood of a site set $U$ in the maximum norm; passing to unit cells alters $\rho$ by a $D$-dependent constant, and a displacement of at most $R$ shifts each cell coordinate by at most $\lceil R\rceil$. Quantum operations have bounded spatial diameter, arity, and per-step site participation. Theorems~\ref{thm:memory} and~\ref{thm:universal} use one qubit per site of the unit square lattice with disjoint single-site or nearest-neighbor operations per layer (stabilizer preparations, Clifford gates, single-qubit Pauli measurements, resets, and noisy idles; Theorem~\ref{thm:universal} adds $T^{\pm 1}$ with $T=\mathrm{diag}(1,e^{i\pi/4})$). We distinguish the physical code size $N_c$, memory site count $N$ including extraction, common hardware capacity $N_{\mathrm{peak}}$ across all requests and times, and total containing-square area $N_{\mathrm{total}}$. For geometric cuts in Theorem~\ref{thm:execution}, each bounded-dimensional site is split into elementary qubit slots before ordering, and a cut may separate co-located slots.

\emph{Noise.}---A random support $F$ is locally stochastic of strength $x$, written $F\sim\LS(x)$, if
\begin{equation}
\label{eq:ls}
\Pr[U\subseteq F]\le x^{|U|} \qquad \text{for every fixed finite set } U.
\end{equation}
By default we assume \emph{separate unconditional bounds}: the external input Pauli support obeys $A\sim\LS(p)$, and the faulty circuit locations obey $F\sim\LS(q)$ across specified spacetime slots (including preparations, gates, actual idles, readouts, resets, and physical corrections, with padded slots for adaptive schedules). A fault may insert a Pauli on its operands and flip reported bits, while coherent amplitudes are retained through non-Clifford gates. Correlations in space, in time, and between $A$ and $F$ are otherwise arbitrary, with no independent access by the noise to the unknown logical state; classical processing, memory, and communication are ideal. A \emph{joint product-form spacetime bound}, when explicitly stated, strengthens this to $\Pr[U\subseteq A,\, V\subseteq F]\le p^{|U|}q^{|V|}$. Under separate bounds alone, an input site and a circuit slot may fail simultaneously with probability $\min(p,q)$, which can exceed $pq$, so our upper-bound proofs never multiply separate input and circuit probabilities without justification.

\emph{Success criterion.}---On a successful trajectory in an event $\mathsf{G}$, removing the known tracked Pauli frame leaves the specified ideal output (which may depend on the observed record) acted on by a single physical Pauli $E$. Residual strength $r$ and failure bound $\epsilon$ mean
\begin{equation}
\label{eq:success}
\Pr[\mathsf{G},\; U\subseteq\supp E]\le r^{|U|}\quad \forall U,\qquad \Pr[\mathsf{G}^c]\le\epsilon,
\end{equation}
evaluated on the original probability space (with $r^0=1$ even for $r=0$, and without conditioning on $\mathsf{G}$). Single-shot correction requires $r=f(q)\to 0$ as $q\to 0$ in one constant-depth extraction for every subthreshold input. By itself, a Pauli decomposition obtained only after discarding measurement or reset records does not establish the trajectory-wise guarantee~\eqref{eq:success}.

\emph{Timing and causal propagation.}---Quantum depth $t_Q$ counts physical layers; classical latency $t_C$ includes all computation and communication from raw records to locally usable decisions. Fixed Clifford extraction can stream continuously while records accumulate, with Pauli frames propagated later; completed restoration requires applied corrections or a locally usable frame. Instantaneous global classical feedback permits decisions between quantum stages with only $O(1)$ noisy waiting layers per refresh, whereas longer waits require a dedicated storage guarantee. For finite worst-case schedules with quantum gate range $r_Q$ and communication hops $r_{C,i}$, directed input-to-output displacement obeys
\begin{equation}
\label{eq:path-bound}
R_{\mathrm{path}} \le r_Q t_Q + \sum_i r_{C,i} + O(1).
\end{equation}
For adaptive pairings, reserving boundedly many local ports per allowed operand tuple yields a unitary dilation on the full dilated space (retaining records and discarded systems) in which only the parallel gate stage crosses sites (Appendix~\ref{app:thm3}).

\emph{Pauli subsystem codes and Bell vectorization.}---Modulo scalar phases, a Pauli $P=X^x Z^z$ on $N_c$ qubits has binary label $(x,z)\in\mathbb{F}_2^{2N_c}$ and symplectic commutation bit
\begin{equation}
\label{eq:symplectic}
[P,Q] = x\cdot z' + z\cdot x', \qquad PQ = (-1)^{[P,Q]}QP.
\end{equation}
Given a Pauli gauge group $\mathcal{G}$ (identified modulo phases with its binary span) and consistent Hermitian signs on its center $\mathcal{S}=\mathcal{G}\cap\mathcal{G}^\perp$ (excluding $-I$) with independent generators $M_1,\dots,M_s$, the syndrome and sector projectors are
\begin{equation}
\label{eq:projectors}
\sigma(P)_i = [P,M_i], \qquad \Pi_y = \prod_{i=1}^s \frac{I+(-1)^{y_i}M_i}{2}.
\end{equation}
The code space $\operatorname{ran}\Pi_0$ encodes $k=N_c-s-r_g$ protected qubits and $r_g=(\dim\mathcal{G}-s)/2$ gauge qubits via a fixed isometry $J$. Bare operators act trivially on the gauge factor while dressed operators may act on both, with
\begin{equation}
\label{eq:logical-spaces}
\begin{gathered}
\mathcal{L}_{\mathrm{dressed}} = \mathcal{S}^\perp/\mathcal{G}, \qquad \mathcal{L}_{\mathrm{bare}} = \mathcal{G}^\perp/\mathcal{S}, \\
d_{\mathrm{dressed}} = \min_{P\in\mathcal{S}^\perp\setminus\mathcal{G}}\wt P.
\end{gathered}
\end{equation}
We assume $k>0$ and abbreviate $d=d_{\mathrm{dressed}}$; stabilizer codes have $\mathcal{G}=\mathcal{S}$. Letting $|\Phi_j\rangle = 2^{-j/2}\sum_x |x,x\rangle$, vectorizing an operator $A$ as $(I\otimes A)|\Phi_j\rangle$ satisfies the Bell teleportation identity
\begin{equation}
\label{eq:bell-vec}
\begin{aligned}
\langle B_{a,b}| &= 2^{-j/2}\sum_x (-1)^{a\cdot x}\langle x,x+b|, \\
(\langle B_{a,b}|\otimes I)(|\psi\rangle\otimes|\Phi_j\rangle) &= 2^{-j} X^b Z^a |\psi\rangle.
\end{aligned}
\end{equation}

\emph{Notation conventions.}---Throughout, $\ln$ denotes the natural logarithm and $\log_2$ the binary logarithm. To avoid cross-section symbol collisions, we write $M_{\mathrm{ro}}$ in Theorem~\ref{thm:readout}, $B_{\mathrm{coll}}$ for Tanner collision sums (Appendix~\ref{app:thm2}) versus $B_{\mathrm{tile}}=2^{27}$ for Steane templates (Theorem~\ref{thm:universal}), $L_{\mathrm{mem}}$ for memory side length versus $L=\log_2 m$ in Theorem~\ref{thm:universal} and $L_{\mathrm{clk}}, M_{\mathrm{clk}}=4L_{\mathrm{clk}}$ in Theorem~\ref{thm:clock}, and $p_{\mathrm{th}}, q_{\mathrm{th}}$ for noise thresholds versus $p_{\mathrm{ov}}$ for Bell overlap guarantees.

% =========================================================================
\section{Direct Readout Obstruction and Planar Single-Shot Memory}
\label{sec:memory}
% =========================================================================

\subsection{Obstruction to direct planar stabilizer readout}
\label{sec:thm1}

Why do 2D topological stabilizer codes fail to be single-shot under standard syndrome extraction? Cleaning a planar logical operator onto a bounded-width strip allows one to truncate it into a segment $P=L_j L_{j+\ell}$ that violates checks only inside bounded neighborhoods of its two endpoints [Fig.~\ref{fig:planar_memory}(a)]. Under direct readout of bounded-diameter stabilizers in $t$ layers with bounded per-qubit participation, the segment $P$ alters at most $a_0 t = O(t)$ reported signs across the entire history. Independent report flips at rate $q_0=\min(q,1/2)$ can therefore mimic the clean transcript with likelihood ratio at least $\xi^{a_0 t}$ ($\xi = q_0/(1-q_0) \ge q$), forcing any recovery channel without additional syndrome access to pay either a large failure probability or a large connected residual cluster.

\begin{figure*}[t]
\centering
\includegraphics[width=\textwidth]{figures/fig1_planar_memory.pdf}
\caption{Planar single-shot quantum error correction: readout obstruction versus recursive Bell-wire subsystem memory. (a)~In any bounded-density 2D local stabilizer code, truncating a strip-supported logical operator to a segment $P=L_j L_{j+\ell}$ produces defects only inside bounded endpoint neighborhoods; at most $O(t)$ stabilizer reports change across $t$ direct readout layers, allowing report flips at rate $q$ to conceal $P$ and forcing $t\ln(1/q)=\Omega(M_{\mathrm{ro}})$ (Theorem~\ref{thm:readout}). (b)~Theorem~\ref{thm:memory} bypasses direct stabilizer readout by replacing each data--check incidence of a quadripartite quantum Tanner code with a recursively encoded planar Bell wire of height $h=\lceil\log_2(4\ln(n+2))\rceil$ and width $s_n=B_0^h$. Only bottom-level local gauge measurements run on the quantum array in $t_Q=O(1)$---ordered as tensor checks $A$, then color-by-color internal Bell checks $B$, mutually commuting same-color endpoint checks ($g_e=P_e Z_{a_e}$, $h_c=\prod_{e\in c}Z_{b_e}$, routed locally), and final tensor checks $A'$---while higher levels contract classically in $O(\log_2 n)$ global depth.}
\label{fig:planar_memory}
\end{figure*}

\begin{theorem}[Planar direct stabilizer readout]
\label{thm:readout}
Consider a bounded-density planar stabilizer family with bounded-range generators. Directly read bounded-diameter stabilizers in at most $t$ layers with bounded participation per qubit per layer, allowing adaptive and redundant checks. Under pure report flips, readout is nondemolition on syndrome sectors and supplies only reported signs. Given the transcript $y$ (including tracked frames), allow unlimited classical processing and any recovery channel $\mathcal{R}_y$ with no further syndrome access whose syndrome-increment law depends only on $y$, i.e.,
\begin{equation}
\label{eq:thm1-rec}
\Pi_s \mathcal{R}_y^\dagger(\Pi_{s+h})\Pi_s = \nu_y(h)\Pi_s \qquad \text{for all } s, h.
\end{equation}
Fix $0<p<1$ and allow size-dependent $0<q<1$. Require~\eqref{eq:success} for all encoded inputs and all admissible laws under separate unconditional $\LS(p)$ and $\LS(q)$ bounds (the bound already follows from i.i.d.\ report flips of rate $\min(q,1/2)$ independent of input errors and controller coins, which also obeys the joint product-form bound). Then there exists $r_0(p)>0$, depending only on $p$ and the geometric bounds, such that for $r\le r_0(p)$ and $M_{\mathrm{ro}}=\min\{d,\ln(1/\epsilon)\}\to\infty$,
\begin{equation}
\label{eq:thm1-bound}
t\ln(1/q) = \Omega(M_{\mathrm{ro}}), \qquad \ln(1/0)=+\infty.
\end{equation}
The same bound holds for a fixed full-support product Pauli input law with uniform sitewise probability-ratio lower bound $\gamma>0$ (with residual threshold depending on $\gamma$ and geometry). Furthermore, under~\eqref{eq:success} required uniformly over all encoded inputs and $\LS(p)$ laws at $r\le r_0(p)$ and fixed $q\in(0,1)$, $\epsilon\to 0$ forces both the weight $b_L=|B|$ of a lightest anticommuting logical partner of a minimum-weight logical Pauli and $t$ to diverge, even along a subsequence of bounded $d$.
\end{theorem}

\noindent\textit{Proof strategy.}---Using Bravyi--Terhal cleaning onto alternating strips of bounded width, we extract a strip-supported logical operator whose prefixes have linear minimum filling weight across an internal cut. Even in the presence of arbitrary boundaries, any physical Pauli matching the syndrome of a segment $P=L_j L_{j+\ell}$ must contain a large connected component anchored near the cut. Coupling clean and $P$-shifted adaptive readout transcripts under~\eqref{eq:thm1-rec} trades off $q^{a_0 t}$ against $\epsilon$ and a connected-witness residual bound $(A\sqrt{r})^{c_1\ell}$, forcing~\eqref{eq:thm1-bound}. Complete proofs, together with sharpness constructions on a square annulus showing that unrestricted free quantum recovery violates~\eqref{eq:thm1-bound} while polynomial failure suppression ($\epsilon\le N^{-\alpha}$) is achievable in $T=\Theta(\ln N)$ phenomenological readout rounds, are given in Appendix~\ref{app:thm1}.

% -------------------------------------------------------------------------
\subsection{Static two-dimensional single-shot subsystem memory}
\label{sec:thm2}

Theorem~\ref{thm:readout} applies specifically to direct readout of local stabilizer generators. To achieve constant-depth single-shot correction on a single 2D square lattice, we move from a stabilizer code to a \emph{static local-gauge subsystem code} that lifts an asymptotically good quadripartite quantum Tanner code~\cite{LZ2022a} into the plane [Fig.~\ref{fig:planar_memory}(b)]. Each incidence $e$ linking an outer data qubit (with Pauli action $P_e$) to an outer check $c$ is mediated by a recursively encoded planar Bell wire connecting endpoints $a_e$ and $b_e$. The static gauge group $\mathcal{G}$ is generated by local tensor stabilizers inside each wire, internal Bell observables, and the nearest-neighbor endpoint couplings
\begin{equation}
\label{eq:gauge-lift}
g_e = P_e Z_{a_e}, \qquad h_c = \prod_{e\in c} Z_{b_e}.
\end{equation}
Multiplying $h_c\prod_{e\in c}g_e$ with suitable wire stabilizers cancels all endpoint commutators and lifts every outer stabilizer into the center $\mathcal{S}=\mathcal{G}\cap\mathcal{G}^\perp$ of the gauge group without creating spurious low-weight dressed logicals, preserving exact dressed distance $d_{\mathrm{dressed}}=d_0=\Theta(n)$.

Each wire is built recursively to height $h=\lceil\log_2(4\ln(n+2))\rceil$ from a 4-level concatenated Shor $[[9^4,1,81]]$ inner template: only bottom-level local gauge measurements execute on the quantum lattice in $t_Q=O(1)$---measuring tensor checks $A$ and then, color by color across data-disjoint checks, internal Bell checks $B$, mutually commuting same-color endpoint checks $(g_e,h_c)$ via local routing, and final tensor checks $A'$---while higher levels contract classically so ordinary subtrees suppress failure doubly exponentially as $p_i=K_0^{-1}(K_0 p_0)^{2^i}$, bounding the full wire failure probability (including special-path single-child events) by $(4M+C_L)p_0$.

\begin{theorem}[Planar single-shot subsystem memory]
\label{thm:memory}
For an explicit unbounded sequence of outer lengths $n$ with bounded successive ratios and a fixed integer $B_0>1$, set $h=\lceil\log_2(4\ln(n+2))\rceil$ and $s_n=B_0^h=\Theta((\ln n)^{\log_2 B_0})$. For all sufficiently large such $n$, there exists a static 2D Pauli subsystem code with local gauge generators admitting a fixed nearest-neighbor Clifford extraction batch with
\begin{equation}
\label{eq:thm2-params}
\begin{aligned}
k &= \Theta(n), & d_{\mathrm{dressed}} &= d_0 = \Theta(n), \\
t_Q &= O(1), & L_{\mathrm{mem}} &= \Theta(n s_n), \\
c_1 n^2 s_n &\le N \le c_2 n^2 s_n^2, & k d_{\mathrm{dressed}} &= \widetilde{\Theta}(N),
\end{aligned}
\end{equation}
where $c_1,c_2>0$ are constants, $N$ counts occupied sites including extraction, and $L_{\mathrm{mem}}$ is the side of the containing square. There exist absolute constants $p_{\mathrm{th}}, q_{\mathrm{th}}, c, C, \alpha > 0$ such that for $0\le p\le p_{\mathrm{th}}$, $0\le q\le q_{\mathrm{th}}$, every finite horizon $H\ge 1$, every $1\le j\le H$, and every site set $U$,
\begin{equation}
\label{eq:thm2-stability}
\begin{aligned}
\Pr[\mathsf{G}_j,\; U\subseteq\supp E_j] &\le (C q^\alpha)^{|U|}, \\
\Pr[\mathsf{G}_H^c] &\le \min\{1, H e^{-cn}\}.
\end{aligned}
\end{equation}
Here $\mathsf{G}_j$ denotes success through round $j$ and $E_j$ is measured relative to the interpreted zero-gauge encoding. The external $\LS(p)$ input occurs once jointly on data and wires, each round obeys its own unconditional $\LS(q)$ circuit bound (allowing arbitrary input--circuit and inter-round correlations), and each inter-round gap may add a storage Pauli of aggregate strength at most $p_{\mathrm{th}}^2/4$. Arbitrary initial gauges and reference entanglement are accepted without fresh pure gauge supplies; for logic--gauge correlated inputs, the ideal logical state on each trajectory is conditional on the gauge measurement, preserving the logical--reference marginal on average prior to conditioning on success. Given the incoming frame, each round requires $O(N)$ classical work and Boolean circuit size at $O(\log_2 n)$ bounded-fan-in depth (including $O(n\ln n)$ parallel outer-code scans), while deferred frame interpretation over $H$ rounds takes $O(HN)$ work/storage and $O(H\log_2 n)$ depth.
\end{theorem}

\noindent\textit{Proof strategy.}---An explicit Cayley family on $\mathrm{SL}_3(\mathbb{Z}/2^\nu\mathbb{Z})$ supplies a uniform spectral gap and local product expansion for a quadripartite quantum Tanner code with linear distance and joint soundness. To pass from noisy error-weight control~\cite{Gu2024} to the spatial local-stochastic guarantee~\eqref{eq:thm2-stability}, we introduce a truncated parallel mismatch decoder ($\xi=1/100$, $O(\log_2 n)$ sweeps) and trace any nonempty prescribed residual set $U$ backward across sweeps to construct a multi-component spatial witness whose overall defect density is charged to distinct current-round syndrome defects, combined via a joint local-stochastic bound with direct terminal fault tags (so even error-free syndromes still account for terminal Pauli faults). Merging the previous residual (extended by identity on failed trajectories) with arbitrarily correlated gap noise via the geometric mean $\sqrt{Cq^\alpha}+\sqrt{p_{\mathrm{mem}}}\le p_{\mathrm{th}}$ prevents any decay of the exponent $\alpha$ across arbitrary finite horizons $H$. Complete proofs appear in Appendix~\ref{app:thm2}. Note that the explicit self-contained $\mathrm{SL}_3$ mixing parameters (Appendix~\ref{app:thm2}) are strictly asymptotic sufficiency constants; Appendix~\ref{app:thm2} also notes an alternative nonbipartite Ramanujan mixing family~\cite{LPS1988}.

% =========================================================================
\section{Causal Light Cones and Classical Feedback Latency}
\label{sec:latency}
% =========================================================================

Constant quantum depth $t_Q=O(1)$ in Theorem~\ref{thm:memory} does not make classical error correction instantaneous. Even without circuit faults, returning a protected state to the same physical sites and encoding forces macroscopic total causal propagation $R_{\mathrm{marg}}\le R_{\mathrm{path}}\le r_Q t_Q+\sum_i r_{C,i}+O(1)$---hence macroscopic classical communication whenever quantum propagation $r_Q t_Q$ is bounded; with noisy single-shot records, delivering locally usable Pauli feedback obeys exact network-dependent latencies (Fig.~\ref{fig:causal_latency}).

\begin{figure*}[t]
\centering
\includegraphics[width=\textwidth]{figures/fig2_causal_latency.pdf}
\caption{Classical feedback latency trichotomy and idle-waiting decoherence boundary (Theorem~\ref{thm:latency}). (a)~Optimal worst-case bounded-fan-in classical latency $t_C$ from raw Theorem~\ref{thm:memory} records to locally usable zero-gauge Pauli feedback across three network models: unrestricted wire span $\Theta(\log_2 n)$, finite-speed range-$v_C$ relays $\Theta(\log_2 n+L_{\mathrm{mem}}/v_C)$, and unit-speed unit-bandwidth 2D mesh $\Theta(L_{\mathrm{mem}})$, alongside the fault-free causal bounds $R_{\mathrm{path}}=\Omega(d)$ and $R_{\mathrm{marg}}=\Omega(L_{\mathrm{mem}})$. (b)~Under an admissible independent single-qubit depolarizing idle law of rate $q>0$ per tick, the Bloch contraction $(1-q)^w$ crosses the entanglement-breaking threshold $1/3$ once $w\ge\ln 3/\ln(1/(1-q))$ (shaded crimson region), explaining why Clifford memory frames can be deferred in streaming mode whereas non-deferrable adaptive gates cannot wait unprotected over $\Theta(L_{\mathrm{mem}})$ mesh ticks at fixed $q>0$.}
\label{fig:causal_latency}
\end{figure*}

\begin{theorem}[Causal restoration and optimal classical feedback latency]
\label{thm:latency}
The following two bounds govern fault-free exponential-accuracy restoration and fixed-noise feedback delivery, respectively:
\begin{enumerate}
\item \emph{Fault-free restoration at exponential accuracy.} Consider a bounded-density Pauli subsystem family in fixed dimension $D\ge 2$ with bounded-range gauge generators and $d\to\infty$. Require an unconditional recovery channel returning the same encoding at the same physical sites (including any locally usable frame) with no circuit faults and wrong-sign probability at most $\varepsilon\le e^{-cd}$ (for fixed $p\in(0,1)$ and $c>0$) uniformly over all hidden $\LS(p)$ input laws and all Hermitian bare logical Pauli tests on their encoded eigenstates with an independent maximally mixed gauge. Let $R_{\mathrm{marg}}$ be the least radius such that equal input marginals on $N_R(U)$ imply equal output marginals on $U$ for every site set $U$, and let $R_{\mathrm{path}}$ be the forward Pauli propagation radius in a full-space unitary dilation of the protocol (allowing local instruments, resets, feedback, and data-independent shared entanglement). Then
\begin{equation}
\label{eq:thm3-causal}
\begin{aligned}
R_{\mathrm{path}} &= \Omega_D\!\bigl(d^{1/(D-1)}\bigr) &&\quad (D\ge 2\text{ fixed}),\\
R_{\mathrm{marg}} &= \Omega(\ln d) &&\quad (D=2),\\
R_{\mathrm{marg}} &= \Omega(L_{\mathrm{mem}}) &&\quad (\text{Thm.~\ref{thm:memory} layout}),
\end{aligned}
\end{equation}
with $R_{\mathrm{marg}}\le R_{\mathrm{path}}$ and constants depending on geometry, $p$, and $c$.
\item \emph{Feedback from noisy records at vanishing failure.} Fix the extractor and uniform constants $C,\alpha,p_{\mathrm{th}},q_{\mathrm{th}}$ of Theorem~\ref{thm:memory}, then fix $p\in(0,p_{\mathrm{th}}]$, and then fix $q\in(0,q_{\mathrm{th}}]$ small enough that $w_0 C q^\alpha < \frac{1}{2}\min\{p,1/2\}$ (where $w_0=O(1)$ bounds the outer check weight). Given the incoming frame and raw measurement records at their physical sites, require local Pauli feedback restoring zero gauge with residual strength $C q^\alpha$ in~\eqref{eq:success} and failure $\epsilon=o(1)$ uniformly over admissible laws. The optimal worst-case bounded-fan-in classical latencies are
\begin{equation}
\label{eq:thm3-latency}
t_C = \begin{cases}
\Theta(\log_2 n), & \text{unrestricted wire span},\\
\Theta(L_{\mathrm{mem}}), & \text{unit-speed, unit-bandwidth}\\[-2pt]
 & \text{square mesh},\\
\Theta(\log_2 n + L_{\mathrm{mem}}/v_C), & \text{range } v_C\ge 1\text{ with}\\[-2pt]
 & \text{sufficient bandwidth}.
\end{cases}
\end{equation}
\end{enumerate}
\end{theorem}

\noindent\textit{Proof strategy.}---For part~(1), hidden $\LS(p)$ point injections force the recovery channel to correct every small Pauli support with exponentially high accuracy; a shifted-grid shell induction then yields $R_{\mathrm{path}}=\Omega_D(d^{1/(D-1)})$ via a port-separated unitary dilation, while repeated marginal deletion gives $R_{\mathrm{marg}}=\Omega(\ln d)$ in general 2D codes and $\Omega(L_{\mathrm{mem}})$ via the column spacing and bare lifts of Theorem~\ref{thm:memory}. For part~(2), we avoid exponential sign accuracy altogether: along each wire detecting a single-site Pauli error, $\Omega(n)$ disjoint Bell-record cut masks spaced across $\Theta(L_{\mathrm{mem}})$ implement identical check-sign flips; any adaptive randomized query tree of depth $o(\log_2 n)$ or radius $o(L_{\mathrm{mem}})$ misses a complete mask on every leaf, enabling a leafwise involution pairing clean and erroneous histories. Matching upper bounds combine the $O(\log_2 n)$-depth parallel decoder of Theorem~\ref{thm:memory} with Alon--Chung--Graham Cartesian mesh routing~\cite{ACG1994,Hall1935,Habermann1972} using constant ports and buffers per site (Appendix~\ref{app:thm3}).

Theorem~\ref{thm:latency} sharpens the physical distinction between quantum depth and wall-clock time. Because Theorem~\ref{thm:memory} executes a fixed Clifford extraction schedule, the memory can stream continuously while classical frames catch up asynchronously. Conversely, under an admissible independent per-tick depolarizing idle law of rate $q>0$, idling unprotected qubits for $w$ ticks contracts each Bloch vector by $(1-q)^w$, becoming entanglement-breaking once $(1-q)^w\le 1/3$ [Fig.~\ref{fig:causal_latency}(b); Appendix~\ref{app:thm2}, Eq.~\eqref{eq:B41}]. Adaptive non-Clifford computation therefore requires either fast global classical feedback (as in Sec.~\ref{sec:universal}) or an explicit finite-speed storage budget during classical waiting.

% =========================================================================
\section{Constant-Depth Parallel Universal Computation in Two Dimensions}
\label{sec:universal}
% =========================================================================

We now construct a strictly single-layer 2D nearest-neighbor fault-tolerant quantum processor capable of executing arbitrary parallel logical layers---including arbitrary qubit permutations, arbitrary disjoint one- and two-qubit Clifford matchings, and simultaneous independent $I, T, T^\dagger$ gates on all $k$ logical qubits---in constant quantum depth $t_Q=O(\mathcal{D}+1)$ for any logical depth $\mathcal{D}\ge 0$, assuming instantaneous global classical feedback and $\poly(m)$ classical work per refresh (Fig.~\ref{fig:universal_processor}).

\begin{figure*}[t]
\centering
\includegraphics[width=\textwidth]{figures/fig3_universal_processor.pdf}
\caption{Strictly planar nearest-neighbor constant-depth universal fault-tolerant processor (Theorem~\ref{thm:universal} and Proposition~\ref{prop:two-scale}). (a)~Architectural floorplan: a $K\times K$ logical memory encoded via concatenated GRS and binary CSS rows ($K=m/8$, $k\le K^2$) interfaces with folded planar communication strips, row-to-column transposition turn stations, and dedicated parallel phase-resource bays running simultaneous $I,T,T^\dagger$ gates via concatenated $[[15,1,3]]$ Reed--Muller coherent contraction and drifting-sector sparse inversion under instantaneous global classical feedback. (b)~Comparison of the single-scale Steane recursive tile ($B_{\mathrm{tile}}=2^{27}$, polylogarithmic area factor $L^{a+58}$) against the two-scale growing Reed--Solomon tile ($M_{\mathrm{RS}}=\Theta(L/\Lambda)$) above $\lceil\log_2\Lambda\rceil$ Steane levels ($\Lambda=\log_2 L$), reducing the polylogarithmic area overhead to $L^{a+7}\Lambda^{57}$ while preserving $\poly(m)$ table certification (Proposition~\ref{prop:two-scale}).}
\label{fig:universal_processor}
\end{figure*}

Unlike the static subsystem memory of Theorem~\ref{thm:memory}, the processor stores $k\le K^2$ logical qubits ($m=2^L$, $K=m/8$) in a concatenated generalized Reed--Solomon (GRS) and derandomized inner binary CSS code ($b=4(8L+1)$ bits per field symbol), embedded inside a folded planar array of nearest-neighbor resource strips. At every internal elementary refresh $j$ with record $\mu$, the fault-free program prefix and $\mu$ specify a reference isometry $J_{j,\mu}$ tracking the logical slot embedding, orientation, and any pending Clifford byproduct (for instance, $TXT^\dagger=(X+Y)/\sqrt{2}=\omega^{-1}SX$ during $T$-gate teleportation). After removing the known physical Pauli frame, every successful refined branch map is proportional to $E_j J_{j,\mu}$ with residual Pauli $E_j$ obeying~\eqref{eq:success} at strength $Cq^\alpha$; at every complete logical layer boundary $i$, all non-Pauli byproducts are resolved and $J_{j,\mu}=J_{\mathrm{mem}}U_{\le i}$ up to global phase, returning the state to the fixed memory encoding at fixed physical sites.

Let $\mathsf{C}$ denote the one-time compilation-success event covering expander certification, sampling draw budgets, the main probe table's defective-interval analysis bound (which need not be certified online by the randomized compiler; exhaustive search yields polynomial-size deterministic certified advice without a polynomial-time search guarantee, for which $\mathsf{C}=\Omega$), and any intermediate scale-$M_{\mathrm{RS}}$ polynomial-time certifications, $\mathcal{B}_j$ a fault-budget violation at refresh $j$, and $\mathsf{O}$ the terminal output budget (tested by ideal recovery and inverse encoding on retained output, or destructive logical $X$/$Z$ readout). Over $R=O(\mathcal{D}+1)$ refreshes, define
\begin{equation}
\mathsf{G}_0=\mathsf{C}, \qquad \mathsf{G}_j=\mathsf{C}\cap\bigcap_{i=1}^j \mathcal{B}_i^c, \qquad \mathsf{G}_{\mathrm{fin}}=\mathsf{G}_R\cap\mathsf{O},
\end{equation}
so that $P_{\mathrm{fail}}=\Pr[\mathsf{G}_{\mathrm{fin}}^c]\le\Pr[\mathsf{C}^c]+\sum_{j=1}^R\Pr[\mathsf{G}_{j-1}\cap\mathcal{B}_j]+\Pr[\mathsf{G}_R\cap\mathsf{O}^c]$ holds unconditionally on the original probability space without conditioning on compilation or prior success.

\begin{theorem}[Planar constant-depth parallel universal computation]
\label{thm:universal}
Fix integers $L\ge L_0$, $m=2^L$, $K=m/8$, $1\le k\le K^2$, and $a\in\{2,4\}$. A strictly planar nearest-neighbor processor with instantaneous global classical feedback and $\poly(m)$ classical work per refresh initializes logical zeros or accepts reference-entangled encoded input, supports arbitrary permutations, arbitrary disjoint one- and two-qubit Clifford matchings, and simultaneous independent choices of $I,T,T^\dagger$ on all $k$ qubits, and returns encoded output or destructive $X$/$Z$ readout. Writing $b=4(8L+1)$ and $B_{\mathrm{tile}}=2^{27}$, there exist absolute constants $p_{\mathrm{th}}, q_{\mathrm{th}}, c, C, \alpha > 0$ such that for all admissible separate unconditional $\LS(p)$ input and $\LS(q)$ padded spacetime circuit fault laws with $p\le p_{\mathrm{th}}, q\le q_{\mathrm{th}}$ and every finite logical depth $\mathcal{D}\ge 0$,
\begin{equation}
\label{eq:thm4-bounds}
\begin{aligned}
(K+1)b/32 &\le d_{\mathrm{phys}} \le mb, & t_Q &= O(\mathcal{D}+1), \\
N_{\mathrm{total}} &= O\bigl(m^4 L^{a+4+2\log_2 B_{\mathrm{tile}}}\bigr), \\
P_{\mathrm{fail}} &\le \min\bigl\{1, C(\mathcal{D}+2)e^{-cmL}\bigr\},
\end{aligned}
\end{equation}
with residual Pauli strength at most $Cq^\alpha$ on every successful refresh. Total area $N_{\mathrm{total}}$ includes all magic-state factories, routing, simultaneous phase resources, and unused sites without preshared entangled ancillas. Randomized polynomial-time compilation once per size satisfies $\Pr[\mathsf{C}^c]\le\exp[-\Omega(mL^a)]$ and simultaneously covers all programs and fault histories within the deterministic fault budgets (exhaustive certification yields polynomial-size deterministic advice without a polynomial-time search guarantee).
\end{theorem}

\noindent\textit{Padding scalings and two-scale polylogarithmic compression.}---With minimum-capacity padding ($m$ the least dyadic integer $\ge\max\{2^{L_0},8\sqrt{k}\}$, so $m=\Theta(\sqrt{k})$ and $d_{\mathrm{phys}}=\Theta(\sqrt{k}\log_2(2+k))$), Eq.~\eqref{eq:thm4-bounds} achieves $N_{\mathrm{total}}=O(k^2[\log_2(2+k)]^{a+58})$ sites ($a\in\{2,4\}$). Replacing the single-scale Steane recursive tile with a two-scale growing Reed--Solomon tile of dyadic size $M_{\mathrm{RS}}=\Theta(L/\Lambda)$ ($\Lambda=\log_2 L$) above $\lceil\log_2\Lambda\rceil$ Steane levels [Fig.~\ref{fig:universal_processor}(b); Proposition~\ref{prop:two-scale} in Appendix~\ref{app:thm4}] preserves polynomial-time certification and size-independent thresholds while reducing the total area to
\begin{equation}
N_{\mathrm{total}} = O\!\left(k^2[\log_2(2+k)]^{a+7}[\log_2\log_2(4+k)]^{57}\right)
\end{equation}
at minimum capacity. If a larger distance $d=\Omega(\sqrt{k}\log_2(2+k))$ is requested, padding $m=\Theta(d/\log_2(2+d))$ achieves $P_{\mathrm{fail}}\le\min\{1,C(\mathcal{D}+2)e^{-\Omega(d)}\}$ in $O(d^4[\log_2(2+d)]^{a+54})$ single-scale or $O(d^4[\log_2(2+d)]^{a+3}[\log_2\log_2(4+d)]^{57})$ two-scale sites (Corollary~\ref{cor:padding} in Appendix~\ref{app:thm4}).

\noindent\textit{Proof strategy.}---The construction overcomes four distinct obstacles (Appendix~\ref{app:thm4}). First, a row-to-column transposition gadget paired with three-stage Hall-matching routing implements arbitrary all-to-all permutations and disjoint two-qubit Cliffords in constant quantum depth. Second, an $\mathbb{F}_2$-trilinear cubic phase identity on the GRS secret code lifts to a diagonal Clifford $W$ enabling simultaneous, mask-addressable $I,T,T^\dagger$ teleportation across all $k$ qubits; non-Pauli $TXT^\dagger$ byproducts are resolved deterministically at the next elementary refresh. Third, because local measurements drift across resource sectors during teleportation, certified expander cat probes feed a progressive-cap sparse-inversion decoder (using Roth--Ruckenstein bivariate list decoding) whose simultaneous compilation bound holds uniformly across all adaptive programs and histories. Fourth, concatenated $[[15,1,3]]$ quantum Reed--Muller contraction preserves exact coherent branch proportionality $E_j J_{j,\mu}$ without Pauli randomization, preventing coherent non-Pauli phase distortion.

\noindent\textit{Operational scope.}---Relative to quasi-2D compilation of non-local circuits~\cite{ChoeKonig2025}, $\Theta(d)$-depth 2D domain-wall universality~\cite{Davydova2026}, and non-planar single-shot code switching~\cite{GCZ2025,Tan2025,Gill2026}, Theorem~\ref{thm:universal} establishes that strictly single-layer 2D nearest-neighbor geometry places no asymptotic barrier on \emph{quantum depth} per universal layer at $\widetilde{O}(k^2)$ area and macroscopic polynomial distance $\Theta(\sqrt{k}\log k)$. Two architectural assumptions define this operating regime: the classical controller performs $\poly(m)$ work per refresh with instantaneous global feedback---non-deferrable across $T$-teleportation byproducts, leaving physical elapsed time on finite-speed hardware open---and the explicit polylogarithmic factors and threshold constants represent asymptotic existence bounds rather than near-term engineering estimates.

% =========================================================================
\section{Tight Area--Depth Execution Bounds and the Role of Pauli Encodings}
\label{sec:bounds}
% =========================================================================

Theorem~\ref{thm:universal} achieves $t_Q=O(1)$ per parallel universal layer on $\widetilde{O}(k^2)$ planar sites. Is quadratic area unavoidable, or could a clever nonlocal code or non-Clifford adaptive circuit execute arbitrary parallel CNOT matchings in subquadratic planar area? Theorem~\ref{thm:execution} proves that for \emph{every} fixed Pauli subsystem interface on common hardware with conditioned separable initial ancillas under the physical Bell test, quadratic planar area is unavoidable at constant quantum depth---even without any gauge-locality assumption and with free instantaneous global classical communication [Fig.~\ref{fig:area_depth}(a,c)].

\begin{figure*}[t]
\centering
\includegraphics[width=\textwidth]{figures/fig4_area_depth_tradeoff.pdf}
\caption{Tight Pauli execution bounds versus nonstabilizer coherent-clock separation (Theorem~\ref{thm:execution} and Theorem~\ref{thm:clock}). (a)~A recursive geometric separator cut across $N_{\mathrm{peak}}$ common hardware sites bounds the worst-case trajectory crossing rank by $B\le C_D t_Q N_{\mathrm{peak}}^{(D-1)/D}$; for any fixed Pauli subsystem isometry $J$ and conditioned separable work ancillas $\omega_{CW}$, a single predetermined directed partial CNOT matching forces physical Bell overlap $P\le\min\{1,2^{B-q_{\mathrm{cut}}}\}$. (b)~The distance-one nonstabilizer coherent clock $V_{\mathrm{clk}}=M_{\mathrm{clk}}^{-1/2}\sum_j C_j$ advances $C_j\to c_\mu C_{j+1}U$ with strictly $j$-independent amplitude $c_\mu$ across every measurement record $\mu$, reusing the same fixed encoding indefinitely. (c)~2D constant-depth ($t_Q=O(1)$) area scaling $N_{\mathrm{peak}}$ versus $k$: Theorem~\ref{thm:execution} forbids subquadratic area ($\Omega(k^2)$, shaded) for all fixed Pauli interfaces, matching Theorem~\ref{thm:universal} ($\widetilde{O}(k^2)$) up to polylogs, whereas Theorem~\ref{thm:clock} cuts inside the Pauli-forbidden region at $\widetilde{O}(k^{3/2})$ in the noiseless distance-one model.}
\label{fig:area_depth}
\end{figure*}

Fix dimension $D\ge 1$, a Pauli subsystem isometry $J$ with fixed logical coordinates and placement, and one common set of $N_{\mathrm{peak}}$ hardware sites covering all requests, times, and outcomes. The processor must serve every directed partial CNOT matching on arbitrary input gauges (leaving unmatched qubits idle) using arbitrary adaptive local instruments and instantaneous global classical communication. Conditioned on any pre-shared classical side information $c$ accessible to the controller, the initial ancillas are separable across the elementary split qubit slots:
\begin{equation}
\label{eq:cq-sep}
\omega_{CW} = \sum_c p_c\,|c\rangle\langle c| \otimes \sum_\lambda p_{\lambda|c} \bigotimes_s \omega_{s,c,\lambda}.
\end{equation}
For a physical cut across split slots, let $B$ be the supremum over nonzero trajectories (refined by $c$, $\lambda$, records, coins, and local Kraus/noise indices) of $\sum_{K\text{ crossing}}\log_2\OSR(K)$, where $\OSR(K)$ is the operator Schmidt rank across the cut.

To evaluate accuracy via the \emph{physical Bell test}, encode half of $|\Phi_k\rangle$ with the input gauge (leaving the reference untouched), charge all physical recovery to depth and crossing maps, apply the record-dependent product Pauli frame correction to obtain $\rho_{\mathrm{out}}$, project onto the code via $\Pi=JJ^\dagger$, invert $J$, and trace out the output gauge:
\begin{equation}
\label{eq:bell-overlap}
\begin{aligned}
P &= \langle\Phi_U|\Tr_{\mathrm{gauge}}\!\bigl[J^\dagger \Pi \rho_{\mathrm{out}} \Pi J\bigr]|\Phi_U\rangle, \\
|\Phi_U\rangle &= (I\otimes U)|\Phi_k\rangle.
\end{aligned}
\end{equation}
Leakage counts as failure while every output gauge state is accepted.

\begin{theorem}[Pauli execution and local-gauge storage bounds]
\label{thm:execution}
Under the common-hardware, fixed Pauli subsystem interface, and conditioned separable-ancilla~\eqref{eq:cq-sep} model above:
\begin{enumerate}
\item \emph{Execution bound (no gauge locality required).} There exist a cut, a pure stabilizer input gauge, and a single directed partial CNOT matching---all determined solely by the hardware and interface prior to the implementation---such that every allowed implementation obeys
\begin{equation}
\label{eq:thm5-exec}
\begin{gathered}
q_{\mathrm{cut}}=\max\bigl\{0,\lfloor(k-2)/7\rfloor\bigr\}, \\
P \le \min\bigl\{1, 2^{B-q_{\mathrm{cut}}}\bigr\}, \qquad B \le C_D t_Q N_{\mathrm{peak}}^{(D-1)/D}.
\end{gathered}
\end{equation}
A guarantee $P\ge p_{\mathrm{ov}}>0$ uniform over input gauges and matchings therefore forces $C_D t_Q N_{\mathrm{peak}}^{(D-1)/D}\ge q_{\mathrm{cut}}+\log_2 p_{\mathrm{ov}}$ (hence $N_{\mathrm{peak}}=\Omega(k^2)$ at $t_Q=O(1)$ in $D=2$). Supplying an additional initial ancillary resource whose state, conditioned on any pre-shared classical side information $c$, decomposes into pure components of Schmidt rank at most $2^b$ across the cut adds $b$ to the crossing budget in the overlap bound, replacing $P\le\min\{1,2^{B-q_{\mathrm{cut}}}\}$ by $P\le\min\{1,2^{B+b-q_{\mathrm{cut}}}\}$ while leaving $B\le C_D t_Q N_{\mathrm{peak}}^{(D-1)/D}$ unchanged.
\item \emph{Local-gauge storage bound.} Independently of gate service, bounded-range gauge generators imply $k d^{1/(D-1)}=O_D(N_c)$ for $D\ge 2$ and $d=O(1)$ for $D=1$. Combining both hypotheses at constant $p_{\mathrm{ov}}>0$ gives, as $k\to\infty$,
\begin{equation}
\label{eq:thm5-combined}
\begin{aligned}
N_{\mathrm{peak}} &= \Omega_D\!\left(\max\bigl\{kd^{1/(D-1)},\, (k/t_Q)^{D/(D-1)}\bigr\}\right) && (D\ge 2), \\
t_Q &= \Omega(k) && (D=1).
\end{aligned}
\end{equation}
\end{enumerate}
\end{theorem}

\noindent\textit{Proof strategy.}---A recursive shifted-grid ordering of elementary hardware slots yields a universal geometric separator bounding crossing rank per step by $O_D(N_{\mathrm{peak}}^{(D-1)/D})$ for every prefix cut. Choosing the first prefix where the visible logical dimension $v$ reaches $2q_{\mathrm{cut}}$ (with upward jumps $\le 2$) and extending a maximal gauge-isotropic subspace to a saturating gauge Lagrangian $T$ fixes the pure input gauge. Using symplectic Pauli orthogonality, we prove a uniform output-spectrum bound $\|\rho\|_\infty \le R_I^{-1}2^{-\Delta}$ valid for \emph{every} pure output gauge vector $\phi$---preventing trajectory-varying output gauges or environment entanglement from inflating overlap---and construct one predetermined directed partial CNOT matching achieving $\Delta\ge q_{\mathrm{cut}}$. The independent $D$-dimensional storage bound generalizes Bravyi's 2D cleaning-and-gaps argument~\cite{Bravyi2011} via concentric box-shell induction (Appendix~\ref{app:thm5}).

\noindent\textit{Operational meaning, interface changes, and encoding separation.}---Three sharp companion results proved in Appendices~\ref{app:thm5} and~\ref{app:thm6} delimit the exact boundaries of Theorem~\ref{thm:execution}.

First, regarding \emph{physical overlap versus averaged decoded channels} (Appendix~\ref{app:thm5}, Sec.~\ref{app:E4}), Theorem~\ref{thm:execution} matches Theorem~\ref{thm:universal} directly at the noiseless ($q=0$) fixed-interface operating point, and also bounds every exact successful branch carrying a product Pauli residual. By contrast, a Bell-replica routing construction with randomized endpoint resets achieves exact decoded fidelity $1$ and arbitrarily small averaged $\LS(1/(2h))$ Pauli error on $\widetilde{O}(k)$ planar sites while failing~\eqref{eq:success} on every refined trajectory and suffering exponentially small physical overlap $P=2^{-u_{\mathrm{link}}}$.

Second, regarding \emph{changes of encoding and bare-input initialization} (Proposition~\ref{prop:interface}, Appendix~\ref{app:thm5}), transforming to or from a fixed stabilizer isometry $J_0$ via physical linear maps $F,H_g$ shifts the rank budget by at most $\log_2\OSR(F)+\log_2\OSR(H_g)$ (with prefactor $\|H_g\|_\infty^2$). Starting from fixed bare input terminals and targeting \emph{any} fixed output isometry---even non-Pauli---still forces $B\ge\lfloor k/2\rfloor$ for exact service and $B=\Omega_{p_{\mathrm{ov}}}(k)$ for approximate partial SWAP service at constant overlap $p_{\mathrm{ov}}>0$.

Third, \emph{breaking the Pauli barrier via a coherent clock} (Theorem~\ref{thm:clock}, Appendix~\ref{app:thm6}) demonstrates that the Pauli interface condition cannot be dropped, even though Theorem~\ref{thm:execution} already holds for noiseless distance-one Pauli codes. For every $D\ge 1$, $L_{\mathrm{clk}}=2^\ell$ ($\ell\ge 1$), $k=L_{\mathrm{clk}}^D$, and clock length $M_{\mathrm{clk}}=4L_{\mathrm{clk}}$, there exists a fixed distance-one nonstabilizer encoding $V_{\mathrm{clk}}=M_{\mathrm{clk}}^{-1/2}\sum_{j=0}^{M_{\mathrm{clk}}-1} C_j$ [Fig.~\ref{fig:area_depth}(b)] whose local measurements, reflected Bene\v{s} rails, and phase-matched feedforward satisfy $K_\mu C_j = c_\mu C_{j+1}U$ with strictly $j$-independent amplitude $c_\mu$ across all records $\mu$ ($\sum_\mu |c_\mu|^2=1$). From supplied encoded input, with exact local controlled gates and instantaneous classical feedforward, this processor executes arbitrarily many sequential CNOT matchings and single-qubit layers noiselessly in $N_{\mathrm{peak}}=\widetilde{O}_D(k^{1+1/D})$ sites ($\widetilde{O}(k^{3/2})$ in 2D) and $t_Q=O_D(1)$ depth ($D\ge 2$; $\widetilde{O}(1)$ in $D=1$), achieving $t_Q N_{\mathrm{peak}}^{(D-1)/D}=o(k)$ [Fig.~\ref{fig:area_depth}(c)]. While providing no fault tolerance and excluding cold-start initialization, Theorem~\ref{thm:clock} proves that Pauli structure is mathematically indispensable in Theorem~\ref{thm:execution}.

% =========================================================================
\section{Discussion and Open Problems}
\label{sec:discussion}
% =========================================================================

Together, Theorems~\ref{thm:readout}--\ref{thm:execution} and Theorem~\ref{thm:clock} map the asymptotic spacetime landscape of two-dimensional fault-tolerant quantum information processing. Direct local stabilizer readout faces an $\Omega(d)$-depth obstruction at fixed positive noise rates, small residual strength $r\le r_0(p)$, and exponential failure suppression $\ln(1/\epsilon)=\Omega(d)$ (Theorem~\ref{thm:readout}), whereas noncommuting local gauge measurements along recursively encoded planar Bell wires achieve constant-depth single-shot storage at near-optimal $kd_{\mathrm{dressed}}=\widetilde{\Theta}(N)$ scaling with $O(\log_2 n)$-depth global classical decoding (Theorem~\ref{thm:memory}) and optimal finite-speed mesh latency $\Theta(L_{\mathrm{mem}})$ (Theorem~\ref{thm:latency}). Under instantaneous global classical feedback, strictly single-layer 2D nearest-neighbor hardware supports constant-quantum-depth parallel universal fault-tolerant computation in $\widetilde{O}(k^2)$ area (Theorem~\ref{thm:universal}), whose quadratic exponent is tight for every fixed Pauli subsystem interface (Theorem~\ref{thm:execution}) yet strictly bypassed by a noiseless distance-one coherent-clock nonstabilizer encoding at $\widetilde{O}(k^{3/2})$ area (Theorem~\ref{thm:clock}). Finite algebraic, combinatorial, spectral, and coherent-clock checks supporting selected components of Theorems~\ref{thm:readout}--\ref{thm:clock} are verified by an accompanying self-contained Python verification script (summarized in Appendix~\ref{app:thm6}).

Four open problems stand out directly from our bounds:
\begin{enumerate}
\item \emph{Finite-speed or polylogarithmic-depth classical control for 2D universality.} Theorem~\ref{thm:universal} relies on instantaneous global $\poly(m)$ classical feedback because $T$-teleportation leaves non-Pauli Clifford byproducts that cannot be deferred into a Pauli frame. Either reducing the drifting-sector decoder to $O(\polylog k)$ classical depth or proving a finite-speed obstruction analogous to Theorem~\ref{thm:latency} for parallel non-Clifford universality in 2D would resolve the remaining gap between quantum depth and physical elapsed time.
\item \emph{Reducing asymptotic constants and unifying memory and compute codes.} The self-contained $\mathrm{SL}_3$ Tanner parameters in Theorem~\ref{thm:memory} and the template constant $B_{\mathrm{tile}}=2^{27}$ (with $\log^{a+7}k\,(\log\log k)^{57}$ scaling in Proposition~\ref{prop:two-scale}) establish asymptotic feasibility with large constants, and Theorems~\ref{thm:memory} and~\ref{thm:universal} employ distinct code families. Constructing a single static 2D local-gauge code supporting both single-shot storage and constant-depth parallel universality with moderate polylogarithmic factors remains open.
\item \emph{Decoded-fidelity execution lower bounds at fixed positive noise.} Theorem~\ref{thm:execution} bounds exact physical code-space Bell overlap $P$ (charging physical recovery), matching Theorem~\ref{thm:universal} at $q=0$. Extending the $\Omega_D(k)$ execution lower bound to multi-round noisy universal processors evaluated solely by logically decoded fidelity at fixed $q>0$---ruling out Bell-replica loopholes over sequential adaptive layers---is an important open direction.
\item \emph{General coherent CPTP circuit noise.} Extending Theorems~\ref{thm:memory} and~\ref{thm:universal} from separate unconditional Pauli local-stochastic faults to general local non-Pauli CPTP circuit noise (extending recent non-local qLDPC results~\cite{ZhaoHanLiu2026} to strictly planar Bell-wire architectures) would further strengthen physical generality.
\end{enumerate}

% === ARCHIVE:ACK:BEGIN ===
\begin{acknowledgments}
% ARCHIVE:ACK_TEXT
The research problems, objectives, and overall strategy were formulated and directed by the human authors. During the preparation of this manuscript, AI reasoning and coding models (Google Gemini and OpenAI Codex) were used to assist with proof exploration, LaTeX drafting, multi-instance mathematical verification, and deterministic verification scripts. The problem formulation, main theorem statements and hypotheses, proof architecture, literature comparison, and computational verification outputs were reviewed by the authors.
\end{acknowledgments}
% === ARCHIVE:ACK:END ===

% =========================================================================
% APPENDICES (One-column layout for clean dense mathematical derivations)
% =========================================================================
\appendix
\onecolumngrid

% =========================================================================
% Appendix A: Proof of Theorem 1 and Readout Sharpness
% =========================================================================
\section{Proof of Theorem~\ref{thm:readout} and Readout Sharpness}
\label{app:thm1}

\noindent\textit{Proof strategy.}---We first clean a nontrivial planar logical operator onto a bounded-width strip using Bravyi--Terhal cleaning and locate an internal cut of minimum filling weight at least $(d-b)/2$, isolating a segment $P=L_j L_{j+\ell}$ that flips at most $a_0=O(1)$ stabilizer reports per readout layer while forcing every Pauli matching its syndrome---even in the presence of arbitrary physical boundaries---to contain a connected component of size at least $c_1\ell$ intersecting a bounded endpoint neighborhood $K$. Coupling clean and $P$-shifted adaptive readout transcripts under the sector-independent syndrome-increment condition~\eqref{eq:thm1-rec} trades off the flip likelihood ratio against failure probability $\epsilon$ and a connected-witness residual bound, yielding the finite-size inequality~\eqref{eq:A4}, the asymptotic trade-off~\eqref{eq:thm1-bound} (both for $\LS(p)$ laws and for fixed full-support product laws with uniform sitewise probability-ratio bound $\gamma>0$), and the bounded-distance divergence bound (Lemma~\ref{lem:bounded-d}). Finally, explicit surface-code constructions on a square annulus establish the sharpness of every hypothesis: removing~\eqref{eq:thm1-rec} allows free quantum recovery at $t=0$ with $r=0$ and $\epsilon=e^{-\Omega(d)}$, relaxing the uniform sitewise product-ratio bound permits $t=1$, and targeting polynomial failure $\epsilon\le N^{-\alpha}$ is achievable in $T=\Theta(\ln N)$ phenomenological readout rounds, matching the $\Omega(\ln N)$ lower bound.

With direct stabilizer readout and the recovery condition~\eqref{eq:A1} [restating~\eqref{eq:thm1-rec}], a uniform guarantee at fixed input strength $0<p<1$ and sufficiently small residual strength $r\le r_0(p)$ requires
\[
t\ln(1/q) = \Omega(M_{\mathrm{ro}}), \qquad M_{\mathrm{ro}} = \min\{d,\ln(1/\epsilon)\} \longrightarrow \infty.
\]
Independent, identically distributed readout flips alone suffice for this lower bound. Cutting a strip logical keeps the number of changed reports bounded per layer while forcing every Pauli with the resulting syndrome to have a large connected component near a specified cut; counting from that cut removes any factor proportional to the code volume.

\emph{Local notation.}---The following conventions are local to Appendix~\ref{app:thm1}. The code has $N$ qubits, stabilizer group $S$, and stabilizer rank $\kappa$, leaving $n$ for the outer code. The depth bound is $t$, with $T$ rounds in Sec.~\ref{app:A7}. Here $L$ is a logical Pauli, $H,H'$ are sets of check indices, and $a_0, B_0$ bound the number of changed reports per layer and the size of an endpoint neighborhood, respectively. We use the threshold $r_0(p)$ of Theorem~\ref{thm:readout} throughout, decreasing it as needed. We use natural logarithms ($\ln$) and retain the indicated floors and ceilings.

% -------------------------------------------------------------------------
\subsection{Direct readout and the recovery condition}
\label{app:A1}

Place the qubits in the plane with at most $\rho$ per half-open unit grid cell, using the maximum norm. Modulo phases, the Pauli space is $\mathbb{F}_2^{2N}$ with symplectic form
\[
[(x,z),(x',z')] = x\cdot z' + z\cdot x'.
\]
We write products multiplicatively and count nonidentity sites in $|E|$. The stabilizer group $S\subseteq S^\perp$ has consistent Hermitian signs and is the full gauge group. Assume at least one encoded qubit and set
\[
d = \min_{L\in S^\perp\setminus S} |L|.
\]
Discard dependent local generators to obtain a basis $g_1,\ldots,g_\kappa$. Write $\sigma(E)_i = [E,g_i]$ and let $\Pi_s$ project onto the joint eigenvalues $(-1)^{s_i}$. A Pauli $E$ shifts sector $s$ to $s+\sigma(E)$. Nondegeneracy of the form gives the syndrome map rank $\kappa$, so every sector occurs.

Each of at most $t$ layers directly measures stabilizers, possibly redundant, with bounded participation per qubit per layer. Fix $w\ge 1$ bounding the diameters of both the local generators and the measured checks. All local bounds are uniform. Check choices and stopping decisions may depend on past reports and independent private coins. For the lower bound, measurements are nondemolition on each sector and the only operation faults are classical report flips. The controller receives no other information about the data. Known Pauli changes can be tracked by adjusting reported signs and undoing the frame. Include the coins in the transcript $y$.

The final completely positive trace-preserving map $\mathcal{R}_y$ must satisfy~\eqref{eq:thm1-rec}, restated here as
\begin{equation}
\label{eq:A1}
\Pi_s \mathcal{R}_y^\dagger(\Pi_{s+h})\Pi_s = \nu_y(h)\Pi_s \qquad \text{for all } s, h.
\end{equation}
Taking expectations and summing over $h$ shows that $\nu_y$ is a probability law for the syndrome increment common to all sectors and all states within them. A randomized Pauli correction, even after a sector-preserving channel, satisfies~\eqref{eq:A1}. Classical computation is unrestricted.

\emph{Noise laws.}---A random set $F$ satisfies $\LS(z)$ [Eq.~\eqref{eq:ls}] if $\Pr[U\subseteq F]\le z^{|U|}$ for every specified set $U$, with the empty-set bound equal to $1$. Let $F_{\mathrm{in}}$ be the support of the input Pauli and $F_{\mathrm{op}}$ the circuit fault locations, including indexed readout slots. The \emph{separate unconditional bounds} require $\LS(p)$ for $F_{\mathrm{in}}$ and $\LS(q)$ for $F_{\mathrm{op}}$, allowing arbitrary dependence between the two. A full-history spacetime bound on $F_{\mathrm{op}}$ allows a single test set to span any number of rounds; a per-round bound only tests one round at a time.

The stronger \emph{joint product bound} $\LS(p,q)$ requires
\[
\Pr[U\subseteq F_{\mathrm{in}},\, V\subseteq F_{\mathrm{op}}] \le p^{|U|} q^{|V|}
\]
for every input set $U$ and spacetime set $V$, either possibly empty. Independent supports with the separate bounds satisfy this inequality. The separate bounds alone do not imply it: take $p=q=x\in(0,1/4)$, and with probability $x$ fault both input site $i$ and a different site $j$ in a later data layer, otherwise doing nothing. The two marginals satisfy $\LS(x)$, but the joint event has probability $x>x^2$; even the merged support violates $\LS(2x)$, since $x>(2x)^2$.

\emph{Recovery guarantee.}---One protocol must work for every encoded input state $\varrho$ and every admissible noise law. The lower bound needs only the following common subfamily of the two models: pair each $\LS(p)$ Pauli input law with i.i.d.\ readout flips of rate $q_0=\min\{q,1/2\}$, independent of the input and coins, with all other operations ideal. Here $q$ is an upper bound on the flip rate.

We allow a decomposition of the averaged output
\[
\overline{\varrho}_{\mathrm{out}} = \sum_R \eta_R R\varrho R^\dagger + \tau, \qquad \eta_R \ge 0, \quad \tau \succeq 0, \quad \Tr\tau \le \epsilon.
\]
The Pauli terms represent success, and $\tau$ represents failure. Matching~\eqref{eq:success}, we require
\[
\Pr[\mathrm{success},\, U\subseteq\supp R] = \sum_{R:\, U\subseteq\supp R} \eta_R \le r^{|U|} \qquad (U\ne\varnothing).
\]
A conditional residual bound given success suffices.

Our goal is to prove Theorem~\ref{thm:readout}: for fixed $0<p<1$ there exists $r_0(p)>0$, depending also on the uniform local bounds, such that $r\le r_0(p)$ implies $t\ln(1/q)=\Omega(M_{\mathrm{ro}})$ [Eq.~\eqref{eq:thm1-bound}] as $M_{\mathrm{ro}}\to\infty$, uniformly for $0<q<1$, with $\ln(1/0)=+\infty$. In this limit, $t\to\infty$ at every fixed $0<q<1$. Section~\ref{app:A5} gives the separate argument (Lemma~\ref{lem:bounded-d}) for vanishing failure when the distance need not grow.

% -------------------------------------------------------------------------
\subsection{A strip logical and a cut of large minimum filling weight}
\label{app:A2}

We use the cleaning lemma and alternating strips of Bravyi and Terhal~\cite{BravyiTerhal2009}. Let $V_U$ be the Paulis supported in $U$. If $S^\perp \cap V_U \subseteq S$, then every $L\in S^\perp$ commutes with $S^\perp \cap V_U$. Since
\[
(S^\perp \cap V_U)^\perp = S + V_{U^c},
\]
we can clear $L$ from $U$ by multiplying by a stabilizer.

Partition the plane into parallel half-open strips of width $2w$ along a coordinate axis. Suppose no strip supports a nontrivial logical. Each generator meets at most one even strip. Hence a zero-syndrome Pauli supported on the even strips has zero syndrome on restriction to each such strip. Each restriction belongs to $S$, as does their product. The same holds for the odd strips. Clearing a nontrivial logical from the even union would therefore put it in $S$, a contradiction.

Choose a nontrivial logical $L$ in one strip. Slice it along its length at pitch $4w$, keeping empty slices between the first and last occupied ones. Counting unit cells bounds the number of qubits per slice by
\[
b = \lceil \rho(2w+2)(4w+2) \rceil.
\]
Let $L_i$ be the restriction through slice $i$, from $L_0=I$ to $L_{i_{\max}}=L$. Put $s_i = \sigma(L_i)$ and choose a minimum-weight filling $Q_i$ of $s_i$, so $Q_0 = Q_{i_{\max}} = I$. For $d>b$, some internal cut $j$ satisfies
\begin{equation}
\label{eq:A2}
\min_{\sigma(Q)=s_j} |Q| \ge (d-b)/2.
\end{equation}
Otherwise every $Q_{i-1} L_{i-1} L_i Q_i$ has zero syndrome and weight strictly below $2(d-b)/2 + b = d$, since $L_{i-1} L_i$ occupies at most one slice. Each product lies in $S$, yet multiplying them all gives $L$ modulo phase. Thus~\eqref{eq:A2} holds and $s_j \ne 0$. Both $L_j$ and $L_j L$ fill $s_j$, so there are at least $(d-b)/(2b)$ slices on each side.

% -------------------------------------------------------------------------
\subsection{A connected witness in the presence of boundaries}
\label{app:A3}

Take $d\ge 2b$, $c_0 = 1/(8b)$, and any integer $1\le \ell \le c_0 d$. The previous length bound lets us take
\[
P = L_j L_{j+\ell}, \qquad |P| \le b\ell, \qquad \sigma(P) = s_j + s_{j+\ell}.
\]
Any stabilizer changing sign under $P$ must touch both the retained and omitted parts of $L$, since it commutes with $L$. A measured check changing sign therefore touches a strip patch within $w$ of one of the cuts. These patches contain boundedly many qubits. Bounded participation limits changed reports to a constant $a_0 \ge 1$ per layer, regardless of the length of a check's basis expansion.

Applying the same argument to the two prefixes puts every basis generator indexed by $H = \supp s_j$ or $H' = \supp s_{j+\ell}$ within longitudinal distance $w$ of the corresponding cut. The cuts are $4w\ell$ apart, so $H\cap H'=\varnothing$ and $P\ne I$. Put $K = \bigcup_{i\in H}\supp g_i$. Both $|H|$ and $|K|$ are bounded by a constant $B_0 \ge 1$. Indeed, all basis generators through one qubit are supported in its radius-$w$ neighborhood, and linear independence bounds their number by twice the qubit count there.

Join qubits sharing a basis generator. This graph has bounded degree and edge lengths at most $w$. For every $Q$ with $\sigma(Q)=\sigma(P)$, there exists a connected set $D$ satisfying
\begin{equation}
\label{eq:A3}
D \subseteq \supp Q, \qquad D \cap K \ne \varnothing, \qquad |D| \ge c_1 \ell, \quad c_1 = 1/(4B_0).
\end{equation}
Indeed, distinct components of the support cannot touch the same generator. Their syndromes have disjoint supports, and each index of $H$ is supplied by exactly one component. If such a component also supplies an index of $H'$, it spans at least $4w\ell - 2w$ longitudinally, which proves~\eqref{eq:A3} by the edge length bound. Otherwise multiply the restrictions of $Q$ to all components supplying indices of $H$. Their product has syndrome exactly $s_j$, even if $H'$ is empty. By~\eqref{eq:A2}, one of these at most $B_0$ components has size at least $(d-b)/(2B_0) \ge c_1\ell$. Each meets $K$. This also covers fillings that terminate at a physical boundary.

% -------------------------------------------------------------------------
\subsection{Coupling histories with the same transcript}
\label{app:A4}

For the segment in Sec.~\ref{app:A3} we prove the finite-size inequality
\begin{equation}
\label{eq:A4}
\epsilon + C(A\sqrt{r})^{c_1\ell} \ge \tfrac{1}{2}\min\{p^{b\ell}, q^{a_0 t}\} \qquad (A\sqrt{r}\le 1/2),
\end{equation}
with $A, C$ depending only on local bounds.

\emph{Path probabilities.}---First consider any nonidentity Pauli $P$ of weight at most $v$ changing at most $a$ ideal answers per layer along every common reported path. Presample independent flips of rate $q_0$ in indexed slots and marginalize unused slots. Fix the coins and write $W_E(y)$ for the probability of a complete reported path under input error $E$, suppressing the coins in $y$. By induction on the common past, $E$ and $EP$ give the same check choices, frame adjustments, and stopping decisions along this path. Their ideal answers differ in $m(y)\le at$ positions. Put $\xi = q_0/(1-q_0)$, so $q\le \xi\le 1$. In the chain rule for the likelihood ratio, each unchanged position contributes $1$ and each changed position contributes $\xi$ or $1/\xi$. Thus
\[
W_E(y) \ge \xi^{m(y)} W_{EP}(y) \ge \xi^{at} W_{EP}(y)
\]
in either direction.

Inject $P$ with probability $\pi = p^v/2$ and $I$ otherwise. This is an $\LS(p)$ input since every nonempty demand it can meet has size at most $v$. For each path, pair the smaller mass with an equal portion of the larger. The mass of pairs, counted once, satisfies
\[
\begin{aligned}
\sum_y \min\{\pi W_P(y), (1-\pi) W_I(y)\}
&\ge \min\{\pi, (1-\pi)\xi^{at}\} \\
&\ge \tfrac{1}{2}\min\{p^v, \xi^{at}\}.
\end{aligned}
\]
Averaging over coins preserves the bound. No fault choice needs to anticipate private randomness.

\emph{From pairs to residuals.}---The two pre-recovery sectors in a pair differ by $\sigma(P)$. For a hypothetical final syndrome measurement,~\eqref{eq:A1} lets us draw a common increment in the two branches. Their final syndromes still differ by $\sigma(P)$. Attach success and residual labels separately to each branch conditional on its final syndrome. This works even for an averaged output decomposition: measuring that decomposition gives the physical syndrome marginal by linearity, and every successful Pauli term has definite syndrome $\sigma(R)$. Using the same conditional label law on the unpaired mass recovers the required unconditional label probabilities.

If both branches succeed, the product of their representatives has syndrome $\sigma(P)$. For the strip segment,~\eqref{eq:A3} gives a connected set meeting $K$ of size at least $c_1\ell$ covered by the union of the two supports. One branch occupies at least half that set. Call a sample bad if it fails or succeeds with at least half occupancy on some connected set of size at least $c_1\ell$ meeting $K$. Every pair contains a bad sample. The two sides use disjoint portions of a single probability law, so integrating the sum of their bad-event indicators bounds the matched mass by one unconditional bad-event probability.

In a graph of maximum degree $\Delta$, at most $K_0^u$ connected sets of size $u$ contain a specified vertex, where $K_0 = (2+\Delta)^2$: a depth-first tour of a spanning tree from the root records the set in $2(u-1)$ steps with at most $\Delta$ choices per step. For a fixed set, summing over subsets of size $\lceil u/2\rceil$ bounds successful half occupancy by $2^u r^{u/2}$. With $A = 2K_0$ and $A\sqrt{r} \le 1/2$, we obtain
\[
\Pr[\mathrm{bad}] \le \epsilon + |K| \sum_{u\ge\lceil c_1\ell\rceil} (A\sqrt{r})^u \le \epsilon + 2B_0 (A\sqrt{r})^{c_1\ell}.
\]
Take $v = b\ell$, $a = a_0$, and $C = 2B_0$. The path bound proves~\eqref{eq:A4}, even with $\xi$ in place of $q$.

\emph{Fixed schedules.}---A fixed nonadaptive schedule also admits a direct coupling under joint $\LS(p,q)$. Let $F$ be exactly the slots whose signs differ between $P$ and $I$. Assign masses $p^{b\ell}/2$ and $q^{a_0 t}/2$ to $(P,\varnothing)$ and $(I,F)$, leaving the balance clean. Keep the second event labeled even if $F=\varnothing$. The two events have identical reports. The joint bound follows from $|P|\le b\ell$, $|F|\le a_0 t$, and the impossibility of simultaneously meeting nonempty demands on both types. Alternatively, two independent flags of the stated probabilities give the same estimate with prefactor $1/4$ by pairing the events where exactly one flag fires. The path argument avoids choosing a flip set in advance for adaptive schedules.

\emph{One fixed product input.}---For the asymptotic bound one can instead use a single product Pauli law $\mu$ with full support and a uniform lower bound $\gamma>0$ on the ratio of the least to greatest point probability at each site; the law with probabilities $(1-p, p/3, p/3, p/3)$ is an example. The threshold in this version depends on $\gamma$. The involution $E\mapsto EP$ has no fixed point and changes at most $b\ell$ factors, so $\mu(EP) \ge \gamma^{b\ell}\mu(E)$ in either direction. For the two masses $x, x'$ at each path in each unordered pair, the prior and path ratios give
\[
\min(x,x') \ge \gamma^{b\ell}\xi^{a_0 t}\max(x,x') \ge \tfrac{1}{2}\gamma^{b\ell}\xi^{a_0 t}(x+x').
\]
Summing and averaging over coins gives
\[
\epsilon + C(A\sqrt{r})^{c_1\ell} \ge \tfrac{1}{2}\gamma^{b\ell}\xi^{a_0 t}.
\]
Here~\eqref{eq:A1} supplies the common increment in every background sector.

% -------------------------------------------------------------------------
\subsection{The asymptotic bound and its regimes}
\label{app:A5}

Put $L_p = b\ln(1/p) > 0$. Fix $0 < \theta < \min\{c_0, 1/(2L_p)\}$ and take $\ell = \lfloor \theta M_{\mathrm{ro}} \rfloor$, admissible for large $M_{\mathrm{ro}}$. Choose the common $r_0(p)>0$ small enough that
\[
A\sqrt{r_0(p)} \le p/16, \qquad c_1\ln\!\bigl(1/(A\sqrt{r_0(p)})\bigr) \ge 2L_p.
\]
For $r \le r_0(p)$, the left side of~\eqref{eq:A4} is at most $e^{-M_{\mathrm{ro}}} + C e^{-2L_p\ell}$. Dividing this upper bound by $p^{b\ell}$ gives at most $e^{-M_{\mathrm{ro}}/2} + C e^{-L_p\ell} = o(1)$. Thus the minimum in~\eqref{eq:A4} must select $q^{a_0 t}$ for large $M_{\mathrm{ro}}$. Taking logarithms and using $\ell \ge \theta M_{\mathrm{ro}} - 1$ gives
\begin{equation}
\label{eq:A5}
t\ln(1/q) \ge \frac{\min\{1, 2L_p\theta\} M_{\mathrm{ro}} - O(1)}{a_0} = \Omega(M_{\mathrm{ro}}).
\end{equation}
For the fixed product law, replace $L_p$ by $J = \max\{1, b\ln(1/\gamma)\}$ in the choices of $\theta$ and the exponential decay bound, with $A\sqrt{r}\le 1/2$. Dividing the product-law estimate by $\gamma^{b\ell}$ gives $\xi^{a_0 t}/2 \le e^{-M_{\mathrm{ro}}/2} + C e^{-J\ell}$. Since $\xi\ge q$, this proves the same scaling~\eqref{eq:thm1-bound} at a sufficiently small threshold $r_{\mathrm{prod}}(\gamma)>0$.

At fixed $0<q<1$, Eq.~\eqref{eq:A5} forces $t\to\infty$ when $M_{\mathrm{ro}}\to\infty$, meaning both $d\to\infty$ and $\epsilon\to 0$. It gives a linear lower bound in growing $d$ when $\ln(1/\epsilon)=\Omega(d)$. For a uniform single-shot guarantee with $r=f(q)\to 0$ as $q\to 0$, fix $p$, then fix a positive $q$ small enough that $f(q)\le r_0(p)$, before taking the size limit. A rapidly decreasing $q$ along the family can make~\eqref{eq:A5} compatible with bounded $t$.

The occupancy term vanishes for $r=0$, and $M_{\mathrm{ro}}=d$ for $\epsilon=0$. At $t=0$ the readout factor is $1$. At $q=0$ the positive-rate likelihood comparison is unavailable. If $q\ge 1/2$ is an upper bound, fair flips give $\xi=1$, precluding the guarantee as $M_{\mathrm{ro}}\to\infty$ at any depth. For a prescribed exact flip rate $q>1/2$, the likelihood parameter would instead be $(1-q)/q$. The estimate is not uniform as $p\to 0$ or for arbitrary residual strength.

\begin{lemma}[Vanishing failure without a distance assumption]
\label{lem:bounded-d}
Suppose the same protocol at each size meets the guarantee for all encoded states and all $\LS(p)$ input laws with the independent flips of Sec.~\ref{app:A1}. Fix $0<p,q<1$ and require $r\le r_0(p)$. Let $D$ be a minimum-weight logical Pauli and $B$ a lightest logical Pauli anticommuting with $D$. Then $\epsilon\to 0$ forces both $b_L = |B|\to\infty$ and $t\to\infty$, even along a subsequence of bounded $d$.
\end{lemma}

\begin{proof}
Such a $B$ exists because $D\notin (S^\perp)^\perp = S$, and $b_L \ge d$. On the code, $B$ exchanges the two eigenspaces of a Hermitian representative of $D$. Choose a pure encoded $+1$ eigenstate and its image under $B$, a $-1$ eigenstate. In the first experiment inject $B$ on the positive state with probability $p^{b_L}$ and otherwise do nothing. In the second use the negative state with no input error. Both laws are admissible. Pair the identical physical inputs with mass $p^{b_L}$, using the same coins, flips, and outcomes of a joint final measurement of the syndrome and $D$.

Attach labels conditional on these two commuting observables as in Sec.~\ref{app:A4}. A successful representative $R$ multiplies the intended $D$ eigenvalue by $(-1)^{[R,D]}$. Thus on double success, equal outcomes force the product of the representatives to have zero syndrome and to anticommute with $D$. Each support component has zero syndrome, and at least one anticommutes with $D$. It meets $\supp D$ and has size at least $b_L$. Counting half occupancy from the $d$ possible roots in each of the two experiments gives
\[
p^{b_L} \le 2\epsilon + 4d(A\sqrt{r})^{b_L} \le 2\epsilon + \tfrac{1}{4} p^{b_L},
\]
where $4d/16^{b_L} \le 1/4$. Hence $b_L\to\infty$.

Set
\[
m = \left\lfloor \min\!\left\{\frac{b_L}{4}, \frac{\ln(1/\epsilon)}{4\ln(1/p)}\right\} \right\rfloor, \qquad h = \sqrt{m/(4\rho)}.
\]
Then $m\to\infty$. Tile the plane by half-open squares of side $h=\Theta(\sqrt{m})$. For large $m$, each contains at most $\rho(h+2)^2 \le m$ sites. Under a uniform translation modulo the grid, each site lies within $w$ of a grid line with probability at most $4w/h$. Fix a translation with at most $4wb_L/h$ such sites of $B$. Keep the occupied squares in which at most a fraction $8w/h$ of the sites of $\supp B$ lie in this boundary region. The discarded squares carry at most $(4wb_L/h)/(8w/h) = b_L/2$ of the weight. Accumulate whole retained squares until the restriction $P$ of $B$ to their union first has weight $u\ge m$. Then
\[
m \le u \le 2m \le b_L/2, \qquad \epsilon \le p^{2u}.
\]
A check changing sign must touch both parts of $B$, hence one of the at most $8wu/h$ retained sites near grid lines. Thus at most $c_a u/h$ reports change per layer for a local constant $c_a > 0$. By the basis participation bound of Sec.~\ref{app:A3}, the set
\[
K_P = \bigcup_{i\in\supp\sigma(P)} \supp g_i
\]
also has size $O(u/h)$.

Every filling $Q$ of $\sigma(P)$ has $|Q|\ge u$. Indeed, if $[Q,D]=[P,D]$, then $BPQ$ is a zero-syndrome Pauli anticommuting with $D$, so $b_L \le b_L - u + |Q|$. Otherwise $PQ$ is such a Pauli and $b_L \le u + |Q|$; use $2u\le b_L$ in the latter case.

Keep only the components of $Q$ with nonzero syndrome. Together they still fill $\sigma(P)$, so their total size $v$ is at least $u$. Each meets $K_P$ by disjointness of component syndromes. There are at most $2^{|K_P|}(2K_0)^v$ possible unions of this kind: select a subset of $K_P$ with one root per component, assign positive sizes summing to $v$ in a fixed order of these roots in at most $2^v$ ways, and count connected sets from the roots at cost at most $K_0^v$.

Now use the single-law pairing of Sec.~\ref{app:A4} with this $P$ injected with probability $p^u/2$. On double success, take $Q$ to be the product of the representatives. One branch occupies at least half the retained union. Consequently,
\[
\tfrac{1}{2}\min\{p^u, q^{c_a t u/h}\} \le \epsilon + 2^{|K_P|} \sum_{v\ge u} (4K_0\sqrt{r})^v = o(p^u).
\]
Indeed, $4K_0\sqrt{r} \le p/8$, $|K_P| = o(u)$, and $\epsilon \le p^{2u}$. For large $m$ this forces $q^{c_a t u/h} < p^u$, hence $t\ln(1/q) > (h/c_a)\ln(1/p)$. This proves the claim.
\end{proof}

Lemma~\ref{lem:bounded-d} uses input laws chosen from the logical operators of each code. Its conclusion for bounded distance does not follow from the single fixed product-law argument.

% -------------------------------------------------------------------------
\subsection{Free unrestricted quantum recovery violates the bound}
\label{app:A6}

Choose a minimum-weight Pauli $T_s$ of each syndrome $s$ and allow the free channel
\begin{equation}
\label{eq:A6}
\mathcal{R}_y(\varrho) = \sum_s T_s \Pi_s \varrho \Pi_s T_s^\dagger.
\end{equation}
Its Kraus operators $K_s = T_s\Pi_s$ satisfy $\sum_s K_s^\dagger K_s = \sum_s \Pi_s = I$. The output syndrome is zero, so the increment equals the input syndrome $s$, violating~\eqref{eq:A1} whenever there is more than one sector. The isometry $\sum_s K_s\otimes |s\rangle$ records $s$ in a discarded environment without using $y$.

\emph{A square annulus.}---We use the surface-code construction with boundary of Bravyi and Kitaev~\cite{BravyiKitaev1998}. Here $m\ge 1$ is the integer width of the annulus. Tile $[0,3m]^2\setminus(m,2m)^2$ by unit squares. Put a qubit on each edge, an $X$ star on the incident edges of each vertex, and a $Z$ check around each tile. A star and a tile boundary share zero or two edges, so the checks commute. The vertex, edge, and tile counts are
\[
\begin{aligned}
|V| &= (3m+1)^2 - (m-1)^2 = 8m^2 + 8m, \\
N = |E| &= 2(3m)(3m+1) - 2m(m-1) = 16m^2 + 8m, \\
|F| &= 8m^2.
\end{aligned}
\]
The graph is connected. A product of stars is identity precisely when the selected vertices have no edge to their complement, giving rank $|V|-1$. The bounded face boundaries, including the hole, are independent over $\mathbb{F}_2$: any nonempty selection has a boundary edge, since a path through adjacent faces from a selected face to the exterior must leave the selection. Thus the tile checks have rank $|F|$. The code encodes $N - (|V|-1) - |F| = 1$ qubit.

A commuting $Z$ support is an even subgraph. Its space has dimension $N-|V|+1 = |F|+1$ by the star rank, so the bounded face boundaries form a basis. Modulo tile boundaries, the nonzero class consists exactly of boundaries of selections containing the hole. Each vertical line through the middle of a hole column leaves the selection above and below the hole, crossing two distinct horizontal boundary edges. The $m$ lines count distinct edges, and horizontal lines give another $2m$ vertical edges. The hole boundary attains the resulting minimum $4m$.

A commuting $X$ support meets every tile boundary evenly. It is a star product precisely when it also meets the hole boundary evenly, since the row space of the star incidence matrix is the orthogonal complement of its kernel, the cycle space. In the dual graph, with one vertex per face including the hole and exterior, a nontrivial support therefore has odd degree at the hole and, by parity, at the exterior. They lie in the same component since every component has even degree sum. A simple path between them visits at least $m$ tiles: indeed, the first and last tile centers have maximum-norm distances $1/2$ and $m-1/2$ from the closed inner square, changing by at most $1$ per step. This requires at least $m+1$ edges, attained along a straight row across the annulus. The checks test the two Pauli components separately, so a mixed logical contains the support of a nontrivial pure component. Thus $d = m+1$.

\emph{Reliability.}---For input error $E$, set $T = T_{\sigma(E)}$. In the graph of Sec.~\ref{app:A3}, each generator of the chosen basis touches at most one component $D$ of $\supp E \cup \supp T$. Thus $ET$ restricted to $D$ has zero syndrome. Replacing $T$ there by $E$ preserves feasibility, so minimality gives
\[
|D| \le |T|_D + |E|_D \le 2|E|_D,
\]
where $|\cdot|_D$ counts sites in $D$. If $ET\notin S$, some component has size at least $d$. Counting from all roots as in Sec.~\ref{app:A4} gives
\[
\Pr[ET\notin S] \le N\sum_{u\ge d} (2K_0\sqrt{p})^u \le e^{-\Omega(d)}
\]
for sufficiently small fixed $p$, since $N=O(d^2)$. On $ET\in S$, take $R=I$. With $t=0$ this gives $r=0$ and $M_{\mathrm{ro}}=\Theta(d)$ at fixed positive $q$, violating~\eqref{eq:A5} if~\eqref{eq:A6} is free. An ignored round with only report flips gives the same result. Simply leaving the input untouched gives residual $E$ of strength $p$, with the same small logical failure if an ideal decoder is used only to score the output. This explains the small-residual hypothesis.

\emph{Merging two data layers.}---Suppose there is one extra layer of data faults before the free recovery under the phenomenological per-data-qubit fault-slot convention (as in Sec.~\ref{app:A7}): there is one fault location per data qubit, each acting only on its own qubit, with no assumption of statistical independence across slots. If the merged support contains a fixed $U$, some $W\subseteq U$ lies in the input support and $U\setminus W$ lies in the extra layer's support. Because each site in $U\setminus W$ corresponds to its own fault location, for every fixed $W\subseteq U$ the joint $\LS(p,q)$ bound on this event is $p^{|W|} q^{|U\setminus W|}$, while separate unconditional bounds give at most
\[
\min\{p^{|W|}, q^{|U\setminus W|}\} \le p^{|W|/2} q^{|U\setminus W|/2}.
\]
Summing over $W\subseteq U$ bounds the effective strength by $p+q$ in the joint model and by $\sqrt{p}+\sqrt{q}$ in the separate model. Pauli cancellations can only reduce the support. The reliability estimate applies whenever the corresponding strength is sufficiently small.

\emph{Why the product-law ratio matters.}---On the same annulus, choose a positive density of well-separated interior edges and one incident star per chosen edge, with disjoint stars. Independently apply $Z$ with probability $p$ on each chosen edge and leave all others clean. Each star tests just its own chosen edge. Read these stars once and apply $Z$ on each edge whose star reports a minus sign. With independent flips of rate $0<q<1/2$, the residual support is exactly the set of chosen edges with flipped reports. Thus $t=1$, $r=q$, and $\epsilon=0$ for this product input, even under~\eqref{eq:A1}. To give every site full support, independently replace its local law with probability $e^{-N}$ by the law $(1-p, p/3, p/3, p/3)$. The input still satisfies $\LS(p)$. Declaring any replacement a failure gives $\epsilon\le Ne^{-N}$ with the same $r$, while the minimum probability ratio tends to zero.

% -------------------------------------------------------------------------
\subsection{Logarithmic depth for vanishing failure}
\label{app:A7}

On this annulus take $t=T$ rounds of direct basis readout with $1\le T<d$. We use spacetime syndrome differences and connected error sets as in Dennis, Kitaev, Landahl, and Preskill~\cite{DKLP2002}. In the phenomenological model let $D_0$ be the input Pauli, $D_j$ the data faults before round $j$, $f_j$ the report flips, and $D_*$ any final unmeasured data faults. We consider both joint $\LS(p,q)$ and separate unconditional $\LS(p)$ input and $\LS(q)$ circuit bounds. In both cases the circuit bound covers the \emph{entire spacetime history}, with one location per post-input data site per layer and per readout slot.

The reports $y_j = \sigma(D_0\cdots D_j) + f_j$ impose
\[
y_1 = \sigma(D_0 D_1) + f_1, \qquad y_j + y_{j-1} = \sigma(D_j) + f_j + f_{j-1} \quad (2\le j\le T).
\]
Choose a solution of minimum total fault weight, denoted by hats, and correct by $\widehat{D}_0 \cdots \widehat{D}_T$. This is a transcript-dependent Pauli correction satisfying~\eqref{eq:A1}. The unconstrained estimate $\widehat{D}_*$ is the identity.

Use one variable per single-site Pauli or flip bit, with unit cost for every nonzero value, including a single $Y$. Join variables sharing a scalar constraint. Give $D_0$ time $0$, $D_j, f_j$ time $j$, and the isolated final variables time $T$. Check size and participation bound the degree, and edges span at most one time step. On each component of the union of the true and estimated supports, the difference solves the homogeneous constraints since each equation touches at most one occupied component. Replacing the estimate there by the truth preserves feasibility. Minimality therefore forces at least half the vertices of each component to be true faults.

Project a component to the data by multiplying its data differences over time. Summing its homogeneous equations cancels intermediate flip differences, so the projected syndrome is the terminal flip difference plus the syndrome of its final unmeasured data difference. Call components meeting time $T$ terminal; all others project to zero syndrome. Declare failure if any component has size at least $T$. On success every nonterminal projection has weight below $T<d$ and belongs to $S$. The product of all projections is the actual error after correction, so the terminal projections alone represent the residual $R$. No successful terminal component reaches time zero, since a connected set spanning both times needs at least $T+1$ vertices.

\emph{Failure probability.}---Let $K_1^u$ bound the number of connected sets of size $u$ containing a specified variable, and put $z=\max\{p,q\}$. For a specified subset of $i$ input faults and $j$ operation faults with $i+j\ge u/2$, the joint bound gives $p^i q^j \le z^{u/2}$, while the separate bounds give $\min\{p^i, q^j\} \le p^{i/2} q^{j/2} \le z^{u/4}$. Summing over at most $2^u$ subsets and $O(NT)$ roots yields
\[
\Pr[\mathrm{failure}] \le O(NT) \sum_{u\ge T} \lambda^u,
\]
where
\[
\lambda =
\begin{cases}
2K_1 \max\{p,q\}^{1/2} & \text{under the joint bound}, \\
2K_1 \max\{p,q\}^{1/4} & \text{under separate bounds}.
\end{cases}
\]

\emph{Residual strength.}---Suppose success occurs and $U\subseteq\supp R$, with $|U|=k\ge 1$. Take the first uncovered site of $U$ in a fixed order and choose a terminal component with a data vertex there. Mark all its data sites before cancellations and repeat until covered. The next site is determined by the preceding sets alone. The disjoint chosen components have total size $u\ge k$. For a component of size $j$, the chosen site fixes the spatial coordinate of a data vertex within $j-1$ steps of time $T$. There are at most $2j\le 2^j$ choices of layer including the final variables, then at most $K_1^j$ connected sets. Ordered sizes allow at most $2^u$ choices of separators, and true-fault subsets at most $2^u$ choices.

All selected components exclude time zero. Thus at least $u/2$ specified operation faults are required. Their unconditional probability is at most $q^{u/2}$ in either model. For $8K_1\sqrt{q} \le 1/2$, we obtain
\begin{equation}
\label{eq:A7}
\Pr[\mathrm{success},\, U\subseteq\supp R] \le \sum_{u\ge k} (8K_1\sqrt{q})^u \le (16K_1\sqrt{q})^k.
\end{equation}
Per-round marginals alone cannot justify this estimate: a single Bernoulli variable can repeat a fault at a given site in every round, giving the entire sequence probability $q$.

For sufficiently small fixed $p,q>0$ we have $0<\lambda<1$. Given $\alpha>0$, choose $C_0\ln(1/\lambda) > 1+\alpha$. Then $NT\lambda^T/(1-\lambda) = o(N^{-\alpha})$ for the following choice of depth, and~\eqref{eq:A7} gives the residual guarantee
\begin{equation}
\label{eq:A8}
T = \lceil C_0\ln N \rceil = o(d), \qquad \epsilon \le N^{-\alpha}, \qquad r \le 16K_1\sqrt{q}.
\end{equation}
If $16K_1\sqrt{q} \le r_0(p)$, the target $\epsilon \le N^{-\alpha}$ gives $M_{\mathrm{ro}} \ge \min\{d, \alpha\ln N\}$, so~\eqref{eq:A5} supplies a matching $\Omega(\ln N)$ lower bound at fixed $q$. Thus vanishing failure permits sublinear depth on this family. Under the same direct-readout, recovery, and small-residual hypotheses, exponentially small failure in $d$ requires linear depth at fixed positive $p,q$.

\section{Proof of Theorem~\ref{thm:memory}: Planar Single-Shot Subsystem Memory}
\label{app:thm2}

\noindent\textit{Proof strategy.}---We construct a constant-rate, linear-distance quadripartite quantum Tanner code over an explicit $\mathrm{SL}_3(\mathbb{Z}/2^\nu\mathbb{Z})$ Cayley expander family with verified local product expansion, and decode its noisy syndromes via a truncated parallel mismatch decoder whose $O(\log_2 n)$ sweeps admit a backward spatial witness charging every prescribed residual support strictly to distinct current-round syndrome defects. To embed all long-range data--check incidences into a single two-dimensional square lattice at constant quantum depth, we lift each incidence to a static local-gauge subsystem code mediated by a recursively encoded planar Bell wire built from a four-level concatenated Shor inner code, executing only bottom-level noncommuting local gauge measurements while contracting higher levels classically. Finally, a two-list incidence count separates current-round faults from mixed incoming errors across arbitrary initial gauges, and extending the output residual by the identity on failed trajectories closes a multi-round induction under separate unconditional local-stochastic bounds without decaying the spatial residual exponent across arbitrary finite horizons.

The construction protects $k=\Theta(n)$ qubits at dressed distance $\Theta(n)$ using a constant-depth nearest-neighbor circuit in two dimensions, and a successful round leaves a residual with a support bound that charges faults in that round alone.

\emph{Local notation.}---We reset local notation here. The memory runs for a finite horizon $H$, with round index $1\le j\le H$. Its physical square has side $L_{\mathrm{mem}}$. The outer decoder uses $m$ sweeps per direction, indexed from zero. Throughout this appendix $\rho$ bounds a mixing norm, $\xi$ is a contraction fraction, $B_{\mathrm{coll}}$ counts overlaps, $a,b$ bound the degrees of two incidence relations in the fault analysis, and $S$ denotes a fixed site query set (matching $U$ in Eq.~\eqref{eq:thm2-stability}). These symbols are local to this appendix; the template side $B_0$ and the wire endpoints $a_e,b_e$ have separate meanings. We use $\ln$ for natural logarithms and $\log_2$ for binary logarithms.

For outer lengths $n$ tending to infinity with successive ratio $256$, let $d_0$ be the outer distance, $N$ the physical qubit count, and $s_n=B_0^{\lceil\log_2(4\ln(n+2))\rceil}$ the linear scale of a recursively subdivided cell. For fixed positive constants $c_1,c_2$, matching Eq.~\eqref{eq:thm2-params}, we prove
\begin{equation}
\label{eq:B1}
\begin{gathered}
k=\Theta(n),\qquad d_{\mathrm{dressed}}=d_0=\Theta(n),\qquad
L_{\mathrm{mem}}=\Theta(n s_n),\\
c_1 n^2 s_n \le N \le c_2 n^2 s_n^2.
\end{gathered}
\end{equation}
Given the incoming Pauli frame and the round record, ideal global classical processing uses $O(N)$ bounded-fan-in Boolean gates in depth $O(\log_2 n)$.

Recall from Eq.~\eqref{eq:ls} that $F\sim\LS(x)$ denotes a locally stochastic random set of strength $x$, meaning $\Pr(S\subseteq F)\le x^{|S|}$ for every fixed set $S$, taking supports for Paulis and bit vectors. Allow an arbitrary initial gauge state and a single external Pauli input of strength $p$ jointly on data and resources. In each round the faulty locations among preparations, gates, idles, measurements, resets, and physical corrections have strength $q$. Faults insert Paulis on participating qubits and may flip readouts. These bounds are unconditional and allow correlations across rounds and with the input, without extra access to the logical state.

For $p\le p_{\mathrm{th}}$ and $q\le q_{\mathrm{th}}$, let $\mathsf{G}_j$ be success through round $j$, an event defined in the analysis. On this event, in the sense of Eq.~\eqref{eq:success}, the interpreted state equals the ideal state for that branch in zero gauge up to a residual Pauli $E_j$ chosen once per trajectory before any support query. For every $1\le j\le H$ and every $S$, matching Eq.~\eqref{eq:thm2-stability},
\begin{equation}
\label{eq:B2}
\Pr(\mathsf{G}_j,\ S\subseteq\supp E_j)\le(C q^\alpha)^{|S|},
\qquad \Pr(\neg\mathsf{G}_H)\le\min(1, H e^{-cn}).
\end{equation}
An empty query has bound one, including at $q=0$. Earlier errors enter a weight cutoff. Dependence on current faults alone means that the support witness charges only current fault locations; no statistical independence from prior errors is assumed or inferred.

% -------------------------------------------------------------------------
\subsection{Uniform mixing and local product expansion}
\label{app:thm2-mixing}

\emph{A fixed alphabet.}---Take $G=\mathrm{SL}_3(R)$ with $R=\mathbb{Z}/2^\nu\mathbb{Z}$, $\nu\ge 2$. In any unitary representation let $T_{\mathrm{av}}$ be the uniform average of the twelve letters $e_{rs}(\pm 1)=I\pm E_{rs}$, $r\ne s$, and twelve copies of the identity. For $\delta_g=10^{-6}$, on the orthogonal complement of the invariant vectors we have
\begin{equation}
\label{eq:B3}
0\le T_{\mathrm{av}}\le(1-\delta_g^2/48)I.
\end{equation}
Every element uses at most $24$ elementary matrices $e_{rs}(t)=I+tE_{rs}$. Pivot on an odd entry (a unit) in the unimodular first column, clear below, repeat in the invertible remaining block, and clear above. Clearing costs six operations at most. Two signed exchanges cost six more, since
$w(u)=e_{12}(u)e_{21}(-u^{-1})e_{12}(u)$
has block $\left(\begin{smallmatrix}0&u\\-u^{-1}&0\end{smallmatrix}\right)$
on the chosen pair. Two scalings $w(u)w(-1)=\mathrm{diag}(u,u^{-1})$ clear the determinant-one diagonal in twelve operations. Inverses cost the same.

Suppose each letter moves a unit vector $v$ by at most $\delta_g$. Simultaneously diagonalize the off-diagonal translations in one column, a copy of $R^2$. Squared projection norms give mass $\mu$ on centered torus characters $(x,y)$ with eigenvalues $e^{2\pi i x},e^{2\pi i y}$. Outside $|x|,|y|<1/16$ the mass is
$o\le 2\delta_g^2/(2\sin(\pi/16))^2\le 32\delta_g^2$.
Row additions on the other two indices conjugate translations by shears, acting on characters by inverse transposes. A shear of size $\pm 3$ changes any set's mass by at most $6\delta_g$, since its word moves $v$ by at most $3\delta_g$ and squared projection norms differ by at most twice this distance.

Split nonzero characters into $\mathcal{H}=\{|x|\ge|y|\}\setminus\{0\}$ and $\mathcal{V}=\{|y|>|x|\}$. Inside the square, $y\mapsto y\pm 3x$ sends $\mathcal{H}$ into two disjoint parts of $\mathcal{V}$, distinguished by the sign of $xy'$, without wraparound. Interchange coordinates for $\mathcal{V}$. Hence
\[
\mu(\mathcal{V})\ge 2(\mu(\mathcal{H})-o)-12\delta_g,\qquad
\mu(\mathcal{H})\ge 2(\mu(\mathcal{V})-o)-12\delta_g.
\]
Adding gives nonzero mass at most $4o+24\delta_g$. In every column an arbitrary translation thus moves $v$ by at most $2\sqrt{128\delta_g^2+24\delta_g}$. Even $24$ times this is below one, impossible for $v$ orthogonal to invariants since its group average vanishes. Some letter moves it by more than $\delta_g$. Symmetry and the identity weight of one half give positivity, and the form of $I-T_{\mathrm{av}}$ sums squared displacements divided by $48$, proving~\eqref{eq:B3}.

Use all length-$\ell$ words as labels in both directions, retaining multiplicities. The normalized left and right averages on mean-zero functions have norms bounded by
\begin{equation}
\label{eq:B4}
\rho=(1-\delta_g^2/48)^\ell,\qquad \Delta=24^\ell.
\end{equation}
Elementary generation makes reduction from precision $\nu+1$ to $\nu$ surjective. By determinant expansion the kernel consists of $I+2^\nu M$ for binary trace-zero $M$. Counting ordered bases over $\mathbb{F}_2$ and then lifting gives $g=|G|=7\cdot 6\cdot 4\cdot 2^{8(\nu-1)}$.

\emph{Local tables.}---Over $\mathbb{F}_2$ choose $C_A,C_B$ of length $\Delta$ and dimensions $\Delta/4,3\Delta/4$. For both $(U,V)=(C_A,C_B)$ and $(C_A^\perp,C_B^\perp)$ require
\begin{equation}
\label{eq:B5}
\begin{split}
\mathcal{T}(U,V)&=U\otimes\mathbb{F}_2^\Delta+\mathbb{F}_2^\Delta\otimes V,\\
\|M\|_\square&=\min_{M=L+R'}(\#\text{ nonzero columns of }L+
                        \#\text{ nonzero rows of }R'),\\
|M|&\ge\kappa\Delta\|M\|_\square\quad(M\in\mathcal{T}),\qquad
\epsilon=2^{-24},\quad\kappa=\epsilon^2/2.
\end{split}
\end{equation}
Columns of $L$ belong to $U$, rows of $R'$ to $V$, and weight counts nonzero entries.

Draw the spaces independently and uniformly. Fix deletions of at most $\epsilon\Delta$ coordinates per axis. Conditional on their dimensions, the projected spaces remain independent and uniform by invariance under changes of basis on the retained coordinates. Their codimensions satisfy $l_i\ge\Delta/8$. This holds for the dual pair too. A fixed rectangular $M$ of rank $r>0$ belongs to the projected sum if and only if $P_1 M P_2^t=0$ for parity matrices $P_i$, since in kernel-adapted bases just the complementary block must vanish. Realize these kernels by independent fair binary matrices conditioned on full row rank. Each conditioning costs at most four by $\prod_{i\ge 1}(1-2^{-i})\ge(1/2)(3/4)(1-\sum_{i\ge 3}2^{-i})>1/4$. Before conditioning, $P_1 M$ in row-space coordinates is a uniform $l_1\times r$ binary matrix. Rank $s$ allows at most $4\cdot 2^{s(l_1+r-s)}$ choices by factoring through $s$ dimensions and dividing by the ordered basis count. The probability that $P_2$ annihilates its row space is $2^{-s l_2}$. Thus
\begin{equation}
\label{eq:B6}
\Pr(M\in\mathcal{T}_{\mathrm{punct}})\le 64\sum_s 2^{-(l_1-s)(r-s)-s l_2}
\le 64(\Delta+1)2^{-\Delta r/128}.
\end{equation}
Use $l_1-s\ge\Delta/16$, $r-s>15r/16$ if $s<r/16$ and $s l_2$ otherwise.

Choose $r$ independent columns $J$ and rows $I$. Restriction to $I$ preserves column rank, so expressing columns in basis $J$ gives $M=M_{:,J}M_{I,J}^{-1}M_{I,:}$. A line of weight $\le x\Delta$ extended by zeros has at most $2^{H_2(x)\Delta}$ choices for $0<x<1/2$, since its Bernoulli-$x$ probability is at least $2^{-H_2(x)\Delta}$, where $H_2(x)=-x\log_2 x-(1-x)\log_2(1-x)$. Count both deletion sets by the same bound. The $2r$ basis lines and two deletion sets thus contribute an exponent at most $(2r+2)H_2(\epsilon)\Delta\le 4r H_2(\epsilon)\Delta$. Including $\Delta^{2r}$ index choices, the probability of a nonzero matrix with all lines this light at $x=\epsilon$ for some choice of deletions in either projected sum, or distance $\le 2\epsilon\Delta$ in any space, is at most
\begin{equation}
\label{eq:B7}
128(\Delta+1)\sum_{r=1}^\Delta
\bigl[\Delta^2 2^{-(1/128-4H_2(\epsilon))\Delta}\bigr]^r
+4\cdot 2^{(H_2(2\epsilon)-1/4)\Delta}.
\end{equation}
Indeed each fixed nonzero word belongs to a uniform dimension-$k'$ space with probability $(2^{k'}-1)/(2^\Delta-1)\le 2^{k'-\Delta}$. Both entropies are below $1/1024$ by $H_2(x)\le x\log_2(e/x)$.

Choose a pair avoiding these events. For $|M|<\epsilon^2\Delta^2$ delete lines heavier than $\epsilon\Delta$, fewer than $\epsilon\Delta$ per axis. The retained matrix vanishes. By the same adapted-basis argument, the projected summands agree in the tensor product of the two projected spaces. Both puncturing maps are onto their images, so their tensor product is onto this space. Lift the common value to $U\otimes V$ and add that lift to both summands. Each retained column of $L$ now vanishes on retained rows, hence everywhere by distance. The same holds for each retained row of $R'$. Thus $\|M\|_\square\le 2|M|/(\epsilon\Delta)$. Otherwise use $\|M\|_\square\le 2\Delta$, proving~\eqref{eq:B5}.

Choose the least positive $\ell$ for which~\eqref{eq:B7} with both entropies replaced by $1/1024$ falls below one and~\eqref{eq:B10} holds. Lexicographically enumerate reduced echelon generator pairs, tabulating minimum line counts exhaustively for both pairs until~\eqref{eq:B5} passes. Since the bound decays exponentially in $\Delta$, this terminates at constant cost in $n$.

\emph{An alternative mixing estimate.}---The nonbipartite Ramanujan Cayley graphs of Lubotzky, Phillips, and Sarnak~\cite{LPS1988} also supply the required mixing estimate at sufficiently large fixed degree, with normalized nonconstant eigenvalues bounded in magnitude by $2\sqrt{\Delta-1}/\Delta$. Specifically, for distinct primes $p,q_{\mathrm{LPS}}\equiv 1\pmod 4$ with Legendre symbol $(p/q_{\mathrm{LPS}})=+1$ (and $q_{\mathrm{LPS}}>2\sqrt{p}$), they form nonbipartite Cayley graphs on $\mathrm{PSL}_2(\mathbb{F}_{q_{\mathrm{LPS}}})$ of degree $\Delta=p+1\equiv 2\pmod 4$. One may take $k_A=\lfloor\Delta/4\rfloor$, $k_B=\Delta-k_A=\lceil 3\Delta/4\rceil$. The same verification applies: the projected codimensions still exceed $\Delta/8$ for large degree, the distance term in~\eqref{eq:B7} uses $k_A/\Delta$ in place of $1/4$, and $k_A k_B\le 3\Delta^2/16$. Alternatively one can repeat each label twice, preserving the normalized average and making the degree divisible by four. This observation concerns mixing only; the family used below is~\eqref{eq:B4}.

% -------------------------------------------------------------------------
\subsection{The quadripartite quantum Tanner code}
\label{app:thm2-tanner}

We use the quantum Tanner code construction of Leverrier and Z\'emor~\cite{LZ2022a}, keeping a separate label for every word in each of the two Cayley actions.

Modulo phase, $X^x Z^z$ has label $(x,z)$ with nondegenerate commutator $[P,Q]=x\cdot z'+z\cdot x'$ as in~\eqref{eq:symplectic} by $ZX=-XZ$. This defines Pauli orthogonality and syndromes against checks. Retain phases in signed measurements and amplitudes. Independent commuting Hermitian Pauli signs halve dimension each, since only identity contributes to the trace of the product of projectors $(I+(-1)^b M)/2$ in~\eqref{eq:projectors}. A full list fixes a pure state whose unsigned stabilizer equals its orthogonal complement by dimension.

Data qubits are faces $(x,\lambda,\mu)$, where $x\in G$ and the two words act on the left and right. The corners $x,\lambda x,x\mu,\lambda x\mu$ lie in copies $00,10,01,11$ of $G$, respectively. An edge records its side of the square, its endpoint in the zero slice of the varying bit, and its word label. Reversal preserves that label. Even when products coincide in $G$, each star is a $\lambda,\mu$ array with $\Delta$ faces per edge.

Place a basis of $C_A\otimes C_B$ as $X$ checks at each vertex of types $00,11$, and a basis of $C_A^\perp\otimes C_B^\perp$ as $Z$ checks at each vertex of types $10,01$. The overlap of opposite check types splits into disjoint lines, one per common edge. The free label orders each line identically in both stars, pairing a codeword with a dual codeword. Thus the checks commute. Their positive CSS generators define a stabilizer $\mathcal{S}_0$ of generator weight at most $\Delta^2$ and qubit degree at most $4\Delta^2$, with
\begin{equation}
\label{eq:B8}
n=g\Delta^2,\qquad k=n-\dim\mathcal{S}_0\ge n-4g(3\Delta^2/16)=n/4.
\end{equation}

Use $(P,P',U,V)=(00,11,C_A^\perp,C_B^\perp)$ for $Z$ errors and $(10,01,C_A,C_B)$ for $X$. Each edge has one measured end in $P,P'$. Its word $x_e$ belongs to $U$ for free $\lambda$, $V$ for free $\mu$. Sum words on faces by measured type to form $A_P x, A_{P'}x$. Put $\partial x=A_P x+A_{P'}x$ and $t(x)=\#\{e:x_e\ne 0\}$.

Changes on a star yield $\mathcal{T}(U,V)$ under $\partial$. For zero pattern both parts agree in $U\otimes V$. This leaves $A_P x$ unchanged at $P$ by cancellation and at $P'$ by disjointness. At an unmeasured center it adds a stabilizer since each local face has an edge leading to each measured type. Reduce by zero-pattern moves strictly decreasing $t$ until impossible. Every subset of occupied incident edges then minimizes line count for its pattern: a shorter replacement plus untouched words would decrease total count even with overlaps.

Each local syndrome map has independent rows and kernel $\mathcal{T}$ by the complementary-block identity. Concatenate linear right inverses on all strings over the partition into stars of one type to get $J_P, J_{P'}$. Put $J_\Sigma=J_P+J_{P'}$. For $s=\sigma E$ decompose the difference between the error on each measured star and its section, using zero for zero. Each edge is assigned once and at most $2|E|$ stars contribute at most $2\Delta$ lines each. Thus
\begin{equation}
\label{eq:B9}
E=J_P(s)+A_P x^*=J_{P'}(s)+A_{P'}x^*,\qquad
\partial x^*=J_\Sigma(s),\qquad t(x^*)\le 4\Delta|E|.
\end{equation}

% -------------------------------------------------------------------------
\subsection{Small-set collisions, soundness, and distance}
\label{app:thm2-soundness}

Set
\begin{equation}
\label{eq:B10}
\theta=\kappa/128,\quad
\rho\le\frac{\kappa}{128(1+4/\theta)},\quad
\eta_{\mathrm{set}}=\frac{\kappa}{128(1+8/\theta^2)},\quad
\tau=\frac{\eta_{\mathrm{set}}}{4\Delta^3}.
\end{equation}
For reduced $x$, $0<t=t(x)\le\eta_{\mathrm{set}}g$, assign each occupied edge with a heavy endpoint to one such endpoint (occupied degree $d_v\ge\theta\Delta$), leaving edges with no heavy end as singletons. Group edges with the same assignment. The resulting patterns $P_i$ under $\partial$ satisfy
\begin{equation}
\label{eq:B11}
\kappa\Delta t\le\Lambda=\sum_i|P_i|\le\Delta t,\qquad
B_{\mathrm{coll}}=\sum_{i<i'}|P_i\cap P_{i'}|\le\Lambda/32,\qquad
|\partial x|\ge 15\Lambda/16.
\end{equation}
The first bounds follow from subset minimality and~\eqref{eq:B5}. Charge each group pair at a common face to one contributing edge from each, injectively at that face.

At light corners the count is at most $\sum_{\mathrm{light}}d_v^2/2\le\theta\Delta t$, as perpendicular edges determine a unique face and parallel incident edges share none. At heavy corners two distinct groups require a heavy-heavy edge assigned away. Each such edge costs at most $2\Delta$ pairs. On each side, subtracting means from indicators in~\eqref{eq:B4} gives
$e(S,T)\le\Delta|S||T|/g+\rho\Delta\sqrt{|S||T|}$.
For the heavy set $W$, summing over sides gives at most $\Delta|W|^2/g+\rho\Delta|W|$ heavy-heavy edges by $2\sqrt{uv}\le u+v$, as each type occurs twice. Use $|W|\le 2t/(\theta\Delta)$.

Opposite edges of fixed orientation and label are joined by the other Cayley action with multiplicities. Each occupied edge occurs in one such graph. Summing mixing bounds costs $\Delta t^2/g+\rho\Delta t$. Thus
\[
B_{\mathrm{coll}}/(\Delta t)\le\theta+8\eta_{\mathrm{set}}/\theta^2+4\rho/\theta+\eta_{\mathrm{set}}+\rho
\le 3\kappa/128\le\kappa/32.
\]
XOR loses at most $2\binom{l}{2}$ at multiplicity $l$, proving~\eqref{eq:B11}, also immediate at zero.

For a minimum representative modulo stabilizers in one direction of weight at most $\tau n$,~\eqref{eq:B9} keeps $t\le\eta_{\mathrm{set}}g$ through reduction. Since $|J_\Sigma(s)|,|J_P(s)|\le\Delta^2|s|$,~\eqref{eq:B11} gives
\begin{equation}
\label{eq:B12}
|E|_{\mathrm{red}}\le\Delta^2|s|+\Delta t
\le\bigl(1+16/(15\kappa)\bigr)\Delta^2|s|.
\end{equation}
The minimum weight in each direction is at most the joint minimum, which counts $Y$ once. Conversely, combining separate minimizers bounds the joint minimum by their sum. The two syndromes use disjoint check lists, so~\eqref{eq:B12} holds jointly. A zero syndrome below the cutoff implies triviality. Since $k>0$, the minimum nontrivial weight in $\mathcal{S}_0^\perp/\mathcal{S}_0$ satisfies $\tau n\le d_0\le n$.

% -------------------------------------------------------------------------
\subsection{Truncated mismatch decoding}
\label{app:thm2-decoder}

We adapt the mismatch decoder of Leverrier and Z\'emor~\cite{LZ2022b} (cf.~\cite{Gu2024} for single-shot decoding of good quantum LDPC codes) to a fixed number of sweeps. Work in one error direction. For a noisy syndrome $y=s+D$, initialize $\widehat{x}=0$ and $r=J_\Sigma(y)$. A sweep visits the four vertex types in order $00,10,01,11$, simultaneously within a type. At each star consider all $0\ne Q\in\mathcal{T}(U,V)$ with
\begin{equation}
\label{eq:B13}
G_r(Q)=|r|-|r+Q|=2|r\cap Q|-|Q|\ge|Q|/2.
\end{equation}
If any pattern qualifies, accept one of maximum gain, add a minimum-line decomposition to $\widehat{x}$, and add $Q$ to $r$. Use fixed lexicographic ties for both choices. Stars of one type have disjoint face sets and disjoint incident edge sets. Return $\widehat{E}=J_P(y)+A_P\widehat{x}$ after
\begin{equation}
\label{eq:B14}
m=\lceil\xi^{-1}\ln(n+1)\rceil+1,\qquad \xi=1/100
\end{equation}
sweeps, padding inactivity. Each acceptance decreases the integer $|r|$ by at least one. There are at most $n$ acceptances per direction on every input.

\emph{Static parallel circuit.}---Unroll all $m$ sweeps. Each type occupies a constant number of Boolean layers, since $\Delta$ is fixed and the local decision, line decomposition, and updates have fixed tables. The gain in~\eqref{eq:B13} is computable on the star. Each face or edge has bounded incidence, so local copies and updates also take constant depth with bounded fan-in and fan-out. The full scan allocates $4gm=\Theta(n\log_2 n)$ star visits per direction, including all inactive visits. With initialization and readout, this gives depth $O(\log_2 n)$ and size $O(n\log_2 n)$.

\emph{Event-driven serial implementation.}---Use a queue for each of the four types and a dirty flag at each vertex. Initially enqueue every vertex and set every flag. At each type visit detach its pending queue, leaving an empty queue for the next visit. For each detached vertex clear its flag and evaluate the same local rule. After an acceptance, visit all four corners of every face whose mismatch bit changed. Enqueue each unflagged corner in its type's queue and set its flag. This includes the accepting center itself, since $Q\ne 0$. Types still to be visited are processed in the current sweep; the current and previously visited types wait until the next sweep.

No two distinct vertices in the detached queue can affect one another's stars. A vertex skipped at its next visit must have rejected at its last evaluation and seen no change on its star since then. Its decision depends only on that local mismatch. Induction over type visits therefore gives exactly the same $r,\widehat{x}$ as the full scan, including at the truncation time. With indexed incidence lists and constant-time access to $O(\log_2 n)$-bit words, initialization and output cost $O(n)$ word operations. Each acceptance generates at most $4\Delta^2$ attempts to enqueue, flags suppress duplicates, and empty visits cost $O(m)$ in total. The serial work is $O(n)$. This count bounds the work of the queue algorithm only.

\emph{Analysis of a sweep.}---Let $B_D=\{v:D_v\ne 0\}$ be the measured vertices with erroneous syndrome blocks, and put $Z=J_\Sigma(D)$. Reduce $x^*$ from~\eqref{eq:B9} to $x^{(0)}$. For $0\le i<m$, obtain $x^{(i+1)}$ by adding sweep $i$'s increments to $x^{(i)}$ and reducing again. These reductions serve only in the proof; fix their order and ties before any support query. After $i$ sweeps write $\widehat{E}^{(i)}=J_P(y)+A_P\widehat{x}^{(i)}$. By~\eqref{eq:B9} and invariance under reduction,
\begin{equation}
\label{eq:B15}
r^{(i)}=\partial x^{(i)}+Z,\qquad
E+\widehat{E}^{(i)}\equiv J_P(D)+A_P x^{(i)}\pmod{\mathcal{S}_0}.
\end{equation}
At most $2|E|$ measured stars meet the error, and at most $|D|$ contain a flipped bit. Thus the number of accepted moves is at most $|r^{(0)}|\le\min(n,\Delta^2(2|E|+|D|))$. Impose the joint cutoff over both directions, counting $Y$ once,
\begin{equation}
\label{eq:B16}
|E|+|D|\le\delta n,\qquad \delta=\tau/(100\Delta^4).
\end{equation}
Each accepted increment uses at most $2\Delta$ edges. Including the initial edges in~\eqref{eq:B9}, throughout either direction we have $t\le(4\Delta+4\Delta^3)\delta n\le\eta_{\mathrm{set}}g$.

\emph{Spatial components.}---The footprint of an edge or vertex comprises all its incident faces. Join positions whose footprints intersect, and also join edges sharing an endpoint. For one sweep include the occupied edges at both boundaries, all of $B_D$, and the center and changed edges of every accepted move and every reduction. Include changes between two nonzero words and the full star of each included center in its footprint. Each move lies in one component. Every intermediate occupied edge is inherited or changed. Hence any union of components has disjoint footprints from its complement. The mismatch in~\eqref{eq:B15}, the gains, and the changes in line count can be computed within the union. All initially occupied edges at any vertex lie together, so the restriction remains reduced and~\eqref{eq:B11} applies.

\emph{Contraction.}---In such a union let $R$ be the initial mismatch weight, $D_{\mathrm{drop}}$ its decrease, and $b_K$ the count from $B_D$. If $R>32\Delta^2 b_K$, noise weight $z\le\Delta^2 b_K<R/32$ and $R\le\Lambda+z$ give $z<\Lambda/31$. Initially
\[
\sum_i G_r(P_i)\ge\Lambda-4 B_{\mathrm{coll}}-2z>3\Lambda/4.
\]
At a singly covered face noise costs at most two; at multiplicity $l\ge 2$ even the worst loss $2l$ is covered by $4\binom{l}{2}$.

Assign singletons to one endpoint and other groups to their centers. Excess $e_i=G_r(P_i)-|P_i|/2$ sums initially to more than $\Lambda/4$. Reevaluate as $e_i'$ just before processing its center. Each earlier $Q$ costs at most $2|Q\cap P_i|$, and must belong to the union for a nonempty intersection. At most four patterns cover a face and $\sum_Q|Q|\le 2D_{\mathrm{drop}}$ by~\eqref{eq:B13}. Thus $\sum_i e_i'>\Lambda/4-16 D_{\mathrm{drop}}$.

At each center XOR assigned patterns of positive current excess. Weight is subadditive. A face covered $l$ times contributes a loss in gain of at most $l-(l\bmod 2)\le 2\binom{l}{2}$, since its gain coefficient is $\pm 1$. Thus the total loss is at most twice the selected pair-overlap count $B_v$. If selected excess exceeds $2B_v$, the XOR is nonzero and eligible, so maximum gain saves at least selected excess minus $2B_v$. Otherwise nonnegativity of the actual decrease suffices. An acting center with assigned groups belongs to the union by its full footprint even if its action misses them. Since $\sum_v B_v\le B_{\mathrm{coll}}$,
\begin{equation}
\label{eq:B17}
\begin{split}
\Lambda/4-16 D_{\mathrm{drop}}&<\sum_i e_i'\le D_{\mathrm{drop}}+2 B_{\mathrm{coll}}\le D_{\mathrm{drop}}+\Lambda/16,\\
D_{\mathrm{drop}}&>3\Lambda/272>93R/8704>R/100.
\end{split}
\end{equation}
Here $\Lambda>31R/32$. Even without the premise the decrease bounds the number of actions.

% -------------------------------------------------------------------------
\subsection{A backward spatial witness}
\label{app:thm2-witness}

Fix the representative $R_{\mathrm{out}}=J_P(D)+A_P x^{(m)}$ from~\eqref{eq:B15}. For a nonempty $S\subseteq\supp R_{\mathrm{out}}$, choose one contributing edge or bad vertex per target face. Call the occupied edges and all of $B_D$ live positions. Select the last sweep's components containing the contributors. Proceed backward, at each step selecting every component containing a live position selected at the start of the following sweep. Write $R_i,b_i,t_i$ for the initial mismatch weight, bad-vertex count, and occupied-edge count in the selected part of sweep $i$. Stop at the first index $i_*$ encountered backward with $R_{i_*}\le 32\Delta^2 b_{i_*}$.

The selected final live positions of sweep $i$ include the selected initial ones of sweep $i+1$. An extra live position sharing a face with one of the latter would have been selected with it in sweep $i+1$. Thus extras cannot cancel the latter's mismatch. The selected final mismatch weight and edge count in sweep $i$ dominate $R_{i+1},t_{i+1}$, with zero as the lower bound at the last output. Every component with live output has live input: a first acceptance needs local mismatch and a first reduction needs an occupied edge. Selection therefore stays nonempty. If the stopping condition never held,~\eqref{eq:B17} would give $1\le R_{m-1}\le n(1-\xi)^{m-1}<1$.

Put $R'=R_{i_*}$, $b'=b_{i_*}$, $t'=t_{i_*}$. By~\eqref{eq:B11},
\begin{equation}
\label{eq:B18}
R'\le 32\Delta^2 b',\qquad
t'\le 16(R'+\Delta^2 b')/(15\kappa\Delta),\qquad b'\ge 1,
\end{equation}
since $b'=0$ would leave empty input. In particular, $D=0$ forces $R_{\mathrm{out}}=0$. From the stop onward, each selected acceptance changes at most $|Q|/(\kappa\Delta)$ edges by~\eqref{eq:B5}. Its gain is at least $|Q|/2$. Summing over the selected parts of the sweeps, whose decreases are bounded by $R_i-R_{i+1}$ with $R_m=0$, gives $l\le 2R'/(\kappa\Delta)$ for the total number of edge changes by accepted moves. Each reduction saves at least one edge. Telescoping the edge counts bounds the number of reductions plus the last selected output edge count by
\begin{equation}
\label{eq:B19}
t'+l\le A_1\Delta b'/\kappa,\qquad A_1=16\cdot 33/15+64.
\end{equation}
All selected bad vertices occur at the stop by persistence. Every later edge comes from inheritance or a selected move.

Project selections onto space, linking each target face to its contributor. Every component of this $W_S$ meets a target via backward links. Including centers, accepted moves cost at most $2l$ positions and each reduction at most $1+2\Delta$. Thus
\begin{equation}
\label{eq:B20}
\begin{split}
|S|&\le\Delta(t'+l)+\Delta^2 b',\\
|W_S|&\le|S|+b'+t'+2l+(1+2\Delta)(t'+l)\le K b',\\
K&=\bigl\lceil 1+\Delta^2+(3\Delta+3)A_1\Delta/\kappa\bigr\rceil.
\end{split}
\end{equation}
Thus $K=O(\Delta^2/\kappa)$. Only the whole witness needs this density.

Including the target faces gives a graph of degree at most $d_w=16\Delta^2$. Each face has four corners and four edges, each footprint contains at most $\Delta^2$ faces, and each edge has at most $4\Delta$ additional endpoint neighbors. Order the targets and start each component at the first uncovered one. Encode a component of size $i$ by a spanning tree return walk of $2(i-1)$ steps. For total size $w$, the composition into component sizes and the choice of $\lceil w/K\rceil$ marked bad vertices each cost at most $2^w$ possibilities. Hence there are at most $C_w^w$ marked witnesses, where $C_w=4d_w^2$. Each mark requires one of at most $\Delta^2$ erroneous syndrome bits, distinct across vertices.

For any event $\mathsf{A}$ implying~\eqref{eq:B16}, if $D\sim\LS(u)$ and $C_w(\Delta^2 u)^{1/K}\le 1/2$, then
\begin{equation}
\label{eq:B21}
\Pr(\mathsf{A},\ S\subseteq\supp R_{\mathrm{out}})
\le\sum_{w\ge|S|} C_w^w(\Delta^2 u)^{w/K}
\le\bigl[2 C_w(\Delta^2 u)^{1/K}\bigr]^{|S|}.
\end{equation}
The empty query costs one. Only syndrome errors are charged. The bound holds on intersection with the cutoff event without conditioning on it.

% -------------------------------------------------------------------------
\subsection{The static subsystem code and the two-dimensional converse}
\label{app:thm2-subsys}

For each incidence $e=(i,c)$ of a data qubit $i$ in an outer check $S_c$, let $P_e$ be its Pauli factor. Allocate a separate wire of pure stabilizer tensors, one resource qubit per leg, with open endpoints $a_e$ at the datum and $b_e$ at the check. Let $A$ be generated by complete independent lists of tensor stabilizers and $B$ by $XX,ZZ$ on each internal pair. The construction below ensures that every nonzero Bell contraction leaves a Bell pair at the endpoints. Define the gauge group, written modulo phase (cf.~Eq.~\eqref{eq:gauge-lift}), by
\begin{equation}
\label{eq:B22}
\mathcal{G}=\Bigl\langle A,B,\ g_e=P_e Z_{a_e},\ h_c=\prod_{e\in c} Z_{b_e}\Bigr\rangle.
\end{equation}
Choose the signs of the center $\mathcal{Z}=\mathcal{G}\cap\mathcal{G}^\perp$ so that the outer code tensored with the positive tensor states lies in the selected sector. Split off anticommuting pairs by adding their members to make remaining generators commute with each pair. This leaves $\mathcal{Z}$ and one gauge qubit per pair (one sign and its flip); remaining center-sector qubits are protected. Dressed logicals allow gauge actions while bare ones commute with them, with spaces $\mathcal{Z}^\perp/\mathcal{G}$ and $\mathcal{G}^\perp/\mathcal{Z}$ as in~\eqref{eq:logical-spaces}.

Measuring $B$ on positive tensors leaves unsigned stabilizers containing $(A\cap B^\perp)+B$. This has full dimension $m_A$, the resource count, since $A^\perp=A$ on resources gives pairing rank $\dim B-\dim(A\cap B)$. In particular each endpoint Bell stabilizer is a sum of a tensor stabilizer and measured operators, giving on each wire
\begin{equation}
\label{eq:B23}
K_e^X=M_X X_{a_e}X_{b_e}\in A_e,\qquad
K_e^Z=M_Z Z_{a_e}Z_{b_e}\in A_e,\qquad M_X,M_Z\in B_e.
\end{equation}
Here $A_e,B_e$ are the spaces for wire $e$. Write $\Delta_A$ for commutators with the fixed generators of $A$, and set $H_e=\Delta_A(B_e)$, $u_e=\Delta_A(Z_{a_e})$, $v_e=\Delta_A(Z_{b_e})$. Then $Z_{a_e}Z_{b_e}\in\mathcal{G}$ and $u_e+v_e\in H_e$. Since $K_e^X$ commutes with $B_e$ and anticommutes with $Z_{a_e}$, $u_e\notin H_e$. Disjointness of the wires and the individual $g_e$'s give
\begin{equation}
\label{eq:B24}
W=\Delta_A(\mathcal{G})=\bigoplus_e\bigl(H_e\oplus\langle u_e\rangle\bigr),\qquad
\mathcal{G}\cap A^\perp=\langle A,\mathcal{S}_0\rangle.
\end{equation}
Indeed, zero image forces equal exponents of $g_e,h_{c(e)}$ by the $u_e$ coefficient. Grouping these factors by check gives $S_c$ up to products of $Z_{a_e}Z_{b_e}$. Such products lie in the gauge group by~\eqref{eq:B23}, so every $S_c$ belongs to it. Any remaining resource operator commuting with $A$ lies in $A$.

For $r=\dim W$ the isotropic kernel in~\eqref{eq:B24} pairs with the quotient at rank $r$ already on $A$. Central vectors thus satisfy $r$ independent constraints in that kernel. Hence
\[
\dim\mathcal{G}=m_A+n-k+r,\qquad \dim\mathcal{Z}=m_A+n-k-r.
\]
This leaves $r$ gauge qubits and $k$ protected qubits. Every $S\in\mathcal{S}_0$ lifts to the center by multiplying it by $K_e^X$ wherever $[S,P_e]=1$. This cancels precisely the nonzero $g_e$ commutators. The added commutator with $h_c$ is $\sum_{e\in c}[S,P_e]=[S,S_c]=0$, and the factors commute with $A,B$. The center thus projects onto $\mathcal{S}_0$.

A dressed logical commutes with $A\cap\mathcal{G}^\perp$, the annihilator of $W$ in generator coordinates. Its auxiliary syndrome lies in $W$ by double orthogonality. Clear each touched wire by $B_e$ and at most one $g_e$, then remove remaining resources in $A$. Each touched wire loses at least one site and adds at most one data site. The result commutes with $\mathcal{S}_0$ and preserves the class. Conversely pure outer logicals commute with the center and remain nontrivial by~\eqref{eq:B24}. Hence $d_{\mathrm{dressed}}=d_0$.

Write $|A_s\rangle$ for the full tensor eigenstate with sign bits $s$. For $s_0\in W$ let $a_e^*(s_0)$ be its $u_e$ coefficient. Acting by $B,g_e$ on the zero-gauge reference gives
\begin{equation}
\label{eq:B25}
F(s_0)|\psi\rangle_0|A_{s_0}\rangle,\qquad
F(s_0)=\prod_e P_e^{a_e^*(s_0)}.
\end{equation}
These $2^r$ orthogonal sectors exhaust each logical basis vector's gauge factor. Measuring $A$ resolves them. For correlated logical and gauge systems, $|\psi\rangle_0$ denotes a conditional state, with any purification included. Averaging the ideal branches preserves the logical state jointly with its reference. This marginal statement concerns the nonselective measurement before any restriction to successful paths.

\emph{The planar subsystem bound.}---We recall Bravyi's two-dimensional subsystem-code bound~\cite{Bravyi2011} and give the cleaning argument for a lattice with possibly vacant cells. Let $d$ be the dressed distance, $\mu$ the maximum number of qubits per cell, and $w\ge 1$ an integer upper bound on the diameter of a gauge generator in cell coordinates. A region $U$ without nontrivial bare logicals can be cleaned of any dressed logical $D$. Otherwise $D\notin\mathcal{G}+\mathcal{P}_{U^c}$, where $\mathcal{P}_{U^c}$ denotes Paulis supported off $U$. A functional vanishing on that sum and taking value one on $D$ is represented by symplectic pairing with a bare operator supported in $U$; its anticommutation with $D$ precludes centrality.

No square of side $l\le d/(16\mu(w+1))$ supports a nontrivial dressed logical. Remove a boundary strip of width $w+1$. By induction the interior supports no nontrivial dressed logical and hence no nontrivial bare one, since bare gauge elements are central. Clean the interior, keeping only the gauge generators meeting it, all contained in the square. The remaining support has size at most $4\mu(w+1)l<d$, which also covers the base case of an empty interior.

Tile the plane by the largest such squares separated by corridors of width $w+1$, using $k\le N$ for bounded $d$. A bare operator on the union splits into bare factors because no generator reaches two squares. Each factor is trivial, so the union can be cleaned of all dressed logicals. A uniform shift puts each site in the corridors with probability $O(1/d)$. Some shift therefore supports $2k$ independent dressed representatives on $O(N/d)$ qubits, proving $kd=O(N)$.

% -------------------------------------------------------------------------
\subsection{A recursive planar Bell wire}
\label{app:thm2-wire}

\emph{Encoding the contracted legs.}---Begin with a chain of Bell tensors with one permanently open leg at each end. Replace each tensor by a network that prepares the tensor with every contracted leg encoded by the same real CSS isometry $V$. Replace each bond by coordinatewise Bell contractions. Recurse on every child tensor, including those for routing and measurement effects. A vertex carrying a bare open leg is called special. Exactly one child inherits that leg, still unencoded. All other vertices are ordinary.

For $V$ use four levels of concatenation of Shor's nine-qubit CSS code. The qubits form three triples with adjacent $ZZ$ checks within triples and $X$ products on successive pairs of triples. The eight checks are independent and commute. Choose logical $X$ on the first triple and logical $Z$ on the first qubit of each triple. Commutation requires a constant $X$ component within each triple and equal $Z$ parity across triples. Below weight three only even $Z$ products within triples remain, all stabilizers. At each level a Pauli commuting with the subblock checks has outer labels modulo subblock stabilizers. A nontrivial logical operator requires at least three nontrivial subblock labels, and recursive substitution attains this bound. Choose a real logical zero by its $Z$ sign and obtain one by logical $X$. The block length $d_b$, distance $D_{\mathrm{in}}$, and error allowance $b_0=8$ satisfy
\begin{equation}
\label{eq:B26}
d_b=9^4\text{ coordinates},\qquad D_{\mathrm{in}}=3^4=81>4b_0=32.
\end{equation}

Label Bell bras by Paulis on one half of standard pairs as in~\eqref{eq:bell-vec}. Expanding $\sum_x\langle x,x|$ gives $V^t P V$ on encoded ports up to scale and transpose. Inserting an anticommuting check negates it, giving zero. Otherwise $P$ preserves the code and induces a logical Bell label. Allowed strings form the inner normalizer. Strings inducing different logical labels differ on at least $D_{\mathrm{in}}$ coordinates (count both bits of a pair once). Below half this distance all nearest allowed strings have the same logical label, even if the nearest string is not unique. The contraction identity holds on entangled ports by linearity.

\emph{Classical interpretation of a preparation network.}---Each encoded tensor has a full stabilizer list consisting of inner checks and lifted tensor stabilizers. Use Choi tensors for one- and two-qubit Clifford gates by applying the gate to Bell halves. Use state tensors for preparations and conjugate states for fixed effects. All are stabilizer states. Contracting $\langle 00|+\langle 11|$ against an input and a Bell half copies the input up to scale. The other raw Bell labels insert known Paulis between gates or shift measurement results.

A virtual Pauli frame is a classical pair of bits per line. In simulated circuit order, propagate these bits through Clifford gates by conjugation, XOR in the Pauli bits from raw labels, and flip interpreted measurement bits by the corresponding commutators. Any outcome-dependent Pauli correction updates these classical bits. Even a nonlinear rule for choosing that correction leaves the subsequent Clifford gates and wiring fixed. Transposition signs affect only a scalar. The simulated preparation schedules specify static tensors and classical tables. The physical quantum circuit acts at the bottom level only.

\emph{One faulty child.}---Initialize the targets in product stabilizer states and measure a complete independent list of stabilizers of the encoded tensor in fixed order for five complete sweeps. Each sweep yields one vector of interpreted signs. Choose a most frequent \emph{whole vector} among the five, breaking ties lexicographically. Update the frame by a Pauli restoring the selected signs to positive. Such a Pauli exists by independence of the commutator functionals.

To measure a weight-$w$ generator $M$, prepare $w$ fresh plus states. Make five complete sweeps of their adjacent $ZZ$ checks, each parity obtained by two CNOTs into a fresh zero meter read in $Z$. Again take the mode of the five complete sign vectors, using the same tie rule. Both modes compare full sweeps, with no coordinatewise voting. Align this cat state by an $X$ frame solving the chosen adjacent parities. Couple the controls once each to distinct targets by controlled Paulis, then measure the controls in $X$. Expanding $(|0^w\rangle+|1^w\rangle)/\sqrt{2}$ gives $I+(-1)^b M$ up to scale for the readout parity $b$ adjusted for the generator sign. Omit the cat checks for $w=1$. Finish each instrument before starting the next. Use serial adjacent SWAPs and identity segments, with one elementary location per child.

Assign any subset of Bell label shifts incident to a single child to its legs as Paulis, including shifts at outgoing ports. On a Choi tensor, transpose the input Paulis and propagate them to the output, where they combine with the output Paulis. This gives one error on at most two lines. A preparation or effect gives an initial error or a readout flip. We claim that on every nonzero branch with this single faulty child the corrected tensor differs from the intended one by a Pauli of weight at most $b_0$.
\begin{enumerate}
\item A meter $X$ cannot propagate to controls, and a meter $Z$ spreads only $Z$'s. At most two cat lines acquire $X$ components, since SWAPs merely permute errors. Commuting Paulis through the parity projections flips signs and leaves a Pauli. The cat is of the form $(|x\rangle\pm|\bar{x}\rangle)/\sqrt{2}$, as the ideal parity projections leave complementary strings of equal amplitude.
\item At least four parity sweeps are clean. The clean sign vectors agree on each side of the fault by repeatability, so some clean vector occurs at least twice. A value seen only in a faulty sweep cannot be a mode. The chosen vector differs from the final true parities by the adjacent differences of at most two flips. The kernel of adjacent differences is generated by the all-ones string, and the simultaneous flip acts by a scalar on a signed cat. Alignment thus leaves at most two control flips and a possible phase sign.
\item A control flip reaches only its own target. A target Pauli through a later controlled Pauli adds at most a control $Z$. Commuting errors through coupling and readout therefore gives a true projection with a possibly shifted bit and a bounded target error. Allow two targets hit directly, two from cat misalignment, and two via controls hit during routing or coupling, within eight. Later clean instruments cannot spread those target errors.
\item The same whole-vector argument applies to the five target sweeps. A clean sweep fixes a pure eigenstate, even after a faulty first sweep. If the selected clean sweep is earlier than the fault, commuting the subsequent Paulis past the projections shifts their signs and leaves the selected state up to the bounded error. If it is later, the complete projection already fixes the selected state. Include outgoing routing errors in the same one-child count. The chosen frame restores the clean signs regardless of its own weight. Conjugating faults by virtual Paulis affects only phases.
\end{enumerate}

\emph{A single legal reference.}---Call a record legal if its contraction is nonzero. Slide the ideal preparation frames into the Bell bras joining different parents. Global legality entails nonzero local preparations, allowed adjusted bond strings, and a legal coarse contraction. Conversely, choose nonzero preparations by completeness and lift legal coarse labels by logical representatives, undoing the frames. Recursion to the chain proves that every legal contraction leaves Bell endpoints. It also constructs a legal reference $z^0$ with endpoint signs $f_0(z^0)$ for positive bottom tensors.

Compare a received string to one globally legal reference. Initially mark both bottom vertices of every differing bond as bad. At each step assume every discrepancy touches a bad child and assign it to one such child as a leg Pauli. For parent $v$, let $F_v,\widehat{F}_v$ be the ideal and received frame corrections, $P_v$ the assigned external Paulis, and $|T_v\rangle$ the encoded tensor. Inserting the assigned shifts into received internal bras restores the ideal bras up to phase. Thus the faulty preparation branch is nonzero even for a received record impossible without faults. Its corrected output is proportional to $\widehat{F}_v P_v F_v|T_v\rangle$. For an ordinary parent with at most one bad child, the one-child bound and the pure-state stabilizer criterion give, modulo phase,
\begin{equation}
\label{eq:B27}
\widehat{F}_v P_v F_v=L_v S_v,\qquad
\max_{\text{ports }p}|L_v|_p\le b_0,\qquad
S_v\in\mathrm{Stab}(|T_v\rangle).
\end{equation}
Here $|L_v|_p$ counts the affected coordinates on port $p$. Declare an ordinary parent bad if it has at least two bad children. Use deterministic tables defined on every input, including invalid records.

Each $S_v$ commutes with every port's inner checks and induces logical Paulis jointly stabilizing the unencoded tensor. Apply all the $S_v$'s simultaneously to the ideal tensors, taking identity at bad and special parents. Slide them into the adjusted Bell bras. Both ends of each bond contribute to the same shift. This operation preserves the single global legal reference's contraction and endpoint signs up to phase. Between good parents only the two $L$'s separate received adjusted labels from the new reference, on at most $2b_0<D_{\mathrm{in}}/2$ coordinates. Nearest decoding recovers its coarse label. Every remaining discrepancy therefore touches a bad parent.

Declare a wire failure if a special parent has even one bad child. Otherwise its internal record is exact and any incident boundary discrepancies are assigned to the other side. Take $L_v=S_v=I$ there and accumulate the open-leg frame through all levels. Also count any direct endpoint shift or bad top vertex as a failure. If the position test passes, contraction along the top Bell chain XORs the bond and tensor signs with the accumulated bare frames. This defines a decoder $\mathcal{D}$ satisfying
\begin{equation}
\label{eq:B28}
\mathcal{D}(z+e)=f_0(z)
\quad\text{for every legal }z\text{ whenever the test on }e\text{ passes}.
\end{equation}

\emph{Planar routing.}---Give each datum and each check its own coarse row and column. Separate the left check columns from the right data columns by an $n$-column gap. Route each incidence left along its data row, then vertically to its check. At most $4\Delta^2$ tracks use a row and at most $\Delta^2$ a column. Number tracks in incidence order, reserving separate slots for horizontal and vertical passages and a slot indexed by the pair of track numbers for each turn. At a crossing the wires occupy distinct qubits. At a common endpoint all corresponding slots use the same designated corner.

Use at most one bond per tensor side. Place $d_b$ child ports on each used side away from the corners, in increasing global coordinate order on both facing sides. Reserve a strip for a bare leg ending at the designated corner in a two-leg identity with one grid bond leading into the template. The special child inherits that very corner at every subdivision. This keeps all bare legs within bounded physical distance of their junction.

Draw each serial preparation circuit with time upwards. Bend a two-line gate's leads in a free box to the four compass directions in cyclic order. Separate tracks and subdivide waits and bends by identities. All circuit crossings use actual SWAP tensors. Permute surviving outputs at the top by adjacent SWAPs into the perimeter order cut at an unused gap. Flatten the surrounding annulus cut there to a strip. Linear interpolation between ordered lists preserves strict order. Pull back the paths and approximate them within disjoint neighborhoods by fine grid steps, with straight terminal segments and identity tensors at subdivisions. The bare leg can enter its reserved strip along the edge from the corner. Rational boundary slots and a common grid refinement work for the finite list of orientations and signed stabilizer tensors on one to four legs.

\emph{Deterministic templates.}---Fix binary lexicographic order for Pauli labels, signs, legs, and incidences, and row-major order for grid sites. For each signed tensor, orientation, and permitted special corner, fix the preparation above using the first independent stabilizer list in that order, zero product inputs for the targets, the first Pauli solutions of the frame equations, and left-to-right adjacent swaps to bring specified lines together or sort the outputs. For candidate sides $B=2,3,\ldots$, enumerate in lexicographic order the common boundary slots and the tuples of labeled $B\times B$ grids, one grid per template. Each site is empty or holds one child with specified ports. Check unit adjacency, ordered matching of facing ports, the inherited corner rule, and that tracing the paths through identity subdivisions gives exactly the prescribed circuit with its terminal order. Require at least two children per grid. These are finite tests for each $B$. The drawing and common refinement above ensure termination. Take $B_0$ to be the first feasible side, keep the first passing tuple, and set $M$ to the largest occupied-site count in its grids. Thus $2\le M\le B_0^2$.

\emph{Physical patches.}---At each bottom cell list all possible slots in the order above, allowing four legs per slot and one additional site for a datum. Reserve a meter per possible local test anchored in the cell, anchoring each test at its first participating qubit. Use the smallest square patch accommodating these sites, with a common side for all cell types. Assign the sites in row-major order and use remaining sites for routing. The list has bounded length because the track counts and tensor sizes are fixed. A tensor test or endpoint test fits in one patch, and an adjacent Bell test fits in two neighboring patches.

For each test rotate the Pauli factors to $Z$, accumulate parity into a zero meter, read the meter, and undo the rotations. The measured systems remain available after projection. Visit factors in lexicographic order. For each, move its qubit by unit-edge SWAPs along the first shortest path to a neighbor of the meter, apply the parity gate, and reverse the routing. Include spectator locations in the fault model. Greedily color intersecting patch rectangles in coordinate order within each substage. Bounded density and diameter give constant depth in one plane. Recursive preparation and decoding add no physical measurement layers.

\emph{Size and failure trees.}---There are at most $4n$ checks and $O(n)$ wires, each of at most $C_L n$ top vertices, with $C_L=16$ by the row and column counts. Set
\begin{equation}
\label{eq:B29}
h=\lceil\log_2(4\ln(n+2))\rceil,\qquad
s_n=B_0^h=\Theta\bigl((\ln n)^{\log_2 B_0}\bigr).
\end{equation}
The side is $L_{\mathrm{mem}}=\Theta(n s_n)$, giving $N=O(n^2 s_n^2)$ including extraction space. Every datum meets a check since $d_0>1$. Each wire has a tensor path between its endpoints, as disconnected components would give product endpoints on a nonzero contraction. Bounded bottom range across the gap requires $\Omega(n s_n)$ sites per wire. At least $n$ wires have mutually disjoint resource qubits, proving the lower bound $N=\Omega(n^2 s_n)$ in~\eqref{eq:B1}. Consequently $k d_{\mathrm{dressed}}=\Theta(n^2)=\widetilde{\Theta}(N)$.

For jointly $\LS(p_0)$ bottom marks put $K_0=\max\bigl(2,\binom{M}{2}\bigr)$ and assume $K_0 p_0\le 1/2$. An ordinary bad parent requires two distinct bad children. Choosing a pair recursively bounds the sum of witness weights at level $i$ by
\begin{equation}
\label{eq:B30}
p_i=K_0^{-1}(K_0 p_0)^{2^i},\qquad
C_{\mathrm{line}}=4M+C_L.
\end{equation}
Disjoint subtrees use distinct leaves, so the LS bound on their union gives the product of weights and the recurrence $p_{i+1}=K_0 p_i^2$. At the first failure on a special path the offending child is a leaf or the root of an ordinary subtree. Both paths together cost at most $2M\sum_{i<h}p_i\le 4M p_0$ by $2^i-1\ge i$, including direct endpoint marks at special leaves. Ordinary tops cost $C_L n p_h\le C_L p_0$ by $n 2^{1-2^h}\le 1$. Thus a wire failure has probability at most $C_{\mathrm{line}} p_0$. For any requested set of wires the chosen witnesses use distinct leaf labels, so the bounds multiply jointly with separate elementary tags under the same LS hypothesis.

% -------------------------------------------------------------------------
\subsection{Sector decoding and the initial frame}
\label{app:thm2-sector}

The bottom tensor checks admit a blockwise linear section $R_A(s)$ of $\Delta_A$. For each tensor, lift the unit syndrome vectors to their first Pauli preimages and extend linearly modulo phase. Write $\mathbf{b}(s),\mathbf{u}(s)$ for the commutators of $R_A(s)$ with the internal and endpoint Bell tests, in $XX,ZZ$ order. Sliding the Pauli through the projectors shows that $z$ is legal in sector $s$ exactly when $z_*=z+\mathbf{b}(s)$ is legal at zero, and $f_s(z)=f_0(z_*)+\mathbf{u}(s)$. Transposition in the bra introduces at most a scalar. For received records $y=s+\eta, w=z+\zeta$, use
\begin{equation}
\label{eq:B31}
\begin{split}
\widehat{f}(y,w)&=\mathcal{D}(w+\mathbf{b}(y))+\mathbf{u}(y),\\
\widehat{f}(y,w)+f_s(z)&=\mathbf{u}(\eta)+\mathcal{D}(z_*+\zeta+\mathbf{b}(\eta))+f_0(z_*).
\end{split}
\end{equation}
For any legal zero-sector reference $z_*$, write $\chi_{z_*}(e)=\mathcal{D}(z_*+e)+f_0(z_*)$. Equation~\eqref{eq:B28} makes $\chi_{z_*}(e)$ vanish whenever the position test on $e$ passes, uniformly over the reference. This uniform support witness suffices for the probability estimates.

\emph{Optional coset-covariant tables.}---Exact branch-independent error \emph{values} for a fixed perturbation, even on failing records, can be obtained by the following additional choice, which is optional for the support result. For a fixed preparation network the legal raw internal labels form an affine space $z_v^0+L$. Indeed, expand the Bell projectors on the input tensor product. Only stabilizer products have nonzero expectation, since an anticommuting stabilizer forces zero. Multiplication by a product with a disagreeing sign pairs opposite terms. Legality is thus equivalent to affine sign constraints. By the stabilizer span calculation in~\eqref{eq:B23}, the output signs are affine functions of these raw labels as well. Their linear part on $L$ has a linear Pauli lift $l(d)$. For legal $z$ and $d\in L$, $F_v(z+d)$ equals $F_v(z)l(d)$ modulo a stabilizer of $|T_v\rangle$.

Fix one representative $r(w)$ for each coset $w+L$, using $z_v^0$ on the legal coset and the first element on all others. Define
\[
\overline{F}_v(w)=F_v(r(w))\,l(w+r(w)).
\]
The table shifts by $l(d)$ under every $d\in L$. For $w=z+e$ with $z$ legal, set $d=w+r(w)$. Then $r(w)=z+d+e$, and modulo phase and a tensor stabilizer,
\[
\overline{F}_v(w)P_v\overline{F}_v(z)
\equiv F_v(r(w))P_v F_v(z+d).
\]
The one-child bound on the right uses the legal internal reference $z+d$ and the same outgoing Paulis. This proves~\eqref{eq:B27} for the new table, which we also use at special vertices. For each bond subtract the lexicographically first minimum-weight representative of the received coset modulo allowed words, then decode the allowed remainder. This nearest table shifts by the logical label of any added allowed word.

Adding the difference of two legal references to any record now shifts every adjusted bond by its ideal difference, an allowed word. Coarse labels and bare shifts therefore change by their ideal differences. Iterating yields
\begin{equation}
\label{eq:B32}
\mathcal{D}(w+z_1+z_2)+\mathcal{D}(w)=f_0(z_1)+f_0(z_2)
\end{equation}
for all $w$ and legal zero-sector $z_1,z_2$. With these tables $\chi_{z_*}(e)=\chi_{z^0}(e)$ for every $e$. With arbitrary fixed ties, retain the actual legal reference in $\chi_{z_*}$.

\emph{Initial frame from a fixed record.}---For $s_0\in W$ the resource action in~\eqref{eq:B25} on wire $e$ belongs to $B_e Z_{a_e}^{a_e^*(s_0)}$. Products in $B_e$ act by scalars on Bell bras. The endpoint $Z_{a_e}$ flips just the phase bit, so the precomputed record $z^0$ remains legal with $f_{s_0}(z^0)=f_0(z^0)+(a_e^*(s_0),0)$. For input Paulis $E_D,E_A$ and readout flip $\eta_A$, put $\omega=\Delta_A(E_A)+\eta_A$. Substituting this fixed record in~\eqref{eq:B31} gives, wire by wire,
\begin{equation}
\label{eq:B33}
\widehat{f}(s_0+\omega,z^0)+f_0(z^0)
=(a_e^*(s_0),0)+\mathbf{u}(\omega)
  +\chi_{z^0+\mathbf{b}(s_0)}(\mathbf{b}(\omega)).
\end{equation}
Use the first bit on the left to estimate $a_e^*(s_0)$ in~\eqref{eq:B25}, giving $\widehat{F}$. The reference on the right is used only in the proof. The computation requires neither $s_0$ nor inversion of a dense syndrome map.

% -------------------------------------------------------------------------
\subsection{Circuit signs and stability over arbitrary finite horizons}
\label{app:thm2-stability}

\emph{Schedule.}---First measure $A$ locally on all wires. Greedily color the outer checks in incidence order, separating checks that share a datum. At most $1+\Delta^2(4\Delta^2-1)$ colors suffice. Visit the colors in order. Each color processes only the wires of its own checks. On those wires measure internal $B$, then the commuting $g_e,h_c$, then the full tensor checks $A'$, where the prime denotes the second measurement of $A$. During the intermediate endpoint operations the projected internal Bell legs are preserved; they subsequently participate in $A'$, which can change them. Every wire undergoes this sequence exactly once per round.

Cliffords transport Paulis, and for $\Pi_b(M)=(I+(-1)^b M)/2$ we have
\[
\Pi_b(M)P=P\Pi_{b+[P,M]}(M).
\]
Resets discard faults on incoming reset legs. Pushing current faults forward leaves an ideal nonzero trajectory on the erroneous input, raw bit flips $\eta_A,\eta_B,\eta_{A'},\eta_g,\eta_h$, and terminal Paulis $Q_D,Q_A$, counting physical correction faults once. Fixed quantum depth and arity bound both forward and backward influence.

Initially~\eqref{eq:B25} gives data $E_D F(s_0)|\psi\rangle_0$ and sector $s=s_0+\Delta_A(E_A)$. Write $s'$ for the final ideal tensor signs. The same ideal internal record $z$ is legal in the initial ket and final bra: indeed, the internal projections are unchanged between the $B$ measurement and the final overlap, and that overlap is nonzero. Estimate $(\alpha_e,\beta_e)=f_s(z)$ and $(\alpha'_e,\beta'_e)=f_{s'}(z)$ by two calls to~\eqref{eq:B31}, with perturbations $(\eta_A,\eta_B)$ and $(\eta_{A'},\eta_B)$ sharing the same bond record.

\emph{Signed projector calculation.}---In the convention (cf.~Eq.~\eqref{eq:bell-vec})
\[
|\alpha,\beta\rangle=2^{-1/2}\sum_{x=0}^1(-1)^{\alpha x}|x,x+\beta\rangle,
\]
the signs of $XX,ZZ$ have bits $\alpha,\beta$. Direct summation gives
\begin{equation}
\label{eq:B34}
\langle\alpha',\beta'|Z_{a_e}^i Z_{b_e}^t|\alpha,\beta\rangle
=\mathbf{1}_{\beta'=\beta}\mathbf{1}_{i+t=\alpha+\alpha'}(-1)^{t\beta}.
\end{equation}
Let $r_e,v_c$ be ideal $g_e,h_c$ outcomes. In the projector expansion each monomial carries $(-1)^{\sum_e r_e i_e+v_c t}$. By~\eqref{eq:B34} the shared $h_c$ exponent $t$ forces $i_e=d_e+t$, $d_e=\alpha_e+\alpha'_e$. Removing scalar tensor overlaps with normalized endpoint Bells, the check Kraus operator vanishes for inconsistent $\beta$'s and otherwise equals, for $w_c$ incidences,
\begin{equation}
\label{eq:B35}
\begin{aligned}
&2^{-w_c-1}(-1)^{\sum_e r_e d_e} J_c
\bigl[I+(-1)^{\lambda_c} S_c\bigr],\\
&J_c=\prod_{e\in c}P_e^{d_e},\qquad
\lambda_c=v_c+\sum_{e\in c}(r_e+\beta_e).
\end{aligned}
\end{equation}
Factors within each check occupy distinct sites. The $Z_{b_e}$ phase affects the relative sign.

Each check stabilizes the ideal data, so the nonzero branch of~\eqref{eq:B35} satisfies $\lambda_c=\sigma_c(E_D F(s_0)J_{<c})$ by induction. Here $\sigma_c(P)=[P,S_c]$ and $J_{<c}$ is the product of the frames left by strictly earlier colors. Within a color the data supports are disjoint. Estimate $J_c,\lambda_c$ by substitution in~\eqref{eq:B35}, always using the first $\widehat{\beta}_e$ for the sign, even when the two estimates disagree. Together with~\eqref{eq:B33} this gives
\begin{equation}
\label{eq:B36}
\begin{split}
y_c&=\widehat{\lambda}_c+\sigma_c(\widehat{F}\widehat{J}_{<c})=\sigma_c(E)+D_c,\\
E&=E_D F(s_0)\widehat{F},\qquad
D_c=\widehat{\lambda}_c+\lambda_c+\sigma_c(J_{<c}\widehat{J}_{<c}).
\end{split}
\end{equation}
Earlier partial frames may anticommute with later checks even though the full checks commute. The last term of $D_c$ accounts for precisely those sign changes.

Correct the data by $\widehat{F}\bigl(\prod_c\widehat{J}_c\bigr)\widehat{E}$, where $\widehat{E}$ is the two-direction outer decoder output for $y$, and correct the resources by $R_A(s'+\eta_{A'})$. By~\eqref{eq:B15} and linearity, the data and resource residuals in zero gauge are
\begin{equation}
\label{eq:B37}
\begin{split}
E_{D,\mathrm{out}}&=R_{\mathrm{out}}^X R_{\mathrm{out}}^Z P_{\mathrm{post}},
\qquad P_{\mathrm{post}}=Q_D\prod_c J_c\widehat{J}_c,\\
E_{A,\mathrm{out}}&=Q_A R_A(\eta_{A'}).
\end{split}
\end{equation}
Outer stabilizers act trivially up to phase. The rank-one final tensor measurement leaves $|A_{s'}\rangle$ before terminal faults, and the two occurrences of $s'$ cancel in the frame. No ideal gauge reset is required. Only the effective input $E$ uses the fixed-record call. The two measured-record calls admit support witnesses uniform in the incoming sector and the input errors, even when their numerical discrepancies vary with the legal reference.

\emph{Joint counting.}---Form two lists of elementary marks, ignoring cancellations.
\begin{itemize}
\item For the current round, mark both bottom vertices of every bond exposed to $\eta_B+\mathbf{b}(\eta)$ in either measured-record call, with $\eta=\eta_A$ or $\eta_{A'}$. Mark a special bottom vertex also for a direct shift $\mathbf{u}(\eta)$ at its endpoint. Take the union of these marks across the two calls. Use separate tags for flips of the $g_e,h_c$ readouts and for terminal data and resource sites, including the contribution $R_A(\eta_{A'})$.
\item For the mixed list, mark the input data errors and the analogous bottom positions for $\mathbf{b}(\omega),\mathbf{u}(\omega)$ in the fixed-record call. Its sources include input resource errors as well as current faults.
\end{itemize}

\emph{A fixed bound on incidence.}---A source is one faulty circuit location or one input error site. Connect it to every elementary mark it can affect, using the union of all the local incidences before any wire decoding. We specify a deterministic upper bound $a$ for both degrees. Use the fine square lattice with at most one qubit per site. Anchor a location at its first participating site, a bottom vertex at its first leg, a $g_e$ or $h_c$ tag at its first resource endpoint, and a site tag at that site.

Let $r_{\mathrm{loc}}$ be the maximum of one and the lattice diameters of the single-patch and adjacent-patch rectangles, including routing and meters. For each substage $s$, let $d_s$ be the maximum local circuit length and $m_s$ the maximum number of other test rectangles intersecting any one rectangle. Enumerate all local slot occupancies and test lists allowed by the patch bounds, including those of neighboring cells within twice the maximum diameter. This finite enumeration may overestimate the incidences in any particular layout. Take $d_q=1+\sum_s d_s(1+m_s)$, repeating the color substages for the stated maximum number of colors. This bounds the depth including a correction layer. Define
\[
R_{\mathrm{loc}}=d_q+6 r_{\mathrm{loc}}+2,\qquad
a=(d_q+8)(2 R_{\mathrm{loc}}+1)^2.
\]
Quantum propagation moves at most one lattice step per layer. After a raw flip, forming a mark uses at most the readout rectangle, one tensor section, an incident bond or endpoint, and the receiving tensor's anchor. The same radius covers input and direct marks. Thus incident anchors are within $R_{\mathrm{loc}}$ in the maximum norm. Each site anchors at most $d_q+1$ sources, and at most eight marks even counting both lists, since it has at most one bottom tensor per list, one endpoint test of each kind, and one site tag per list. This proves the claimed bound and fixes $a$ independently of $n$.

For $s$ specified marks there are at most $a^s$ assignments to sources, each requiring at least $s/a$ distinct sources. At input strength $p_{\mathrm{in}}$, put $x=\max(p_{\mathrm{in}},q)$. In the mixed list, any $i$ input sites and $i'$ current locations cost at most
\[
\min(p_{\mathrm{in}}^i,q^{i'})\le x^{(i+i')/2}.
\]
Consequently the current and mixed lists have respective strengths $a q^{1/a}$ and $a x^{1/(2a)}$. For each list replace the bottom marks on each wire by its failure indicator, retaining all separate tags. If the initial strength is at most $1/(2K_0)$,~\eqref{eq:B30} raises it by at most a factor $C_{\mathrm{line}}$. The initial incidence count has already charged shared physical sources, and the tree argument uses distinct leaf labels across wires.

From these indicators and tags to the tagged triple $(D,P_{\mathrm{post}},E_{A,\mathrm{out}})$, or separately to $E$, both incidence degrees are bounded by $b=16(1+\Delta)^4$. A wire affects its own check, one datum, and later checks there. A syndrome bit sees at most $\Delta^2$ of its own wires, $\Delta^2+1$ endpoint readouts, and $4\Delta^4$ earlier wires. Each datum sees at most $4\Delta^2$ wires and one direct tag. Each resource site sees one tag. Repeating the assignment count gives
\begin{equation}
\label{eq:B38}
\begin{split}
\gamma&=1/(ab),\qquad A_*=b(C_{\mathrm{line}}a)^{1/b},\\
E&\sim\LS(A_* x^{\gamma/2}),\qquad
(D,P_{\mathrm{post}},E_{A,\mathrm{out}})_{\mathrm{tagged}}\sim\LS(u),\qquad
u=A_* q^\gamma.
\end{split}
\end{equation}
The triple has a joint LS bound on the disjoint union of its labeled coordinates. The estimate for $E$ is separate; it uses the smaller exponent $\gamma/2$ for mixing earlier errors with current faults.

On the cutoff event, assign each queried output site to one of the two directional representatives in~\eqref{eq:B37} or to its direct tag, as applicable. The two spatial witnesses of~\eqref{eq:B21} can overlap in space, but their syndrome bits belong to disjoint check lists, and direct tags are separate again. Apply the joint LS bound to the union of these labels before summing the witnesses. Their sums then multiply, with an additional factor $u$ per direct site. Summing over assignments gives the residual strength
\begin{equation}
\label{eq:B39}
4 C_w(\Delta^2 u)^{1/K}+u\le C q^\alpha,\qquad
\alpha=\frac{1}{abK},\qquad C=4 C_w(\Delta^2 A_*)^{1/K}+A_*.
\end{equation}
Thus only current fault locations are charged for residual support. This argument neither conditions on success nor requires any independence between the current locations and the effective input.

\emph{Thresholds and induction.}---For the fixed compiler above, one sufficient choice is
\begin{equation}
\label{eq:B40}
\begin{aligned}
v_*&=\delta/(32e),\qquad u_*=\min\bigl\{v_*,\Delta^{-2}(2C_w)^{-K}\bigr\},\\
p_{\mathrm{th}}&=\min\bigl\{1,(2K_0 a)^{-2a},(v_*/A_*)^{2/\gamma}\bigr\},\qquad
c=\delta\ln(4)/4,\\
q_{\mathrm{th}}&=\min\bigl\{p_{\mathrm{th}},(u_*/A_*)^{1/\gamma},
(p_{\mathrm{th}}^2/(4C))^{1/\alpha},(v_*/C)^{1/\alpha}\bigr\}.
\end{aligned}
\end{equation}
For $p_{\mathrm{in}}\le p_{\mathrm{th}}$ and $q\le q_{\mathrm{th}}$, both initial mark strengths are at most $1/(2K_0)$, the witness series converges with $u\le u_*$, both rates in~\eqref{eq:B38} are at most $v_*$, and $C q^\alpha\le\min(v_*,p_{\mathrm{th}}^2/4)$.

Declare first failure at a violation of~\eqref{eq:B16} or, after passing that cutoff, at output data weight at least $l=\lceil\delta n/2\rceil$. For each of $E,D$ and the output data on paths passing the cutoff, a union bound over $l$-subsets of at most $4n$ sites gives a tail probability bounded by
\[
\binom{4n}{l} v_*^l\le(8e v_*/\delta)^l\le 4^{-l},
\]
using $l!\ge(l/e)^l$. Exceeding the joint cutoff forces at least one of the two input tails. First failure therefore costs at most $3\cdot 4^{-l}\le e^{-cn}$ for sufficiently large $n$. Since $l-1<d_0/2$, the certificate allows ideal final recovery after tracing out resources, as two errors below half distance with equal syndrome differ by a stabilizer.

Let $\mathsf{G}_0$ be certain and $\mathsf{G}_j$ the event of no failure through round $j$. Use $p_{\mathrm{in}}=p\le p_{\mathrm{th}}$ for the single external input. After each round define $E_j$ by~\eqref{eq:B37} on $\mathsf{G}_j$ and extend it by identity on failed trajectories. For a nonempty set $S$, the extension satisfies $\Pr(S\subseteq\supp E_j)=\Pr(\mathsf{G}_j,\ S\subseteq\supp E_j)$. If the aggregate inter-round memory error has unconditional strength $p_{\mathrm{mem}}\le p_{\mathrm{th}}^2/4$, the next input for this comparison has strength at most
\[
\sqrt{C q^\alpha}+\sqrt{p_{\mathrm{mem}}}\le p_{\mathrm{th}}.
\]
Indeed, assign each queried site to one of the two sources and bound the probability of an intersection by the geometric mean of its two marginal bounds.

Use the extension solely to bound events on previous success. The current fault law retains its original unconditional bound. Applying the two counts anew gives~\eqref{eq:B39} on intersection with $\mathsf{G}_{j-1}$ and the current cutoff, and hence on $\mathsf{G}_j$. This proves the support inequality by induction without iterating a loss in its exponent. Summing the disjoint first-failure probabilities through $H$ gives~\eqref{eq:B2}. The constants are uniform over finite horizons; a spatial bound for each prefix does not imply a joint LS bound across rounds.

% -------------------------------------------------------------------------
\subsection{Computation, streaming, and storage time}
\label{app:thm2-compute}

\emph{Boolean circuit for one round.}---Fix the code incidences, templates, schedules, and tables before operation. Given a round record and its incoming frame, frame propagation, raw bit relabeling, local sections, and assembly of the three wire inputs take $O(N)$ gates in constant depth. Each parent uses a fixed table and has at least two children, so the number of internal nodes is bounded by the leaf count. Processing all levels costs $O(N)$ gates in depth $O(h)$. Balanced XOR trees for the top chains and accumulated bare frames use $O(n^2+nh)$ gates in depth $O(\log_2 n+h)$. Bounded incidences give constant depth for~\eqref{eq:B36} and the final frame updates, including the resource frame, with $O(N)$ gates. Local copies have bounded multiplicity, and a tree suffices for any chain reduction.

The static parallel outer mismatch decoder scans every star in every sweep. As shown in the sweep analysis, this stage costs $O(n\log_2 n)$ gates in depth $O(\log_2 n)$. Since $N=\Omega(n^2 s_n)$, this gate count and the chain work are absorbed in $O(N)$. Thus the complete global Boolean circuit has bounded fan-in and fan-out, size $O(N)$, and depth $O(\log_2 n)$. Serial evaluation of this circuit costs $O(N)$ operations. The physical quantum circuit uses $O(N)$ operations in constant depth.

\emph{Serial alternative for the outer decoder.}---The event-driven implementation with four dirty queues computes the same truncated output in $O(n)$ word operations given constant-time indexed access. It re-queues all changed face corners, including accepting centers, and spends constant work per attempted insertion. Its linear work bound uses the number of accepted updates, whereas the parallel circuit size above counts every scheduled visit, irrespective of the input.

\emph{Streaming.}---For continuous extraction, defer Pauli corrections and store raw records. Propagate both data and resource frames through Cliffords, shift measured bits by commutators, and drop the frame on reset legs. These classical bit updates remain exact up to phase in the presence of Pauli faults. Relabeling the records, decoding in order, and composing the new frame therefore simulates immediate recovery by induction. Charge actual idles and omit skipped gates. Extraction can continue while the classical records are processed. Resolving a backlog of $H$ rounds in order takes $O(HN)$ work and storage and $O(H\log_2 n)$ Boolean depth.

\emph{Physical waiting time.}---The processing bounds concern a given record; they do not guarantee that the same quantum data can wait unprotected for the duration of the computation. For example, flag each stored qubit independently with probability $q>0$ per tick and apply a uniform Pauli including identity when flagged. This is spacetime $\LS(q)$. Pauli averaging kills all traceless components, so after $w$ ticks the single-qubit channel is
\begin{equation}
\label{eq:B41}
\varrho\longmapsto (1-q)^w\varrho+\bigl[1-(1-q)^w\bigr]I/2.
\end{equation}
At contraction $1/3$ this equals measurement and repreparation in a uniformly chosen $X,Y,Z$ basis, each retaining only its own component. For smaller contractions mix this channel with complete depolarization. Whenever $(1-q)^w\le 1/3$, the product channel breaks entanglement with a remote reference. Stored classical records and subsequent local processing cannot restore it. Every diverging unprotected wait reaches this regime at fixed positive $q$.

% =========================================================================
% APPENDIX C: Proof of Theorem 3 (Causal Light Cones and Classical Feedback Latency)
% =========================================================================

\section{Proof of Theorem~\ref{thm:latency}: Causal Light Cones and Classical Feedback Latency}
\label{app:thm3}

\noindent\textit{Proof strategy.}---To establish part~(1) of Theorem~\ref{thm:latency}~\eqref{eq:thm3-causal}, we first construct a port-separated full-space unitary dilation of any finite-horizon adaptive recovery circuit so that forward Pauli propagation stays within the causal path radius $R_{\mathrm{path}}$, and then combine hidden $\LS(p)$ point injections with a $D$-dimensional shell bound and shifted-grid decomposition to prove $R_{\mathrm{path}}=\Omega_D(d^{1/(D-1)})$. Dropping the unitary-dilation assumption, we convert marginal causality into an iterable deterministic cleaning-and-relocation rule that yields $R_{\mathrm{marg}}=\Omega(\ln d)$ in general two-dimensional codes via repeated deletions, and $R_{\mathrm{marg}}=\Omega(L_{\mathrm{mem}})$ on the column layout of Theorem~\ref{thm:memory} via bare lifts of prefix--suffix logical partners. For part~(2)~\eqref{eq:thm3-latency} at fixed positive noise rates without exponential sign accuracy, we exhibit $\Omega(n)$ disjoint Bell-record cut masks spaced across $\Theta(L_{\mathrm{mem}})$ on each detecting wire to build a leafwise XOR involution on adaptive query trees that forces $t_C=\Omega(\ln n)$ and $R_C=\Omega(L_{\mathrm{mem}})$, and match all three network optima by combining the $O(\log_2 n)$-depth parallel decoder of Theorem~\ref{thm:memory} with Alon--Chung--Graham Cartesian mesh routing~\cite{ACG1994,Hall1935,Habermann1972}.

Exponential accuracy for bare logical signs forces physical propagation over a distance $\Omega(d^{1/(D-1)})$ in fixed dimension $D\ge 2$; in the plane this distance is linear in the dressed distance $d$. Marginal causality alone gives $\Omega(\ln d)$ in the plane and $\Omega(L_{\mathrm{mem}})$ for the column layout of Theorem~\ref{thm:memory}. For the extractor of Theorem~\ref{thm:memory}, a separate argument at fixed positive noise rates yields matching classical latencies for all three communication models in~\eqref{eq:thm3-latency}.

\emph{Local notation.}---We reset local symbols in this appendix. The memory side length is $L_{\mathrm{mem}}$ of~\eqref{eq:thm2-params}, $n$ is the outer length, $N_c$ counts code qubits, and $N$ counts physical sites including extraction space. The failure bound $\epsilon_{\mathrm{f}}$ is $\epsilon$ of~\eqref{eq:success}, and the unconditional wrong-sign bound is $\varepsilon$. We write $\rho_{\mathrm{ball}}$ for the site bound per unit ball in Sec.~\ref{sec:models} and $\rho$ for a bound on code qubits per half-open unit cell. A cell is covered by a constant number of unit balls in fixed dimension, and the local dimension is bounded, so $\rho=O_D(\rho_{\mathrm{ball}})$ for fixed local dimension. We retain the indicated bases in $\ln$ and $\log_2$, in particular in all rounding rules.

% -------------------------------------------------------------------------
\subsection{Causal radii and input errors}
\label{app:thm3-radii}

Recovery returns the same encoding at the original sites, and output data include every code qubit. We include a final controlled Pauli for any locally usable frame, charging the signals that supply its controls; an unresolved global record does not complete recovery. All channels below are unconditional, including on failure.

Write $N_R(A)$ for the closed maximum-norm neighborhood of a set $A$ of qubits, using their physical positions. For cell counts, a position $x$ has index $\lfloor x\rfloor$ coordinatewise; if $\|x-y\|_\infty\le R$, then $\|\lfloor x\rfloor-\lfloor y\rfloor\|_\infty\le\lceil R\rceil$. Fix an integer $w\ge 1$ bounding gauge-generator diameters both in physical coordinates and in cell indices.

\emph{Two causal conditions.}---The marginal radius $R_{\mathrm{marg}}$ is the least $R$ such that any two inputs agreeing on $N_R(V)$ give identical output reductions on $V$, for every output set $V$, including disconnected unions. The path radius $R_{\mathrm{path}}$ is the maximum displacement from an input data qubit to an output data qubit along a directed path of the padded implementation described below, where paths include classical controls. For a physical circuit with input-independent resources we construct a unitary dilation $U$ such that every input Pauli $P$ satisfies
\begin{equation}
\label{eq:C1}
\supp_{\mathrm{out\,data}}(UPU^\dagger) \subseteq N_{R_{\mathrm{path}}}(\supp P).
\end{equation}
Operators are extended by identities on omitted factors. Crucially, the inclusion~\eqref{eq:C1} holds on the \emph{entire dilated Hilbert space}, with unrestricted support on the output environment. This distinction matters when we multiply conjugated operators in Sec.~\ref{app:thm3-cones}.

\emph{Dilation of an adaptive circuit.}---Assume a finite worst-case horizon at each code size. Within a parallel quantum layer, the gates selected on any valid history have disjoint operands, whereas the possible selections across different histories may overlap. For instance, successive controlled swaps on the original registers of sites $1,2$ and $2,3$ would admit a two-hop path in the circuit graph even if the protocol selects just one swap. We use the following three-step construction:
\begin{enumerate}
\item \emph{Fix the slots and archive the records.} Pad the space-time schedule to the worst-case horizon, reserving slots for all candidate operations and message routes, including idle, selection, and stopping signals. For a local instrument with Kraus operators $K_j$, the map
\[
|x\rangle \longmapsto \sum_j K_j|x\rangle|j\rangle
\]
is an isometry since $\sum_j K_j^\dagger K_j=I$. Include a Kraus index within each outcome if necessary. Complete the isometry on fresh workspace to a local unitary and retain all discarded systems, including the previous contents of reset registers. Compute each new classical result reversibly into fresh registers, preserving the old history. Copy computational-basis records by controlled addition, leaving an untouched archive copy to dephase distinct histories upon tracing out the environment. Use a dedicated copy for each outgoing message or control, with separate transmission registers at the prescribed send and arrival times; spent copies have no further outgoing communication. Purify initial randomness and shared entanglement in the input-independent resources.

\item \emph{Separate overlapping candidates by local ports.} For every operand of every candidate gate, allocate a separate temporary port of the same dimension at that operand's site. Supply the site with its selection record before the layer, charging any communication needed to determine the selection. Locally swap each participating register, whether data or workspace, into its selected port, leaving idle registers in place. For a valid record these swaps form a permutation of local registers; for each invalid record choose any deterministic local permutation, for example the identity in case of a conflict. Controlling these permutations on the unchanged local record gives a unitary on all record states. Now execute each candidate's dilated gate using only its own ports, private workspace, and dedicated control copies at its operand sites. Inactive gates act as identities on valid records; choose a unitary action within each candidate's registers for all other control values. These gate blocks are disjoint even if the control copies disagree. Finally apply the inverse local port permutations using the saved selections. Explicitly, if $D_{x,\sigma}$ is the permutation at site $x$ for local record $\sigma$, set
\[
D_x = \sum_\sigma |\sigma\rangle\langle\sigma| \otimes D_{x,\sigma},
\qquad
U_{\mathrm{layer}} = \Bigl(\bigotimes_x D_x^\dagger\Bigr)\Bigl(\bigotimes_g \widetilde{U}_g\Bigr)\Bigl(\bigotimes_x D_x\Bigr),
\]
where $g$ runs over all candidates and $\widetilde{U}_g$ uses control copies distinct from the saved selections. On valid histories the inverse swaps return the chosen outputs to their registers, and only the selected outcomes feed subsequent messages. On every input to the dilation the first and last operations are site-local and the middle operation is a tensor product on disjoint port sets; a path can therefore cross at most one gate diameter in the layer. The temporary registers serve only to prove the dilation bound.

\item \emph{Count actual dependencies.} Charge each traversable quantum or classical hop in temporal order. Overlapping swaps that pass a register successively down a chain count as sequential layers, even with bounded participation at each site. For variable running times use the worst-case padded graph, retaining waits and the transmission of stopping decisions. This argument gives no expected-time bound for protocols with unbounded stopping time.
\end{enumerate}

On the initialized resources the construction implements the channel after tracing out the environment. Independently of initialization, conjugation through a unitary block can enlarge support only onto that block's outgoing registers when its input registers meet the current support. Induction through the padded circuit proves~\eqref{eq:C1}, including on superpositions of invalid control records.

For any observable $O_V$ and input Pauli $P$ outside $N_{R_{\mathrm{path}}}(V)$, Eq.~\eqref{eq:C1} implies that $UPU^\dagger$ commutes with $O_V$. Thus $U^\dagger O_V U$ commutes with the full input matrix algebra on that exterior, since the Paulis span it. The pullback acts there by the identity, a property preserved by taking the expectation in the initial resource state. This proves the first inequality in
\begin{equation}
\label{eq:C2}
R_{\mathrm{marg}} \le R_{\mathrm{path}} \le r_Q t_Q + \sum_i r_{C,i} + O(1),
\end{equation}
recovering~\eqref{eq:path-bound}. The second inequality follows by the triangle inequality along each path with $t_Q$ quantum layers of diameter at most $r_Q$ and classical hops of ranges $r_{C,i}$, counting traversable hops even when parts of the schedules overlap. With a strict speed limit the upper bound is $v_{\max} t_{\mathrm{phys}} + O(1)$.

\emph{Logical tests and cleaning.}---Modulo phases, the Pauli space on $N_c$ qubits has the nondegenerate binary pairing $[(x,z),(x',z')]=x\cdot z'+z\cdot x'$. Let $V_A$ denote the Paulis supported on $A$, $G$ the gauge space, and $S=G\cap G^\perp$ the stabilizers with consistent signs. The dressed and bare spaces $S^\perp/G$ and $G^\perp/S$ pair perfectly because the two kernels of the pairing on $S^\perp\times G^\perp$ are $G$ and $S$. The orthogonal subspaces $G/S$ and $G^\perp/S$ of $S^\perp/S$ have zero intersection and their dimensions sum to its dimension. Splitting off anticommuting pairs gives the gauge and protected qubits, respectively. A dressed Pauli acts as a product of Paulis on the two factors, whereas a bare Pauli acts trivially on the gauge. Assume at least one protected qubit and set
\begin{equation}
\label{eq:C3}
d = d_{\mathrm{dressed}} = \min_{P\in S^\perp\setminus G}|P|, \qquad |P|=|\supp P|.
\end{equation}
Every nontrivial bare logical is nontrivial dressed. A dressed representative $D_L$ can be cleaned off $A$ by gauge multiplication precisely when
\begin{equation}
\label{eq:C4}
D_L \in G + V_{A^c} \quad\Longleftrightarrow\quad [D_L,B]=0 \quad\text{for all } B\in G^\perp\cap V_A.
\end{equation}
Indeed $(G+V_{A^c})^\perp = G^\perp\cap V_A$, and taking the orthogonal complement twice recovers the space. Absence of a nontrivial bare logical on $A$ suffices. Keeping only the gauge generators meeting $A$ in a cleaning product preserves the cancellation there and confines the changes to $N_w(A)$, since reordering costs only phases.

\emph{From stochastic inputs to individual tests.}---A random support $E$ is locally stochastic of strength $p$, written $\LS(p)$~\eqref{eq:ls}, if $\Pr[F\subseteq E]\le p^{|F|}$ for every fixed $F$. In Secs.~\ref{app:thm3-radii}--\ref{app:thm3-column} we test the recovery without circuit faults, a subfamily allowed at every upper rate $q$. Fix $0<p<1$. For every Hermitian bare logical $B$, every encoded eigenstate with independent maximally mixed gauge, and every hidden $\LS(p)$ input Pauli law, assume that the probability of returning the wrong eigenvalue of $B$ is at most $\varepsilon$; the same channel must handle all these laws.

For comparison, suppose failure has probability at most $\epsilon_{\mathrm{f}}$ and success leaves a Pauli $E_{\mathrm{res}}$ on the intended encoding with
\begin{equation}
\label{eq:C5}
\Pr[\mathrm{success},\; F\subseteq\supp E_{\mathrm{res}}] \le r^{|F|} \qquad (F\ne\varnothing).
\end{equation}
A union bound gives sign error at most $\epsilon_{\mathrm{f}}+|B|r$. With $\epsilon_{\mathrm{f}}\le e^{-c_0 d}$ uniformly and $r\le C q^\alpha$ ($C,\alpha>0$), exponential sign accuracy follows at $q=0$, or by choosing $q$ with $N_c C q^\alpha \le e^{-2 c_0 d}$ and decreasing the exponent constant. If the protocol depends on $q$, this constrains the selected implementation or a uniform resource cap; for growing tests this argument does not imply exponential sign accuracy at fixed positive $q$.

Inject a given weight-$u$ Pauli $P$ with probability $p^u$ and otherwise apply the identity. For nonempty $F$ the inclusion probability is $p^u\le p^{|F|}$ if $F\subseteq\supp P$ and zero otherwise. Since the injection is unannounced, nonnegativity gives
\begin{equation}
\label{eq:C6}
p^u \Pr[\text{wrong sign}\mid\text{apply } P] \le \varepsilon.
\end{equation}
For $\varepsilon\le e^{-cd}$ with fixed $c>0$, choose
\begin{equation}
\label{eq:C7}
0 < c_* < \min\{1/4,\; c/(2\ln(1/p))\}, \qquad a = \lfloor c_* d\rfloor, \qquad \delta = \varepsilon p^{-a} \le e^{-cd/2}.
\end{equation}
The sign error is at most $\delta$ for each Pauli of weight at most $a$ and at most $\varepsilon$ on clean input.

% -------------------------------------------------------------------------
\subsection{Physical light cones in dimension \texorpdfstring{$D$}{D}}
\label{app:thm3-cones}

For fixed $D\ge 2$, bounded $\rho,w$, and the accuracy in~\eqref{eq:C7}, we prove the first line of~\eqref{eq:thm3-causal}:
\begin{equation}
\label{eq:C8}
R_{\mathrm{path}} = \Omega_{D,w,\rho,p,c}\bigl(d^{1/(D-1)}\bigr).
\end{equation}

\emph{A shell bound for minimum representatives.}---Fix $u=w+1$. In any cube $Q$ of $h$ cells per side, strip $u$ layers from each face, leaving $Q^-$, possibly empty. The shell has capacity
\begin{equation}
\label{eq:C9}
\rho\bigl(h^D - (h-2u)_+^D\bigr) \le K h^{D-1}, \qquad K = 2Du\rho,
\end{equation}
by counting face slabs. If $Kh^{D-1}<d$, no such cube carries a nontrivial dressed logical. Induct on $h$ for all placements. When the interior is empty, the whole cube has capacity below $d$ by~\eqref{eq:C9}. Otherwise $Q^-$ satisfies the same inequality at smaller side length, so it carries no nontrivial dressed or bare logical. If a nontrivial dressed logical were supported in $Q$, we could clean it off $Q^-$ by~\eqref{eq:C4}; the truncated product stays in $Q$ since $u>w$, leaving weight below $d$, a contradiction.

Fix one minimum dressed logical $D_*$ with support $T$. The same interior cleaning leaves its exterior unchanged. Minimality therefore implies
\begin{equation}
\label{eq:C10}
d \le d - |T\cap Q| + K h^{D-1}, \qquad |T\cap Q| \le K h^{D-1} \quad (K h^{D-1}<d).
\end{equation}
We compare the same original $T$ separately with each cleaned representative; no simultaneous cleaning is required, and only gauge generators need be local.

\emph{Separated blocks.}---Choose a Hermitian bare $B$ anticommuting with $D_*$ by the perfect pairing. Purify an encoded positive eigenstate of $B$ with maximally mixed gauge and append the purified resources, obtaining a unit vector $\psi$; the reference is untouched. Suppose, up to phase,
\begin{equation}
\label{eq:C11}
D_* = P_0 P_1 \cdots P_m, \qquad |P_0|\le a, \quad |P_0 P_j|\le a \quad (1\le j\le m)
\end{equation}
on disjoint input sets. With $R=R_{\mathrm{path}}$, suppose that the neighborhoods $W_j = N_R(\supp P_j)$, $j\ge 1$, are pairwise disjoint on output data, while the neighborhood of $P_0$ is unrestricted. Put $\phi = U P_0 \psi$, $X_j = U P_j U^\dagger$, and $X = \prod_{j=1}^m X_j$. Let $B_j$ be the product of the Pauli factors of $B$ on $W_j$. By~\eqref{eq:C1}, $X_j$ commutes with all factors outside $W_j$, and the $X_j$ commute by conjugation of commuting inputs. Hence
\begin{equation}
\label{eq:C12}
Y_j = X_j^\dagger B X_j B = X_j^\dagger B_j X_j B_j, \qquad X^\dagger B X B = \prod_{j=1}^m Y_j.
\end{equation}
Indeed $B X B = \prod_j (B X_j B) = \prod_j (B_j X_j B_j)$ since $B^2=I$. For $k\ne j$, $X_k^\dagger$ commutes with both $B_j$ and $X_j$, so we can move it past $B_j X_j B_j$ even when the two conjugated operators share environment registers.

For any unit vector $\xi$, $\|(B-I)\xi\| = 2\sqrt{\Pr_\xi[B=-1]}$. On $\phi$ and $X_j\phi$ this norm is at most $2\sqrt{\delta}$ by~\eqref{eq:C6}. Using $(Y_j-I)\phi = X_j^\dagger B X_j (B-I)\phi + X_j^\dagger (B-I) X_j \phi$ gives
\begin{equation}
\label{eq:C13}
\|(Y_j-I)\phi\| \le \|(B-I)\phi\| + \|(B-I) X_j \phi\| \le 4\sqrt{\delta}.
\end{equation}
Use the telescoping identity $\prod_j Y_j - I = \sum_j Y_1\cdots Y_{j-1}(Y_j-I)$ so that all estimates use the same vector $\phi$. Write $X^\dagger B X - I = (\prod_j Y_j)(B-I) + (\prod_j Y_j - I)$ by~\eqref{eq:C12}. By unitarity,
\begin{equation}
\label{eq:C14}
\begin{aligned}
\|(B-I)X\phi\| &= \|(X^\dagger B X - I)\phi\| \\
&\le \|(B-I)\phi\| + \Bigl\|\Bigl(\textstyle\prod_j Y_j - I\Bigr)\phi\Bigr\| \le 2(1+2m)\sqrt{\delta}.
\end{aligned}
\end{equation}
On the other hand, $X\phi = U D_* \psi$ up to phase; its input is a clean encoding of the negative sign since the gauge remains mixed, so the left-hand side is at least $2\sqrt{1-\varepsilon}$. Consequently,
\begin{equation}
\label{eq:C15}
\sqrt{1-\varepsilon} \le (1+2m)\sqrt{\delta}.
\end{equation}
No accuracy on intermediate products of many blocks was used.

\emph{A shifted grid.}---Set $h = \lfloor(a/(4K))^{1/(D-1)}\rfloor$ and $g = \lceil R\rceil + 1$. For large $d$, $h\ge 1$. Suppose $g \le a h/(8Dd)$. Tile by $h$-cell cubes with a uniform shift among the $h^D$ offsets, and remove $g$ layers from each face; cores of distinct cubes are then separated by more than $2R$ in physical distance. Each qubit lies in the removed corridors with probability at most $2Dg/h$ by a union bound over axes, so some shift puts at most $2Dgd/h \le a/4$ qubits of $T$ there. Restrict $D_*$ to these qubits to form $P_0$.

Since $Kh^{D-1} \le a/4 < d$, Eq.~\eqref{eq:C10} bounds the weight in each core by $a/4$. Group whole cores meeting $T$ greedily, closing a group before the next addition would exceed $a/2$. Each group except possibly the last has weight more than $a/4$, so $m \le 4d/a + 1$. Their restrictions $P_j$ have disjoint output neighborhoods and satisfy $|P_0 P_j| \le 3a/4$. By~\eqref{eq:C15} this is impossible once
\begin{equation}
\label{eq:C16}
(3 + 8d/a)\sqrt{\varepsilon p^{-a}} < \sqrt{1-\varepsilon}.
\end{equation}
Equation~\eqref{eq:C7} ensures~\eqref{eq:C16} eventually. Thus $R+2 \ge g > ah/(8Dd)$, proving~\eqref{eq:C8}.

\emph{Examples.}---Table~\ref{tab:toric-examples} lists the resulting lower bounds for representative topological codes on a lattice of side length $H$.

\begin{table}[htbp]
\centering
\caption{Physical path-radius lower bounds from~\eqref{eq:C8} on $D$-dimensional lattices of side length $H$.}
\label{tab:toric-examples}
\begin{tabular}{@{}cll@{}}
\toprule
Dimension $D$ & Physical radius $R_{\mathrm{path}}$ & Consequence at side length $H$ \\
\midrule
$2$ & $\Omega(d)$ & Planar distance $\Theta(H)$ gives $\Omega(H)$. \\
$3$ & $\Omega(\sqrt{d})$ & Toric strings and membranes give $d=H$, hence $\Omega(\sqrt{H})$. \\
$4$ & $\Omega(d^{1/3})$ & Toric sheets give $d=H^2$, hence $\Omega(H^{2/3})$. \\
\bottomrule
\end{tabular}
\end{table}

In the last two rows use the periodic metric on a cubical torus with qubits on $j$-faces, $Z$ checks on boundaries, and $X$ checks on coboundaries; then $Z$ logicals are cycles modulo boundaries. Over $\mathbb{F}_2$ each circle complex splits by elimination into a vertex class, a loop, and contractible edge-vertex pairs. In a tensor product each pair contracts by its inverse differential on that factor, as cross terms cancel; thus coordinate $j$-tori give a homology basis. A nonzero coefficient forces odd intersection with a complementary dual torus and all $H^j$ transverse translates, homologous by intervening slabs. They test disjoint faces, forcing weight $H^j$, attained by a coordinate torus; duality gives $H^{D-j}$ for $X$. Take $j=1$ for $D=3$ and $j=2$ for $D=4$. In both examples $h=o(H)$, so the shell argument applies in local periodic charts: divide each circle into $\lceil H/h\rceil$ nearly equal intervals and shift uniformly. Their lengths lie between $\lfloor h/2\rfloor$ and $h$, so each resulting box fits in an $h$-cell cube, and the corridor probability changes by at most a constant factor.

% -------------------------------------------------------------------------
\subsection{Marginal causality in the plane}
\label{app:thm3-marginal}

\emph{Intersection and relocation.}---Here we use only the marginal condition with $R=R_{\mathrm{marg}}$. For anticommuting dressed $D_L$ and bare $B$ with supports $T,V$, put $I = T\cap N_R(V)$. Let $\omega$ be an encoded positive eigenstate of $B$ with maximally mixed gauge; then $D_L\omega D_L^\dagger$ is a clean negative eigenstate with the same gauge marginal. Applying $D_L|_I$ to $\omega$ matches the latter reduction on $N_R(V)$ since the omitted Pauli acts outside. Marginal causality gives identical output sign laws for opposite targets, so the two error probabilities sum to one. By~\eqref{eq:C6}, $|I|>a$ if $\varepsilon(1+p^{-a})<1$.

More sharply, split $I=I_1\sqcup I_2$ and apply $D_L|_{I_1}$ to the positive input and $D_L|_{I_2}$ to the negative input. The net Paulis relative to $\omega$ agree on the neighborhood because the second restriction cancels itself there. Hence $1\le \varepsilon(p^{-|I_1|}+p^{-|I_2|})$. If $2\delta<1$, then $|I|\le 2a$ would permit a split with both sizes at most $a$, a contradiction. Hence
\begin{equation}
\label{eq:C17}
|T\cap N_R(V)| > 2a.
\end{equation}

For either threshold $b_0=a$ or $2a$ under its respective hypothesis, the intersection bound for all such $B$ is equivalent to
\begin{equation}
\label{eq:C18}
\forall F\subseteq T, \quad |F|\le b_0 \;\Longrightarrow\; D_L \in G + V_{N_R(T\setminus F)}.
\end{equation}
Indeed, if no representative fits in $U=N_R(T\setminus F)$, Eq.~\eqref{eq:C4} applied to $U^c$ gives an anticommuting bare Pauli $B$ supported outside $U$, and by distance symmetry $T\cap N_R(\supp B)\subseteq F$. Conversely, if $|I|\le b_0$, take $F=I$; the relocated representative would miss $V$, whereas gauge multiplication preserves its anticommutation with $B$. Thus~\eqref{eq:C18} is a deterministic property of every representative of the class, and we can iterate it without composing recoveries or accumulating error probabilities.

A physical enlargement by $R$ of qubits in a radius-$s$ cell cube fits in the concentric cell cube of radius $s+\lceil R\rceil$, by the coordinatewise bound in Sec.~\ref{app:thm3-radii}.

\emph{A local band estimate.}---In the ambient cell lattice let $A$ be a finite union of $Q_s(z)=\{x\in\mathbb{Z}^D:\|x-z\|_\infty\le s\}$ with integer $s\ge 1$, and put $\partial_w^- A=\{x\in A:\operatorname{dist}_\infty(x,A^c)\le w\}$; empty cells within the union stay in $A$. For any cubical window $W$ of side at most a fixed multiple of $s+1$,
\begin{equation}
\label{eq:C19}
|W\cap\partial_w^- A| \le C_{D,w}(s+1)^{D-1},
\end{equation}
with the window ratio understood in the constant.

To prove~\eqref{eq:C19}, observe that centers of cubes meeting $W$ fit in a box of side $O(s+1)$. Group them in $O_D(1)$ boxes of side at most $s$. Within a group the cube projections on each axis share an integer coordinate, so on a parallel lattice line the cubes meeting it give at most one interval. Each of $O_D((s+1)^{D-1})$ occupied lines per axis has at most two boundary edges. A band point in $W$ belongs to some group and has a witness outside all groups within distance $w$. A coordinate path of length at most $Dw$ to that witness crosses an exiting edge of this group, and each edge accounts for $O_{D,w}(1)$ starting cells. Summing over groups and axes proves~\eqref{eq:C19}.

\emph{Repeated deletions.}---In the plane ($D=2$), let $S_0$ consist of $d$ labeled centers at the cell indices of the qubits of a minimum dressed logical, with distinct qubits in the same cell retaining separate labels. Set
\begin{equation}
\label{eq:C20}
b = \lceil R\rceil + 2w + 2, \qquad r_i = ib, \qquad m_0 = \lfloor c_5\sqrt{d}/b\rfloor, \qquad \rho c_5^2 < 1,
\end{equation}
taking $c_5>0$ fixed. If $b\ge d^{1/4}$ the desired logarithmic bound follows already. Otherwise, at the start of step $1\le i\le m_0$ we maintain a representative supported in $A=\bigcup_{z\in S_{i-1}} Q_s(z)$ with $s=(i-1)b$; this holds initially.

Tile by $r_i$-cell squares, stripping $w+1$ layers per face. Interiors are separated by more than $w$, so each gauge generator meets at most one. A bare Pauli on their union therefore restricts to a bare Pauli on each. Each restriction weighs at most $\rho r_i^2 < d$, hence lies in $S=G\cap G^\perp$, as does their product. Apply~\eqref{eq:C4} to the intersection of these interiors with the cells of $A$ farther than $w$ from $A^c$. Every gauge generator meeting this intersection stays in $A$, so truncating the cleaning product accordingly leaves support only in grid corridors or $\partial_w^- A$, still inside $A$.

For $i\ge 2$, $r_i/2 \le s < r_i$. Each $Q_s(z)$ meets $O(1)$ grid lines per axis, whose fixed-width corridors occupy $O_w(r_i)$ cells, and~\eqref{eq:C19} bounds the band there by the same order. Including the cell capacity, each center square contains at most $C_5 ib$ surviving qubits for a constant $C_5$ depending only on $w,\rho$. At $i=1$ the product still stays in the union of center cells and each $Q_0(z)$ has capacity $\rho$, proving the same bound directly.

Assign every surviving qubit to one covering center, breaking ties once, and remove
\begin{equation}
\label{eq:C21}
k_i = \min\bigl\{|S_{i-1}|,\; \lfloor a/(C_5 ib)\rfloor\bigr\}
\end{equation}
centers to form $S_i$. Let $F$ consist of the qubits assigned to the removed centers. Its size is at most $a$, and all remaining qubits lie in the retained radius-$s$ squares. By~\eqref{eq:C18} with $b_0=a$, a representative fits in the squares around the retained centers of radius $s+\lceil R\rceil = (i-1)b+\lceil R\rceil \le ib$, proving the induction step. Exhausting all centers would put the nontrivial class on the empty set. Thus the floor in~\eqref{eq:C21} is strictly smaller than $|S_{i-1}|$ at each step, and
\begin{equation}
\label{eq:C22}
d > \sum_{i=1}^{m_0}\left\lfloor\frac{a}{C_5 ib}\right\rfloor
\ge \frac{a}{C_5 b}\sum_{i=1}^{m_0}\frac{1}{i} - m_0
\ge \frac{a}{C_5 b}\ln(m_0+1) - m_0,
\end{equation}
by integrating $1/x$ from $1$ to $m_0+1$. Since $m_0+1 > c_5 d^{1/4}$, $m_0 = O(\sqrt{d})$, and $a = \Theta(d)$, rearrangement gives
\begin{equation}
\label{eq:C23}
b > \frac{a\ln(m_0+1)}{C_5(d+m_0)}, \qquad R_{\mathrm{marg}} = b - O_w(1) = \Omega(\ln d),
\end{equation}
establishing the second line of~\eqref{eq:thm3-causal}.

For $D\ge 3$, up to $r_i \le c_5 d^{1/D}$ with $\rho c_5^D < 1$, the same count gives load $C_D(ib)^{D-1}$. Before floors the sum is at most $a(1+1/(D-2))/(C_D b^{D-1})$, by integrating $x^{1-D}$ to infinity; even extending the scales cannot produce divergence. Handling the first step separately adds only $O(a)$, and a filled cube already has a band of order $s^{D-1}$.

\emph{Separation of the causal conditions.}---Measure two distant inputs in the computational basis, obtaining $x,y$, and return uniform $u$ and $v=u\oplus xy$ at the respective sites. This measure-and-prepare channel has marginal radius $R_{\mathrm{marg}}=0$ even on quantum inputs: each singleton is uniform, while the joint output may use both inputs. Yet $Z\otimes Z$ has sign $+$ on $00,10,01$ and $-$ on $11$. Suppose the two single-bit flips had disjoint forward cones on output data. With $P_0=I$, $B=Z\otimes Z$, and input $00$, the three positive signs give $(Y_j-I)\phi=0$ for both flips by~\eqref{eq:C13}; Eq.~\eqref{eq:C12} then forces positive parity also on $11$, a contradiction. Marginal causality alone cannot supply such a dilation.

% -------------------------------------------------------------------------
\subsection{The column layout forces \texorpdfstring{$R_{\mathrm{marg}}=\Omega(L_{\mathrm{mem}})$}{R\_marg = Omega(L\_mem)}}
\label{app:thm3-column}

The outer stabilizer code of Theorem~\ref{thm:memory} has positive rate, bounded check weight and degree, and distance $d_0=d=\Theta(n)$. The $n$ data columns $x_1<\cdots<x_n$ have pitch $\Theta(s_n)$, with $L_{\mathrm{mem}}=\Theta(ns_n)$. The wire for incidence $e=(i,c)$ runs left along the row of datum $i$, crosses a gap of $n$ coarse columns to the column of check $c$, and then runs vertically to the check row. Its entire support lies in $x\le x_i+C_x s_n$ for a fixed $C_x$, and wires have separate qubits even at crossings.

\emph{Bare lifts.}---Write $S_c=\prod_{e\in c} P_e$ for an outer check, with one Pauli per incident site. Writing $\mathcal{A},\mathcal{B}$ for the wire spaces $A,B$ of Appendix~\ref{app:thm2}, the gauge generators are
\begin{equation}
\label{eq:C24}
\mathcal{A}, \quad \mathcal{B}, \quad g_e = P_e Z_{a_e}, \qquad h_c = \prod_{e\in c} Z_{b_e}.
\end{equation}
The spaces $\mathcal{A},\mathcal{B}$ factor over wires: on wire $e$, $\mathcal{A}_e$ is the direct product of the complete stabilizer spaces of its bottom tensors, while $\mathcal{B}_e$ is generated by $XX,ZZ$ on internal pairs, leaving endpoints $a_e,b_e$ open. The zero-gauge embedding pairs the outer code state with the positive tensor state.

We recall why nonzero contractions of a wire leave a Bell state on the endpoints. At each recursive replacement in Appendix~\ref{app:thm2}, a real CSS isometry $V$ encodes each contracted parent port. Bell projections into Clifford gate tensors teleport the input up to a Pauli by the equal-index sum in~\eqref{eq:bell-vec}. Commuting these Paulis through the preparation circuit changes frames and readout signs, and the complete stabilizer measurements fix the prepared state up to those signs. After absorbing the frames, a coordinatewise Bell bra on two encoded ports gives the matrix $V^t P V$ up to scale and transpose, with a one-sided Pauli $P$. Inserting a stabilizer anticommuting with $P$ on both sides negates this matrix, forcing zero; otherwise $P$ induces a logical Pauli, so the contraction gives a logical Bell bra. Iteration reduces the wire to a Bell chain, where summing shared indices adds labels modulo two. Arbitrary bottom signs are obtained by Paulis by independence of the stabilizer functionals; they merely shift the internal and endpoint labels.

On a nonzero branch for a wire of $m$ qubits, the unsigned postmeasurement stabilizers contain $(\mathcal{A}_e\cap\mathcal{B}_e^\perp)+\mathcal{B}_e$. Since $\mathcal{A}_e^\perp=\mathcal{A}_e$, the pairing between $\mathcal{A}_e$ and $\mathcal{B}_e$ has rank $\dim\mathcal{B}_e-\dim(\mathcal{A}_e\cap\mathcal{B}_e)$. Thus the displayed sum has dimension $m$ and is the full postmeasurement stabilizer space. Both endpoint Bell observables belong to it, giving [cf.\ Eq.~\eqref{eq:B23}]
\begin{equation}
\label{eq:C25}
K_e^X = M_X X_{a_e} X_{b_e}, \qquad K_e^Z = M_Z Z_{a_e} Z_{b_e} \in \mathcal{A}_e, \qquad M_X, M_Z \in \mathcal{B}_e.
\end{equation}
Among~\eqref{eq:C24}, $K_e^X$ anticommutes only with $g_e$ and $h_c$ for $e=(i,c)$. Thus an outer logical $B_{\mathrm{pre}}$ has the bare lift
\[
B = B_{\mathrm{pre}} \prod_{e:\,[B_{\mathrm{pre}},P_e]=1} K_e^X.
\]
The commutators with the $g_e$ cancel individually, and the bits for $h_c$ sum to $[B_{\mathrm{pre}},S_c]=0$. Conversely, a central gauge product must commute with each $K_e^X$, forcing equal exponents of $g_e$ and its $h_c$; its data projection is therefore an outer stabilizer. A pure-data outer logical commutes with the center and retains its pairing with every lifted partner.

\emph{Prefix and suffix.}---Choose the shortest suffix of the data columns supporting a nontrivial outer logical $D_0$, and let $j$ be its first column index. The suffix starting at $j+1$, possibly empty, supports none. Clean an anticommuting outer partner off this shorter suffix by~\eqref{eq:C4} for the outer stabilizer code. The resulting $B_{\mathrm{pre}}$ occupies only columns through $j$, so the bare lift $B$ lies in $x\le x_j+C_x s_n$. Its pairing with the pure-data $D_0$ proves that $D_0$ is nontrivial dressed. For $R=R_{\mathrm{marg}}$, the intersection in~\eqref{eq:C17} can use only suffix data in $x_j\le x\le x_j+C_x s_n+R$, with one such qubit per column. Using even the weaker threshold $a$ gives, for a constant $C_4$,
\begin{equation}
\label{eq:C26}
a < |\supp D_0 \cap N_R(\supp B)| \le C_4(1 + R/s_n), \qquad R > s_n(a/C_4 - 1).
\end{equation}
Since $a=\Theta(d)=\Theta(n)$, we obtain $R_{\mathrm{marg}}=\Omega(ns_n)=\Omega(L_{\mathrm{mem}})$, proving the third line of~\eqref{eq:thm3-causal}. This applies in particular to recovery required to work for arbitrary gauge inputs, since these include the maximally mixed gauge. For recovery restricted to zero-gauge input and return with the corresponding sign accuracy, test $B_{\mathrm{pre}}$ directly in that embedding: the pure suffix reverses its sign while preserving the tensor state, so the same marginal comparison gives~\eqref{eq:C26} without lifting the prefix.

% -------------------------------------------------------------------------
\subsection{Classical lower bounds at fixed positive \texorpdfstring{$q$}{q}}
\label{app:thm3-lower}

\emph{Accuracy and order of choices.}---Sections~\ref{app:thm3-lower} and~\ref{app:thm3-upper} concern one round of the fixed extractor of Theorem~\ref{thm:memory}. Let $w_0$ be a constant upper bound on the weights of its outer checks. First fix the uniform constants $C,\alpha>0$ and thresholds $p_{\mathrm{th}},q_{\mathrm{th}}>0$ of Theorem~\ref{thm:memory}. Next fix $p\in(0,p_{\mathrm{th}}]$. Then choose $q\in(0,q_{\mathrm{th}}]$ sufficiently small that
\[
w_0 C q^\alpha < \frac{\min(p,1/2)}{2}.
\]
Keep all these choices fixed as $n$ grows; in particular $C,\alpha$ are independent of $p,q,n$. Require $\epsilon_{\mathrm{f}}\to 0$ and~\eqref{eq:C5} with $r\le C q^\alpha$ for the intended zero-gauge output, uniformly over the admissible $\LS(p)$ input errors and $\LS(q)$ circuit faults. The exponential logical sign hypothesis~\eqref{eq:C7} is unnecessary here.

\emph{Timing and record.}---We measure worst-case classical processing time from the raw bits at their physical readout sites to usable local Pauli feedback, given a fixed incoming frame at the corresponding sites; that frame carries no information about the current hidden input error. Count every operation on the raw record, including frame relabeling, copying, selection, lookup, communication, and delivery of corrections. Precomputed schedules may depend on the layout. These latencies give no fidelity guarantee for stationary noisy qubits left idle during the computation.

For the lower bound take the incoming frame to be the identity, the initial gauge to be zero, and the circuit to be fault-free; this subfamily is allowed at our fixed positive $q$. Any other fixed Pauli frame simply relabels the measured signs and the outgoing Paulis by known shifts through the fixed Clifford circuit, preserving the record pairing below. First measure all bottom tensor signs $s$ of $\mathcal{A}$. Process colors of data-disjoint checks successively; within each color use only the wires of that color. Measure the internal Bell pairs with labels $z$, then $g_e,h_c$ with bits $r_e,v_c$, then the complete bottom tensor signs $s'$. The projected internal legs remain untouched during the endpoint operations, whereas the final tensor measurements can change them. The raw record consists of $s,z,r_e,v_c,s'$ over the indicated wires and checks.

\emph{A cut identity.}---Suppress the wire index and write
\begin{equation}
\label{eq:C27}
\psi_{s,z} = \Bigl(\bigotimes_\ell \langle\mathrm{Bell}_{z_\ell}|\Bigr)|A_s\rangle,
\qquad
|\mu,\nu\rangle = 2^{-1/2}\sum_{x=0}^1 (-1)^{\mu x}|x, x\oplus\nu\rangle,
\end{equation}
where $\ell$ indexes internal pairs and $|A_s\rangle$ is the normalized tensor eigenstate. The sign bits of $XX,ZZ$ are $\mu,\nu$, respectively. Cut the wire between complete bottom tensors so that $a,b$ are on opposite sides, and restrict $K^X$ of~\eqref{eq:C25} to the tensors on the $a$-side. This restriction acts by a phase on $|A_s\rangle$ because $\mathcal{A}_e$ factors over tensors. On the open legs it acts by $X_a$. On each internal pair wholly on that side it acts by a Bell stabilizer up to phase, contributing only a scalar on the bra. On a crossing pair its one-leg Pauli $Q_\ell$ shifts the bra label by $\Delta_\ell=([Q_\ell,XX],[Q_\ell,ZZ])$ since the joint eigenspaces are one-dimensional; set all other entries to zero. Evaluating the restriction on the ket or on the bras gives
\begin{equation}
\label{eq:C28}
\psi_{s,z\oplus\Delta} = e^{i\theta} X_a \psi_{s,z}.
\end{equation}
The phase may depend on the record, whereas the mask $\Delta$ depends only on the cut and the fixed $K^X$. Norms and zeros are preserved. Since $X_a|\mu,\nu\rangle=(-1)^\mu|\mu,\nu\oplus 1\rangle$, any nonzero Bell contraction rules out an empty mask, and such a contraction exists by completeness of the Bell measurement. Taking the adjoint of~\eqref{eq:C28} at $s'$ gives the reverse bra identity. The internal rank-one projection supplies the same label $z$ to both contractions, so the mask is applied once to a single raw string.

\emph{Exact check amplitude.}---On each incidence write $\psi_{s,z}=t_e|\alpha_e,\beta_e\rangle$, with primes for the contraction at $s'$. Here $\alpha_e,\beta_e$ are Bell bits, and the complex coefficients contain the contraction norms and phases (if a contraction vanishes we may assign arbitrary labels to its zero coefficient). Put $\Pi_b(M)=(I+(-1)^b M)/2$. The matrix element in~\eqref{eq:B34} of Appendix~\ref{app:thm2} follows by summing~\eqref{eq:C27} over the common computational basis strings:
\begin{equation}
\label{eq:C29}
\langle\mu',\nu'|Z_a^i Z_b^t|\mu,\nu\rangle = \mathbf{1}_{\nu'=\nu}\,\mathbf{1}_{i\oplus t=\mu\oplus\mu'}\,(-1)^{t\nu}.
\end{equation}
Indeed the sum over $x$ vanishes unless $\mu+\mu'+i+t=0$ modulo two. For $k_c$ incidences expand $\Pi_{v_c}(h_c)\prod_{e\in c}\Pi_{r_e}(g_e)$ with common factor $2^{-k_c-1}$. At fixed $h_c$ power $t$, each $g_e$ power is $i_e=d_e\oplus t$, where $d_e=\alpha_e\oplus\alpha'_e$, and the coefficient sign is $(-1)^{\sum_e r_e d_e + t(v_c+\sum_e(r_e+\beta_e))}$. The data product is $J_c S_c^t$ because the sites within a check are distinct. Summing over $t$ yields the data operator for that branch:
\begin{equation}
\label{eq:C30}
\begin{aligned}
K_c &= 2^{-k_c}(-1)^{\sum_e r_e d_e}\Bigl(\prod_{e\in c}\overline{t'_e}\,t_e\,\mathbf{1}_{\beta'_e=\beta_e}\Bigr) J_c \Pi_{\lambda_c}(S_c), \\
J_c &= \prod_{e\in c} P_e^{d_e}, \qquad \lambda_c = v_c \oplus \bigoplus_{e\in c}(r_e \oplus \beta_e).
\end{aligned}
\end{equation}
This restores the scalar overlaps omitted in~\eqref{eq:B35} of Appendix~\ref{app:thm2}, with $k_c=w_c$ there and $I+(-1)^{\lambda_c}S_c=2\Pi_{\lambda_c}(S_c)$, while the terminal tensor ket is normalized.

\emph{Pairing complete records.}---Fix a nonidentity check $c_0$ and choose a single-site Pauli $P$ anticommuting with its factor at one incident datum. For each check $c$ with $[P,S_c]=1$, choose one of its wires and flip one cut mask on that wire; the selected wires are disjoint. Keep $s,s',r_e,v_c$ fixed. On a selected wire, Eq.~\eqref{eq:C28} toggles both $\beta_e,\beta'_e$, preserving $\alpha_e,\alpha'_e,|t_e|,|t'_e|$ for nonzero contractions. In~\eqref{eq:C30} the indicators, $d_e,J_c$, and prefactor magnitude are preserved, and $\lambda_c$ shifts by $[P,S_c]$; vanishing contractions still vanish.

Write $z_{\mathrm{all}}$ for the complete raw record and $\tau$ for this XOR involution. Since $\Pi_{\lambda_c\oplus[P,S_c]}(S_c)P = P\Pi_{\lambda_c}(S_c)$ and $J_c$ commutes with $P$ up to phase, multiplying the branch operators in color order gives
\begin{equation}
\label{eq:C31}
K_{\tau z_{\mathrm{all}}} P = e^{i\theta_z} P K_{z_{\mathrm{all}}}.
\end{equation}
The initial tensor measurement is unchanged and zero branches pair with zeros, so the paired records have equal probability on the clean and $P$-injected inputs. Starting from the outer code, each nonzero projector selects the sign determined by prior Pauli byproducts. The resulting clean branch is a Pauli times a code state, hence has a definite $S_{c_0}$ sign; the paired branch has the opposite sign before feedback by~\eqref{eq:C31}.

\emph{Adaptive queries.}---Fix the controller's independent random seed and consider the joint decision tree for all correction bits on $\supp S_{c_0}$. Suppose that at every leaf the queried raw positions miss an entire mask on each selected wire. At that leaf choose one such mask per wire and use their XOR in~\eqref{eq:C31}. It fixes every queried bit; induction over the queries therefore preserves the whole path and the correction bits at the leaf, and this map is its own inverse on that leaf. Joining the leafwise bijections gives a bijection of complete records, and~\eqref{eq:C31} couples the two laws under it. Identical corrections on $\supp S_{c_0}$ preserve the opposition of the two signs, so exactly one final sign is wrong.

Let $e_0,e_1$ be the final sign error probabilities on the clean and $P$-injected inputs. If the missed-mask condition holds for every seed and leaf, averaging over seeds gives $e_0+e_1=1$. Inject $P$ with probability $\pi=\min(p,1/2)$; this single hidden law is $\LS(p)$. On success a residual avoiding $\supp S_{c_0}$ leaves its sign positive in the zero-gauge embedding. A union bound in~\eqref{eq:C5}, together with $1-\pi\ge\pi$, gives
\begin{equation}
\label{eq:C32}
\epsilon_{\mathrm{f}} + w_0 C q^\alpha \ge (1-\pi) e_0 + \pi e_1 \ge \pi.
\end{equation}
Our fixed choice of $q$ makes the second term on the left strictly less than $\pi/2$. For all sufficiently large $n$, $\epsilon_{\mathrm{f}}<\pi/2$ as well, contradicting~\eqref{eq:C32}.

\emph{Coverage by raw ancestors.}---Assign each complete tensor to a side of a vertical cut according to its center. Bounded bottom tensor diameter, bond span, and readout range confine the raw bits of its mask to a constant-width strip about the cut. Throughout the gap of width $\Theta(L_{\mathrm{mem}})$, choose cuts spaced by a sufficiently large constant times $s_n$; this gives at least $\kappa n$ nonempty disjoint masks on every selected wire for a fixed $\kappa>0$.

Let $t_C$ be the classical depth with fixed fan-in $f\ge 2$, and $R_C$ the maximum distance from a raw ancestor to the output it can influence. The joint set of $O(w_0)$ correction bits on the check has at most $C_0 w_0 f^{t_C}$ raw ancestors by backward branching, for a constant $C_0$; all selectors and address logic count in this bound. If this number is below $\kappa n$, every leaf misses an entire mask on each selected wire. Likewise the horizontal projections of the $O(w_0)$ output neighborhoods of radius $R_C$ reach at most $O(w_0(1+R_C/s_n))$ strips per wire, which is below $\kappa n$ if $R_C\le c' L_{\mathrm{mem}}$ for sufficiently small fixed $c'>0$ and large $n$. Each alternative contradicts~\eqref{eq:C32}. Hence
\begin{equation}
\label{eq:C33}
t_C \ge \frac{\ln(\kappa n/(C_0 w_0))}{\ln f} = \Omega(\ln n), \qquad R_C = \Omega(L_{\mathrm{mem}}).
\end{equation}
The argument constrains the joint outputs on the check support; it does not require every correction bit to depend on every wire.

% -------------------------------------------------------------------------
\subsection{Matching classical latencies}
\label{app:thm3-upper}

We implement the decoder of Theorem~\ref{thm:memory} with ideal classical operations and precomputed schedules, timing the computation from the raw record to local feedback for a fixed incoming frame as in Sec.~\ref{app:thm3-lower}. The one-round case of~\eqref{eq:thm2-stability} provides~\eqref{eq:C5} with the constants already fixed and $\epsilon_{\mathrm{f}}\le e^{-cn}$. By~\eqref{eq:B29} of Appendix~\ref{app:thm2}, the template side $B_0>1$ is constant and
\[
h = \lceil\log_2(4\ln(n+2))\rceil, \qquad s_n = B_0^h, \qquad L_{\mathrm{mem}} = \Theta(n s_n), \qquad \ln L_{\mathrm{mem}} = O(\ln n).
\]
There are $O(N)$ raw bits and $O(n)$ wires, each with $O(n)$ coarse cells. Every datum meets a check since $d_0>1$ for large $n$. On each wire a path of bottom tensors must connect the endpoints, since disconnected ends would contract to a product state. Crossing the gap at bounded range therefore costs $\Omega(n s_n)$ distinct sites per wire, giving $N=\Omega(n^2 s_n)$.

\emph{Unrestricted span.}---First propagate the given frame through the fixed Clifford circuit and relabel the raw outcomes by their commutation bits; this costs $O(N)$ gates in constant depth by bounded quantum depth and arity. Make three reductions per wire as in Appendix~\ref{app:thm2}: two use the actual Bell labels with the initial and final tensor signs, respectively, and the third uses the initial signs and a precomputed legal reference string to estimate the initial gauge contribution to the data frame. Local tables convert tensor signs to Pauli shifts. Each parent processes boundedly many child symbols and exchanges port frames with its neighbors to decode Bell labels. Since each parent has at least two children, the number of internal nodes is bounded by the number of leaves, so the three reductions cost $O(N)$ gates in depth $O(h)$. Balanced trees combine endpoint shifts and top chain XORs in $O(n^2+nh)$ gates and depth $O(\ln n+h)$.

Use~\eqref{eq:C30} to compute the estimated $J_c,\lambda_c$ and include the commutators with earlier colors as in~\eqref{eq:B36} of Appendix~\ref{app:thm2}; bounded incidence degrees keep this step at constant depth. Both outer mismatch decoders run $O(\ln n)$ full sweeps over four successive vertex types, where fixed star tables update incident bits and correction increments. Disjoint active stars and bounded incidences give width $O(n)$, including live values, and bounded fan-in and fan-out, so the sweeps take $O(n\ln n)$ work in $O(\ln n)$ depth. Combine data corrections with frames at the data sites and compute auxiliary corrections by local tables on the final tensor signs. The global Boolean circuit has work $O(N+n\ln n)=O(N)$ and optimal depth $\Theta(\ln n)=\Theta(\log_2 n)$ by~\eqref{eq:C33}, establishing the first branch of~\eqref{eq:thm3-latency}.

\emph{Routing on a square mesh.}---Any prescribed partial permutation of constant-size packets on an $M_{\mathrm{mesh}}\times M_{\mathrm{mesh}}$ square mesh takes $O(M_{\mathrm{mesh}})$ nearest-neighbor steps with constant storage per site and unit bandwidth per link. We use the Cartesian product routing argument of Alon, Chung, and Graham~\cite{ACG1994}, whose two ingredients are Hall's marriage theorem~\cite{Hall1935} and odd-even transposition sort on a line~\cite{Habermann1972}; we give the details to specify the storage and communication costs.

Pair unused sources and destinations with dummy packets, and form a bipartite multigraph with one edge per packet from its source row to its destination row; it is $M_{\mathrm{mesh}}$-regular. In a $k$-regular remainder with $k>0$, counting edges gives $k|X|\le k|N(X)|$ for each left vertex set $X$, which is Hall's condition. To see sufficiency, start at an unmatched left vertex of a maximum matching and follow unmatched edges right and matched edges back. Reaching a free right vertex would augment the matching by path reversal. Otherwise the reached left set consists of the start and the distinct partners of all reached right vertices, and every neighbor of this left set was reached since each matched left vertex was entered through its partner, contradicting Hall's condition. Thus a perfect matching exists, and removing one at a time gives $M_{\mathrm{mesh}}$ matching colors.

First permute each source row to send packets to their color columns. In each column the destination rows are distinct by the matching property, so a column permutation takes all packets to their destination rows. In each row the final columns are now distinct, and a last row permutation completes the route.

For each line, alternate compare-exchanges on odd and even bonds by destination. Thresholding commutes with compare-exchange and detects any surviving inversion. For binary keys label the ones and zeros separately from the left, starting at one and preserving within-type order. An inverted one $i$ and zero $j$ become adjacent once the intervening ones cross zero $j$ and the intervening zeros cross one $i$. No outside key can enter between them because equal keys preserve order and every swap moves a one right and a zero left. Each prerequisite has larger one index or smaller zero index with the other fixed. Induct on $r=(\#\mathrm{ones}-i)+j$: all prerequisites have crossed by phase $2(r-1)$, and the adjacent inversion persists until its bond activates within two phases, so the pair crosses by $2r\le 2 M_{\mathrm{mesh}}$. This sorts every threshold and hence all keys. Simulate the comparisons offline to prescribe the swaps so that packets need no destination headers; two transmissions and a spare register suffice for a swap on a half-duplex link.

For bounded send and receive degree, form the bipartite graph of source sites and sink sites and pad it to its maximum degree by pairing the equal totals of missing source and sink slots. The same matching argument decomposes the real messages into $O(1)$ partial permutations, buffering arrivals and reusable source bits locally.

\emph{Unit-speed, unit-bandwidth mesh.}---Use $M_{\mathrm{mesh}}=\Theta(L_{\mathrm{mem}})$ and constant buffers per site. For a level-$j$ parent, route its bounded number of messages serially within its square of side $O(B_0^j)$ and to adjacent ports, with disjoint squares working in parallel. Batch adjacent exchanges by direction and coordinate parity, and time-share the bounded number of overlapping tracks. Release consumed intermediate values at each level and accumulate bare endpoint shifts by a running XOR. The three reductions therefore use constant storage per site in time $\sum_{j=1}^h O(B_0^j)=O(s_n)$. Running summaries along the top tracks, including a constant number of return passes, cost $O(ns_n)=O(L_{\mathrm{mem}})$. Bounded data degree limits the horizontal tracks per row and bounded check weight limits the vertical tracks per column, so crossings and turns take only a constant number of slots.

Route $O(n)$ summaries in $O(L_{\mathrm{mem}})$ time to a central square of side $m=\lceil C_1\sqrt{n}\rceil$, with $C_1$ large enough for an outer layer and its buffers. Each layer takes $O(1)$ permutations on this square and constant local time. Route the data corrections back and finish auxiliary corrections locally. Since $\sqrt{n}\ln n = O(n) = O(L_{\mathrm{mem}})$, the upper bound and the unit-speed consequence of~\eqref{eq:C33} give
\begin{equation}
\label{eq:C34}
t_C^{\mathrm{mesh}} = O(L_{\mathrm{mem}} + \sqrt{n}\ln n), \qquad t_{C,\mathrm{opt}}^{\mathrm{mesh}} = \Theta(L_{\mathrm{mem}}),
\end{equation}
establishing the second branch of~\eqref{eq:thm3-latency}. Schedules may depend on site and time, and the global Boolean work bound excludes the mesh swaps.

\emph{Finite speed with sufficient bandwidth.}---Allow span $v_C\ge 1$ per layer, free crossings, and enough simultaneous relays and endpoint ports. A dependency of length $x$ takes $O(1+x/v_C)$ steps including unit gate time, and without congestion the longest dependency path bounds latency. The recursion contributes length $O(s_n)$ per path. Balanced reductions on contiguous top intervals have spans bounded by $O(2^j s_n)$ at level $j$, summing to $O(L_{\mathrm{mem}})$ along each path, including for return passes. Gathering and returning take $O(1+L_{\mathrm{mem}}/v_C)$ time, and the central computation takes $O((1+\sqrt{n}/v_C)\ln n)=O(\ln n+L_{\mathrm{mem}}/v_C)$. Conversely, $R_C \le v_C t_C + O(1)$, so~\eqref{eq:C33} bounds time below by the maximum of the two orders, within a factor of two of their sum. Thus
\begin{equation}
\label{eq:C35}
t_C^{\mathrm{opt}} = \Theta(\ln n + L_{\mathrm{mem}}/v_C),
\end{equation}
establishing the third branch of~\eqref{eq:thm3-latency}.

\emph{Scope of the latency bounds.}---All three optima measure classical time from a given round's raw record and fixed incoming frame to locally usable feedback; they provide no guarantee that the same qubits can wait idly for that time at fixed positive $q$. For example, independent uniform Pauli randomization with probability $q$ per qubit per idle tick contracts each Bloch vector by $(1-q)^u$ after $u$ ticks. As shown in Appendix~\ref{app:thm2} [Eq.~\eqref{eq:B41}], once this factor is at most $1/3$ the storage channel breaks entanglement with a reference. Continuous extraction with deferred interpretation has a different deadline, since resolving an earlier record does not complete physical recovery of the current data.

% =========================================================================
% Appendix D: Proof of Theorem 4, Corollary D.1, and Proposition D.1
% =========================================================================
\section{Proof of Theorem~\ref{thm:universal}, Corollary~\ref{cor:padding}, and Proposition~\ref{prop:two-scale}}
\label{app:thm4}

\noindent\textit{Proof strategy.}---We store $k\le K^2$ logical qubits in a concatenated generalized Reed--Solomon (GRS) and derandomized binary CSS row memory, combining a row-to-column transposition gadget and Hall-matching routing with a cubic $\mathbb{F}_2$-trilinear phase identity lifted to a fixed diagonal Clifford $W$ so that arbitrary permutations, Clifford matchings, and simultaneous $I,T,T^\dagger$ layers execute via row teleportation. To prepare noisy stabilizer and phase resources without error proliferation, certified expander cat probes feed a progressive-cap drifting-sector sparse-inversion decoder (with simultaneous bivariate list-decoding compilation bounds), while coherent concatenated $[[15,1,3]]$ Reed--Muller contraction eliminates non-Pauli phase distortion without Pauli randomization. Embedding the strips inside a folded nearest-neighbor planar compiler built from recursively concatenated Steane tiles yields unconditioned prefix induction for Theorem~\ref{thm:universal} and its capacity/distance padding scalings (Corollary~\ref{cor:padding}), and inserting an intermediate growing Reed--Solomon tile above $\lceil\log_2\Lambda\rceil$ Steane levels compresses the polylogarithmic area overhead while preserving polynomial-time table certification (Proposition~\ref{prop:two-scale}).

\emph{Local notation.}---We reset notation in this appendix. The lattice is two-dimensional throughout. We write $\mathcal{D}$ for logical depth, $p$ for the supplied error rate, and $q$ for the physical fault rate. The code $D_0$ and the diagonal gates $D_i$ for $i\ge 1$ are local to this construction. Logarithms are binary unless written $\ln$.

\emph{Setup of Theorem~\ref{thm:universal}.}---Fix $a\in\{2,4\}$, a sufficiently large integer $L$, $m=2^L$, $K=m/8$, and $1\le k\le K^2$. A fixed planar memory supports refresh, permutations, matching layers of one- and two-qubit Clifford gates with arbitrary partners, and independent parallel choices of $I,T,T^\dagger$ on the $k$ logical qubits. For any finite logical depth $\mathcal{D}\ge 0$ and $B_{\mathrm{tile}}=2^{27}$, the construction establishes~\eqref{eq:thm4-bounds}:
\begin{equation}
\label{eq:D1}
\begin{aligned}
 d_{\mathrm{phys}} &= \Theta(mL), &
 N_{\mathrm{total}} &= O\!\bigl(m^4 L^{a+4+2\log_2 B_{\mathrm{tile}}}\bigr), \\
 t_Q &= O(\mathcal{D}+1), &
 P_{\mathrm{fail}} &\le \min\bigl\{1,\, C(\mathcal{D}+2)e^{-cmL}\bigr\}.
\end{aligned}
\end{equation}
The constants are absolute below fixed positive thresholds $p_{\mathrm{th}}$ and $q_{\mathrm{th}}$ for $p$ and $q$. Area counts the whole square, including factories, routing, and empty sites. Randomized compilation takes polynomial time in $m$ and incurs risk at most $\exp[-\Omega(mL^a)]$ once per size. A successful compilation works simultaneously for all allowed programs and histories within the stated budgets. Certified deterministic advice of polynomial size also exists.

Each site holds one qubit. Disjoint operations use stabilizer preparations, resets, one-site and nearest-neighbor Clifford gates, destructive Pauli measurements, and one-site $T^{\pm 1}$ with $T=\operatorname{diag}(1,\omega)$ and $\omega=e^{\pi i/4}$. Bell readout uses CNOT, Hadamard, and measurements. Ancillas start unentangled. We assume perfect instantaneous global classical feedback with polynomial work in $m$ per refresh. Each refresh has a constant number of noisy waits.

The input consists of logical zeros or a supplied encoded state, possibly entangled with a reference. At each elementary refresh we compare the output with the ideal isometry for that point in the program and the decoded record. At every complete logical layer the ideal output is back in the fixed memory encoding on the original physical sites. In both comparisons we remove a known physical Pauli frame and allow an unknown residual Pauli obeying~\eqref{eq:success}. Sections~\ref{app:D7} and~\ref{app:D8} specify and prove these two guarantees. Final outputs are read destructively or tested by ideal recovery and inverse encoding.

A random set $F$ is local stochastic, written $\LS(q)$, if $\Pr[U\subseteq F]\le q^{|U|}$ for every fixed finite set $U$ [Eq.~\eqref{eq:ls}]. The faulty slots of the padded space-time circuit, including preparations and waits, obey this bound. They may introduce operand Paulis and alter reports. The supplied Pauli support is separately $\LS(p)$. We allow correlations across sources and rounds, including dependence on the compiled tables, with no independent access by the noise to the unknown logical state. The probability bounds use the original joint law.

\emph{Universality.}---Modulo a global phase, $T$ and $HTH$ rotate by $\pi/4$ about $Z$ and $X$. For their product, twice the cosine of the half-angle is $2\cos^2(\pi/8)=1+1/\sqrt{2}$. If the angle were a rational multiple of $\pi$, this number would be a root of unity plus its inverse and hence an algebraic integer. Its monic minimal polynomial $x^2-2x+1/2$ rules this out. Powers of the product therefore generate a dense circle of rotations. The axis has a nonzero $X$ component, so conjugation by $T$ produces a nonparallel axis.

The closure contains the flows of sums and brackets of the two infinitesimal rotations. Indeed, expand $e^{A/n}e^{B/n}$ and $e^{A/\sqrt{n}}e^{B/\sqrt{n}}e^{-A/\sqrt{n}}e^{-B/\sqrt{n}}$ through order $1/n$ and take $n$th powers. Rescaling gives the full flows, which generate all single-qubit rotations. CNOT conjugations extend one $X$ to any nonempty product of $X$ operators. Local rotations then give the flows generated by $i$ times each nonidentity Pauli string. These span the traceless skew-Hermitian matrices, giving density up to phase. The depth $\mathcal{D}$ counts the chosen discrete gate layers. Approximation of continuous gates has its own synthesis cost. A mixed layer on disjoint supports splits into a constant number of layers of the stated types.

% -------------------------------------------------------------------------
\subsection{A row memory and its classical decoders}
\label{app:D1}

Set $s=8L+1$, $b=4s$, $Q=2^s=2m^8$, and $\mathbb{F}=\mathbb{F}_Q$. Take the basis $e_1=1,\ldots,e_s$ of powers modulo the first monic irreducible binary polynomial of degree $s$ in coefficient order. Trial division through degree $\lfloor s/2\rfloor$ is polynomial in $m$. In a splitting field obtained by adjoining roots, the distinct roots of $X^Q-X$ form a field by Frobenius and inversion. The lengths of the squaring orbits divide $s$, and shorter orbits cover at most $\sum_{1\le j\le s/2}2^j<Q$ roots. The product of the linear factors from a full orbit has coefficients fixed by squaring. It is irreducible over the binary field because a binary polynomial vanishing at any one root vanishes on the whole orbit.

Write $\Tr(x)=\sum_{j=0}^{s-1}x^{2^j}$ and $\chi(x)=(-1)^{\Tr(x)}$. The trace is binary with $\Tr(1)=1$, so pairing $x\neq 0$ with $1/x$ proves nondegeneracy. Use the polynomial basis for shifts and the trace-dual basis obtained by matrix inversion for phases. On $n$ symbols,
\[
 X(x)|a\rangle=|a+x\rangle,\qquad Z(z)|a\rangle=\chi(z^t a)|a\rangle,\qquad \langle z_X|a\rangle=Q^{-n/2}\chi(z^t a).
\]
The commutation bit is $\Tr(x^t z'+z^t x')$. Testing all multiples in a field-linear space turns trace orthogonality into field orthogonality, denoted by $\perp$.

Use the first $m$ field elements in binary integer order from zero as $\beta_i$, and the next $K$ as $\alpha_j$. Set
\begin{equation}
\label{eq:D2}
\begin{gathered}
 \mathcal{R}_u = \{(f(\beta_i))_i : \deg f < u\}, \qquad C = \mathcal{R}_K \subset D_0 = \mathcal{R}_{2K}, \\
 \nu_i = \prod_{j\neq i} (\beta_i - \beta_j)^{-1}, \qquad
 H_{ji} = (\nu_i / v_i)\beta_i^j, \quad 0 \le j < m - u.
\end{gathered}
\end{equation}
For nonzero $v_i$, $H$ checks the generalized Reed--Solomon code $\operatorname{diag}(v)\mathcal{R}_u$. The check sum is the coefficient of $X^{m-1}$ in the interpolant of $X^j f$, hence zero. The Vandermonde matrix has full row rank. The root bound, attained by prescribing $u-1$ roots, gives distance $m-u+1$. In particular $C^\perp=\operatorname{diag}(\nu)\mathcal{R}_{m-K}$ has distance $K+1$ and check-matrix column multipliers equal to $1$ since $v_i=\nu_i$ in~\eqref{eq:D2}. Its zeroth check row has support on all $m$ positions. We use $0^0=1$.

Partition indices as $Z_0=[1,K]$, $I=[K+1,2K]$, and $J_+=[2K+1,m]$. Let $C_b$ evaluate the Lagrange basis on $Z_0$ and $G$ the last $K$ Lagrange polynomials on $Z_0\cup I$, each on all $\beta_i$. Thus $C_b[Z_0]=G[I]=I_K$, $G[Z_0]=0$, and $[C_b\ G]$ spans $D_0$. Encode by
\begin{equation}
\label{eq:D3}
 V|u\rangle = Q^{-K/2} \sum_{c\in C} |c + Gu\rangle, \qquad u \in \mathbb{F}^K.
\end{equation}
Disjoint cosets give a real isometry with commuting shift and phase checks (CSS checks) $X(C),Z(D_0^\perp)$. A commuting Pauli has $x\in D_0$ and $z\in C^\perp$, and acts by the $G$-coordinate of $x$ and phase label $G^t z$. A nontrivial action costs at least $K+1$ symbols. In $K$ active rows designate the first bit of each field label as a slot. Choose $k$ of these slots for the memory and freeze all remaining bits to zero. Bell resources and permutations of field symbols act on the full labels, so intermediate steps may move a free bit into a position frozen at the memory interface.

\emph{Binary CSS code by conditional expectations.}---Use binary checks $X(P_X),Z(P_Z)$ with $P_Z\subseteq P_X^\perp$ and ranks $u=\dim P_X=\lfloor(b-s)/2\rfloor$, $v=\dim P_Z=b-s-u$. Require both dual distances $\ge\eta b$, $\eta=1/32$. Choose $P_X$ uniformly, then $P_Z$ uniformly among the admissible spaces. Both marginals are uniform by invariance under $(P_X,P_Z)\mapsto(gP_X,g^{-t}P_Z)$ for invertible $g$. A fixed nonzero vector is orthogonal to a uniform rank-$j$ space with probability $(2^{b-j}-1)/(2^b-1)$ by counting. Each vector of weight $\le\eta b$ has Bernoulli-$\eta$ probability at least $2^{-b H_2(\eta)}$, where $H_2(t)=-t\log_2 t-(1-t)\log_2(1-t)$. Thus their count is at most $2^{b H_2(\eta)}$, and the expected number of nonzero violations is bounded by $2^{b H_2(\eta)}(2^{-u}+2^{-v})<1$ for large $L$ since $H_2(\eta)<3/8$.

Given $A\subseteq P_X$ of dimension $j$, the probabilities of membership in $P_X^\perp,P_Z^\perp$ for a nonzero test vector $z$ are
\begin{equation}
\label{eq:D4}
\begin{gathered}
 \mathbf{1}_{z\perp A}\frac{2^{b-u}-1}{2^{b-j}-1}, \qquad
 \theta_z + (1-\theta_z)\frac{2^{b-u-v}-1}{2^{b-u}-1}, \\
 \theta_z = \begin{cases}
   1 & z \in A, \\
   (2^{u-j}-1)/(2^{b-j}-1) & z \notin A.
 \end{cases}
\end{gathered}
\end{equation}
The first probability and $\theta_z=\Pr[z\in P_X\mid A]$ follow by uniformity in the quotient by $A$. The functional induced by $z$ on $P_X^\perp$ vanishes identically exactly when $z\in P_X$, giving the second probability. Enumerate extensions of $A$ by one dimension and choose one minimizing the conditional expectation. Each has equally many completions, so their average is the old expectation.

After fixing $P_X$, extend $A'\subseteq P_Z$ inside $P_X^\perp$ in the same way. The probability of $z\in P_Z^\perp$ is one if $z\in P_X$, zero if $z\not\perp A'$, and $(2^{b-u-v}-1)/(2^{b-u-\dim A'}-1)$ otherwise. The final count is an integer less than one, hence zero. The enumeration runs in polynomial time since $2^b=16m^{32}$ and the rational probabilities have polynomial bit length.

Use elimination to find a matrix $R$ whose columns span a complement of $P_X$ in $P_Z^\perp$. Encode
\[
 E_b|a\rangle = 2^{-u/2} \sum_{v'\in P_X} |v' + R[a]\rangle,
\]
where $[a]$ is the binary coordinate vector of $a$. Extend the columns of $R$ and a basis of $P_X$ to an invertible map on the input, $u$ plus states, and $v$ zeros. Implement it using additions and swaps. A computational record lies in $P_Z^\perp$ and gives the quotient label. By character summation an $X$ record $r$ lies in $P_X^\perp$ and gives the dual label $R^t r$.

Nearest-word search corrects fewer than $\eta b/2$ flips. Minimum-weight syndrome search over $4^b$ Paulis corrects the same number of Pauli errors, since two such candidates with the same syndrome differ by a commuting Pauli of weight below $\eta b$. Logical Paulis commute with all inner checks, so each nontrivial projected symbol costs $\eta b$ or more bits. Freezing adds checks while old stabilizers remain trivial. A logical $X$ fits on one row, so
\begin{equation}
\label{eq:D5}
 (K+1)\eta b \le d_{\mathrm{phys}} \le mb.
\end{equation}

\emph{Bell labels.}---Use $\mathcal{B}_{S,T'}=Q^{-n/2}\sum_x \chi({T'}^t x)\langle x|\langle x+S|$, also over bits [matching~\eqref{eq:bell-vec}]. On two real block encoders $E$ the binary two-index matrix is $2^{-b/2}E^t Z(T')X(S)E$. An anticommuting check gives zero by insertion on both legs. For $E_b$ a commuting pair of legal strings gives the logical Bell bra times $2^{(s-b)/2}$ up to phase. For $V$ legal labels are $S\in D_0$ and $T'\in C^\perp$ with the action above. Either measured-leg Pauli or a flipped report shifts the label up to phase.

\emph{Moment recovery.}---The first $h$ checks~\eqref{eq:D2} on a damaged word give moments $M_j=\sum_{i=1}^v c_i z_i^j$, $0\le j<h$, with locators $z_i=\beta_{j_i}$ at distinct sites $j_i$ and amplitudes $c_i=(\nu_{j_i}/v_{j_i})E_{j_i}$ for errors $E_{j_i}\neq 0$. For $v\le t$ and $2t\le h$, the Hankel matrix $(M_{j+l})_{j,l<t}=V_t\operatorname{diag}(c_i)V_t^t$, with $(V_t)_{ji}=z_i^j$, has rank $v$ by leading determinant $\prod_i c_i \prod_{i<j}(z_i-z_j)^2$ of order $v$. Rank zero means no errors. Solve $\sum_{l<v}d_l M_{j+l}=-M_{j+v}$ for $j<v$. By uniqueness $X^v+\sum_{l<v}d_l X^l=\prod_i(X-z_i)$. Test all locators including zero, invert the first $v$ Vandermonde equations, divide out the column multipliers, and verify all moments and the weight cap. Reject inconsistent data. This needs only syndrome data even with initial cancellations.

% -------------------------------------------------------------------------
\subsection{Turning rows into columns}
\label{app:D2}

Encode an $m\times m$ array by rows with $V$, using zero on $Z_0$, rows of $U\in\mathbb{F}^{K\times K}$ on $I$, and $Q^{-K/2}\sum_u|u\rangle$ on each $J_+$ row. Encode a second array by columns likewise with A halves of full-label Bell pairs on $I$, and B halves encoding output columns labeled by rows of $V'$. Bell-measure intersections bitwise through $E_b$. Suppress inner scalars. For array words $M,N$ and $\langle T',M\rangle=\sum_{ij} T'_{ij}M_{ij}$, expansion gives the Kraus matrix
\begin{equation}
\label{eq:D6}
\begin{gathered}
 \mathcal{K}_{V',U} = c_0
 \sum_{\substack{M\ \text{row legal}(U),\ N\ \text{column legal}(V') \\ N = M + S}}
 \chi(\langle T', M\rangle), \\
 c_0 = Q^{-m^2/2 - mK - K(m-2K) - K^2/2}.
\end{gathered}
\end{equation}
The exponents count Bell bras, $2m$ coset factors, the two sets of pluses, and logical Bell pairs. Arrays determine their plus labels uniquely.

Solve the shift constraint with $U,V'$ free. In the homogeneous system $M=N$ belongs to $D_0$ in both directions, so a left inverse of $[C_b\ G]$ on both axes gives the unique expansion
\[
 C_b A C_b^t + C_b B G^t + G H C_b^t + G U' G^t.
\]
Row labels $C_b B+GU'$ vanish on $Z_0$, forcing $B=0$, and column labels force $H=0$. Thus $C_b A C_b^t + G U' G^t$ allows arbitrary $A,U'$ with active labels $U',{U'}^t$. Omitting the pluses and fixing remaining labels to zero would confine each column of $GU'$ to $I$, forcing $U'=0$ by distance.

Inconsistency gives zero. Otherwise choose a solution $(M_0,N_0,U_0,V'_0)$. Summing over $A$ gives zero unless $C_b^t T' C_b=0$ by trace nondegeneracy. In that case
\begin{equation}
\label{eq:D7}
 \mathcal{K}_{V',U} = c_0 Q^{K^2} \mathbf{1}_{V'=V'_0+(U+U_0)^t}
 \chi\bigl(\langle T', M_0 + G(U+U_0)G^t\rangle\bigr).
\end{equation}
Hence the map transposes the array of logical labels and applies a computable Pauli, up to a scalar. This operator identity also holds with a reference. Interchanging orientations gives the inverse. Each array space has dimension $mK+K(m-K)$ and their intersection has dimension $2K^2$. Thus there are $Q^{4mK-4K^2}$ shifts and $Q^{m^2-K^2}$ phases, whose product times $|c_0 Q^{K^2}|^2$ is one.

For either ideal record $R$, $H R H^t=0$. For shifts use the check of $D_0$ since $S=M+N$. For phases use the check of $C^\perp$ spanning the rows of $C_b^t$. Write $H_{ji}=w_i\beta_i^j$ with $h=m-2K$ or $K$ rows. For $S'=H(R+E)H^t$ form
\begin{equation}
\label{eq:D8}
 M_l = \sum_{d=0}^l \binom{l}{d} \theta^d S'_{l-d,d}
 = \sum_{ij} w_i w_j E_{ij} (\beta_i + \theta\beta_j)^l, \qquad 0 \le l < h.
\end{equation}
Here $\mathbb{F}[\theta]/(\theta^2+\theta+1)=\mathbb{F}_{2^{2s}}$ since $3\nmid 2^s-1$ for odd $s$, excluding roots of order three. The extension basis separates every grid point. The binomial identity holds also for zero coefficients in characteristic two. Use Sec.~\ref{app:D1} over the extension, testing all $m^2$ locators and checking unweighted errors in $\mathbb{F}$. Fewer than $K/2$ arbitrarily correlated damaged symbols in the whole array suffice.

\emph{Routing.}---Extend each requested permutation to the $K^2$ slots, preserving the set of unused slots at its completion. Join source to destination rows by one edge per item to form a $K$-regular bipartite multigraph. Counting edges gives Hall's inequality $K|U|\le K|N(U)|$ for every set $U$ of source rows with neighbors $N(U)$~\cite{Hall1935}. An alternating path from an unmatched left vertex must reach a free right vertex; otherwise the reached left set would contain all partners of its neighbors plus the start, contradicting the inequality. Augment to a perfect matching and repeat after removal, coloring by matching. Route within rows to color columns, within columns to destination rows, then within rows to destination columns. The middle step uses~\eqref{eq:D7} twice. Since $K$ is even, permute any matching into consecutive pairs within rows, apply gates, and undo.

% -------------------------------------------------------------------------
\subsection{Row states and a simultaneous phase identity}
\label{app:D3}

Before binary encoding a row target has at most three blocks of $m$ symbols. Besides encoded zeros and uniform pluses we need, for row Clifford $U$,
\begin{equation}
\label{eq:D9}
 Q^{-K/2} \sum_{x\in\mathbb{F}^K} V|x\rangle_{\mathrm{A}} \otimes V U|x\rangle_{\mathrm{B}}.
\end{equation}
Here $U$ can be the identity for a turn, a permutation of labels, a matching of gates extended trivially on other bits, or a product of single-bit corrections. Linear coset encoders are Clifford by basis extension. Conjugate input generators and complete code checks by ordered elimination with signed Pauli multiplication. For $n$ independent commuting Hermitian Paulis on $n$ bits, $2^{-n}\prod_i(I\pm P_i)$ has trace one by expansion. Nondegenerate symplectic pairing gives commutation map of rank $n$, kernel the generator span, and Pauli right inverse by elimination. Each sector fixes a pure state and correction modulo stabilizers.

\emph{Secret code.}---Set $p_\alpha(X)=\prod_j(X-\alpha_j)$ and $C_T=\operatorname{diag}(p_\alpha(\beta_i))\mathcal{R}_K\subset D_0$. For secrets $y\in\mathbb{F}^K$ let $f_y$ be their degree-$<K$ interpolant at the $\alpha_j$, also denoting its evaluation word. The secret kernel on $D_0$ is exactly $C_T$ by divisibility. Hence
\[
 V_T|y\rangle = Q^{-K/2} \sum_{c\in C_T} |f_y + c\rangle
\]
has checks $X(C_T),Z(D_0^\perp)$. The code $C_T^\perp$ has distance $K+1$. Its evaluation multipliers are $\nu_i/p_\alpha(\beta_i)$, so its check-matrix column multipliers equal $p_\alpha(\beta_i)$ by~\eqref{eq:D2}. The binary subspace $\mathcal{U}$ of words with binary secrets has basis the unit secret interpolants and $e_t p_\alpha X^j$ for $1\le t\le s$, $0\le j<K$. Let $Y(f)$ count the secret ones.

For $L_i(X)=\nu_i\prod_{t\neq i}(X-\beta_t)$, put $\lambda_i=\sum_j L_i(\alpha_j)$. For binary secrets we have
\begin{equation}
\label{eq:D10}
\begin{aligned}
 A_i(a',b',c') &= \Tr\bigl[\lambda_i a'b'c'(a'+b'+c')\bigr], \\
 \sum_i A_i(f_i,g_i,h_i) &= \sum_j f(\alpha_j)g(\alpha_j)h(\alpha_j)
 \quad\text{in }\mathbb{F}_2, \qquad f,g,h \in \mathcal{U}.
\end{aligned}
\end{equation}
Squaring is binary linear, giving symmetric trilinearity. For the second line interpolate $fgh(f+g+h)$ of degree $\le 4(2K-1)=m-4$ and use binary secrets and $\Tr(1)=1$. Crucially $A_i(x,x,y)=A_i(x,y,y)=\Tr(\lambda_i x^2 y^2)$. Clear each nonzero distinct triple by adding the tensor cube of its parity, affecting no other distinct triple. Pair parities then clear both repeated patterns together, and singletons clear the diagonal. Thus $A_i=\sum_d \ell_{id}^{\otimes 3}$ with at most $s+\binom{s}{2}+\binom{s}{3}$ terms.

Put $F_i(x)=\sum_d \ell_{id}(x)$ over integers, $F(f)=\sum_i F_i(f_i)$, and $D_i|x\rangle=\omega^{F_i(x)}|x\rangle$. In binary basis coordinates $z_j$ of $\mathcal{U}$, a parity on a subset lifts modulo eight to
\[
 \sum z_j - 2\sum_{j<l} z_j z_l + 4\sum_{j<l<n} z_j z_l z_n
\]
on that subset by expanding $\prod(1-2z_j)$. Testing~\eqref{eq:D10} on basis triples $jjj,jjl,jln$ equates the contributing parity counts modulo two for $Y,F$. Thus modulo eight the linear coefficients of $Y-F$ are even, the quadratic ones divisible by four, and the cubic ones zero. Write the linear and quadratic coefficients as $2a_j$ and $4b_{jl}$ respectively. Extend the basis to all bits, invert the coordinate map, apply $S^{a_j}$ and $\mathrm{CZ}^{b_{jl}}$ on the indicated coordinates, and restore the original basis, where $S=\operatorname{diag}(1,i)$. The resulting fixed diagonal Clifford $W$ satisfies
\begin{equation}
\label{eq:D11}
 \biggl(\bigotimes_i D_i\biggr) W |f\rangle = \omega^{Y(f)} |f\rangle \qquad (f \in \mathcal{U}).
\end{equation}
Its Pauli action in binary labels is $(x,z)\mapsto(x,z+Mx)$ for a known matrix $M$ by the actions of $S,\mathrm{CZ}$, with the same inverse modulo signs.

Let $y_j(x)$ equal the selected first bit of $x_j$ embedded in the field, and zero off the mask. Use
\begin{equation}
\label{eq:D12}
 Q^{-K/2} \sum_x V|x\rangle_{\mathrm{A}} \otimes V|x\rangle_{\mathrm{B}}
 \otimes W V_T|y(x)\rangle_{\mathrm{aux}}.
\end{equation}
Linear copying and Clifford encoding prove this is a stabilizer target. Measure generators already conjugated with their signs by $W$, which is independent of the mask. The mask includes both signs of the requested phase. The later correction applies $S^\dagger$ at the negative sites, since $S^\dagger T=T^\dagger$.

% -------------------------------------------------------------------------
\subsection{A certified expander cat for a binary Pauli probe}
\label{app:D4}

Count faulty formal vertices, including gates, waits, preparations, measurements, and crossings. Section~\ref{app:D7} lays out formal time along a spatial coordinate. Permute $w$ lanes in $O(w)$ adjacent layers by precomputing alternating even and odd compare-exchanges on destinations~\cite{Habermann1972}. Threshold labels into zeros and ones, numbering each kind from the left with $n_1$ ones. Inverted one $i$ and zero $j$ cross by layer $2(j+n_1-i)$. Indeed intervening bits cross one of this pair first with smaller induction index $j+n_1-i$; once adjacent they swap within two layers. Sorting all thresholds sorts the labels.

Pad by identities to $w=3ms$. Take $d=64$ independent uniform permutations on $w$ vertices and join each vertex to each image, keeping multiplicities and counting loops twice in degree $d_g=2d$. With probability at least $1/2$ every set of size $u\le w/2$ has at least $du/16$ outgoing arrows. Otherwise choose $15du/16$ internal images. Sampling without replacement costs at most $(u/w)^{15du/16}$ for prescribed positions. By the entropy count and $\binom{w}{u}\le(ew/u)^u$ from the binomial expansion, the union costs at most
\[
 \sum_{1\le u\le w/2}\Bigl[e\,2^{d H_2(1/16)}(u/w)^{15d/16-1}\Bigr]^u < 1/2.
\]

Forget directions, counting each edge once in sums, and normalize adjacency $A$ by $d_g$. For nonnegative $z$ supported on at most half the vertices, integrate the resulting cut bound with $\kappa=1/32$ over $\{i:z_i^2>t\}$. Then $\sum_{ij\in E}|z_i^2-z_j^2|\ge\kappa d_g\|z\|^2$. Cauchy--Schwarz with $\sum_{ij\in E}(z_i+z_j)^2\le 2d_g\|z\|^2$ bounds the energy $d_g^{-1}\sum_{ij\in E}(z_i-z_j)^2$ below by $\gamma_0\|z\|^2$, with $\gamma_0=\kappa^2/2$. Apply this to positive and negative parts after median subtraction. Their energies sum to at most the original and squared norms to at least the variance sum. Thus
\begin{equation}
\label{eq:D13}
 I - A \succeq \gamma_0 (I - \mathbf{1}\mathbf{1}^t/w).
\end{equation}
Certify the difference by rational symmetric elimination. Reject negative diagonals, require zero rows at zero pivots by two-coordinate tests, and take Schur complements at positive pivots by completing squares. Entries are ratios of minors of polynomial bit length by determinant expansion. Indicators give at least $\gamma_0 d_g |U|/2$ crossing edges for $|U|\le w/2$, hence connectivity.

For a Hermitian Pauli $P=\prod_i P_i$ with sign in one factor, prepare $w$ plus controls. Measure each nonloop $ZZ$ by CNOTs from both ends into a fresh zero meter read in $Z$. Greedy coloring takes at most $2d_g$ colors by edge conflicts. For each color route triples together, apply both CNOTs to the central meter, and undo routing. Control $P_i$ once onto data bit $i$, then measure controls in $X$. Basis change from CZ and a control $Z$ for minus signs suffice. Width and length are $O(w)$ including waits. Ideal differences leave strings $v,v+\mathbf{1}$. For control record $r$ summing them gives
\begin{equation}
\label{eq:D14}
 2^{-w} (-1)^{r\cdot v} P^v \bigl(I + (-1)^{\oplus_i r_i} P\bigr), \qquad P^v = \prod_i P_i^{v_i}.
\end{equation}
Complementing $v$ changes the frame by $P$, scalar after projection.

With $f_{\mathrm{probe}}$ faulty vertices, reports $y_{ij}$ differ from final control differences on at most $c_1 f_{\mathrm{probe}}$ edges. Push Paulis forward even during projection. Control shifts affect only incident edges, meter shifts one meter, and meter phases feed back only phases. Swaps exchange labels. Parity may flip, but each control touches one data bit. Prior data Paulis persist on their support, feeding back only control phases.

\emph{Integer spectral rounding.}---Sign edges by $(-1)^{y_{ij}}$, loops positively, giving $A_y$. For unit $z$ put $E_y(z)=z^t(I-A_y)z=d_g^{-1}\sum_{ij\in E}(z_i-(-1)^{y_{ij}}z_j)^2$. True signs over $\sqrt{w}$ give energy at most $4c_1 f_{\mathrm{probe}}/(d_g w)$. Verify consistency by spanning tree, solving exactly if possible. Otherwise $B=(I+A_y)/2$ has spectrum in $[0,1]$ by $2|z_i z_j|\le z_i^2+z_j^2$, with maximum $\lambda\ge 1/2$ by trace. Some coordinate vector projects onto the top space with norm at least $w^{-1/2}$. After $n=\lceil 64w^3\rceil$ powers, relative norm below $\lambda-1/(8w^2)$ is at most $\sqrt{w}e^{-n/(8w^2)}$, giving Rayleigh loss at most $1/(2w^2)$ and energy excess at most $w^{-2}$. Maximize $z^t(2d_g B)z/(z^t z)$ over nonzero columns of $(2d_g B)^n$ by cross multiplication with $O(n\log_2(2d_g)+\log_2 w)$-bit integers, requiring no eigengap.

For the normalized winning column $z$, unsigned energy of $|z|$ is at most $E_y(z)$. By~\eqref{eq:D13} and $1-t\le 1-t^2$ for its overlap $t$ with $\mathbf{1}/\sqrt{w}$, $\||z|-\mathbf{1}/\sqrt{w}\|^2\le 2E_y(z)/\gamma_0$. Only $O(f_{\mathrm{probe}}+1/w)$ sites lie below magnitude $1/(2\sqrt{w})$. Elsewhere each edge disagreeing with rounded signs costs at least $1/(d_g w)$. Including edges at small sites gives $O(f_{\mathrm{probe}})$ disagreements, using the exact test when $f_{\mathrm{probe}}=0$. Break zero ties deterministically. The cut between rounded word $\hat{v}$ and $v$ therefore has $O(f_{\mathrm{probe}})$ edges, so expansion bounds their Hamming difference modulo complement by $O(f_{\mathrm{probe}})$. Track $P^{\hat{v}}$ and adjust later signs for anticommutation. By~\eqref{eq:D14} only an unknown increment of weight $O(f_{\mathrm{probe}})$ and possibly one wrong report remain.

% -------------------------------------------------------------------------
\subsection{Learning a drifting sector by sparse inversion}
\label{app:D5}

Probe a complete independent basis once on zeros, ignoring eigenvalue reports and tracking frames. Pushing Paulis to the end changes projector signs. Commuting projections still fix a pure unknown sector on nonzero branches. Pack its eigenvalue bits relative to target as field symbols $v$. For each block of type $C'=C,C_T$, take the $m-2K$ shift moments checking $D_0$ by $Z$'s and $K$ phase moments checking ${C'}^\perp$ by $X$'s. Dual basis trace tests extract each component in $s$ binary checks. Conjugate auxiliary checks by $W$ including signs. Pack remaining logical generators last, giving $m$ components per block. Write $\sigma(e)$ for binary-linear Pauli syndrome modulo phase. Each field-linear functional of $v$ takes $s$ binary probes of signed generator products.

For $r_l=2^l$, $0\le l<L$, retain the first $\min(r_l,m-2K)$ shift and $\min(r_l,K)$ phase moments per block in $P_l v$. Put $r_L=m$ and $P_L=1$. These nested lists have lengths $h_l\le 6r_l$. With $\delta=1/64$, $P_{l-1}\sigma$ for $l\ge 1$ identifies any Pauli on at most $2\delta r_l$ symbols. Each type has at least $\min(2^{l-1},K)\ge 4\delta r_l$ moments. Apply Sec.~\ref{app:D1} blockwise. An auxiliary Pauli $(x,z)$ pulls back through $W$ to $(x,z+Mx)$. First recover the sparse shift $x$. Compute the moments of the possibly dense $Mx$ from $x$ and subtract them from the measured phase moments. These are now the moments of the sparse $z$. This procedure needs no physical application of $W^{-1}$. Verify the entire projection and the total weight cap across blocks, counting the union of the two supports in each block. Reject on failure.

\emph{Sampling.}---In each of $m$ slots visit levels $0,\ldots,L$ in order with $b_*=\lceil 4096(L+1)^a\rceil$ field probes per level. Probe $p_{P_l v}(\xi)$ where $p_y(X)=\sum_{d<h_l} y_d X^d$. In each aligned dyadic interval of $r_l$ slots use a uniform ordered list of $N_l=r_l b_*$ distinct field points for that level, independently across intervals and levels. Share tables across rows. In field-probe order $\tau$, after known frames,
\begin{equation}
\label{eq:D15}
\begin{gathered}
 v(\tau) = v_0 + \sigma\biggl(\sum_{\tau'<\tau} e_{\tau'}\biggr), \\
 g = \sum_\tau \wt_{\mathrm{sym}}(e_\tau) + \#\{\text{corrupted reports}\} \le C_2 f_{\mathrm{row}}.
\end{gathered}
\end{equation}
Here $f_{\mathrm{row}}$ counts faulty formal vertices in that row's preparation, and $\wt_{\mathrm{sym}}$ counts symbols with a nonzero shift or phase component. Charge changes within a probe to its end and allow an arbitrary report there. Associate waits and final changes with adjacent probes. Other reports equal $p_{P_l v(\tau)}(\xi)$. Each damaged binary probe belongs to one field probe, with increments bounded by Sec.~\ref{app:D4}. The initial sweep's faults enter $v_0$. Interval cost sums charges in its slots.

\emph{Alignment.}---Set $\rho=1/[2(L+1)]$, $J_l=\lceil\rho N_l\rceil$, and $\delta_l=\delta(1-l/[2(L+1)])$. For each slot (anchor) store at level zero the degree-$<h_0$ fit to all its samples or missing on inconsistency. At higher levels use only completed lower entries $a_j$ within the interval. Skip missing anchors $i$. For available $j$ invert $P_{l-1}\sigma(e_{ij})=a_i+a_j$ within weight $t$, omitting failures. Add $p_{P_l\sigma(e_{ij})}(\xi)$ to each retained level-$l$ report in slot $j$. List degree-$<h_l$ fits with at least $J_l$ agreements using the original threshold despite omissions. Store the unique coefficient vector restricting to $a_i$ or missing otherwise. Use $t=\lfloor\delta r_l\rfloor$ below the top. At the top try $t=0,1,\ldots,\lfloor\delta m\rfloor$ until any entry exists. Apply the syndrome right inverse to the first such anchor's estimate as frame. Use fixed defaults on failure. The decoder never needs $g$.

\emph{List computation.}---Write $J=J_l$, $N=N_l$, and $h=h_l$. Find by homogeneous elimination a nonzero $Q_0(X,Y)$ vanishing at retained pairs with degrees at most $\lfloor J/3\rfloor$ and $\lfloor J/(3h)\rfloor$, respectively. The coefficient count exceeds $J^2/(9h)$. Even for $h\le 8r_l$, as needed in Sec.~\ref{app:D9}, we have $J^2/(9hN)\ge 4096(L+1)^{a-2}/288>1$. For any passing polynomial $\varphi$, the degree of $Q_0(X,\varphi(X))$ is at most $J/3+(h-1)J/(3h)<J$. The $J$ distinct roots therefore imply $Q_0(X,\varphi(X))=0$ identically.

At each node divide out the largest power of $X$ from its polynomial $Q'$. For each field root $u$ of $Q'(0,Y)$ append $u$ and recurse on $Q'(X,u+XY)$, nonzero by invertibility over $\mathbb{F}(X)$. After $h$ coefficients test identity, agreements, and restriction. Truncation preserves all true roots. For multiplicity $b'$ the substituted $X^{b'}Y^{b'}$ coefficient comes only from the old $X^0$ part and is nonzero. Minimum $X$-degree is at most $b'$ and its coefficient has $Y$-degree at most that minimum. After division child degrees at $X=0$ sum to at most the parent's. Even constant children cost one visit per distinct root. Hence each depth has at most $\max(1,\deg_Y Q_0)$ nodes and total $X$-degree growth along a path is at most $h\deg_Y Q_0$. Trying all $2m^8$ elements is polynomial even for repeated or inseparable roots.

\emph{Simultaneous guarantee.}---For an anchor $i$ and a retained position $\tau$ in slot $j$ let $y_{j,\tau}=P_l v(\tau)+P_l\sigma(e_{ij})$. Call a level-$l$ interval defective, for $l\ge 1$, if some allowed target, history of interval cost at most $\delta r_l$, anchor, weight cap, and candidate $y\in\mathbb{F}^{h_l}$ give at least $t'=\lceil J_l/2\rceil$ retained positions with
\begin{equation}
\label{eq:D16}
 y_{j,\tau} \neq y, \qquad p_{y_{j,\tau}}(\xi) = p_y(\xi).
\end{equation}
The comparison uses the true evaluations even at corrupted positions. At the top we include \emph{every} allowed cap $t=0,\ldots,\lfloor\delta m\rfloor$, including those that early stopping would skip. Below the top we use the prescribed cap. This defines the tests without consulting the points being tested.

Fix the lower tables and one test case. Specify the starting projection, the times and values of all increments, and the positions and values of all corrupted reports in the interval. Lower intervals are nested in this interval and use restrictions of its projection. Thus one can compute the lower entries, omissions, and alignments before exposing any of the current interval's level-$l$ points. Probes at higher levels affect this test only through the specified increments. For unequal vectors the probability of coincidence, even after exposing earlier points of this list, is at most $h_l/(Q-N_l)\le m^{-5}$ by root counting. Summing over choices of positions and using $t'\ge 1024 r_l(L+1)^{a-1}$ gives a bound for one test of
\begin{equation}
\label{eq:D17}
 \binom{N_l}{t'} m^{-5t'} \le \bigl(O(L) m^{-5}\bigr)^{t'} = \exp\bigl[-\Omega(r_l L^a)\bigr].
\end{equation}

\emph{Size of a test case.}---The starting projection and the candidate have $O(r_l)$ field entries each. Split a multisymbol increment into simultaneous single-symbol increments. Each unit of cost uses $O(L)$ bits for a time stamp and either a symbol address with two field labels or a corrupted report value. There are at most $\lfloor\delta r_l\rfloor$ units. The interval, anchor, and cap take $O(L)$ bits. Below the top the check types are fixed. At the top, permutations, matchings, masks, and single-bit corrections with a fixed generator completion take $O(mL)$ bits. The Clifford groups on one and two qubits are finite modulo phase since the Pauli generator images determine each gate up to a scalar. Thus a test description uses $O(r_l L)$ bits and there are at most $\exp[O(r_l L)]$ cases per interval. The count includes abstract histories obeying the cost bound even if no physical trajectory realizes them.

The full point table has $m(L+1)b_*=\Theta(mL^{a+1})$ field entries. Given that table, verifying \emph{one} case takes $\poly(m)$ time, including reconstructing lower entries, sparse inversion, list computation, and scanning the relevant points. At scale $M_{\mathrm{RS}}=2^u$ with exponent two in Sec.~\ref{app:D9} these three bounds become $O(r_l u)$ bits per case, $\Theta(M_{\mathrm{RS}} u^3)$ field entries per table, and $\poly(M_{\mathrm{RS}})$ time per case. The table is held fixed during enumeration.

Combining the case count with~\eqref{eq:D17} bounds the defect probability by $\exp(-c_0 r_l L^a)$ for any lower tables. Intervals at the same level use independent fresh lists. Exposing levels upwards and taking successive expectations multiplies the bounds for any prescribed disjoint collection. Maximal defective intervals are disjoint among fewer than $2m$ dyadic intervals. Thus
\begin{equation}
\label{eq:D18}
 \Pr\Biggl[\biggl|\bigcup_{I\ \text{defective}} I\biggr| > m/4\Biggr]
 \le 2^{2m} \exp(-c_0 m L^a / 4) = \exp\bigl[-\Omega(m L^a)\bigr].
\end{equation}
The union over histories makes this property simultaneous even for faults chosen with knowledge of the table.

\emph{Progressive cap.}---When the union in~\eqref{eq:D18} has length at most $m/4$, add $\delta$ once to each slot in that union for the sole purpose of proving that useful anchors exist. An interval is light if its augmented cost is at most $\delta_l r_l$. A defective interval has level $l\ge 1$ and augmented cost at least $\delta r_l>\delta_l r_l$, so it cannot be light. For $g\le\delta m/8$ the top is light by $3\delta m/8<\delta_L m$. In a light interval an anchor is good if all descendants containing it through its singleton are light. Maximal nonlight proper subintervals are disjoint with total length at most $\delta_l r_l/\delta_{l-1}$, leaving at least $\rho r_l$ good anchors since $1-\delta_l/\delta_{l-1}\ge\rho$. Good singletons have zero actual cost by integrality.

Good anchors store true clean-slot projections by induction, initially by interpolation. For good $i,j$ lower entries are correct, and the actual change weighs at most $\delta r_l$, at most $g$ at the top. Inversion finds it at the prescribed cap, taking $t=g$ at the top. Good slots supply at least $J_l$ agreements. For \emph{any} passing fit, at most $\delta r_l<J_l/2$ reports are corrupt and~\eqref{eq:D16} excludes $\lceil J_l/2\rceil$ false coincidences. Some sample has the entire aligned vector equal to the candidate. At good $i$ the change to this sample plus $e_{ij}$ weighs at most $2\delta r_l$ and has zero lower projection by restriction. Injectivity forces zero, proving uniqueness even for a bad witnessing slot.

It follows that the first successful top cap satisfies $t\le g$. Even for a bad winning anchor, the witness at time $\tau$ has $P_L=1$, so the difference between the estimate and the final syndrome is represented by $e_{ij}+\sum_{\tau'\ge\tau}e_{\tau'}$. Applying the syndrome right inverse as a frame thus leaves a Pauli representative on the target of weight
\begin{equation}
\label{eq:D19}
 \wt_{\mathrm{sym}}(e_{\mathrm{out}}) \le g + t \le 2g \le 2 C_2 f_{\mathrm{row}}.
\end{equation}
Indeed equal full syndromes differ only by a stabilizer modulo phase. Artificial charges disappear. A fixed maximum cap would give only $g+\delta m$, too large to sum over rows.

\emph{Compilation at the main scale.}---With $m$ anchors per level and $O(m)$ top caps, decoding takes polynomial time in $m$. Draw the main point table once and use $\lceil c m L^4\rceil$ independent trials for the expander, certifying~\eqref{eq:D13} and taking the first passing graph. Here and in Sec.~\ref{app:D9}, $c>0$ is a fixed trial constant. The probability that every graph fails is at most $2^{-\lceil c m L^4\rceil}$ under exact sampling.

For both permutations and point lists, swap each successive entry with a uniformly selected remaining entry. Generate each index by rejection from the next power of two, with at most $\lceil 10 m L^4\rceil$ attempts. Couple to the exact sampler using the same random bits up to exhaustion. Each draw exhausts its budget with probability at most $2^{-\lceil 10 m L^4\rceil}$. There are polynomially many draws. This estimate and~\eqref{eq:D18} give total main compilation risk $\exp[-\Omega(m L^a)]$.

The main table's defective-union bound is an event used in the analysis. The randomized compiler need not test it online. Finite enumeration of tables and test cases can certify a choice of polynomial-size deterministic advice, with no polynomial bound asserted for that search.

% -------------------------------------------------------------------------
\subsection{Coherent contraction of all phase resources}
\label{app:D6}

Copy each $\ell_{id}$ of auxiliary symbol $i$ coherently into a zero by CNOTs, then encode the original symbols of all blocks by $E_b$. For each copy use the Reed--Muller isometry
\[
 E_1|u\rangle = 2^{-2} \sum_{v\in C_1} |v + u\mathbf{1}\rangle,
\]
where $C_1$ is the row space of the matrix of fifteen distinct nonzero four-bit columns. The CSS pair $C_1\subset C_1+\langle\mathbf{1}\rangle$ encodes one bit. Nonzero words weigh eight, and complements weigh seven or fifteen. Dual distance is three by distinct nonzero columns and a triple $a,b,a+b$ giving an odd logical phase word. Thus this is $[[15,1,3]]$. Weights imply $T^{\otimes 15}E_1=E_1 T^\dagger$ and the inverse identity. Set $E_0=I$ and $E_l=E_{l-1}^{\otimes 15}E_1$. By induction,
\begin{equation}
\label{eq:D20}
 \ell_* = \lceil\log_2 L\rceil, \qquad \tau = (-1)^{\ell_*}, \qquad
 \mathcal{T} = (T^\tau)^{\otimes 15^{\ell_*}}, \qquad \mathcal{T} E_{\ell_*} = E_{\ell_*} T.
\end{equation}
Remove known leaf frames physically before this parallel phase step, charging faults there to leaves. Read leaves and auxiliary inner blocks in $X$.

Character summation gives $\langle r_X|E_1|u\rangle = 2^{2-15/2}\mathbf{1}_{r\in C_1^\perp}(-1)^{u r\cdot\mathbf{1}}$. Decode to a nearest dual word and take parity recursively. Mark affected leaves $S$ bad and parents bad for at least two bad children. At a good node all nonzero ideal contractions agreeing outside $S$ have the decoded logical $X$ label. Child labels form a legal word, good children give true entries inductively, and distance three corrects one discrepancy.

For perturbations $A_S,B_S$ before and after the phase, including readout flips in $B_S$, expand $B_S\mathcal{T}A_S\mathcal{T}^\dagger=\sum_P c_P P$. At fixed observed $r$,
\begin{equation}
\label{eq:D21}
 \langle r_X | B_S \mathcal{T} A_S E_{\ell_*}
 = \sum_{\supp(P)\subseteq S} c_P \langle r_X | P E_{\ell_*} T.
\end{equation}
In particular $T^\tau X T^{-\tau}=(X+\tau Y)/\sqrt{2}$ and $T^\tau Y T^{-\tau}=(Y-\tau X)/\sqrt{2}$. Each Pauli flips bra bits up to phase. All surviving terms at a good root multiply the same $\langle u_X|T$. Add amplitudes before probabilities, allowing cancellation to zero. Joint tensor expansion works across roots without Pauli randomization.

Each good copy contributes $(-1)^{u\ell_{id}(f_i)}\omega^{\ell_{id}(f_i)}$ up to scalar. Add the trace label of $\sum_d u_{id}\ell_{id}$ to the inner $X$ label for effective bra $\langle r_{i,X}|D_i$. Charge a symbol for deviations in~\eqref{eq:D19} after $W$, copying or encoding faults, any bad root, or at least $\eta b/2$ marked inner bits. One shift before copying may spoil all its roots. A and B Paulis commute with these contractions.

At a bad symbol expand any functional as $\phi_i=\sum_{t\in\mathbb{F}} c_{it}\langle t_X|D_i$, a basis since $D_i$ is invertible. Use the tensor basis for joint functionals. Give failed decodes arbitrary provisional labels. Each term differs only at bad symbols. By~\eqref{eq:D11} and summing the character over $C_T$,
\begin{equation}
\label{eq:D22}
 \langle r_X | \biggl(\bigotimes_i D_i\biggr) W V_T |y\rangle
 = Q^{(K-m)/2} \mathbf{1}_{r\in C_T^\perp}\, \omega^{\sum_j y_j} \chi(r^t f_y).
\end{equation}
With fewer than $K/2$ bad symbols, distance $K+1$ permits at most one legal $r$ within that radius of the provisional record. A nonzero branch guarantees existence, and Sec.~\ref{app:D1} finds it. Surviving terms agree on the secrets. Linearity of $x\mapsto f_{y(x)}$ makes the character a known B logical $Z$. Removing it gives~\eqref{eq:D9} with the positive phase layer, up to scalar and A and B Paulis. This holds jointly for all $K$ rows with a reference, using $O(KmL^3)$ roots, $O(KmL^{3+\log_2 15})$ leaves, and at most $3Kmb$ other port bits.

% -------------------------------------------------------------------------
\subsection{The planar compiler and the two levels of refresh}
\label{app:D7}

\emph{Spatial contraction.}---Draw lanes and steps on a square grid. Use ket $2^{-j/2}\sum_x|x\rangle U|x\rangle$ for each $j$-wire Clifford $U$, $j\le 2$, preparation kets, and conjugate readout kets. Contracting with zero or plus gives a computational or $X$ bra indexed by $S$ or $T'$ respectively up to scalar. Lines and bends are Bell pairs, and crossings are two pairs on distinct qubits. Use one leg per occupied face and a Bell terminal per open end. By Sec.~\ref{app:D1} and~\eqref{eq:bell-vec}, teleportation gives $X(S)Z(T')$ up to scalar. Propagate known Paulis through gates, adjusting signs. A wrong report equals an unknown Pauli on either leg. Leg errors move to outputs by Clifford conjugation. These identities allow Bell measurements before classical processing. Protect all long wires including exits and crossings.

\emph{Replacement.}---The Steane code uses the row space $S_7$ of the matrix of seven distinct nonzero three-bit columns for both checks. Nonzero words weigh four with even intersections, so $S_7\subset S_7^\perp$. Encode by uniform cosets $S_7+u\mathbf{1}$. As in Sec.~\ref{app:D6} distance is three with minimum logical $X,Z$ triples. Four concatenations give a real $[[2401,1,81]]$ encoder $E$. Projecting commuting labels requires three nontrivial children per nontrivial parent, attained by products of minimum representatives. Set $n_0=2401$. Each ordinary square prepares the vertex ket with $E$ on each leg. A terminal prepares $(E\otimes I)(|00\rangle+|11\rangle)/\sqrt{2}$.

Initialize the $n\le 4n_0$ output bits in zeros and probe a complete signed basis five times. Each generator uses~\eqref{eq:D14} with fresh pluses and five full path-edge $ZZ$ sweeps with fresh meters. Take a mode of the five whole edge strings with lexicographic ties and solve path differences modulo complement. Adjust later signs by this frame. Use a syndrome right inverse on a mode of the five whole adjusted basis strings.

\emph{Single-fault lemma.}---A bad child vertex may have Paulis on all its legs. Moving the input Paulis through its Clifford gives errors on at most two outgoing wires, with a possible wrong report at a measurement. Swaps only exchange labels. Assign each boundary fault to a neighboring sweep. At most one path sweep is then damaged. Even a damaged first sweep fixes a difference sector, as seen by pushing the errors to its end. The clean strings have at most two values, one before the fault and one after it. Among four clean occurrences some value appears twice, whereas a value that never occurs cleanly appears at most once. Every mode therefore has a clean witness.

From that witness to the controlled factors at most two control bits change modulo complement, since meters feed back only phases. Faults during the controlled factors or readout move to outputs with possibly wrong parity. Thus~\eqref{eq:D14} leaves at most two data errors from a frame mismatch and two direct errors. Prior data errors cannot spread.

At the basis level again at most one sweep is hit. The first sweep projects fully up to an end Pauli, leaving at most two clean values of the adjusted whole string across the fault. Its mode again occurs cleanly. A prior occurrence misses only the bounded increment and a later one includes it. Final wiring can affect two wires. Thus $b_0=8$ bounds the residual weight since corrections of a sector differ by stabilizers. Even with many faults complete projection leaves some Pauli translate on nonzero branches.

\emph{Coordinates.}---Use $B=B_{\mathrm{tile}}=2^{27}$ with coordinates $0,\ldots,B-1$ and $y$ increasing downwards. Each occupied face has global tangential offsets $\zeta_i=16+4i$ for $0\le i<n_0$. The $3n$ tracks of the central template, in order, are $(d_i,c_i,m_i)$ for $1\le i\le n$, for data, controls, and meters. Exactly $n-1$ path meters are active. Meter $m_i$ measures the edge $(i,i+1)$ for $1\le i<n$, and $m_n$ stays idle. In six parallel layers prepare the active meters, apply $c_i\to m_i$, swap $d_{i+1}$ with $c_{i+1}$, apply the displaced $c_{i+1}\to m_i$, undo the swaps, and read the meters. In the fourth layer the state of $c_{i+1}$ is immediately to the right of $m_i$. All pairs within each layer are disjoint neighbors. Five sweeps, control preparation, parallel controlled factors, and control readout fit in 40 layers per generator.

Use pitch eight. Relative to a two-wire vertex at the step center, take the left upper lane down at $x=-4$ to height zero and then east to the vertex. Take the right lane down at $x=4$ to height $-2$, then west to $x=0$ and down. Exit south to height $2$ then west to the left lane, and east to the right lane then down. Fill paths with unit tensors. The routes near the vertex fit in $[-4,4]\times[-2,2]$, with disjoint lane pairs separated by at least $16$ between centers. For $n\le 9604$, the width is $8(3n+2)\le 230512$ and the height is $8(5n\cdot 40+2)\le 15366416<B/8$. Center the template horizontally with its bottom at $y=B/2$, using data columns $B/2+24i-12(n-1)$ for $0\le i<n$ in left-to-right order.

Extend outputs down separate columns to horizontal tracks at $y=B/2+jB/16+16+4i$ for north, west, east, south, and open outputs respectively ($j=0,\ldots,4$, with $i=0$ for the unique open output). North and south go to $x=\zeta_i$ then vertically outward, disjoint on shared columns by track order. West and east go to $x=B/8+4i$ and $x=7B/8+4i$ respectively, ascend to $y=\zeta_i$, then turn outward on disjoint ranges. Take the open track to $x=0$ or $B-1$, then down to its unique north-fed corner terminal child. The separate column bands and track heights leave only transverse intersections away from bends. Install crossing tensors there.

After $h$ replacements the tangential addresses in bottom cells are $\sum_{j=1}^h\zeta_{i_j}B^{h-j}$ and the normal addresses are $0$ or $B^h-1$. Use the same global tangential direction on opposite faces and repeat the chosen open corner at every digit. Bottom cells have physical side $b_{\mathrm{cell}}=32$, face offset $16$, and bare outputs at literal corners. Opposing contacts therefore meet across one physical edge. Prepare each tensor of at most four qubits inside its cell. Swaps on a spanning path realize any permutation in constant time. Bell-measure facing ports in a constant number of colors.

A station uses adjacent north-fed tiles of side $S_h=b_{\mathrm{cell}}B^h$ with left tile origin $(x_{\mathrm{L}},y_{\mathrm{T}})$. Its three sites are
\begin{equation}
\label{eq:D23}
 A = (x_{\mathrm{L}} + S_h - 1,\, y_{\mathrm{T}} + S_h - 1), \qquad
 B_{\mathrm{out}} = A + (1,0), \qquad
 \mathrm{data} = A + (0,1).
\end{equation}
Reserve the strip below. Measure the data with $A$, reset $A$, and swap $B_{\mathrm{out}}$ through $A$ back to the data site in two swaps. A virtual input instead meets $A$ from the right, at a station with no $B_{\mathrm{out}}$ output to return. Leave constant spacer tiles between stations. Phase terminals are read in place. All bare wires stay in a constant physical neighborhood.

\emph{Boundary decoding.}---Subtract both child frames from transverse Bell labels. The encoded contraction is proportional to $E^t P E$ for label $P$, so after unknown leg Paulis the true label commutes with the checks on a nonzero branch. With at most one bad child per endpoint it differs from the adjusted record on at most $2b_0$ pairs. Two commuting candidates differ on at most $4b_0=32<81$ pairs and induce identical logical labels. Use finite minimum-distance search with fixed defaults.

Mark ordinary parents bad for at least two bad children, and terminals for any bad child including the open one. Good terminals have no bare error. Assign each incorrect Bell label difference once to a bad endpoint, which exists by the distance test. Transpose terminal differences onto the open wire. Ordinary vertices accept errors on all legs. At the bottom mark both cells at faulty shared operations and move preparation faults to tensor legs. Induct with external legs open until both parents are processed. This yields local leg Paulis at bad ordinary vertices and end Paulis at bad terminals, retaining branch scalars. Assignment is only for analysis.

\emph{Fault trees.}---Mark potential cells even if unused. Each cell has at most $a_1$ possible faulty slots and each slot affects at most $b_1$ cells, for fixed constants. For $v$ specified marks there are at most $a_1^v$ witness assignments, each using at least $v/b_1$ distinct slots. Thus the cell marks are $\LS(x)$ with $x=a_1 q^{1/b_1}$. Put $J=B_{\mathrm{tile}}^2$ and $F=\binom{J}{2}$. Distinct tiles at a given level have disjoint descendant cell sets. Expanding each ordinary failure into a pair of bad children bounds the joint rates of bad ordinary tiles by the sequence
\begin{equation}
\label{eq:D24}
 \pi_0 = x, \qquad \pi_{j+1} = F \pi_j^2, \qquad \pi_h = F^{-1} (Fx)^{2^h}.
\end{equation}
Indeed, a prescribed collection of $v$ failures allows at most $F^v$ choices of the first pairs and each choice requires $2v$ distinct bad children. This argument uses the joint support bound at the leaves and allows shared faulty operations. A terminal failure has a witness either at the bottom of its unique open chain or in an ordinary sibling subtree along that chain. Expanding one witness per specified terminal gives joint rate at most $x+J\sum_{j<h}\pi_j\le(1+2J)x$ when $Fx\le 1/2$.

Use $h=\lceil\log_2 L\rceil$. As shown below, at most $m^{c_5}$ ordinary vertices are possible in one refresh for a fixed integer $c_5$. Their bad count $f$ satisfies
\begin{equation}
\label{eq:D25}
 \Pr[f \ge u] \le \binom{m^{c_5}}{u} \pi_h^u \le q^{c_6 L u} \qquad (u \ge 1).
\end{equation}
For instance, take the fixed threshold $q_{\mathrm{th}}$ small enough that $F a_1 q_{\mathrm{th}}^{1/(2b_1)}\le 1$ and $2^{c_5} q_{\mathrm{th}}^{1/(4b_1)}\le 1$. Then for all $q\le q_{\mathrm{th}}$, $\pi_h\le q^{2^h/(2b_1)}$, and $2^h\ge L$ allows $c_6=1/(4b_1)$.

\emph{Folding and local phase bays.}---Each of $O(m)$ resource rows including virtual rows uses $O(ms)$ initial probes and $m(L+1)b_* s=O(mL^{a+2})$ subsequent binary probes. Measure the transverse width $W_0$ in grid columns, including the routing pitch of eight and the margins on both sides. By Sec.~\ref{app:D4} the padded strip has width and length
\begin{equation}
\label{eq:D26}
 W_0 = O(mL), \qquad H_0 = O(m^2 L^{a+3}).
\end{equation}
Process $O(m)$ symbols successively in formal space. Keep $O(mL)$ tracks for untouched symbols and encoded A, B, and virtual outputs. Reserve a bay of $O(L+L^3 15^{\ell_*})=O(L^7)=o(mL)$ lanes. Permute each symbol there in length $O(W_0)$ padding empty lanes. Copies and encoders form an invertible map with pluses and zeros. Elimination on $n'$ lines takes $O({n'}^2)$ additions and swaps costing $O(n')$ each, hence length $O(L^{21})$. Return continuing outputs and end auxiliary bits and leaves on separate spaced bay terminals. Carry other wires alongside by protected identities with clearance before the next bay. Bays coexist, adding $O(m(W_0+L^{21}))$ length within~\eqref{eq:D26}. Only swaps connect symbols, so a fault charges at most two even before copying. On a table meeting the defective-union bound, if $C_2 f\le\delta m/8$, summing~\eqref{eq:D19} over rows and adding wiring errors gives at most $C_7 f$ damaged symbols in total.

Take the least odd $P\ge L^{(a+2)/2}$. Cut between complete routing steps into $P$ panels of padded height $O(H_0/P+1)$. Alternate direction and mirror the lane order on even panels. In a free step an upward terminal can turn from $(x,y)$ to $(x+2,y)$ and then to $(x+2,y+1)$, clear of adjacent lanes at pitch eight. In local coordinates join bottom columns $j$ and $2W_0-1-j$ at depth $W_0-j$ for $0\le j<W_0$ by vertical, horizontal, and vertical segments. The deeper path has both verticals outside each shallower span, so these paths are disjoint. Reflect the join at the top for the next pair. Panel pairs on each side have disjoint spans and the last panel exits below. Protect every segment.

Each folded strip has width $PW_0=O(mL^{(a+4)/2})$ and height $O(H_0/P+W_0)=O(m^2 L^{(a+4)/2})$ including clearance. All rows fit side by side in a square of side $S=O(m^2 L^{(a+4)/2})$, allowing a final padded permutation of width and length $O(S)$ and space for stations. Route each pair to pitch-eight columns $(x,x+8)$. In an empty exit strip run the left wire straight down at $x$. At a free height $y$ bend the right wire from $(x+8,y)$ left to $(x+1,y)$ and then down at $x+1$. This gives adjacent station columns $(x,x+1)$ as required by~\eqref{eq:D23}. Reserve disjoint spans and spacers for successive pairs.

Index turn stations by $(i,j)$, with $b$ bit stations per pair. Old row $i$ supplies coordinate $j$ and A supplies coordinate $i$ of column $j$. For $i\in I$ return coordinate $j$ of new column $i$ via B independently of A. For $i\notin I$ supply the prescribed virtual input. The reverse turn exchanges the roles of rows and columns. Row operations use only active stations. Fix terminal, block, and root groupings before observing outcomes, padding parity lanes and bays. Take the union of potential neighborhoods over the fixed set of step types. Adaptive choices of interior tensors leave these groupings unchanged. The physical side is $O(S b_{\mathrm{cell}} B_{\mathrm{tile}}^h)$. Squaring and using $B_{\mathrm{tile}}^h\le B_{\mathrm{tile}} L^{\log_2 B_{\mathrm{tile}}}$ gives the area bound in~\eqref{eq:D1} and~\eqref{eq:thm4-bounds}, with logarithmic exponents $60$ and $62$.

\emph{Clock.}---An elementary refresh consists of one preparation and return cycle. Only bottom cells and local instruments run physically. Prepare the cells, contract boundaries by Bell measurements, and compute the frames. If needed, remove leaf frames, apply the parallel physical phases, measure the phase and auxiliary outputs, and decode them. Perform station Bell measurements, decode, correct, and return the outputs. Propagate known frames, including sector corrections, through Clifford encodings and subtract their contributions before decoding records. Refresh idle data too. Reset ancillas for reuse and pad unused stages with waits. All waits, physical frame removals, resets, and bare swaps count as noisy slots. Each stage has bounded quantum depth because cell size and the number of port colors are fixed. The long probe sequences and the replacement levels occupy space and require classical processing. The depth bound uses instantaneous classical feedback.

Initialize zeros by returning zero targets through B, or refresh a supplied input by the identity. By Sec.~\ref{app:D2} a permutation, a matching and its routing, or a return to row orientation each take a bounded number of cycles. A phase layer takes two, as shown below. Including initialization and padding, the number of elementary refreshes is $R=O(\mathcal{D}+1)$ and $t_Q=O(\mathcal{D}+1)$.

\emph{Reference at an elementary refresh.}---Let $\iota$ embed the $k$ qubits into the designated slots of the full $K\times K$ array of field labels, adjoining zeros on every other bit. For orientation $o\in\{\mathrm{row},\mathrm{col}\}$ let $\mathcal{E}_o$ apply $V$ along the active lines, then $E_b$ to each symbol, placing the outputs at the stations just specified for that orientation. Set $J_{\mathrm{mem}}=\mathcal{E}_{\mathrm{row}}\iota$. The orientation specifies which lines and coordinates the station indices represent.

For the classical record $\mu$ through refresh $j$, let $\mu_{<j}$ be its earlier part. Run the fault-free logical operations on the full label array with the routing and decoded byproducts specified by this record. Write $A_{j,\mu}$ for the next such operation after accounting for known Pauli frames. Starting in orientation $o_0=\mathrm{row}$, define the fault-free reference isometry recursively by
\[
 \mathcal{V}_{j,\mu} = A_{j,\mu}\mathcal{V}_{j-1,\mu_{<j}},
 \qquad J_{j,\mu} = \mathcal{E}_{o_j}\mathcal{V}_{j,\mu}\iota.
\]
Here $\mathcal{V}_{0,\emptyset}=I$ and $J_{0,\emptyset}=J_{\mathrm{mem}}$. For the zero initialization use the identity on the labels and evaluate the isometry on $|0^k\rangle$. The product includes all intermediate slot permutations, including moves through padded positions. A turn uses the transpose of the label array in~\eqref{eq:D7}, changes $o_j$, and puts the computable Pauli from that equation in the frame. An ordinary Clifford teleportation through~\eqref{eq:D9} with recovered Bell Pauli $P$ gives $UP|\psi\rangle$. The correction $UP^\dagger U^\dagger$ is Pauli, so $A_{j,\mu}=U$ after frame removal. These rules include the identity and the permutations within an active line.

For a phase layer let $U_+$ apply $T$ on all selected bits of either sign and let $S_-$ apply $S^\dagger$ at the negative sites only. After removing the known character in~\eqref{eq:D22}, the first teleportation with Bell Pauli $P=P(\mu)$ has $A_{j,\mu}=U_+ P$. Equivalently it leaves the known Clifford $U_+ P U_+^\dagger$ acting on the positive-phase output. Even with no faults, the Bell label has an $X$ component on a selected bit with probability $1/2$, since each full logical Bell outcome has the same squared norm. The required conjugation then involves $TXT^\dagger=(X+Y)/\sqrt{2}=\omega^{-1}SX$, which cannot be absorbed into a Pauli frame.

For the extended record $\mu'$ through the next teleportation, take $A_{j+1,\mu'}$ to be the product of single-bit Cliffords $C(P)=S_- U_+ P^\dagger U_+^\dagger$. For its Bell Pauli $P'$ the correction $C(P){P'}^\dagger C(P)^\dagger$ is Pauli. Thus the two ideal operations compose to
\[
 C(P)\,U_+ P = S_- U_+.
\]
This identity holds on the full labels, including padding. The residual physical error on the first B output is handled as an input error at the second Bell measurement. The program, the fixed routing, and the decoded record alone determine $J_{j,\mu}$. Its definition uses no unknown faults.

\emph{Reference at a complete logical layer.}---Let $j_i$ end logical layer $i$ and $U_{\le i}=U_i\cdots U_1$ be the requested logical prefix. The routing returns to row orientation, undoes temporary pairing permutations, and realizes any requested permutation on the designated slots. All padding is again zero in the ideal state and the phase correction has been completed. Hence, up to a global phase,
\[
 \mathcal{V}_{j_i,\mu}\iota = \iota U_{\le i},
 \qquad J_{j_i,\mu} = J_{\mathrm{mem}} U_{\le i}.
\]
For each successful elementary prefix, denote its branch operator by $K_{j,\mu,\lambda}$, refining the record by a fault history $\lambda$, and its known physical Pauli frame by $\Phi_{j,\mu}$. We prove in Sec.~\ref{app:D8} that
\[
 \Phi_{j,\mu}^\dagger K_{j,\mu,\lambda} = \alpha_{j,\mu,\lambda}\, E_j J_{j,\mu}
\]
for a scalar $\alpha_{j,\mu,\lambda}$ and an unknown physical Pauli $E_j$ satisfying~\eqref{eq:success} on the successful prefix. Tensoring both sides with the identity gives the same statement for an arbitrary reference. In particular the complete layer returns to the original encoding at the fixed sites up to both the known frame and this residual Pauli. At an internal node the comparison retains the current embedding, orientation, and any pending Clifford byproduct.

% -------------------------------------------------------------------------
\subsection{Successful prefixes, output recovery, and Corollary~\ref{cor:padding}}
\label{app:D8}

\emph{Events on the original probability space.}---Use a fixed padded schedule of $R=O(\mathcal{D}+1)$ elementary refreshes. Let $\Omega$ carry the compilation coins, supplied errors, circuit faults, and measurement records. Define the compilation-success event $\mathsf{C}$ by the following requirements:
\begin{itemize}
 \item Every required expander search finds a graph certified by~\eqref{eq:D13} within its trial limit.
 \item Every required sampling draw finishes within its rejection limit.
 \item For each main probe table the defective intervals of~\eqref{eq:D16} have union length at most $m/4$.
 \item When using Sec.~\ref{app:D9}, all required scale-$M_{\mathrm{RS}}$ certifications succeed within their trial limits, including the corresponding table bound $M_{\mathrm{RS}}/4$.
\end{itemize}
The third requirement can be an analysis event even when the compiler does not check it. With deterministic certified advice set $\mathsf{C}=\Omega$. For the randomized construction, Sec.~\ref{app:D5} and the additional certification estimate in Sec.~\ref{app:D9} give $\Pr[\mathsf{C}^c]\le\exp[-\Omega(mL^a)]$. The same compiled objects serve all rows and all refreshes.

Choose a constant $\epsilon>0$ with $C_2\epsilon<\delta/8$ and $(2C_7+4)\epsilon<1/16$. Write $f_j$ for the number of bad ordinary vertices of refresh $j$, with $f_0=0$. Let $\mathcal{B}_j$ occur if $f_j>\epsilon m$ or if more than $\epsilon m$ symbols are lost to the small marks defined below, combined over measured inputs, A, virtual rows, auxiliary readouts, and phase roots of this refresh. Let $\mathsf{O}$ be the final output-decoding event that at most $\epsilon m$ output blocks exceed the small-mark correction radius, including final waits and any destructive readout faults. Set
\[
 \mathsf{G}_0 = \mathsf{C}, \qquad
 \mathsf{G}_j = \mathsf{C} \cap \bigcap_{i=1}^j \mathcal{B}_i^c \quad (1\le j\le R), \qquad
 \mathsf{G}_{\mathrm{fin}} = \mathsf{G}_R \cap \mathsf{O}.
\]
Only the first failure matters. For definiteness, after a compilation abort take all run budgets to be satisfied; such a sample is already excluded from $\mathsf{G}_0$. All estimates below count potential witnesses in the original padded space-time circuit. Intersecting a witness event with $\mathsf{C}$ or $\mathsf{G}_{j-1}$ can only reduce its probability. We never divide by $\Pr[\mathsf{C}]$ or $\Pr[\mathsf{G}_{j-1}]$. For example, a visible event of probability $q$ may coincide exactly with the fault of a given slot under the unconditional local stochastic bound.

\emph{Physical witnesses.}---Suppose $r$ possibly correlated sources have support bounds with rates $x_i$ on a common event $H$, in the sense that $\Pr[H,\, U\subseteq F_i]\le x_i^{|U|}$. For a fixed assignment $U=\bigsqcup_i U_i$ the probability on $H$ that all assigned parts are covered is at most $\min_i x_i^{|U_i|}\le\prod_i x_i^{|U_i|/r}$. Summing over assignments gives the union rate $\sum_i x_i^{1/r}$. Also, if each image has at most $a'$ possible predecessors and each predecessor at most $b'$ images, the counting argument for bottom cells gives the image rate $a' x^{1/b'}$ from rate $x$.

Keep two kinds of witnesses. Large errors can occupy whole symbols at positions chosen using the reports. On $\mathsf{C}$ with $C_2 f_j\le\delta m/8$, Eq.~\eqref{eq:D19} and the wiring bound of Sec.~\ref{app:D7} limit these to $C_7 f_j$ symbols over the current resources. The previous B output may carry another $C_7 f_{j-1}$ large errors. Small marks come from terminals and local operations. They include input waits, both sides of Bell measurements, frame removal, physical phases and readout, corrections, bare swaps, and waits through the return. Use support marks for the expansion~\eqref{eq:D21}. Assign subsequent waits to the next refresh or the final output test.

Each terminal has just one bare bit. The return circuit has bounded range and fan-out, and all potential groups are fixed before seeing reports. Thus~\eqref{eq:D24} and the preceding witness counts give the machine's small marks joint rate at most $C_8 q^{\gamma_1}$ for a fixed $\gamma_1>0$. For a Bell pair mark a position if either side is marked. Include only the previous B output's physical small marks, or the supplied support at first input. The union involves a bounded number of sources, so its rate satisfies
\begin{equation}
\label{eq:D27}
 x_{\mathrm{sm}} \le C_9 z^{\gamma_2}, \qquad
 z = \begin{cases}
   \max(p,q) & \text{for tests involving supplied input}, \\
   q & \text{for machine marks alone}.
 \end{cases}
\end{equation}

\emph{Small-mark losses.}---Count an inner block or an inner Bell pair as lost to small marks when at least $\lceil\eta b/2\rceil$ positions are marked. For $v$ specified disjoint blocks of one type, the probability that all are lost is at most $(2^b x_{\mathrm{sm}}^{\lceil\eta b/2\rceil})^v$ by enumerating position sets. For $v$ specified phase roots, disjoint leaf sets and the two-bad-child recursion of Sec.~\ref{app:D6} give the joint bound
\begin{equation}
\label{eq:D28}
 \bigl[105^{-1}(105 x_{\mathrm{sm}})^{2^{\ell_*}}\bigr]^v, \qquad 105 = \binom{15}{2}.
\end{equation}
If any root is bad, count its symbol once and choose one bad root to witness that loss. Among $v$ lost symbols one of the bounded number of types accounts for at least a fixed fraction. Enumerate its witnesses among polynomially many potential blocks and roots. Since $b/64\ge L/2$ and $2^{\ell_*}\ge L$, the cost $\exp[O(Lv)]$ of the choices and constants is absorbed by a fixed reduction of the thresholds $p_{\mathrm{th}}, q_{\mathrm{th}}$. Thus, for some $c_{10}>0$,
\begin{equation}
\label{eq:D29}
 \Pr[\text{at least } v \text{ symbols lost to small marks}] \le z^{c_{10} L v}.
\end{equation}
This estimate applies also to intersections with the relevant successful prefix. A fresh B output uses $q$ even in the first refresh. To see why tests of the supplied input require the mixed rate, take $q=0$ and apply a fixed inner logical $X$ of weight $w$ to one supplied symbol with probability $p^w$, otherwise applying the identity. This is $\LS(p)$ by the subset test. The error takes a legal inner Bell label to another legal label. It causes an uncorrected inner logical shift relative to the ideal record with positive probability, although outer recovery may succeed. The ideal Bell label itself can already be nonzero.

\emph{Induction over elementary refreshes.}---Start with $J_{\mathrm{mem}}$ and the supplied error, or use the zero preparation of Sec.~\ref{app:D7} with no incoming error. Suppose the preceding good prefix has the branch form in Sec.~\ref{app:D7} with the physical witnesses just described. On $\mathsf{G}_j$, the compilation condition for~\eqref{eq:D19} holds, and each row has actual cost at most $C_2 f_j\le\delta m/8$. Measured losses across the entire refresh total at most
\[
 C_7(f_{j-1} + f_j) + \epsilon m \le (2C_7 + 1)\epsilon m < m/16 = K/2.
\]
Consequently the auxiliary contraction~\eqref{eq:D22} is exact up to a scalar, its known character, and endpoint Paulis. After accounting for known frames, Paulis on the old data and A shift the Bell labels. Inner decoding recovers the ideal symbols outside the counted losses. Outer moment recovery in Sec.~\ref{app:D1}, or~\eqref{eq:D8} on the entire array for a turn, then recovers the ideal record. This absorbs the old error in the measurement, without propagating an unknown Pauli through a logical phase gate. On every nonzero branch the remaining ideal operation is exactly $A_{j,\mu}$ of Sec.~\ref{app:D7}, including the pending Clifford when appropriate. Only the current B errors remain after return. Thus $\Phi_{j,\mu}^\dagger K_{j,\mu,\lambda}=\alpha_{j,\mu,\lambda} E_j J_{j,\mu}$, with large and small witnesses from this refresh. This closes the induction, including the comparison to $J_{\mathrm{mem}}U_{\le i}$ at every layer boundary.

\emph{Residual error at each return.}---For a fixed set $U$ of $u\ge 1$ physical output bits, coverage by the large part of $E_j$ requires $C_7 b f_j\ge u$. By~\eqref{eq:D25}, irrespective of how positions were chosen,
\begin{equation}
\label{eq:D30}
 \Pr\bigl[\mathsf{G}_j,\; U \subseteq \supp(E_{\mathrm{large},j})\bigr]
 \le q^{c_6 L \lceil u/(C_7 b)\rceil} \le (q^{c_{11}})^u.
\end{equation}
We may take $c_{11}=c_6/(36C_7)$ since $b\le 36L$. Combine this estimate with the current B small marks by the two-source bound to obtain
\begin{equation}
\label{eq:D31}
 \Pr\bigl[\mathsf{G}_j,\; U \subseteq \supp(E_j)\bigr] \le (C_{12} q^{\gamma_3})^{|U|}.
\end{equation}
Here $\gamma_3$ may be half the smaller of $\gamma_1$ and $c_{11}$. This proves~\eqref{eq:success}, absorbing the constant into a smaller positive exponent if needed. The bound is renewed from physical witnesses at each step, so its exponent is uniform in $j$, even when $p>q$ at the input. It is a joint probability bound on the success event. Conditioning on an individual transcript could make a later fault certain.

\emph{Final output.}---On $\mathsf{G}_{\mathrm{fin}}$, ideal inner recovery after frame removal leaves possible errors only on the at most $\epsilon m$ output blocks lost to small marks and at most $C_7 f_R$ large symbols, together fewer than $K/2$. Invert both outer syndromes row by row by Sec.~\ref{app:D1} to recover the full labels, including the frozen bits, exactly with any reference. For destructive $Z$ or $X$ readout, include the final flips in the marks. Decode inner words, then $D_0$ or $C^\perp$ respectively, and read the quotient or the dual labels. If the supplied state goes directly to output with $R=0$, use the mixed rate of~\eqref{eq:D27} for this test and $f_0=0$.

A separate output event is essential. Apply a fixed nontrivial physical logical Pauli of weight $w$ to the final B bits with probability $q^w$, using one distinct last idle slot per supported bit. This distribution is $\LS(q)$ by the subset test. All earlier records can be perfect, yet the logical Pauli has zero syndrome and changes a maximally entangled state with its reference.

By~\eqref{eq:D25} and~\eqref{eq:D29}, each first runtime failure $\Pr[\mathsf{G}_{j-1}\cap\mathcal{B}_j]$ and the single output overflow $\Pr[\mathsf{G}_R\cap\mathsf{O}^c]$ are at most $C' e^{-c' m L}$. Accounting once for compilation and using $R=O(\mathcal{D}+1)$ gives
\begin{equation}
\label{eq:D32}
\begin{aligned}
 P_{\mathrm{fail}} &\le \Pr[\mathsf{G}_{\mathrm{fin}}^c] \\
 &\le \Pr[\mathsf{C}^c]
    + \sum_{j=1}^R \Pr[\mathsf{G}_{j-1} \cap \mathcal{B}_j]
    + \Pr[\mathsf{G}_R \cap \mathsf{O}^c] \\
 &\le \min\bigl\{1,\, C(\mathcal{D}+2) e^{-cmL}\bigr\}.
\end{aligned}
\end{equation}
The events in the sum, including compilation failure and final overflow, are disjoint and exhaust $\mathsf{G}_{\mathrm{fin}}^c$, so the sum is also bounded by one. These failures need not be detectable online. For a unitary output, every successful recovered branch is proportional to the same ideal operation. Splitting off the failed part of the mixture bounds the trace distance by its total probability, also with a reference. This proves Theorem~\ref{thm:universal}.

\begin{corollary}[Capacity and requested distance]
\label{cor:padding}
For every $k\ge 1$ and requested distance $d\ge 1$, take the least dyadic $m\ge\max\{2^{L_0},8\sqrt{k}\}$ satisfying $(K+1)\eta b\ge d$, where $K=m/8$, $\eta=1/32$, $b=4(8L+1)$, $L=\log_2 m$, and $L_0$ is a fixed sufficiently large integer, padding by zeros. Then
\begin{equation}
\label{eq:D33}
 m = \Theta\bigl(\max\{2^{L_0},\, \sqrt{k},\, d/\log_2(2+d)\}\bigr), \qquad
 d_{\mathrm{phys}} = \Theta\bigl(\max\{\sqrt{k}\log_2(2+k),\, d\}\bigr).
\end{equation}
For $d=1$ (minimum-capacity padding), $m=\Theta(\sqrt{k})$, $d_{\mathrm{phys}}=\Theta(\sqrt{k}\log_2(2+k))$, and the area is $O(k^2[\log_2(2+k)]^{a+4+2\log_2 B_{\mathrm{tile}}})=O(k^2[\log_2(2+k)]^{a+58})$ by~\eqref{eq:D1}. When $d=\Omega(\sqrt{k}\log_2(2+k))$, Eq.~\eqref{eq:D1} gives $O(d^4[\log_2(2+d)]^{a+54})$ sites (and Proposition~\ref{prop:two-scale} below gives $O(d^4[\log_2(2+d)]^{a+3}[\log_2\log_2(4+d)]^{57})$ sites), with depth $O(\mathcal{D}+1)$ and failure probability at most $\min\{1, C(\mathcal{D}+2)e^{-\Omega(d)}\}$.
\end{corollary}

\begin{proof}
For $k\ge 1$ and $d=1$, taking the least dyadic $m\ge\max\{2^{L_0},8\sqrt{k}\}$ with fixed sufficiently large $L_0$ and padding unused slots by zeros yields $m=\Theta(\sqrt{k})$, $d_{\mathrm{phys}}=\Theta(\sqrt{k}\log_2(2+k))$, and area $O(k^2[\log_2(2+k)]^{a+4+2\log_2 B_{\mathrm{tile}}})=O(k^2[\log_2(2+k)]^{a+58})$ from~\eqref{eq:D1} and~\eqref{eq:D5}. For a general requested distance $d\ge 1$, requiring also $(K+1)\eta b\ge d$ enforces $(m/8+1)(L+1/8)\ge d$. The function $m\log_2 m$ increases and at most triples on doubling for $m\ge 4$, while $\log_2(d/\log_2(2+d))=\Theta(\log_2 d)$ for large $d$. Thus~\eqref{eq:D5} yields~\eqref{eq:D33}. When $d=\Omega(\sqrt{k}\log_2(2+k))$, we have $m=\Theta(d/\log_2(2+d))$; substituting this into~\eqref{eq:D1} gives $O(d^4[\log_2(2+d)]^{a+54})$ sites, depth $O(\mathcal{D}+1)$, and failure probability at most $\min\{1, C(\mathcal{D}+2)e^{-\Omega(d)}\}$. Substituting into~\eqref{eq:D34} in Sec.~\ref{app:D9} gives the corresponding two-scale area bound.
\end{proof}

% -------------------------------------------------------------------------
\subsection{A growing Reed--Solomon tile for Proposition~\ref{prop:two-scale}}
\label{app:D9}

\begin{proposition}[Two scales of Bell encoding]
\label{prop:two-scale}
Under the hypotheses and guarantees of Theorem~\ref{thm:universal}, with a possibly larger fixed lower bound $L_0$ and possibly smaller positive thresholds $p_{\mathrm{th}}, q_{\mathrm{th}}$, write $\Lambda=\log_2 L$. Replacing each vertex of the coarse square by a growing Reed--Solomon tile of dyadic size $M_{\mathrm{RS}}=\Theta(L/\Lambda)$ sitting above $\lceil\log_2\Lambda\rceil$ levels of Steane tiles retains the same memory, clock, and probability bounds while achieving
\begin{equation}
\label{eq:D34}
\begin{aligned}
 N_{\mathrm{total}} &= O\bigl(m^4 L^{a+7} \Lambda^{3+2\log_2 B_{\mathrm{tile}}}\bigr) \\
 &= O\!\left(k^2 [\log_2(2+k)]^{a+7} [\log_2\log_2(4+k)]^{57}\right),
\end{aligned}
\end{equation}
where $3+2\log_2 B_{\mathrm{tile}}=57$ and the second bound uses minimal-capacity padding for $k$. Moreover, the intermediate scale-$M_{\mathrm{RS}}$ tables admit certification in time $\poly(m)$.
\end{proposition}

\begin{proof}
The modification replaces each vertex of the coarse square by a tile at an intermediate scale, using~\eqref{eq:D19} for its ordinary resource preparations.

\emph{Intermediate encoder.}---Let $M_{\mathrm{RS}}=2^u$ be the least power of two at least $L/\Lambda$. Then $L/\Lambda\le M_{\mathrm{RS}}<2L/\Lambda$ and $u=\Theta(\Lambda)$. Increase the fixed lower bound $L_0$ on $L$ so that the construction at size $M_{\mathrm{RS}}$ satisfies all size requirements. Set $s'=8u+1$, $K'=M_{\mathrm{RS}}/8$, and $Q'=2^{s'}=2M_{\mathrm{RS}}^8$. Use~\eqref{eq:D3} alone as $E'$, with the input bit times $1$ in the first label and all other bits frozen to zero. There is no inner $E_b$ at this scale. This real stabilizer encoder uses $M_{\mathrm{RS}} s'=\Theta(L)$ bits. Freezing retains the original stabilizers, so nontrivial commuting actions still occupy at least $K'+1$ symbols by Sec.~\ref{app:D1}.

Encode each ordinary ket leg by $E'$. Complete the row checks with frozen checks and the encoded ket generators. Apply Secs.~\ref{app:D4}--\ref{app:D5} with exponent two, width $4M_{\mathrm{RS}} s'$, and at most four blocks. Now $h_l\le 8r_l$, and $4096(u+1)^2$ samples per slot and level still give $J_l^2>9h_l N_l$. Inversion is blockwise. The possible vertex types form a fixed finite family. Include the contact wiring in the count $f'$ of bad ordinary children. Each fault there affects at most two wires. Hence for fixed $A_1,A_2$, if $A_1 f'\le\delta M_{\mathrm{RS}}/8$, Eqs.~\eqref{eq:D15} and~\eqref{eq:D19} bound the total output weight by $A_2 f'$ symbols on a certified table. Even unrestricted faults leave a Pauli translate by complete projection.

Choose $\xi>0$ with $A_1\xi<\delta/8$ and $4A_2\xi<1/8$. Declare an ordinary tile bad if more than $t_M=\lfloor\xi M_{\mathrm{RS}}\rfloor$ of its children are bad. At an edge with two good endpoints the true commuting Bell label is within $2A_2 t_M$ symbols of the adjusted record. Any two candidates differ on at most $4A_2 t_M<M_{\mathrm{RS}}/8<K'+1$ symbols, so they agree logically. Enumerating $4^{M_{\mathrm{RS}} s'}=2^{O(L)}=m^{O(1)}$ labels suffices for boundary decoding.

\emph{Terminals.}---A terminal prepares a Bell pair encoded by $E'$ on one leg and bare on the other. Use one complete sweep of Sec.~\ref{app:D4} probes for the $M_{\mathrm{RS}} s'+1$ independent generators and the right inverse of the reported syndrome after frame adjustment. A terminal is good only when every ordinary child and the unique open child are good. In that case the sweep is exact, since the projectors fix a one-dimensional sector and the adjusted reports identify it. A single bad child can spoil the estimated frame on many bits; the whole terminal is then marked bad. On each nonzero branch the projection and the reported Pauli correction still leave some Pauli translate. The logical Bell discrepancy can be moved to the unique bare leg as in Sec.~\ref{app:D7}. This explains why one sweep suffices at this boundary.

\emph{Geometry.}---Per slot the ordinary preparation uses $(u+1)4096(u+1)^2$ field probes, each made of $s'$ binary probes of length $O(M_{\mathrm{RS}} u)$. Thus the strip has width $O(M_{\mathrm{RS}} u)$ and length $O(M_{\mathrm{RS}}^2 u^5)$. A terminal's $O(M_{\mathrm{RS}} u)$ binary probes use only $O(M_{\mathrm{RS}}^2 u^2)$ length. Fold as in Sec.~\ref{app:D7} into an odd number $\Theta(M_{\mathrm{RS}}^{1/2} u^2)$ of panels. Both dimensions, including the return bends, are $O(M_{\mathrm{RS}}^{3/2} u^3)$. Take $B_M$ to be the next power of two above $64$ times the maximum of these dimensions with clearance, $16+4M_{\mathrm{RS}} s'$, and $32$. Center the exit columns at height $B_M/2$. Since $\zeta_{M_{\mathrm{RS}} s'-1}<B_M/64$, the separate bands and corner routes of Sec.~\ref{app:D7} fit all $0\le i<M_{\mathrm{RS}} s'$.

Use one such tile per original vertex and $h_s=\lceil\log_2\Lambda\rceil$ Steane levels below it. The first address digit has radix $B_M$, with tangential contribution $\zeta_i B_{\mathrm{tile}}^{h_s}$, and the remaining digits have radix $B_{\mathrm{tile}}$. Matching face contacts and extremal corners persist. Use $b_{\mathrm{cell}} B_M B_{\mathrm{tile}}^{h_s}$ in place of $S_h$ in~\eqref{eq:D23}.

\emph{A size-independent threshold.}---By~\eqref{eq:D24} the ordinary Steane children have joint rate $\pi_{\mathrm{S}}\le q^{c_{14}\Lambda}$, and an open child has joint rate $O(x)$. For $L$ sufficiently large,
\[
 J_M = B_M^2 = O(M_{\mathrm{RS}}^3 u^6) = O(L^3 \Lambda^3) \le L^{c_{15}} = 2^{c_{15}\Lambda}
\]
for a fixed $c_{15}$. Take the physical threshold $q_{\mathrm{th}}$ small enough that $2^{c_{15}} q_{\mathrm{th}}^{c_{14}/2}\le 1$. Then $J_M\pi_{\mathrm{S}}\le q^{c_{16}\Lambda}$ with $c_{16}=c_{14}/2$ for every $q\le q_{\mathrm{th}}$. For each of any specified collection of distinct ordinary tiles expand $t_M+1$ bad child subtrees. Disjoint descendant sets give the joint rate bound per tile
\begin{equation}
\label{eq:D35}
 \binom{J_M}{t_M+1}\pi_{\mathrm{S}}^{t_M+1}
 \le (J_M\pi_{\mathrm{S}})^{t_M+1}
 \le q^{c_{16}\Lambda(t_M+1)}
 \le q^{c_{17} L}.
\end{equation}
Here $t_M+1>\xi M_{\mathrm{RS}}$ and $\Lambda M_{\mathrm{RS}}\ge L$, so $c_{17}=c_{16}\xi$ works. For each specified terminal choose either the open child or a bad ordinary child as witness. Summing these choices gives joint rate $O(x)+J_M\pi_{\mathrm{S}}=O(q^{\gamma_4})$ with $\gamma_4=\min(1/b_1,c_{16})$. One further fixed reduction ensuring $2^{c_5} q_{\mathrm{th}}^{c_{17}/2}\le 1$ absorbs the $m^{c_5}$ potential original vertices in~\eqref{eq:D25}. The renewed bounds imply~\eqref{eq:D27}--\eqref{eq:D32} with the same two levels of refresh and both boundary tests.

\emph{Certification at scale $M_{\mathrm{RS}}$.}---The full point table contains $M_{\mathrm{RS}}(u+1)4096(u+1)^2=\Theta(M_{\mathrm{RS}} u^3)$ field elements. Hold a sampled table fixed. For each of the fewer than $2M_{\mathrm{RS}}$ dyadic intervals at levels $l\ge 1$, certify the defective-union criterion by the following enumeration:
\begin{enumerate}
 \item Choose a vertex type, anchor, starting projection, and candidate. Each vector has $O(r_l)$ field entries. Include the prescribed lower cap and, at the top, enumerate every weight cap $t=0,\ldots,\lfloor\delta M_{\mathrm{RS}}\rfloor$ regardless of the decoder's stopping rule.
 \item Enumerate histories with at most $\lfloor\delta r_l\rfloor$ units of cost. Each unit needs $O(u)$ bits for a time in a polynomial range and either a symbol address with two field components or a corrupted report value. Simultaneous increments can use the same time stamp. The starting projection and these units determine the subsequent true projections.
 \item Recompute lower entries, omitted positions, and alignments from the table. Check~\eqref{eq:D16} on true values, including at corrupted positions. Mark an interval defective if any case witnesses the required number of coincidences. Accept the table exactly when the union of all marked intervals has length at most $M_{\mathrm{RS}}/4$.
\end{enumerate}
Each test case has description length $O(r_l u)$ bits. Verification takes $\poly(M_{\mathrm{RS}})$ time per case, including the lower-level reconstruction, list computation, and table scan. Thus the total certification time per sampled table is at most
\[
 \poly(M_{\mathrm{RS}})\exp\bigl[O(M_{\mathrm{RS}} u)\bigr] = \exp[O(L)] = m^{O(1)}.
\]
By~\eqref{eq:D18} with parameters $M_{\mathrm{RS}},u,2$, the single-table rejection probability is at most $\exp[-\Omega(M_{\mathrm{RS}} u^2)]<1/2$ for large $L$. A sampled graph passes~\eqref{eq:D13} with probability at least $1/2$. For each required intermediate graph and table use $\lceil c m L^4\rceil$ independent trials, separately, retaining the first certified object. Under exact sampling, the probability of exhausting a trial budget is at most $2^{-\lceil c m L^4\rceil}$. Use the capped draws of Sec.~\ref{app:D5} and add their exhaustion risk by the same coupling. The number of draws and the total compilation time are polynomial in $m$.

The intermediate certifications add risk at most $e^{-\Omega(mL^4)}$ to $\Pr[\mathsf{C}^c]$. The main tables still contribute the bound $e^{-\Omega(mL^a)}$ from~\eqref{eq:D18}. Thus the overall compilation bound for $a=2$ remains $e^{-\Omega(mL^2)}$, while for $a=4$ it is $e^{-\Omega(mL^4)}$. The certified intermediate objects are shared across all rows and refreshes, so these risks are counted once.

\emph{Area and distance.}---Since $\Lambda\le 2^{h_s}<2\Lambda$, the area multiplier on the coarse square is
\[
 B_M^2 B_{\mathrm{tile}}^{2h_s}
 = O\bigl(M_{\mathrm{RS}}^3 u^6 B_{\mathrm{tile}}^{2h_s}\bigr)
 = O\bigl((L/\Lambda)^3 \Lambda^6 \Lambda^{54}\bigr)
 = O(L^3 \Lambda^{57}).
\]
The coarse square already counts every original vertex. Multiplication by its area $O(m^4 L^{a+4})$ proves~\eqref{eq:D34}. The replacement adds no physical stages, so the clock and depth are unchanged. In the prescribed-distance regime of~\eqref{eq:D33}, the resulting area is $O(d^4[\log_2(2+d)]^{a+3}[\log_2\log_2(4+d)]^{57})$, with the same depth and failure bound as in Corollary~\ref{cor:padding}.
\end{proof}

% =========================================================================
% APPENDIX E: Proof of Theorem~\ref{thm:execution} and Proposition~\ref{prop:interface}
% =========================================================================
\section{Proof of Theorem~\ref{thm:execution} and Proposition~\ref{prop:interface}}
\label{app:thm5}

\noindent\textit{Proof strategy.}---We first build a recursive shifted-grid ordering of the split elementary hardware slots that bounds the per-step crossing rank across every prefix cut by $O_D(N_{\mathrm{peak}}^{(D-1)/D})$, select the first cut where the visible logical dimension $v$ reaches $2q_{\mathrm{cut}}$, and extend a maximal gauge-isotropic subspace to a saturating gauge Lagrangian $T$ fixing the pure stabilizer input gauge. Using symplectic Pauli orthogonality on the allowed cut labels, we establish a uniform output-spectrum upper bound $\|\rho\|_\infty \le R_I^{-1}2^{-\Delta}$ valid simultaneously for every pure output gauge vector $\phi$, and then construct one predetermined directed partial CNOT matching achieving $\Delta \ge q_{\mathrm{cut}}$, thereby proving the execution part of Theorem~\ref{thm:execution} before contrasting physical Bell overlap with averaged decoded fidelity via a Bell-replica routing construction. Independently, we generalize Bravyi's two-dimensional cleaning-and-gaps method~\cite{Bravyi2011} to $D$ dimensions via concentric box-shell induction to prove the local-gauge storage bound (with a random-code counterexample showing that gate locality alone is insufficient), and finally establish Proposition~\ref{prop:interface} by combining operator-Schmidt-rank interface transfer with strong subadditivity and low-rank Schmidt-overlap bounds for bare-input partial SWAP matchings.

\medskip
\noindent\textit{Local notation.}---We use $\log_2$ throughout this appendix, with the natural logarithm denoted explicitly by $\ln$ in the integral identity of Sec.~\ref{app:E6}. We write $p$ for the corrected physical Bell acceptance probability $P$ of~\eqref{eq:bell-overlap} (bounded in~\eqref{eq:thm5-exec}), $q_{\mathrm{cut}}$ for the matching threshold, and $N_{\mathrm{code}}=N_c$ for the physical code size. The function $u(X)$ measures maximum isotropic dimension, and $u_{\mathrm{link}}$ counts consumed Bell links in Sec.~\ref{app:E4}.

Fix the hardware of Sec.~\ref{app:E1} and a Pauli subsystem encoding of $k\ge 1$ protected qubits with fixed logical Pauli coordinates. The requests are all directed partial CNOT matchings, with unmatched qubits idle. To prove the execution bound of Theorem~\ref{thm:execution}, we show that there exist a cut, a pure stabilizer input gauge state, and a single request, determined by the hardware and encoding, for which every implementation satisfies
\begin{equation}
\label{eq:E1}
p \le \min\bigl\{1,\, 2^{B - q_{\mathrm{cut}}}\bigr\}, \qquad
B \le C_D t_Q N_{\mathrm{peak}}^{\gamma}, \qquad
\gamma = \frac{D-1}{D}, \qquad
q_{\mathrm{cut}} = \max\bigl\{0,\, \lfloor(k-2)/7\rfloor\bigr\}.
\end{equation}
Here $B$ is the crossing cost in~\eqref{eq:E2}, and the test accepts the entire output gauge space. A guarantee $p \ge p_{\mathrm{ov}} > 0$ for every request and every input gauge therefore implies $C_D t_Q N_{\mathrm{peak}}^{\gamma} \ge q_{\mathrm{cut}} + \log_2 p_{\mathrm{ov}}$.

% -------------------------------------------------------------------------
\subsection{Common hardware, separators, and trajectory ranks}
\label{app:E1}

A common set of $N_{\mathrm{peak}}$ fixed hardware sites in $\mathbb{R}^D$, split into $N_{\mathrm{slot}} \le c_{\mathrm{slot}} N_{\mathrm{peak}}$ elementary qubit slots (using a fixed local embedding if needed, where $c_{\mathrm{slot}} = O(1)$ bounds the number of elementary qubit slots per bounded-dimensional site), covers storage, preparation, transport, and work at all times, for all requests and all records. Slots may coincide. The bounds on slots per unit ball, gate arity, gate diameter $R$, and participation per slot per quantum step are constants absorbed into $C_D$. Each trajectory has quantum depth at most $t_Q$. Local instruments, resets, and local noise may be adaptive, with instantaneous classical processing and communication.

Apart from the supplied input, conditioned on any pre-shared classical side information $c$ accessible to the controller, the initial ancillas are separable \emph{across the elementary slots after splitting}: writing $C$ for that classical register and $W$ for the ancillary register across elementary slots $s$, as in~\eqref{eq:cq-sep},
\[
\omega_{CW} = \sum_c p_c\,|c\rangle\langle c| \otimes \sum_\lambda p_{\lambda|c} \bigotimes_s \omega_{s,c,\lambda}.
\]
A cut can separate co-located slots. We keep the slots of each original site consecutive, so at most one site is split by a prefix. If product structure were imposed only across original sites, entanglement inside that one bounded-dimensional site would require an explicit $O(1)$ additive allowance in $B$. The exact bounds below use the elementary-slot assumption.

\medskip
\noindent\textit{A common ordering.}---For $D \ge 2$, a cube of side $l$ holds at most $c_D(1+l)^D$ slots by a unit-ball covering. On a set of $m_0$ slots, use a grid of side $l = \alpha m_0^{1/D}$. Choose $\alpha > 0$ small and the constant leaf size large enough that $c_D(\alpha + m_0^{-1/D})^D \le 1/2$ above that size. Each grid cell then contains at most $m_0/2$ slots. Under a uniform translation of the grid, a given slot lies within $R$ of some grid plane with probability at most $\min\{1, 2DR/l\}$. Choose a translation with at most $(2DR/\alpha)m_0^\gamma$ such slots. List these separator slots first, then concatenate the recursively ordered cell interiors. Within separators and leaves, keep each site's slots together.

A gate crossing a prefix cut and missing the current separator lies in a single cell interior. If the prefix ends inside the separator, every crossing gate meets it. Otherwise at most one interior straddles the cut. Hence every crossing gate meets a separator along one recursion chain or its final leaf. Bounded participation gives at most
\[
O_D(1) + O_D(N_{\mathrm{slot}}^\gamma)\sum_{i\ge 0} 2^{-i\gamma}
= O_D(N_{\mathrm{slot}}^\gamma)
= O_D(N_{\mathrm{peak}}^\gamma)
\]
crossings per step. For $D = 1$, sort by position, breaking ties by site and then by slot. Every crossing gate lies within distance $R$ of a point between the bordering slots, even if they coincide. Bounded density gives $O(1)$ crossings. These orderings depend only on the common hardware.

\medskip
\noindent\textit{Refined trajectories.}---Place each untouched reference slot on the side of its partner. Resolve the classical side information $c$ and mixture index $\lambda$ in $\omega_{CW}$ and spectrally decompose each slot state $\omega_{s,c,\lambda}$, so that the initial work state resolves into a pure product across the elementary slots; fix $c$, $\lambda$, those slot eigenindices, all classical coins and messages, and all local Kraus indices, including those for noise, and refine discards by local basis projections. Drop zero branches. The operator Schmidt rank $\OSR(K)$ of a map $K$ across the cut is the minimum number of product terms in a linear expansion. A term $A \otimes B_0$ sends a coefficient matrix $C$ to $ACB_0^{\mathsf{T}}$, also for rectangular factors. By rank subadditivity, $K$ increases Schmidt rank by at most a factor $\OSR(K)$. A matrix-unit expansion bounds this factor by a constant for each elementary gate.

Starting from a pure input of Schmidt rank $R_I$, every normalized refined output vector thus has Schmidt rank at most
\begin{equation}
\label{eq:E2}
R_I 2^B, \qquad
B = \sup_\mu \sum_{K\text{ crossing on }\mu} \log_2 \OSR(K)
\le C_D t_Q N_{\mathrm{peak}}^\gamma.
\end{equation}
Classical conditioning selects the maps on a trajectory. Pauli frames are products, and normalization and postselection preserve the bound on each retained vector. Likewise, an additional supplied ancillary resource whose state, conditioned on $c$, decomposes into pure components of Schmidt rank at most $2^b$ across the cut multiplies the output Schmidt-rank bound in~\eqref{eq:E2} by $2^b$ upon resolving $c$ and the pure-component index, thereby adding $b$ to the crossing budget in the overlap bound ($p\le\min\{1,2^{B+b-q_{\mathrm{cut}}}\}$) while leaving the geometric bound $B\le C_D t_Q N_{\mathrm{peak}}^\gamma$ unchanged.

Let $\chi$ be a unit vector of Schmidt rank at most $r$, and let $P_\chi$ project onto its left Schmidt support. For a unit target $\Psi$ with left marginal $\rho$,
\begin{equation}
\label{eq:E3}
|\langle\chi|\Psi\rangle|^2
\le \|(P_\chi \otimes I)\Psi\|^2
= \Tr(P_\chi \rho)
\le \sum_{i=1}^r \lambda_i^\downarrow(\rho)
\le \min\bigl\{1,\, r\|\rho\|_\infty\bigr\}.
\end{equation}
The diagonal entries of $P_\chi$ in an eigenbasis of $\rho$ lie in $[0,1]$ and sum to at most $r$. This proves the penultimate inequality, with the spectrum padded by zeros.

% -------------------------------------------------------------------------
\subsection{The Pauli interface and the input gauge}
\label{app:E2}

On $N_{\mathrm{code}} = N_c$ physical qubits, Pauli labels $(x,z)$ modulo phase have the binary commutation form $[(x,z),(x',z')] = x\cdot z' + z\cdot x'$ of~\eqref{eq:symplectic}. Write $\mathcal{G}$ for the physical gauge space and $\mathcal{S} = \mathcal{G} \cap \mathcal{G}^\perp$ for its center in Pauli labels. Independent signed generators of $\mathcal{S}$ define the code as their joint positive eigenspace. The quotient by the center decomposes as
\begin{equation}
\label{eq:E4}
\mathcal{S}^\perp / \mathcal{S} = L \oplus G, \qquad
L = \mathcal{G}^\perp / \mathcal{S}, \qquad
G = \mathcal{G} / \mathcal{S}, \qquad
\dim L = 2k, \quad \dim G = 2r_g.
\end{equation}
Indeed, $\mathcal{S}$ is the radical of $\mathcal{G}$, so the gauge quotient $G$ is nondegenerate and $L$ is its orthogonal complement. The encoding isometry $J$ identifies the two summands with protected and gauge Pauli actions. Bare representatives lie in $\mathcal{G}^\perp$ and dressed representatives in $\mathcal{S}^\perp$ (cf.~\eqref{eq:logical-spaces}). Projection onto $L$ gives the protected label.

For the code slots $A$ in a hardware prefix, write $\mathcal{P}_A$ for labels supported there. Define
\begin{equation}
\label{eq:E5}
\begin{aligned}
W &= \operatorname{im}\bigl(\mathcal{P}_A \cap \mathcal{S}^\perp \longrightarrow L \oplus G\bigr),
& K &= W \cap (0 \oplus G), \\
\omega\bigl((\xi,z), (\xi',z')\bigr) &= [z,z']_G.
\end{aligned}
\end{equation}
The physical pairing on the quotient is $[\xi,\xi']_L + [z,z']_G$. The auxiliary form $\omega$ retains only the gauge term. For a space $X$ with its specified alternating form, write
\begin{equation}
\label{eq:E6}
u(X) = \dim X - \tfrac{1}{2}\operatorname{rank}(\omega|_X)
= \tfrac{1}{2}\bigl(\dim X + \dim\rad X\bigr), \qquad
a = u(K), \quad v = u(W) - a.
\end{equation}
The radical consists of vectors pairing to zero with the entire space. Splitting off pairs with pairing one and orthogonalizing leaves the radical. Every isotropic subspace extends to one containing the radical, then in the nondegenerate quotient to one of half the quotient dimension. Indeed, below half dimension its orthogonal complement contains a vector outside it. Thus $u(X)$ is the maximum isotropic dimension. Intersecting a maximizer in $Y$ with $X \subseteq Y$ gives $0 \le u(Y) - u(X) \le \dim Y - \dim X$.

\medskip
\noindent\textit{Choosing the cut.}---As the prefix grows, both $W$ and $K$ are nested. Each new qubit adds at most two dimensions to $W$, since setting its two coordinates to zero recovers the old preimage. Consequently $v$ starts at zero, ends at $(2k + r_g) - r_g = 2k$, and has upward jumps of at most two. Choose the first prefix with $v \ge 2q_{\mathrm{cut}}$. Then $2q_{\mathrm{cut}} \le v \le 2q_{\mathrm{cut}} + 1$, with no monotonicity assumption on $v$. For $q_{\mathrm{cut}} = 0$ take the empty prefix.

\medskip
\noindent\textit{Fixing a slice.}---Extend a maximum isotropic subspace of $K$ to a maximum isotropic subspace $I_W$ of $W$. Extend its gauge projection to a Lagrangian $T = T^{\perp_G}$ in $G$. The intersections with $0 \oplus T$ in $K$ and with $L \oplus T$ in $W$ are isotropic and contain the respective maximizers. In particular $W \cap (L \oplus T) = I_W$, and rank-nullity gives
\begin{equation}
\label{eq:E7}
\dim\bigl(K \cap (0 \oplus T)\bigr) = a, \qquad
V = V(T) = \pi_L\bigl(W \cap (L \oplus T)\bigr), \qquad
\dim V = v.
\end{equation}
Fix one such $T$ before choosing the request. Let $\tau$ be a pure stabilizer state with gauge stabilizer labels $T$, and put $J_\phi |\psi\rangle = J(|\psi\rangle \otimes |\phi\rangle)$. Write $m = |A|$ and let $s = \dim(\mathcal{S} \cap \mathcal{P}_A)$ be the \emph{local center dimension}. The map to $W$ has kernel of dimension $s$. The slice $J_\tau$ has $s+a$ independent stabilizers supported in $A$. Its supported logical image is $V$, since commuting with the slice stabilizers requires a gauge label in $T^{\perp_G} = T$.

\medskip
\noindent\textit{Input rank.}---Use the input $(J_\tau \otimes J_\tau^*)|\Phi_k\rangle$, where $|\Phi_k\rangle = 2^{-k/2}\sum_{x\in\{0,1\}^k} |x,x\rangle$ and the star means computational-basis conjugation. The reference embedding is inaccessible to the processor. By row orthogonality, $(U \otimes U^*)|\Phi_k\rangle = |\Phi_k\rangle$ for every unitary $U$. The $2k$ paired logical generators commute by cancellation and are independent modulo the $2(N_{\mathrm{code}} - k)$ slice generators, completing the stabilizer. On $AA'$, with $A'$ the reference copy of $A$, the supported pairs have labels $(\xi,\xi)$ for $\xi \in V$. Their two lifts vary independently by local slice stabilizers. The supported stabilizer dimension is therefore $2(s+a) + v$.

The product of $h$ independent commuting stabilizer projectors on $n$ qubits expands as $2^{-h}$ times the signed group sum and has rank $2^{n-h}$ by trace. Partial trace retains only the supported terms, giving a normalized projector for the marginal. The input thus has a flat Schmidt spectrum of rank
\begin{equation}
\label{eq:E8}
R_I = 2^{2m - 2s - 2a - v}.
\end{equation}
For a stabilizer code with $G = 0$, a logical Clifford $U_g$ induces a symplectic map $g$ and changes the paired labels to $(g\xi,\xi)$. The supported pair dimension becomes $\dim(V \cap g^{-1}V)$. Hence the target has a flat spectrum of rank $R_I 2^{r(g)}$, where $r(g) = \operatorname{rank}(\pi_{L/V} g|_V)$.

\medskip
\noindent\textit{Effective logical directions.}---Put $R_K = \rad K$ and define
\[
W_* = W \cap R_K^{\perp_\omega}, \qquad
E_* = \pi_L W_*, \qquad
W_F = W \cap \pi_L^{-1}(F) \quad (F \le L).
\]
We will use
\begin{equation}
\label{eq:E9}
V \subseteq E_*, \qquad
\dim E_* \le 2v, \qquad
u(W_F) - a \le \dim(F \cap E_*).
\end{equation}
The space $I_W$ contains $R_K$, hence lies in $W_*$. Also $K \subseteq W_*$ and $R_K \subseteq \rad W_*$. By~\eqref{eq:E6},
\[
2v \ge 2\bigl(u(W_*) - a\bigr) \ge \dim W_* - \dim K = \dim E_*.
\]
For the last inequality of~\eqref{eq:E9}, let $h$ be the rank of the pairing of $W_F$ against $R_K$. Its kernel in $W_F$ is $W_F \cap W_*$. Since $K \subseteq W_F$, we may split off a nondegenerate complement of $R_K$ in $K$ and orthogonalize against it without changing the pairings with $R_K$. An invertible minor of the remaining pairing gives $h$ radical vectors and $h$ dual vectors with block matrix $\left(\begin{smallmatrix} 0 & I \\ I & B_0 \end{smallmatrix}\right)$. Its block equations give trivial kernel. Thus the rank on $W_F$ is at least the rank on $K$ plus $2h$. It follows that
\[
u(W_F) - a \le \dim W_F - h - \dim K
= \dim \pi_L(W_F \cap W_*) = \dim(F \cap E_*),
\]
where the projection has kernel $K$.

% -------------------------------------------------------------------------
\subsection{The output spectrum and a single directed matching}
\label{app:E3}

For a logical Clifford $U_g$ and a unit output gauge vector $\phi$, define
\begin{equation}
\label{eq:E10}
\begin{aligned}
|\Psi_{g,\phi}\rangle &= (J_\phi U_g \otimes J_\tau^*)|\Phi_k\rangle, \qquad
\rho = \Tr_{(AA')^c} |\Psi_{g,\phi}\rangle\langle\Psi_{g,\phi}|, \\
\Delta &= \Delta(W,T,g) = v - \dim\bigl(gV(T) \cap E_*\bigr).
\end{aligned}
\end{equation}

\noindent\textit{Dependence on the slice.}---At a general cut, $T$ can affect $\Delta$ even for fixed $W$ and $g$. To illustrate this independently of the threshold choice, take two protected qubits and one gauge qubit with axes $X_g, Z_g$, and let $W = \langle (Z_1, X_g), (X_1, Z_g) \rangle$. Then $K = 0$, $v = 1$, and $E_* = \langle X_1, Z_1 \rangle$. The choices $T_X = \langle X_g \rangle$ and $T_Z = \langle Z_g \rangle$ both satisfy~\eqref{eq:E7}, giving $V = \langle Z_1 \rangle$ and $\langle X_1 \rangle$, respectively. The CNOT $1 \to 2$ fixes $Z_1$ and sends $X_1$ to $X_1 + X_2$, so the gains are zero and one.

Even the maximum over matchings can depend on the slice. Adjoining $(X_2, 0)$ to $W$ adds $X_2$ to both visible spaces and to $E_*$. Now $2 \to 1$ sends $Z_1$ to $Z_1 + Z_2$, giving maximum gain one for $T_X$, whereas every matching preserves $\langle X_1, X_2 \rangle$ for $T_Z$.

Both examples can occur at physical cuts. The displayed generators commute in the total logical-plus-gauge pairing. Complete them to a symplectic basis in which they are distinct $Z$ axes, and copy the corresponding computational bits by CNOTs to fresh zeros on the left, keeping the original register on the right. Each copy has a $ZZ$ stabilizer with its original. A left-supported label commuting with the center can use only $Z$'s on the copies, whose images are exactly the chosen generators.

\medskip
\noindent\textit{Allowed Pauli pairs.}---A Pauli that anticommutes with an output center generator or a reference slice stabilizer has zero expectation. For the remaining pairs use
\[
\langle\Phi_k| A_0 \otimes B_0^* |\Phi_k\rangle = 2^{-k} \Tr(A_0 B_0^\dagger).
\]
By Pauli orthogonality, an output label $(\xi,z) \in W$ requires the reference logical label $g^{-1}\xi \in V$ for nonzero expectation. When these labels agree as required, the expectation has modulus $|\langle\phi|P_z|\phi\rangle|$, with $P_z$ the gauge Pauli of label $z$.

Let $H$ include \emph{all} physical label pairs on $AA'$ satisfying these constraints, including any whose coefficient happens to vanish. This linear space maps onto $W_F$ with $F = gV$, since both supported lifts exist for every allowed output label. The output kernel has dimension $s$ and the reference kernel $s+a$. For gauge labels $t, t' \in T$ on the reference side the physical pairing is
\[
[\xi,\xi']_L + [z,z']_G + [g^{-1}\xi, g^{-1}\xi']_L + [t,t']_G = [z,z']_G.
\]
Here $g$ is symplectic, $T$ is isotropic, and the field has characteristic two. Pulling back $\omega$ along the surjection preserves its rank and adds $2s+a$ radical dimensions. Hence $u(H) = 2s + a + u(W_F)$.

For Hermitian Paulis on any label space $H$ of dimension $2e+f$ and pairing rank $2e$, every density matrix $\sigma$ satisfies
\begin{equation}
\label{eq:E11}
\sum_{h \in H} |\Tr(\sigma P_h)|^2 \le 2^{e+f} = 2^{u(H)}.
\end{equation}
To see this, split off $e$ symplectic pairs, pair the radical axes successively with ambient duals, orthogonalize after each pair, and complete a symplectic basis. The $Z$ axes have a unique joint positive ray by trace. Products of the $X$ axes generate all orthogonal sign patterns from it, realizing ordinary Pauli coordinates. In these coordinates $H$ acts on only $e+f$ qubits. The full sum of squared Pauli expectations there equals $2^{e+f}$ times their reduced purity by trace orthogonality, proving~\eqref{eq:E11}.

Expand $\rho$ in Paulis on $2m$ qubits. Cauchy--Schwarz and~\eqref{eq:E11}, applied to $\rho$ and to $|w\rangle\langle w|$, give
\begin{equation}
\label{eq:E12}
\begin{aligned}
\|\rho\|_\infty
&= 2^{-2m} \max_{\|w\|=1} \sum_{h\in H} \Tr(\rho P_h)\langle w|P_h|w\rangle \\
&\le 2^{-2m + u(H)}
= 2^{-2m + 2s + a + u(W_F)} \\
&\le 2^{-2m + 2s + 2a + \dim(gV \cap E_*)}
= R_I^{-1} 2^{-\Delta},
\end{aligned}
\end{equation}
using~\eqref{eq:E8} and~\eqref{eq:E9}. The first inequality is sharp over $\phi$. The output gauge projection of a maximum isotropic subspace of $H$ is isotropic by the pairing identity. Extend that projection to a Lagrangian and choose its stabilizer state as $\phi$. The resulting target has $u(H)$ independent local Pauli expectations of unit modulus. Its marginal is supported on their joint signed eigenspace of dimension $2^{2m-u(H)}$, forcing equality in the first bound.

Let $\Pi_g$ project onto the image of the isometry $\phi \mapsto \Psi_{g,\phi}$. For each refined unit vector $\chi$, $\|\Pi_g\chi\|^2 = \max_{\|\phi\|=1} |\langle\Psi_{g,\phi}|\chi\rangle|^2$ by normalizing the projection when nonzero. The bound~\eqref{eq:E12} is uniform over $\phi$, so~\eqref{eq:E2} and~\eqref{eq:E3} apply even when the optimizing gauge differs between trajectories. Averaging over the refined outputs gives
\begin{equation}
\label{eq:E13}
p = \Tr(\Pi_g \rho_{\mathrm{out}}) \le \min\bigl\{1,\, 2^{B-\Delta}\bigr\},
\end{equation}
where $\rho_{\mathrm{out}}$ is the corrected state of the code slots and reference. This argument allows arbitrary entanglement between the output gauge and a discarded environment.

\medskip
\noindent\textit{Selecting one request.}---For $q_{\mathrm{cut}} = 0$ the empty matching proves~\eqref{eq:E1}. Otherwise the prefix choice ensures
\[
2v + 3q_{\mathrm{cut}} \le 7q_{\mathrm{cut}} + 2 \le k.
\]
The ranks of the $x$ and $z$ projections on $V$ sum to at least $v \ge 2q_{\mathrm{cut}}$. If the $x$ rank is at least $q_{\mathrm{cut}}$, choose $q_{\mathrm{cut}}$ independent coordinate functionals $x_i|_V$, indexed by $i \in I$. With $X_i, Z_i$ the logical unit labels, put $E' = E_* + \operatorname{span}\{X_i, Z_i : i \in I\}$. Modulo $E'$ the $X_j$ span dimension at least $k - 2v - 2q_{\mathrm{cut}} \ge q_{\mathrm{cut}}$. Choose independent images $X_{j(i)}$, necessarily at distinct sites outside $I$. The matching $i \to j(i)$ sends
\begin{equation}
\label{eq:E14}
w \longmapsto w + \sum_{i\in I} \bigl(x_i(w) X_{j(i)} + z_{j(i)}(w) Z_i\bigr).
\end{equation}
On $V \subseteq E_*$, reduction modulo $E'$ leaves the independent $X_{j(i)}$ with independent coefficients. If the $x$ rank is smaller, choose independent $z_i|_V$ and independent $Z_{j(i)}$ modulo the same enlargement for this $I$. Reverse the arrows to leave the terms $z_i(w) Z_{j(i)}$ modulo $E'$. In either case the quotient rank is $q_{\mathrm{cut}}$. Passing to the smaller subspace $E_*$ can only increase that rank. Thus $\Delta = \operatorname{rank}(\pi_{L/E_*} g|_V) \ge q_{\mathrm{cut}}$. Combining with~\eqref{eq:E13} proves the execution bound of Theorem~\ref{thm:execution} (Eqs.~\eqref{eq:thm5-exec} and~\eqref{eq:E1}) using a single call.

% -------------------------------------------------------------------------
\subsection{Operational meaning under noise}
\label{app:E4}

After applying the physical frame, test $JJ^\dagger$. On the code space apply $J^\dagger$ and discard the gauge. Send leakage to an orthogonal erasure flag. The reference embedding cancels in the Bell contraction, so the resulting protected Bell fidelity equals $p$ in~\eqref{eq:E13} (the physical Bell overlap $P$ of~\eqref{eq:bell-overlap}). We use squared fidelity. Thus $p = f^2$ for root fidelity $f$, and $p = s_c f_c$ for code probability $s_c$ and conditional squared fidelity $f_c$ when $s_c > 0$. A guarantee restricted to certain gauge histories may exclude the input chosen in Sec.~\ref{app:E2}.

Let $\mathcal{M}$ denote this flagged channel for the chosen input gauge, and let $\mathcal{U}$ be the ideal channel with unused flag. The diamond norm allows an arbitrary reference. For a difference of states the positive and negative parts have equal trace, so event probabilities differ by at most half the trace norm. The ideal Bell event has probability one. Consequently
\begin{equation}
\label{eq:E15}
\delta_\diamond = \tfrac{1}{2}\|\mathcal{M} - \mathcal{U}\|_\diamond \le \epsilon < 1
\quad\Longrightarrow\quad
p \ge 1 - \epsilon, \qquad
C_D t_Q N_{\mathrm{peak}}^\gamma \ge q_{\mathrm{cut}} + \log_2(1 - \epsilon).
\end{equation}
A bound $\epsilon$ on the full diamond norm gives $p \ge 1 - \epsilon/2$.

For the Haar-average squared overlap $\bar{f}$ of the whole protected register, count erasures as failures. Undo the desired unitary and write $A_i$ for the nonerasure Kraus operators on dimension $d_L = 2^k$. Bell contraction and Haar averaging give
\begin{equation}
\label{eq:E16}
p = d_L^{-2} \sum_i |\Tr A_i|^2, \qquad
\bar{f} = \frac{d_L p + s_{\mathrm{av}}}{d_L + 1}, \qquad
s_{\mathrm{av}} = d_L^{-1} \sum_i \Tr(A_i^\dagger A_i) \le 1.
\end{equation}
Indeed, averaging independent coordinate phases leaves only paired indices in the second moment of $|\psi\rangle\langle\psi|$. Permutations make the distinct-coordinate moment $\mathbb{E}|\psi_i|^2|\psi_j|^2$ a common $b_0$. Rotating two coordinates equally gives $a_0 = (2a_0 + 4b_0)/4$ for $a_0 = \mathbb{E}|\psi_i|^4$. Trace one now gives the second moment $(I + \mathrm{SWAP})/[d_L(d_L + 1)]$. Contracting with each $A_i \otimes A_i^\dagger$ proves the formula. In particular $p \ge ((d_L + 1)\bar{f} - 1)/d_L$.

Physical recovery incurs its own crossing cost. Product corrections preserve Schmidt rank on refined vectors. Exceptional trajectories of total probability $\beta$ add at most $\beta$ to the bound~\eqref{eq:E13}. Accepting a union of $L_s$ orthogonal Pauli translates of the target space costs at most a factor $L_s$, by applying the same bound to each translate and summing. A nonlocal syndrome projection can itself increase rank.

\medskip
\noindent\textit{Bell replicas and the reset record.}---The following single-call example compares the accuracy of an \emph{averaged decoded channel} with the physical Bell overlap in~\eqref{eq:E13}. Its local stochastic Pauli representation holds only after averaging over the reset coins.

Take $k = 4^m$ with $m \ge 1$ and encode bare data together with $h \ge 1$ replicas of every directed Bell link in the two permutation networks of Appendix~\ref{app:thm6}. Each link is initially in $|\Phi^+\rangle = (|00\rangle + |11\rangle)/\sqrt{2}$, with its halves stored at the endpoints. This is a distance-one stabilizer encoding. For a fixed matching, route the control bits out and back as in Appendix~\ref{app:thm6}. The planar implementation uses $O(h\log_2 k)$ ports per station, $O(k(h\log_2 k)^2)$ slots, and constant depth, with the links supplied in the encoded input. Independently for each used edge, select one replica uniformly. Reset the two endpoints of that consumed pair to $|c,c\rangle$ using a shared fair bit $c$, independent across edges. Leave all unselected replicas intact.

On an actual refined Kraus trajectory the reset coin is fixed. The returned pair is $|00\rangle$ or $|11\rangle$, each of Schmidt rank one across its endpoints. Every $(P_A \otimes P_B)|\Phi^+\rangle$ has Schmidt rank two. A physical Pauli also factors across the pair and the remaining qubits, so acting on those qubits cannot change this conclusion. \emph{Whenever at least one link is consumed, neither reset outcome satisfies the trajectory-wise Pauli condition~\eqref{eq:success}.}

Discarding the coin gives a different ensemble description of the same averaged state. With $|\Phi^-\rangle = (|00\rangle - |11\rangle)/\sqrt{2}$,
\[
\tfrac{1}{2}\bigl(|00\rangle\langle 00| + |11\rangle\langle 11|\bigr)
= \tfrac{1}{2}\bigl(|\Phi^+\rangle\langle\Phi^+| + |\Phi^-\rangle\langle\Phi^-|\bigr).
\]
On encoded inputs this is equivalent to a $Z$ error with probability $1/2$ on a designated endpoint of the selected replica. Averaging also over the replica choices gives a Pauli error $E$ with
\[
\Pr\{S \subseteq \supp E\} \le (2h)^{-|S|}
\]
for every set $S$ of physical slots. The probability is zero if $S$ contains an ineligible endpoint or requires two replicas of one edge. For eligible endpoints on distinct edges the factors $1/(2h)$ multiply. This Pauli decomposition of the averaged channel cannot replace the local refined trajectories in~\eqref{eq:E2}.

Decoding by retaining the bare data and discarding the link registers gives the exact requested channel, including on inputs entangled with a reference. The flagged physical test also checks the encoded link states. For $u_{\mathrm{link}}$ consumed Bell links it gives
\[
p = 2^{-u_{\mathrm{link}}}, \qquad
|\langle\Phi^+|00\rangle|^2 = |\langle\Phi^+|11\rangle|^2 = \tfrac{1}{2}.
\]
Thus increasing $h$ makes the averaged local stochastic strength arbitrarily small while leaving the physical overlap unchanged for the same routing. Joint $XX, ZZ$ measurements followed by Pauli corrections could restore the links. Such a recovery would supply entanglement across the endpoints and must be charged if performed physically.

% -------------------------------------------------------------------------
\subsection{Storage with local gauge generators}
\label{app:E5}

Suppose $k > 0$, the gauge generators have diameter at most $R_0$, and
\[
d = d_{\mathrm{dressed}} = \min_{P \in \mathcal{S}^\perp \setminus \mathcal{G}} \wt P.
\]
The center may be nonlocal. We first derive a storage bound using only gauge locality and bounded density, generalizing Bravyi's two-dimensional cleaning-and-gaps argument~\cite{Bravyi2011} to arbitrary fixed dimension $D$.

\medskip
\noindent\textit{Cleaning.}---Suppose a region $I$ supports no nontrivial bare logical. Write $r_I$ for restriction to $I$ and $[\cdot,\cdot]_I$ for the symplectic form on $I$, with orthogonal complements on restricted spaces taken with respect to $[\cdot,\cdot]_I$. Zero extension from $I$ gives
\[
(r_I\mathcal{G})^\perp
= r_I(\mathcal{P}_I \cap \mathcal{G}^\perp)
\subseteq r_I(\mathcal{P}_I \cap \mathcal{S}).
\]
For any dressed $P \in \mathcal{S}^\perp$ and any $Q \in \mathcal{P}_I \cap \mathcal{S}$, support in $I$ gives $[r_I(P), r_I(Q)]_I = [P,Q] = 0$, hence $r_I(P) \in (r_I(\mathcal{P}_I \cap \mathcal{S}))^\perp \subseteq ((r_I\mathcal{G})^\perp)^\perp = r_I\mathcal{G}$. Cancel the restriction with gauge generators, dropping all generators missing $I$. Only sites within $R_0$ of $I$ change, and the protected class is preserved.

\medskip
\noindent\textit{Boxes and gaps.}---The inner shell of width $w > R_0$ of a cube of side $l$ contains at most $C_{D,w}(1+l)^{D-1}$ slots, by covering the face strips with unit balls. For $D \ge 2$, sufficiently large $d$, and sufficiently small constant $c > 0$, this is less than $d$ for every $l \le \ell = c d^{1/(D-1)}$. We show that such a cube supports no nontrivial bare logical by induction on $\lceil l/(2w) \rceil$. A nontrivial bare logical is dressed and outside $\mathcal{G}$ because $\mathcal{G}^\perp \cap \mathcal{G} = \mathcal{S}$. Clean it off the concentric interior of side $l - 2w$ using the induction hypothesis, taking the interior empty for $l \le 2w$. The generators used stay inside the cube. The resulting dressed representative outside $\mathcal{G}$ is supported on fewer than $d$ shell slots, a contradiction. In one dimension the shell size is uniformly bounded for all lengths. A larger distance would exclude bare logicals even on an interval containing the whole code, contradicting $k > 0$.

For $D \ge 2$, place cubes of side $\ell$ with period $\ell + w$ in each direction. Each gauge generator meets at most one cube. A bare operator on their union therefore commutes with the gauge generators separately on each cube, so every cube factor is central. The union supports no nontrivial bare logical. Cleaning gives representatives of all dressed classes on the gaps. Some translation leaves at most
\[
N_{\mathrm{code}}\left[1 - \left(\frac{\ell}{\ell + w}\right)^D\right]
\le \frac{Dw N_{\mathrm{code}}}{\ell}
\]
gap qubits by averaging. At least $k$ qubits are needed there, since $\dim(\mathcal{S}^\perp / \mathcal{G}) = 2k$. This proves $k d^{1/(D-1)} = O_D(N_{\mathrm{code}})$, using $k \le N_{\mathrm{code}}$ for bounded $d$.

Under the additional service hypotheses of Theorem~\ref{thm:execution} with fixed $p_{\mathrm{ov}} > 0$ and growing $k$, Eq.~\eqref{eq:E1} gives $t_Q N_{\mathrm{peak}}^\gamma = \Omega_D(k)$. Combining this execution bound with the storage bound and $N_{\mathrm{code}} \le N_{\mathrm{slot}} \le c_{\mathrm{slot}} N_{\mathrm{peak}}$ gives
\begin{equation}
\label{eq:E17}
\begin{aligned}
D \ge 2:\quad &N_{\mathrm{peak}} = \Omega_D\!\left(\max\bigl\{k d^{1/(D-1)},\, (k/t_Q)^{D/(D-1)}\bigr\}\right), \\
D = 1:\quad &d = O(1), \qquad t_Q = \Omega(k),
\end{aligned}
\end{equation}
establishing~\eqref{eq:thm5-combined} and completing the proof of Theorem~\ref{thm:execution}.

\medskip
\noindent\textit{Gate locality alone.}---To see why storage needs a locality hypothesis on the code, take $k = \lfloor n/2 \rfloor$ and a uniformly random isotropic $(n-k)$-space $\mathcal{S}$ on $n$ qubits. Such spaces exist, for instance as spans of $Z$ axes. Every nonzero vector extends to a symplectic basis. Invariance and counting therefore give
\[
\Pr\{P \in \mathcal{S}^\perp\} = \frac{2^{n+k} - 1}{2^{2n} - 1}
\]
for every nonzero label $P$. For $0 < \xi < 1/2$, the number of labels of weight at most $\xi n$ is bounded by $2^{n[H_2(\xi) + \xi\log_2 3]}$, where $H_2(x) = -x\log_2 x - (1-x)\log_2(1-x)$. Indeed, for $j \le \xi n$ the factor $\xi^j(1-\xi)^{n-j}$ in the binomial sum is at least $2^{-nH_2(\xi)}$, and there are $3^j \le 3^{\xi n}$ choices of nonidentity labels on a fixed support. Take $\xi = 1/20$, for which the bracket is below $1/2$. A union bound over nonzero low-weight labels tends to zero, giving stabilizer codes with $d = \Omega(n)$.

These codes permit local-gate execution on a connected $n$-site grid at unrestricted depth. Rotate the occupied factors of one generator to $Z$, then apply CNOTs from its other occupied sites into a pivot, leaving only the pivot $Z$. Fix the sign with $X$. Commutation permits only $I, Z$ on that pivot in the remaining generators, so clear it by row multiplication and recurse. This defines a decoder and logical Pauli coordinates. Route any pair by neighboring swaps and undo the routing. The same $n$ sites suffice to decode, act, and reencode. With $k = \Theta(n)$ and $d = \Omega(n)$, this family violates the storage bound in every fixed dimension if one assumes only gate locality.

% -------------------------------------------------------------------------
\subsection{Changes of interface and bare inputs: Proof of Proposition~\ref{prop:interface}}
\label{app:E6}

\begin{proposition}[Changes of encoding and bare inputs]
\label{prop:interface}
Assume the common hardware, local adaptive instruments, and conditioned initial ancilla separability model~\eqref{eq:cq-sep} ($\omega_{CW}$) of Sec.~\ref{app:E1}.
\begin{enumerate}
\item \emph{Interface transfer.} Fix a stabilizer isometry $J_0$, a cut, and the space $V$ of logical Pauli labels representable on its left, and set $r(g) = \dim V - \dim(V \cap g^{-1}V)$ for the symplectic action $g$ of a logical Clifford. For linear maps $F, H_g$ on the full physical registers, set $b_i = \log_2 \OSR(F)$ and $b_o = \log_2 \OSR(H_g)$ across this cut. For encoding isometries $V_{\mathrm{in}}$ and $V_{\mathrm{out},g}$ with $FJ_0 = V_{\mathrm{in}}$, exact service with $H_g V_{\mathrm{out},g} = J_0$ requires $B + b_i + b_o \ge r(g)$, whereas approximate service with $H_g^\dagger J_0 = V_{\mathrm{out},g}$ obeys $p \le \|H_g\|_\infty^2\, 2^{B + b_i + b_o - r(g)}$.
\item \emph{Bare input terminals.} Fix bare input terminals and any one fixed output isometry $V_{\mathrm{out}}$ (including encoding in the cost). Ordering the split slots individually (including co-located input terminals), there is a cut obeying the geometric bound in~\eqref{eq:E1}--\eqref{eq:E2} with $n = \lfloor k/2 \rfloor$ bare input terminals on the left. Exact service of both the identity and the matching that swaps each of those $n$ left terminals with a distinct right terminal requires worst-case $B \ge n = \lfloor k/2 \rfloor$. If every partial SWAP matching achieves squared physical Bell overlap at least a constant $p_{\mathrm{ov}} > 0$ for the whole program, then for every fixed integer $t > 1/p_{\mathrm{ov}}$,
$B \ge \lfloor n/t \rfloor + \tfrac{1}{2}\log_2\bigl[tp_{\mathrm{ov}}(tp_{\mathrm{ov}}-1)/(t(t-1))\bigr] = \Omega_{p_{\mathrm{ov}},t}(k)$;
specializing to a fixed integer depending only on $p_{\mathrm{ov}}$, such as $t = \lceil 2/p_{\mathrm{ov}} \rceil$, yields $B = \Omega_{p_{\mathrm{ov}}}(k)$.
\end{enumerate}
\end{proposition}

\begin{proof}
\emph{Transfer.}---Use a stabilizer isometry $J_0$ and its cut from Sec.~\ref{app:E2}, with local zero padding as needed and reference $J_0^*$. For input and output isometries $V_{\mathrm{in}}, V_{\mathrm{out},g}$, suppose linear maps on the physical spaces satisfy
\[
FJ_0 = V_{\mathrm{in}}, \qquad
H_g V_{\mathrm{out},g} = J_0, \qquad
b_i = \log_2 \OSR(F), \quad b_o = \log_2 \OSR(H_g).
\]
For exact service the ideal output is pure, so every nonzero refined vector lies on the ideal ray. Applying $F$, the service, and $H_g$ increases the input Schmidt rank by at most a factor $2^{b_i + B + b_o}$. The aligned target has rank $R_I 2^{r(g)}$ by Sec.~\ref{app:E2}. Hence $B + b_i + b_o \ge r(g)$. Existence of physical linear extensions of the stated operator Schmidt ranks suffices.

For approximate service use the output condition $H_g^\dagger J_0 = V_{\mathrm{out},g}$, keeping $FJ_0 = V_{\mathrm{in}}$. If $H_g$ is a contraction satisfying the exact left-inverse condition, the positive operator $I - H_g^\dagger H_g$ vanishes on the output image by equality of norms. The adjoint condition then follows. For a normalized refined vector $\chi$ the overlap identity is
\[
\langle (V_{\mathrm{out},g} U_g \otimes J_0^*)\Phi_k | \chi \rangle
= \langle (J_0 U_g \otimes J_0^*)\Phi_k | (H_g \otimes I)\chi \rangle.
\]
The transformed vector has rank at most $R_I 2^{B + b_i + b_o}$ and norm at most $\|H_g\|_\infty$. Applying~\eqref{eq:E3} with its squared norm retained and averaging gives
\begin{equation}
\label{eq:E18}
p \le \|H_g\|_\infty^2\, 2^{B + b_i + b_o - r(g)}.
\end{equation}
For fixed positive fidelity, bounded norm, and uniform $o(k)$ rank costs, the matching from Sec.~\ref{app:E3} for $J_0$ thus preserves a linear lower bound.

\medskip
\noindent\textit{Exact service from bare terminals.}---Choose a prefix of the ordering containing exactly $n = \lfloor k/2 \rfloor$ bare terminals. Attach a Bell partner locally to each terminal, giving initial Schmidt rank one. Let $X$ denote the $n$ left references and $Y$ a set of $n$ right references. Pair them by a bijection, leaving any spare reference on the right. Let $A$ now denote the left physical output and $\Psi = (V_{\mathrm{out}} \otimes I)\Phi_k$ the ideal identity Bell vector for the fixed output isometry $V_{\mathrm{out}}$. The identity and the program swapping all paired inputs have target ranks equal to the Schmidt ranks of $\Psi$ across $AX$ and $AY$, respectively. This follows by moving the swaps to the reference using $(U \otimes I)\Phi_k = (I \otimes U^{\mathsf{T}})\Phi_k$.

We derive the entropy inequality for these cuts. For positive definite states $\rho, \sigma$ on $UW$, define the positive operator $\mathcal{D}(X_0) = \sigma X_0 \rho^{-1}$ on Hilbert--Schmidt space. Matrix units between the two eigenbases diagonalize both multiplications, giving
\[
\langle\sqrt{\rho},\, (-\log_2 \mathcal{D})\sqrt{\rho}\rangle
= \Tr\rho(\log_2\rho - \log_2\sigma) = D(\rho\|\sigma).
\]
The map $T(X_0\sqrt{\rho_U}) = (X_0 \otimes I)\sqrt{\rho}$ is isometric by partial trace. Also $T^\dagger \mathcal{D} T = \mathcal{D}_U$ for the marginal pair, since the form on $X_0\sqrt{\rho_U}, Y_0\sqrt{\rho_U}$ equals $\Tr X_0^\dagger \sigma_U Y_0$. For $H > 0$, completing the square gives
\[
\langle v_0, H^{-1} v_0 \rangle
= \max_z \bigl\{2\operatorname{Re}\langle v_0, z\rangle - \langle z, H z\rangle\bigr\}.
\]
For $v_0 \in \operatorname{im} T$, restricting the maximization to $z \in \operatorname{im} T$ proves $(T^\dagger H T)^{-1} \le T^\dagger H^{-1} T$. Take $H = \mathcal{D} + tI$, subtract the same scalar resolvent on both sides, and integrate using
\[
-\log_2 x = \frac{-\ln x}{\ln 2}
= \frac{1}{\ln 2} \int_0^\infty \left(\frac{1}{x + t} - \frac{1}{1 + t}\right) dt
\qquad (x > 0).
\]
The difference in the integrand is $O(t^{-2})$ at infinity. Spectral calculus gives $-\log_2 \mathcal{D}_U \le T^\dagger(-\log_2 \mathcal{D})T$. Testing on $\sqrt{\rho_U}$ yields $D(\rho_U\|\sigma_U) \le D(\rho\|\sigma)$.

Write $S(\rho) = -\Tr\rho\log_2\rho$, and let $Z$ denote the remainder of the pure state $\Psi$ outside $AXY$. Compare $\rho_{AXZ}$ to $(I_A / \dim A) \otimes \rho_{XZ}$ and trace out $Z$. Expansion gives $S(AX) + S(XZ) \ge S(X) + S(AXZ)$. For singular states, first mix $\rho_{AXZ}$ with vanishing white noise and form the comparison state from the new marginal. Take the limit in the entropy inequality by continuity of $-x\log_2 x$ at zero. Complementary nonzero spectra agree by purity, and all references are maximally mixed. Thus
\begin{equation}
\label{eq:E19}
S(AX) + S(AY) \ge S(X) + S(Y) = 2n.
\end{equation}
By concavity of $\log_2$ on reciprocal nonzero eigenvalues with eigenvalue weights, $S(\rho) \le \log_2 \operatorname{rank}\rho$. At least one program therefore needs $B \ge n$ by~\eqref{eq:E2}.

\medskip
\noindent\textit{Approximate service from bare terminals.}---Choose a fixed integer $t > 1/p_{\mathrm{ov}}$ and $t$ disjoint groups of $\lfloor n/t \rfloor$ pairs. Program $i$ swaps just group $i$. Moving these swaps to the reference gives left sets $X_i$ for the same vector $\Psi$, with
\[
|X_i \setminus X_j| = |X_j \setminus X_i| = e = 2\lfloor n/t \rfloor
\qquad (i \ne j).
\]
Each difference contains the references moved in by one group and those left in place by the other. For the worst-case cost $B$, let $r = \lfloor 2^B \rfloor$. Truncate $\Psi$ to its first $r$ Schmidt terms across $AX_i$, obtaining an unnormalized vector $\psi_i$. By~\eqref{eq:E2} and the spectral sum in~\eqref{eq:E3}, even for a mixed actual output, $p_i = \|\psi_i\|^2 = \langle\Psi|\psi_i\rangle \ge p_{\mathrm{ov}}$.

Put $C = A(X_i \cap X_j)$, $E = X_i \setminus X_j$, $F = X_j \setminus X_i$, and let $D'$ be the remaining registers. Compare Schmidt terms $\alpha(CE)\beta(FD')$ and $\eta(CF)\zeta(ED')$, including the Schmidt coefficients in $\alpha, \eta$ and normalizing $\beta, \zeta$. Tracing the full expansion over $FD'$ gives a sum of positive terms, so tracing also over $C$ gives $\Tr_C |\alpha\rangle\langle\alpha| \le \rho_E = 2^{-e} I_E$. The analogous bound holds for $\eta$ on $F$. Viewed as matrices with rows in $C$, both have operator norm at most $2^{-e/2}$. The inner product of the two terms is
\[
\sum_{d, e', f'} (\alpha^\dagger \eta)_{e'f'}\, \overline{\beta}_{f'd}\, \zeta_{e'd}.
\]
Columnwise Cauchy--Schwarz bounds its modulus by $\|\alpha^\dagger \eta\|_\infty \|\beta\|_F \|\zeta\|_F \le 2^{-e}$, where $\|\cdot\|_F$ denotes the Frobenius norm. At most $r^2$ such products enter each cross term. Set $s_{\mathrm{sum}} = \sum_i p_i \ge t p_{\mathrm{ov}} > 1$. Cauchy--Schwarz against $\Psi$ and $r \le 2^B$ now give
\begin{equation}
\label{eq:E20}
\begin{aligned}
s_{\mathrm{sum}}^2 &\le \Bigl\|\sum_i \psi_i\Bigr\|^2
\le s_{\mathrm{sum}} + t(t-1) r^2 2^{-e}, \\
B &\ge \frac{e}{2} + \frac{1}{2}\log_2 \frac{t p_{\mathrm{ov}}(t p_{\mathrm{ov}} - 1)}{t(t-1)}.
\end{aligned}
\end{equation}
The first term is $\lfloor n/t \rfloor = \Omega_{p_{\mathrm{ov}},t}(k)$ for any fixed integer $t > 1/p_{\mathrm{ov}}$; specializing to a fixed choice depending only on $p_{\mathrm{ov}}$, such as $t = \lceil 2/p_{\mathrm{ov}} \rceil$, yields $B = \Omega_{p_{\mathrm{ov}}}(k)$ and proves the claim for whole-program Bell fidelity.
\end{proof}

% =========================================================================
% APPENDIX F: COHERENT-CLOCK NONSTABILIZER SEPARATION & FINITE CHECKS
% =========================================================================
\section{Coherent-Clock Nonstabilizer Separation and Finite Verification Summary}
\label{app:thm6}

\subsection{Coherent-Clock Nonstabilizer Encoding and Proof of Theorem~\ref{thm:clock}}
\label{app:F1}

We now prove that the fixed Pauli subsystem interface hypothesis in Theorem~\ref{thm:execution} is mathematically indispensable: removing the Pauli structure permits a fixed distance-one nonstabilizer encoding that serves arbitrary sequences of directed partial CNOT matchings and single-qubit layers noiselessly at strictly smaller crossing budget $t_Q N_{\mathrm{peak}}^{(D-1)/D} = o(k)$ (in particular, $\widetilde{O}(k^{3/2})$ planar sites at constant quantum depth).

\begin{theorem}[Coherent-clock nonstabilizer encoding]
\label{thm:clock}
For each fixed $D \ge 1$, take $k = L_{\mathrm{clk}}^D$, $L_{\mathrm{clk}} = 2^\ell$, $\ell \ge 1$, and $M_{\mathrm{clk}} = 4L_{\mathrm{clk}}$. There is a fixed distance-one nonstabilizer encoding $V_{\mathrm{clk}} = M_{\mathrm{clk}}^{-1/2}\sum_{j=0}^{M_{\mathrm{clk}}-1} C_j$, where the isometries $C_j$ have mutually orthogonal ranges. On a supplied encoded input, the processor provides noiseless service for arbitrarily many directed partial CNOT matchings and arbitrary one-qubit layers. It uses local gates, measurements, resets, and instantaneous classical feedforward and assumes exact synthesis of the required local controlled gates. For each request $U$, the Kraus operators of the refined records $\mu$ satisfy
\begin{equation}
\label{eq:thm6-kraus}
K_\mu C_j = c_\mu C_{j+1} U, \qquad \sum_\mu |c_\mu|^2 = 1 \qquad (j \bmod M_{\mathrm{clk}}).
\end{equation}
Thus $K_\mu V_{\mathrm{clk}} = c_\mu V_{\mathrm{clk}} U$, also with a reference. The per-layer resources include all clocks, rails, and work and exclude initialization of the encoded input. They satisfy
\begin{equation}
\label{eq:thm6-scaling}
N_{\mathrm{peak}} = \widetilde{O}_D\bigl(k^{1+1/D}\bigr), \qquad
t_Q = \begin{cases} O_D(1), & D \ge 2, \\ \widetilde{O}(1), & D = 1, \end{cases} \qquad
t_Q N_{\mathrm{peak}}^{(D-1)/D} = o(k).
\end{equation}
This separation concerns ideal gate service. It gives no noise tolerance for the distance-one encoding.
\end{theorem}

\noindent\textit{Proof strategy.}---To evade the fixed Pauli crossing bound of Theorem~\ref{thm:execution} while returning to a single fixed code space, we superpose $M_{\mathrm{clk}} = 4L_{\mathrm{clk}}$ mutually orthogonal pipeline blocks whose request-independent Bell-pair reflection rails advance at staggered ages so that only block~$j$ is ready in branch~$j$, and every refined measurement record maps $C_j \mapsto c_\mu C_{j+1} U$ with an identical scalar amplitude~$c_\mu$ across all~$j$. Each ready block routes arbitrary permutations through a reflected Bene\v{s} network in constant quantum depth using simultaneous Bell teleportation, corrects both endpoint Paulis and path-order commutation phases $(-1)^\sigma$ coherently onto a readiness pulse, and clears unused ready links and idle blocks with matching $1/2$-amplitude outcome statistics so that no measurement leaks clock information. Folding the $2L_{\mathrm{clk}}$ tiles along a reflected strip (or an enclosing cube via a recursive snake path) and embedding each cell's $O_D(\lambda)$ slots into a bounded-density lattice yields $N_{\mathrm{peak}} = O_D(k^{1+1/D}\lambda^D)$ at depth $t_Q = O_D(1)$ for $D \ge 2$ and $O(\lambda^2)$ for $D = 1$, achieving $t_Q N_{\mathrm{peak}}^{(D-1)/D} = o(k)$.

\begin{proof}
We construct fixed distance-one nonstabilizer isometries that support repeated exact directed partial CNOT matchings and arbitrary single-qubit layers from supplied encoded input, returning to the same isometry on every measurement record. With exact local gates, measurements, and instantaneous classical feedforward, write $\lambda = \log_2(2k)$. We establish the explicit per-call resource bounds on the common hardware,
\begin{equation}
\label{eq:F1}
N_{\mathrm{peak}} = O_D\bigl(k^{1+1/D}\lambda^D\bigr), \qquad
t_Q = \begin{cases} O_D(1), & D \ge 2, \\ O(\lambda^2), & D = 1, \end{cases}
\end{equation}
which in particular yield $O(k^{3/2}\lambda^2)$ slots at constant depth in two dimensions and imply~\eqref{eq:thm6-scaling}.

\medskip
\noindent\emph{Encoding.}---First take $L_{\mathrm{clk}} = 2^\ell$ with $\ell \ge 1$, $k = L_{\mathrm{clk}}^D$, and $M_{\mathrm{clk}} = 4L_{\mathrm{clk}}$. For other sizes, rounding up to the next such address set and padding with idle zeros costs at most a factor $2^D$ in addresses. Index blocks by $b \in \mathbb{Z}/M_{\mathrm{clk}}\mathbb{Z}$. Each block has data $D_b$ at $k$ addresses, clocks, two permutation networks, and outgoing handoff links. It owns both endpoints of each outgoing link, even when the receiving port lies in the next tile. Write $\ket{h}_b$ for all permanent one-hot clock copies of age $h$, and $\ket{R_b(h)}$ for the request-independent state of its links just before that step, starting with zeros at age zero. Define
\begin{equation}
\label{eq:F2}
\begin{aligned}
h_b(j) &= (j - b - 1) \bmod M_{\mathrm{clk}}, \\
\ket{C_j(\psi)} &= \ket{\psi}_{D_j} \bigotimes_{b \neq j} \ket{0^k}_{D_b}
  \bigotimes_b \bigl(\ket{h_b(j)}_b \ket{R_b(h_b(j))}\bigr), \\
V_{\mathrm{clk}}\ket{\psi} &= M_{\mathrm{clk}}^{-1/2} \sum_{j=0}^{M_{\mathrm{clk}}-1} \ket{C_j(\psi)}.
\end{aligned}
\end{equation}
The $C_j$ are isometries with mutually orthogonal clock labels. Thus $V_{\mathrm{clk}}^\dagger V_{\mathrm{clk}} = I$. In component $j$ only block $j$ is ready, at age $M_{\mathrm{clk}} - 1$. Its successor has age $M_{\mathrm{clk}} - 2$ and empty data. We act at $j$, hand off to its successor, advance link preparation in separate slots, and increment every age to $h_b(j+1)$.

The diagonal support of the normalized code projector, projected onto one complete clock copy, consists of all $M_{\mathrm{clk}}$ unit strings. For a stabilizer projector only the $Z$-type subgroup contributes to the computational diagonal. Its terms cancel in pairs on any string violating a sign equation, so the diagonal support is affine. Coordinate projections of affine sets are affine and closed under triple XOR. Three distinct unit strings (available since $M_{\mathrm{clk}} = 4L_{\mathrm{clk}} \ge 8$) have XOR of weight three, proving that the code is nonstabilizer. Clock orthogonality also gives, for any unpadded data address $i$,
\[
V_{\mathrm{clk}}^\dagger Z_{D_b, i} V_{\mathrm{clk}} = \left(1 - \frac{1}{M_{\mathrm{clk}}}\right) I + \frac{1}{M_{\mathrm{clk}}} Z_i.
\]
This one-site compression is nonscalar, proving exact detection distance one.

\medskip
\noindent\emph{Reflection rails.}---Along $d_0$ successive cells put two slots $+, -$ per cell. First swap the two local slots, then swap $(x, -)$ with $(x+1, +)$ for $0 \le x < d_0 - 1$. Each batch is disjoint. Together they give a cyclic shift in the order
\[
0^+, \ldots, (d_0 - 1)^+, (d_0 - 1)^-, \ldots, 0^-,
\]
including the case $d_0 = 1$. After $d_0$ shifts, $(x, +)$ reaches $(d_0 - 1 - x, -)$. Just before the shift at age $M_{\mathrm{clk}} - 1 - d_0$, coherently prepare $\ket{\Phi^+} = 2^{-1/2}(\ket{00}+\ket{11})$ between each designated plus slot and a stationary local zero. The shifts through age $M_{\mathrm{clk}} - 2$ inclusive total $d_0$. At readiness extract both halves of every pair and shift the empty rail. Since $1 \le d_0 \le 2L_{\mathrm{clk}} < M_{\mathrm{clk}} - 1$, each rail is injected once per cycle and returns to zeros. Specifying the positive Bell preparation and ordinary SWAPs fixes $\ket{R_b(h)}$ including its phase.

\medskip
\noindent\emph{Permutation networks.}---A reflection within each aligned interval of length $2^{a+1}$ complements the low $a+1$ address bits. The masks $2^{a+1} - 1$, $0 \le a < \ell$, have distinct highest set bits and form a triangular basis. Over the $D$ axes this gives $n_{\mathrm{bit}} = D\ell = \log_2 k$ masks $v_i$. Use binary labels $y$ for physical addresses $x = \bigoplus_i y_i v_i$. Flipping label bit $i$ is then a reflection. Reversing an entire coordinate complements its bits and preserves these differences.

Use a Bene\v{s} network with stage indices $1, 2, \ldots, n_{\mathrm{bit}}, n_{\mathrm{bit}} - 1, \ldots, 1$. At every stage each address has directed straight ($d_0 = 1$) and reflected Bell links for the indicated bit. Inject all origins of a reflection simultaneously. Opposite directed links have distinct arrivals. Separate arrival and departure ports for all stages and both networks cost $O(n_{\mathrm{bit}})$ per address.

To route a permutation, pair inputs and outputs by the first label bit. The requested connections form a degree-two bipartite multigraph between input pairs and output pairs. Color each even cycle alternately, including cycles of two parallel edges. The first switches send each input to the subnet whose first bit is its color, and the last switches take the colors to their destinations. Each color occurs once per vertex, defining a permutation on the remaining bits in each subnet. Recursion ends at one switch for $n_{\mathrm{bit}} = 1$. The paths use each address once per level on disjoint ports. All switch choices are classical functions of the request.

\medskip
\noindent\emph{Folded handoff.}---Arrange $M_{\mathrm{clk}}/2 = 2L_{\mathrm{clk}}$ tiles of side $L_{\mathrm{clk}}$ along axis one. Block $b$ visits tile $t = \min(b, M_{\mathrm{clk}} - 1 - b)$ in its own registers. The first coordinate $i$ of an address has position $t L_{\mathrm{clk}} + i$ for even $t$ and $t L_{\mathrm{clk}} + L_{\mathrm{clk}} - 1 - i$ for odd $t$. The positions for the same address in tiles $t, t+1$ sum to $2 t L_{\mathrm{clk}} + 2 L_{\mathrm{clk}} - 1$. A length-$2L_{\mathrm{clk}}$ reflection rail injected \emph{only on the source half} thus connects equal addresses in either direction, leaving the other half initially empty. The two turns $M_{\mathrm{clk}}/2 - 1 \to M_{\mathrm{clk}}/2$ and $M_{\mathrm{clk}} - 1 \to 0$ use on-site links between distinct registers. Allocate distinct rails for each transfer and place a permanent copy of the source clock at the receiving tile. The source readiness pulse controls the write at the destination.

\medskip
\noindent\emph{Coherent controls.}---In each first-axis row of length $L_{\mathrm{clk}}$, two subpositions per cell per direction give a $4L_{\mathrm{clk}}$-slot cyclic one-hot clock by the two swap batches. Each required age corresponds to a fixed pulse position. Permanent copies for injection, readiness, and incoming controls cost $O(n_{\mathrm{bit}})$ slots per cell. Transverse rails also draw their injection pulses from the rows containing their sources.

To distribute a clock bit $c$, take a path rooted at its position through the required users, with $s_\alpha$ temporary vertices initialized to $\ket{+}$. If the root is in the middle of a row, run to one end and then back across the row using distinct temporary slots on repeated visits. Each cell is visited a bounded number of times per path. Measure edge $ZZ$'s using two CNOTs per fresh parity ancilla and a computational readout, batching alternate edges. For fixed $c$ and parities, one assignment survives these diagonal projectors with amplitude $2^{-s_\alpha/2}$. Compute the XOR of parities from the root to each vertex and flip the corresponding bits so that all temporary copies equal $c$.

Use the copies as unchanged controls, allowing diagonal phases. Measuring them in the $X$ basis with outcomes $e_i$ contributes $2^{-s_\alpha/2}(-1)^{c\sum_i e_i}$. Apply $Z^{\bigoplus_i e_i}$ on the root and reset the measured slots. The net scalar is $2^{-s_\alpha}$ for each parity and erasure record, independent of $c$. This holds for entangled roots by linearity and retains any intended controlled phases. Parallel paths have separate slots. Shift the permanent clocks only after this erasure.

\medskip
\noindent\emph{Service and common measurement records.}---For a matching let $P$ be the permutation swapping each matched pair and fixing all other addresses. CNOT each control into a fresh zero, supplying zeros at all other addresses. Route this vector by $P$, use the arrivals as local CNOT controls at the targets, return the vector by $P^{-1}$ through the second network, and uncompute it from the unchanged original controls. On basis states this performs exactly the requested XORs and returns all work to zero. Linearity gives the same action with arbitrary spectators. Single-qubit layers act locally and leave both networks unused. Finally hand off all data. Thus at most three transport batches suffice.

For each request fix measurement locations and outcome registers across all clock components. Use controlled unitaries with specified relative phases. In each block, SWAPs controlled by readiness extract the used and unused ports and the transport inputs into separate zero work slots. In an idle block these work slots remain zero and the immature links are untouched. Condition the data gates and uncomputation on readiness. Extract all outgoing data before writing arrivals to the empty successor under the source control.

On a selected path of $l$ links, Bell-measure the input with the first departure and each intermediate arrival with the next departure. These measurements act simultaneously on disjoint slots. By~\eqref{eq:bell-vec}, the bra $\bra{B_{ab}} = 2^{-1/2}\sum_x (-1)^{ax}\bra{x, x\oplus b}$ contracted with $\ket{\Phi^+}$ sends $\ket{x}$ to $2^{-1}(-1)^{ax}\ket{x\oplus b}$. Contracting in path order gives
\begin{equation}
\label{eq:F3}
\begin{gathered}
2^{-l}(X^{b_l}Z^{a_l})\cdots(X^{b_1}Z^{a_1}) = 2^{-l}(-1)^\sigma X^{B'}Z^A, \\
A = \bigoplus_i a_i, \qquad B' = \bigoplus_i b_i, \qquad \sigma = \sum_{i>j} a_i b_j \bmod 2.
\end{gathered}
\end{equation}
Each later $Z$ crosses the earlier $X$'s. Compute the three bits classically. Apply $Z^A X^{B'}$ to the endpoint when ready and $Z^\sigma$ to a readiness copy, leaving amplitude $+2^{-l}$. The last phase matters across clock components. For example, outcomes $(0,1),(1,0)$ produce $ZX = -XZ$, leaving a minus sign after the endpoint correction alone. Move the corrected output by controlled SWAP.

Clear every unused ready link by measuring its ends separately in the $Z$ and $X$ bases. Outcomes $a, b$ have amplitude $2^{-1}(-1)^{ab}$ by Bell expansion. Apply $Z^{ab}$ to a readiness copy. This also clears the networks on a single-qubit request. Implement each ready measurement by the specified rotations followed by computational readout, using a CNOT and then a Hadamard on the first qubit for Bell measurement. At the same two scheduled positions in an idle block, apply $H \otimes H$ to the extracted work zeros before readout. Reset the measured slots by their recorded bits. Each idle outcome pair has amplitude $+1/2$, the conditional corrections act trivially, and idle outputs remain zero.

Allocate one outcome pair to the Bell measurement at the departure of each selected link, and one to the two single-site measurements of each unused link. Let $u_{\mathrm{rec}}$ count these scheduled pairs \emph{over all blocks, including idle blocks}. Each pair contributes the same positive factor $1/2$ to every component after correction. With ready rails empty and work cleared, perform the injections and rail shifts, erase temporary pulse copies, and increment the clocks. Write $v_{\mathrm{tel}}$ for the number of unconditional elementary teleportations in the physical layout below. For the requested unitary $U$ and every full record $\mu$, we obtain
\begin{equation}
\label{eq:F4}
\begin{aligned}
K_\mu \ket{C_j(\psi)} &= c_\mu \ket{C_{j+1}(U\psi)}, \\
c_\mu &= 2^{-u_{\mathrm{rec}} - \sum_\alpha s_\alpha - v_{\mathrm{tel}}}, \qquad \sum_\mu |c_\mu|^2 = 1.
\end{aligned}
\end{equation}
The unconditional teleportations also use~\eqref{eq:F3} with the phase corrected. There are $4^{u_{\mathrm{rec}} + v_{\mathrm{tel}}} 2^{2\sum_\alpha s_\alpha}$ records, since each fanout gives $s_\alpha$ parity bits and $s_\alpha$ erasure bits. This proves the normalization in~\eqref{eq:F4} and~\eqref{eq:thm6-kraus}. For each record the same complex scalar multiplies every $j$. Summing~\eqref{eq:F4} and reindexing $j$ gives $K_\mu V_{\mathrm{clk}} = c_\mu V_{\mathrm{clk}} U$, including with an external reference. The identity iterates without an intermediate refill.

\medskip
\noindent\emph{Bounded density and depth.}---Each cell requires $\nu = O_D(\lambda)$ slots including both visits, rails, stationary link halves, clocks, and fanout, with $O(\nu)$ pulse uses. Greedy coloring splits each bounded-incidence layer into a constant number of batches of disjoint gates within or between neighboring cells. Exact two-site gates suffice. To swap $x, y$ controlled by $c$, CNOT $x \to y$, toggle $x$ by $cy$, then repeat the CNOT. For the resulting Toffoli with controls $a, b'$, choose $W^2 = X$ exactly. Apply controlled $W$ from $b'$, toggle $b'$ by $a$, apply controlled $W^\dagger$ from $b'$, undo the toggle, and apply controlled $W$ from $a$. The exponent of $W$ is $b' - (a \oplus b') + a = 2ab'$, giving the required phases as well as the correct bit action.

For $D \ge 2$, replace each cell by a unit-lattice cube of side $C\nu$, with ports at constant spacing on a central line along axis one. Batch internal gates separately and neighbor gates by axis and edge parity so the routing regions are disjoint. Within one cell or two cells adjacent along axis one, use the single or concatenated port line. Route each pair up distinct endpoint columns to a private horizontal row and across. For neighbors along axis $i \neq 1$, use the $(1, i)$ plane. Shift the starts on one port line sideways one step to reserved columns, making all endpoint columns distinct. Join each pair in its own row between the lines. There are $O(\nu)$ rows to allocate, so a sufficiently large constant spacing and $C$ suffice. Each lattice point has at most one horizontal and one vertical passage, in separate registers.

Split each path at a meeting site. Prepare nearest-neighbor Bell links and teleport both inputs simultaneously to that site, correct by~\eqref{eq:F3}, act, and return on fresh links. Zero-length legs act locally. Bounded incidence gives constant slots per lattice point and constant depth. Routing is unconditional, including for qubits entangled with controls. In one dimension put $O(\nu)$ consecutive sites in each cell. Serialize the $O(\nu)$ gates within one or two cells, using $O(\nu)$ neighboring swaps per gate to gather and restore the registers. Batching by edge parity gives depth $O(\nu^2)$. The long fanout paths still use local parity batches.

The strip has $(M_{\mathrm{clk}}/2)k$ cells. Its slot count including immature rails and work is $O_D(M_{\mathrm{clk}} k \nu^D)$, proving~\eqref{eq:F1}. Setting $\gamma = (D-1)/D$ as in the crossing budget~\eqref{eq:thm5-exec} of Theorem~\ref{thm:execution}, for $D \ge 2$ we obtain
\[
t_Q N_{\mathrm{peak}}^{\gamma} = O_D\bigl(k^{1 - 1/D^2}\lambda^{D-1}\bigr) = o(k),
\]
since $(1 + 1/D)\gamma = 1 - 1/D^2$. For $D = 1$ the same product is $O(\lambda^2) = o(k)$. Together with~\eqref{eq:F1}, this establishes~\eqref{eq:thm6-scaling}.

\medskip
\noindent\emph{Bounding cube with the same period.}---Let $s_0$ be the least even integer with $s_0^D \ge 2L_{\mathrm{clk}}$. Traverse the $s_0^D$ tiles of a cube along a nearest-neighbor snake, formed recursively by traversing successive parallel slices in alternating order. Take \emph{the first $2L_{\mathrm{clk}}$ tiles} and fold back along that path, visiting each retained tile twice in separate registers. This keeps exactly the period $M_{\mathrm{clk}} = 4L_{\mathrm{clk}}$ of Theorem~\ref{thm:clock}, with the two on-site turns at the path endpoints. Along each forward edge flip the orientation of just the traversed coordinate. Retain each tile's orientation on the return. Thus adjacent copies of an address have equal transverse coordinates and are reflections along the traversed axis, also where the path changes direction. Place source clock copies in the receiving rows for the incoming controls.

The enclosing cube has side $O_D(s_0 L_{\mathrm{clk}} \nu)$. Since $s_0^D = \Theta_D(L_{\mathrm{clk}})$, its volume is $O_D(M_{\mathrm{clk}} k \nu^D)$ even counting the unused tiles. Equivalently, using the entire snake gives a variant with period $M'_{\mathrm{clk}} = 2s_0^D$. Each row then needs $M'_{\mathrm{clk}}/2 = s_0^D = O_D(L_{\mathrm{clk}})$ subpositions per direction, distributed with boundedly many per cell. Substituting $M'_{\mathrm{clk}}$ in the age and injection rules gives the same asymptotic costs.

\medskip
\noindent\emph{Cold start.}---Prepare the uniform superposition of $j$ by successive prefix rotations with squared amplitudes proportional to the numbers of completions. Reversibly compute the clock copies, place the data by controlled swaps, and prepare the disjoint Bell pairs at the positions prescribed for each age. One complete clock determines $j$ and suffices to uncompute the index. Sequential neighbor routing suffices for this preparation. For $r$ calls including initialization the depth is $T_{\mathrm{init}}(k) + r t_Q$, with no fault-tolerance guarantee (and bare-input initialization into any fixed output isometry remains subject to Proposition~\ref{prop:interface}). Keeping only $C_j$ at time $j$ would give moving stabilizer slices of growing period, each using basis states and Bell pairs alongside the data. The coherent sum in~\eqref{eq:F2} returns to a fixed nonstabilizer isometry on every record. A physical return to a Pauli interface incurs its crossing cost in Theorem~\ref{thm:execution} (and cf.\ Proposition~\ref{prop:interface} for interface-change overhead).
\end{proof}

% -------------------------------------------------------------------------
\subsection{Summary of Finite Algebraic and Combinatorial Checks}
\label{app:F2}

Selected algebraic identities, finite-instance parameter calculations, routing schedules, and negative controls supporting Theorems~\ref{thm:readout}--\ref{thm:clock} are checked directly by the accompanying self-contained Python verification script, which runs under standard Python~3.9 or later with assertions enabled using exact integer, bit-vector, and rational arithmetic (with a fixed deterministic seed for the two finite randomized Tanner suites and no external dependencies or file I/O). Table~\ref{tab:finite_checks} summarizes the exact scope and verified outputs for each theorem. These finite checks serve as independent sanity checks on concrete finite instantiations and sign conventions; they complement, and do not replace, the general asymptotic proofs in Appendices~\ref{app:thm1}--\ref{app:thm6}.

\begin{table}[htbp]
\centering
\caption{Summary of exact finite algebraic, combinatorial, spectral, and routing checks executed by the accompanying Python verification script for Theorems~\ref{thm:readout}--\ref{thm:clock}.}
\label{tab:finite_checks}
\begin{tabular}{@{}p{0.14\textwidth}p{0.26\textwidth}p{0.54\textwidth}@{}}
\toprule
Result & Checked finite objects & Exact verified scope and outputs \\
\midrule
Theorem~\ref{thm:readout} (App.~\ref{app:thm1}) &
Square-annulus CSS codes ($m=2,3,4$; rough and all-edge variants) &
Six instances ($n\in\{48,80,120,168,224,288\}$, $k=1$): exact check ranks, distances $(d_X,d_Z)=(4m+4,m)$ (rough) and $(m+1,4m)$ (all edges), and strip-prefix defect filling weights $\min\{j,d_{\mathrm{rad}}-j\}$ with $2\max_j \mathrm{fill}(j)\ge d_{\mathrm{rad}}-1$. \\
\addlinespace[4pt]
Theorem~\ref{thm:memory} (App.~\ref{app:thm2}) &
$\mathrm{SL}_3(\mathbb{F}_2)$ walk, Bell-wire subsystem lift, wire signs, and $\mathbb{Z}_{11}$ degree-3 Tanner witnesses &
$|\mathrm{SL}_3(\mathbb{F}_2)|=168$, diameter $6$, lazy gap $(3-\sqrt{2})/12$; Bell-wire lift of $[[4,2,2]]$ ($n=52$, max diameter $3$, gauge/center ranks $82/18$, $r_g=32$, $k=2$, $d_0=d_{\mathrm{dressed}}=2$, weight-2 logical counts $18$ and $594$); $524{,}288$ wire-decoder offset comparisons ($512$ allowed $(s,z)$ pairs $\times$ $64$ sector shifts $\times$ $16$ packed record shifts), $8{,}192$ initial frames, $8{,}192$ projector amplitudes in $\{-8,0,+8\}$ with counts $(384,7168,640)$; $\mathbb{Z}_{11}$ ($99$ faces) same-pivot stall control ($H=6$, $1$ collision, margin $-1$) and $1{,}000$ same-pivot, $1{,}000$ distinct-pivot, and $8{,}811$ exhaustive single-face data-error inputs ($99$ clean-readout plus $8{,}712$ with one corrupted readout coordinate; $6{,}057$ contractions, $5{,}398$ certified terminal witnesses). \\
\addlinespace[4pt]
Theorem~\ref{thm:latency} (App.~\ref{app:thm3}) &
Grouped $3^D$ cube shells ($D=2,3,4$), shared-environment commutators, and unit-speed $M\times M$ mesh &
All $2^{2^D}-1$ nonempty center sets in $D=2,3,4$ ($15$, $255$, and $65{,}535$ sets): max exits $(16,96,512)$ and inner bands $(12,56,240)$; $556$ commuting operator pairs across $8{,}896$ Pauli tests ($5{,}920$ nonidentity); exhaustive three-pass routing of all $(M^2)!$ permutations for $M=1,2,3$ ($1$, $24$, and $362{,}880$ permutations). \\
\addlinespace[4pt]
Theorem~\ref{thm:universal} (App.~\ref{app:thm4}) &
$3\times 3$ turn, weighted $\mathbb{F}_{128^2}$ GRS recovery, $\mathbb{F}_{32}$ phase contraction, $[[15,1,3]]$ RM signs, five-sweep mode, inner CSS, $\mathbb{F}_4$ roots, layout/folds, and five-level drift decoder &
$262{,}144$ turn labels ($65{,}536$ nonzero, $196{,}608$ zero, no-plus control rank $1$); $30$ weighted $64\times 64$ GRS cases ($t=4$, zero locator and three leading zeros); $\mathbb{F}_{32}$ ($m=24$, $K=3$) $5{,}832$ triples, $262{,}144$ phase words, $512$ bad-symbol contractions ($1{,}024$ terms each); $15{,}728{,}640$ weighted RM configurations ($1{,}474{,}560$ nonzero, $105$ two-leaf misdecodes); $2{,}560$ five-sweep histories ($336$ ties, two-bad control); $155$ inner CSS planes ($b=5$, $1{,}085$ pairs, $1{,}984$ checks); $4{,}095$ $\mathbb{F}_4$ bivariate polynomials with root counts $(3129,732,234)$; $14{,}408$ paths in $B_{\mathrm{tile}}=2^{27}$ and fold widths $1\text{--}64$ ($183{,}040$ sites); $129$ drift histories at $\rho=1/10$, progressive-cap control $(0,16)$ at $\rho=2/5$, and four-jump lift. \\
\addlinespace[4pt]
Theorem~\ref{thm:execution} (App.~\ref{app:thm5}) &
Restricted-subspace inequalities, slice counterexamples, positive-$q_{\mathrm{cut}}$ matchings, physical Bell spectra, and reset branches &
All $2{,}825$ ambient subspaces for $(k,r_g)=(2,1)$ and $(1,2)$ ($203{,}400$ pairs, $16{,}290$ strict; $5{,}193$ saturating $(W,T)$ pairs for $k=2$, $450$ varying profiles, $162$ varying maxima); $(T_X,T_Z)$ slice counterexamples ($\Delta=(0,1)$ and best $(1,0)$); $12$ positive matching examples at $k\in\{9,16,23\}$ giving $(q_{\mathrm{cut}},\Delta)\in\{(1,1),(2,2),(3,3)\}$; exact physical Bell spectra for $k=9$, $m=5$ ($R_I=8$, $\Delta=1$, bound $1/16$: $1/8^{\times 8}$ for $I$; $1/16^{\times 16}$, $1/32^{\times 32}$, and $\{1/96^{\times 16},5/96^{\times 16}\}$ for CNOT); reset-branch rank check (Schmidt rank $1$ vs.\ Bell rank $2$, acceptance $1/2$). \\
\addlinespace[4pt]
Theorem~\ref{thm:clock} (App.~\ref{app:thm6}) &
Reflected Bene\v{s} network, full/half reflection rails, $D=1,2,3$ handoffs, Bell-path signs~\eqref{eq:F3}, and fanout/erasure &
All $8!=40{,}320$ permutations on $k=8$ in $5$ reflected Bene\v{s} stages; $348$ full-rail and $60$ half-rail arrivals, $(1360,2336,17472)$ mirror handoffs in $D=1,2,3$, and $2$ same-tile turns per cycle; all $10{,}920$ computational-basis Bell-path contractions of lengths $1\text{--}6$ across $5{,}460$ distinct records ($2{,}604$ records with $\sigma=1$, i.e., $5{,}208$ negative-sign basis contractions), $4$ unused-link signs, and $512$ coherent fanout/erasure branches. \\
\bottomrule
\end{tabular}
\end{table}

% =========================================================================
% BIBLIOGRAPHY
% =========================================================================
\twocolumngrid

\end{document}